\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,margin=1.06in,headheight=15pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{tikz,enumitem,caption,fancyhdr,needspace,booktabs,tabularx}
\usetikzlibrary{arrows.meta,positioning}
\newcommand{\fieldguide}[1]{\par\medskip\noindent
{\small\renewcommand{\arraystretch}{1.16}\begin{tabularx}{\linewidth}{@{}lX@{}}
\toprule #1\\\bottomrule\end{tabularx}}\par\medskip}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{sea}{HTML}{087871}
\definecolor{water}{HTML}{B6E0DA}
\definecolor{plum}{HTML}{C6CAE6}
\definecolor{sand}{HTML}{FAD69A}
\definecolor{rust}{HTML}{B22F17}
\definecolor{ink}{HTML}{19374A}
\definecolor{ocean}{HTML}{006D6B}
\definecolor{land}{HTML}{92CCCA}
\definecolor{witnesscolor}{HTML}{A43B19}
\usepackage[colorlinks=true,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,
  pdftitle={Improved Bounds for the Rectilinear Polygon Cover Problem (Version 1)},
  bookmarksnumbered=true]{hyperref}

\setlist{itemsep=3pt,topsep=4pt,leftmargin=1.8em}
\renewcommand{\sectionmark}[1]{\markboth{\thesection\quad #1}{\thesection\quad #1}}
\renewcommand{\subsectionmark}[1]{}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem*{groupedjoin}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\synopsis}[1]{\par\smallskip\Needspace{5\baselineskip}\noindent
  \textcolor{ocean}{\bfseries\sffamily Proof idea.}\enspace #1\par\smallskip}
\newcommand{\steps}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\cR}{\mathcal R}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{doi.org/#1}}}}
\newcommand{\Hh}{\mathsf H}
\newcommand{\Vv}{\mathsf V}

\colorlet{pool}{water}
\colorlet{coral}{rust}
\colorlet{honey}{sand}
\definecolor{stone}{HTML}{E2EAF0}
\definecolor{dusk}{HTML}{59699A}

\title{Improved Bounds for the Rectilinear Polygon Cover Problem}

\author{
Bhaskar DasGupta \\
Department of Computer Science \\
University of Illinois Chicago \\
Chicago, IL 60607, USA \\
\emph{bdasgup@uic.edu}
\and 
Katie Kruzan \\
Department of Mathematics, Statistics \& Computer Science \\
University of Illinois Chicago \\
Chicago, IL 60607, USA\\
\emph{kkruza3@uic.edu}
}

\begin{document}

\maketitle

\renewcommand{\abstractname}{\textcolor{ink}{\sffamily Abstract}}
\pdfbookmark[1]{Abstract}{abstract}
\vspace{-6pt}
\begin{abstract}
\normalsize
\noindent
Let $P$ be a connected rectilinear polygon with $n$ vertices and $h$ holes.
We seek the minimum number $\theta$ of closed axis-parallel rectangles
contained in $P$ whose union is $P$. Overlaps are allowed.
Let $\alpha$ be the largest number of interior points of $P$ no two
of which lie in one such rectangle. All our algorithms are deterministic.
\begin{itemize}[leftmargin=1.35em,itemsep=5pt,topsep=5pt,parsep=0pt,
 label=\textcolor{ocean}{\textbullet}]
\item \textbf{Cover versus packing.}
For some absolute $c>0$, we construct a cover of size
$O\bigl(\alpha\log\alpha/2^{c\sqrt{\log\log\alpha}}\bigr)$.
This improves the bound $\theta/\alpha\le 2(1+\log_2\alpha)$
(\href{https://doi.org/10.1137/0402027}{Franzblau, \emph{SIAM J. Discrete Math.}
\textbf{2} (1989), 307--321}). The improvement surpasses every bound
of the form $\log\alpha/(\log\log\alpha)^k$ for fixed $k$.
\item \textbf{Approximation with holes allowed.}
We obtain an $O(\log\log\alpha)$-approximation even relative to the
fractional optimum. Since $\alpha\le(n-1)^2$, this gives
$O(\log\log n)$, improving $O(\sqrt{\log n})$
(\href{https://doi.org/10.1145/301250.301369}{Kumar and Ramesh,
\emph{STOC} 1999, 445--454}).
\item \textbf{Lower bound.}
We construct polygons with $\theta/\alpha$ increasing to $19/15$,
improving the reported lower bound $21/17-\varepsilon$
(\href{https://doi.org/10.1137/0602042}{Chaiken, Kleitman, Saks and Shearer,
\emph{SIAM J. Algebraic Discrete Methods} \textbf{2} (1981), 394--410}).
\item \textbf{Two matching covers.}
Two matchings give a $3/2$-approximation without holes. For nonrectangular
$P$ we use at most $\lfloor 3\theta/2\rfloor+h-1$ rectangles,
improving $2\theta+h-1$
(\href{https://doi.org/10.1137/0402027}{Franzblau, \emph{SIAM J. Discrete Math.}
\textbf{2} (1989), 307--321}).
\item \textbf{Boundary versus interior.}
For polygons without holes the least $\beta$ such that
$\theta\le\beta\theta_\partial$, where $\theta_\partial$ is the boundary
covering number, is $3/2$. This answers the question in the full version
of \href{https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2025.2}{Basu Roy
(\emph{APPROX/RANDOM} 2025, 2:1--2:23)}. The same constant is sharp
for fractional boundary covers.
\item \textbf{Planar supports.}
Deleting one of 21 maximal rectangles can destroy all planar boundary
supports. We refute Lemma~31, Observation~32 and Theorem~4 of Basu Roy's
conference paper. This leaves a gap in the proofs of all three PTAS
claims.
\item \textbf{Approximation schemes without holes.}
For covering the polygon, its boundary or its corners we give
$(1+\varepsilon)$-approximations with polynomial exponent independent
of $\varepsilon$. This improves our factor $3/2$ for the polygon and
establishes the two covering guarantees of Basu Roy independently of
the proposed local search.
\item \textbf{Approximation schemes with a fixed number of holes.}
For arbitrary $h$ and any $0<\varepsilon\le1$, we cover $P$ with at most
$(1+\varepsilon)\theta+A(\varepsilon)h$ rectangles, where $A$ depends
only on $\varepsilon$. The same bound holds for covering the boundary
or the corners with the corresponding optimum in place of $\theta$.
For fixed $h$ this yields a $(1+\varepsilon)$-approximation for all
three problems, with polynomial exponent independent of both $h$ and
$\varepsilon$.
\end{itemize}
\end{abstract}


\section{Introduction}\label{sec:main}

Let $P$ be a bounded, connected rectilinear polygon of positive area.
Its boundary consists of disjoint simple closed orthogonal curves,
one outer curve and one per hole, all included in $P$. After suppressing
collinear subdivisions, let $n$ count all vertices, or \emph{corners},
both convex and reflex. A \emph{feasible rectangle} is a closed
axis-parallel rectangle of positive area contained in $P$.
A \emph{cover} is a family of feasible rectangles with union $P$.
A \emph{packing}, or \emph{antirectangle}, is a set of interior points
with at most one in each feasible rectangle. Write $\theta=\theta(P)$
for the minimum cover size and $\alpha=\alpha(P)$ for the maximum
packing size. Thus $\alpha\le\theta$. Is $\theta/\alpha$ bounded by a
constant? This question is attributed to Erd\H{o}s \citep[\S6]{BD1997}.

\paragraph{Prior work.}
For convexity in both coordinate directions Chaiken et al.~\cite{Chaiken1981}
proved $\alpha=\theta$, and Gy\H{o}ri~\cite{Gyori1984} proved it for one.
Franzblau and Kleitman~\cite{FK1984} gave a quadratic algorithm.
In general Szemer\'edi's example has $\alpha=7$, $\theta=8$.
Chaiken et al.~\cite{Chaiken1981} also report ratios tending to $21/17$.
Heinrich-Litan and L\"ubbecke~\cite{HL2007} discuss the missing details.

Extending slices gives upper bounds of $2\alpha(1+\log_2\alpha)$
\citep[Theorem~2]{Franzblau1989} and $O(\theta\sqrt{\log n})$
\citep{KR1999} even with holes. A different bound of
$2\theta+h-1$ follows from Franzblau's partition
\citep[Theorem~1]{Franzblau1989}.

\paragraph{What does a hole cost?}
Consider a large polygon with a single hole. A rectangle may span
two distant parts of the polygon, yet a proposed replacement for it
may pass through the hole. We show how to check a replacement while
remembering only a small amount of information about each part.
For an arbitrary number of holes, this gives the additive term
$A(\varepsilon)h$ in Theorem~\ref{thm:hfixed}. For any fixed number
of holes, we can absorb that term into the approximation guarantee
or solve a bounded instance exactly.

\paragraph{Guide to the results.}
The first three results compare covering, packing and fractional
covering. The remaining results examine the geometry of the demands
and the role of holes. The table links each statement to its proof.
\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
Theorem & Main question & Proof sections\\
\midrule
\ref{thm:packing} & How many rectangles suffice in terms of $\alpha$? &
\ref{sec:grid}--\ref{sec:finish}\\
\ref{thm:newapprox} & How close can we get to the fractional optimum? &
\ref{ag97:coarea}--\ref{sec:rec97}\\
\ref{thm:cycles} & How large can the ratio $\theta/\alpha$ become? & \ref{sec:cycles}\\
\ref{thm:two-sweeps} & What can two matchings save? & \ref{sec:sweep}\\
\ref{thm:beta} & How much more can the interior cost than the boundary? & \ref{sec:beta}\\
\ref{thm:support} & Does a planar support survive deletion? & \ref{sec:counterexample}\\
\ref{thm:132scheme} & How do we approximate all three covers without holes? &
\ref{sec:132tiles}--\ref{sec:132fast}\\
\ref{thm:hfixed} & What changes when the polygon has holes? & \ref{sec:hresult}\\
\bottomrule
\end{tabularx}
\end{center}

\clearpage
\subsection{Two ways to measure the size of a cover}\label{intro:results}

Draw the horizontal and vertical lines supporting the edges of
$P$. A grid cell is \emph{occupied} if its interior lies inside $P$
and \emph{missing} otherwise. A \emph{full} rectangle consists
entirely of occupied cells. Two occupied cells \emph{see} each
other if their smallest spanning box is full. Thus a packing consists
of pairwise invisible cells.

A fractional cover assigns nonnegative weights to full rectangles
so that the weights at each occupied cell sum to at least one.
Let $z$ be the minimum total weight. Each rectangle meets
a packing at most once. Summing over a maximum packing gives
$a\le z\le\theta(P)$, where
\[
 a=\alpha(P),\qquad L=\log(2+a),\qquad \lambda=\log(2+L).
\]
We use $\log=\log_2$ and write $\ln$ for the natural logarithm. Section~\ref{sec:grid}
justifies the grid model.

\begin{mainthm}[Cover versus packing]\label{thm:packing}
A polynomial-time algorithm returns a cover $\mathcal A$ such that,
for some absolute $c>0$ and $a\to\infty$,
\[
     \frac{\theta(P)}{a}\ \le\ \frac{|\mathcal A|}{a}
           \ =\ O\left(\frac{L}{2^{c\sqrt{\lambda}}}\right).
\]
\end{mainthm}

The improvement surpasses every bound of the form
$\log\alpha/(\log\log\alpha)^k$ for fixed $k$. Indeed,
$2^{c\sqrt{\lambda}}/\lambda^k\to\infty$ because
$c\sqrt{\lambda}-k\log\lambda\to\infty$ as $\lambda\to\infty$.

\begin{mainthm}[Improved approximation]\label{thm:newapprox}
Let $z=\theta^*(P)$ denote the fractional optimum. Let $m$ be the
smaller grid dimension in Section~\ref{sec:grid}.
A deterministic polynomial-time algorithm returns a cover $\mathcal C$ with
\[
     \frac{|\mathcal C|}{\theta(P)}
     \le\frac{|\mathcal C|}{z}
     \le 7\log_2\log_2(2+m)+O(1).
\]
In particular the ratio is $O(\lambda)$, or $O(\log\log a)$
as $a\to\infty$. Since $a\le(n-1)^2$, this also gives
$O(\log\log n)$ as $n\to\infty$.
\end{mainthm}

\paragraph{Why the two problems require different arguments.}
Suppose no rectangle contains
more than $k$ of $N$ witness cells. Every fractional cover then
has weight at least $N/k$. This is the counting principle behind
the use of witnesses in the strip analysis of Kumar and Ramesh
\cite{KR1999}. This count alone does not yield a packing
of comparable size. In the identity
\[
 \frac{\theta(P)}{a}=\frac{\theta(P)}{z}\,\frac{z}{a},
\]
Theorem~\ref{thm:newapprox} bounds the first factor by $O(\lambda)$
without controlling the second.
Theorem~\ref{thm:packing} bounds the product directly.

\medskip
\noindent
\begin{minipage}[c]{.26\linewidth}
\centering
\begin{tikzpicture}[x=.53cm,y=.53cm,font=\small]
  \fill[land!38] (0,6)--(2,6)--(2,4)--(4,4)--(4,2)--(6,2)--(6,0)--(7,0)--(7,7)--(0,7)--cycle;
  \draw[step=1,ink!32,thin] (0,0) grid (7,7);
  \draw[ink!70] (0,0) rectangle (7,7);
  \foreach \x/\y in {1/5,3/3,5/1} {
     \fill[ink] (\x,\y) rectangle ++(1,1);
     \draw[white,thin] (\x+.25,\y+.25)--++(.5,.5) (\x+.25,\y+.75)--++(.5,-.5);
  }
  \foreach \x/\y in {.5/6.5,2.5/4.5,4.5/2.5,6.5/.5}
    \fill[ocean] (\x,\y) circle (.235);
  \node[text=witnesscolor,font=\bfseries] at (6.5,6.5) {$q$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.70\linewidth}
\textbf{A cell can see an entire packing.}
Each dot sees $q$ along a full rectangle in the shaded region.
Yet the box spanned by any two dots contains a missing cell
(marked $\times$). Extending the staircase gives
arbitrarily many dots with the same property. Thus a large number
of dots visible from $q$ can be harmless if we never select $q$.
This distinction will matter in the proof of
Theorem~\ref{thm:packing}.
\end{minipage}

\medskip
\noindent
The algorithms of Theorems~\ref{thm:packing}, \ref{thm:newapprox} and~\ref{thm:two-sweeps}
do not need $a$. Taking their smallest cover gives all three guarantees.

\clearpage
\subsection{A lower bound from shifted five-cycles}\label{intro:lower}

How large can the ratio in Theorem~\ref{thm:packing} be?
The next result gives a family on which both factors in
$\theta/\alpha=(\theta/z)(z/\alpha)$ are bounded away from one.

\begin{mainthm}[A family with ratio tending to $19/15$]\label{thm:cycles}
For every integer $k\ge1$ there is a connected rectilinear polygon $P_k$
with holes such that
\[
\begin{aligned}
 \alpha(P_k)&=15k^2+6k+1,\\
 \theta^*(P_k)&=17k^2+6k+1,\\
 \theta(P_k)&=19k^2+6k+1.
\end{aligned}
\]
In particular, $\theta(P_k)/\alpha(P_k)$ increases to $19/15$.
\end{mainthm}

Already $P_4$ has $\theta/\alpha=329/265>21/17$. Thus any universal
constant in the question of Erd\H{o}s must be at least $19/15$.
Whether such a constant exists remains open.

\paragraph{Why share rectangles?}
Suppose five marked cells see one another exactly along a cycle.
Two can be packed and three rectangles are needed to cover them.
Suppose five rectangles cover the remaining cells, each with a witness
invisible to every mark and to the other four witnesses. Then the
ratio falls from $3/2$ on the marks alone to $(5+3)/(5+2)=8/7$
on the whole polygon. We arrange many cycles so that some of the
surrounding rectangles serve four tiles at once.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=0.38cm,y=0.38cm]
\fill[plum] (0,0) rectangle (3,1);
\fill[water] (5,0) rectangle (7,1);
\fill[water] (18,0) rectangle (20,1);
\fill[plum] (22,0) rectangle (25,1);
\fill[plum] (0,1) rectangle (3,2);
\fill[sand] (3,1) rectangle (4,2);
\fill[water] (5,1) rectangle (7,2);
\fill[water] (18,1) rectangle (20,2);
\fill[sand] (21,1) rectangle (22,2);
\fill[plum] (22,1) rectangle (25,2);
\fill[plum] (0,2) rectangle (3,3);
\fill[sand] (3,2) rectangle (4,3);
\fill[water] (5,2) rectangle (7,3);
\fill[water] (18,2) rectangle (20,3);
\fill[sand] (21,2) rectangle (22,3);
\fill[plum] (22,2) rectangle (25,3);
\fill[sand] (1,3) rectangle (5,4);
\fill[water] (5,3) rectangle (7,4);
\fill[sand] (7,3) rectangle (8,4);
\fill[sand] (17,3) rectangle (18,4);
\fill[water] (18,3) rectangle (20,4);
\fill[sand] (20,3) rectangle (24,4);
\fill[sand] (3,4) rectangle (5,5);
\fill[water] (5,4) rectangle (7,5);
\fill[sea!55] (7,4) rectangle (18,5);
\fill[water] (18,4) rectangle (20,5);
\fill[sand] (20,4) rectangle (22,5);
\fill[water] (0,5) rectangle (5,6);
\fill[sea!55] (7,5) rectangle (18,6);
\fill[water] (18,5) rectangle (20,6);
\fill[sand] (20,5) rectangle (22,6);
\fill[water] (0,6) rectangle (5,7);
\fill[sea!55] (7,6) rectangle (18,7);
\fill[water] (20,6) rectangle (25,7);
\fill[sand] (3,7) rectangle (4,8);
\fill[sea!55] (4,7) rectangle (7,8);
\fill[sea!80] (7,7) rectangle (18,8);
\fill[sea!55] (18,7) rectangle (20,8);
\fill[sea!80] (20,7) rectangle (21,8);
\fill[water] (21,7) rectangle (25,8);
\fill[sea!55] (4,8) rectangle (7,9);
\fill[sea!80] (7,8) rectangle (18,9);
\fill[sea!55] (18,8) rectangle (21,9);
\fill[sand] (21,8) rectangle (22,9);
\fill[sea!55] (4,9) rectangle (7,10);
\fill[sea!80] (7,9) rectangle (18,10);
\fill[sea!55] (18,9) rectangle (21,10);
\fill[sea!55] (4,10) rectangle (7,11);
\fill[sea!80] (7,10) rectangle (18,11);
\fill[sea!55] (18,10) rectangle (21,11);
\fill[sea!55] (4,11) rectangle (7,12);
\fill[sea!80] (7,11) rectangle (18,12);
\fill[sea!55] (18,11) rectangle (21,12);
\fill[sea!55] (4,12) rectangle (7,13);
\fill[sea!80] (7,12) rectangle (18,13);
\fill[sea!55] (18,12) rectangle (21,13);
\draw[white,line width=.22pt] (0,0)--(0,13);
\draw[white,line width=.22pt] (1,0)--(1,13);
\draw[white,line width=.22pt] (2,0)--(2,13);
\draw[white,line width=.22pt] (3,0)--(3,13);
\draw[white,line width=.22pt] (4,0)--(4,13);
\draw[white,line width=.22pt] (5,0)--(5,13);
\draw[white,line width=.22pt] (6,0)--(6,13);
\draw[white,line width=.22pt] (7,0)--(7,13);
\draw[white,line width=.22pt] (8,0)--(8,13);
\draw[white,line width=.22pt] (9,0)--(9,13);
\draw[white,line width=.22pt] (10,0)--(10,13);
\draw[white,line width=.22pt] (11,0)--(11,13);
\draw[white,line width=.22pt] (12,0)--(12,13);
\draw[white,line width=.22pt] (13,0)--(13,13);
\draw[white,line width=.22pt] (14,0)--(14,13);
\draw[white,line width=.22pt] (15,0)--(15,13);
\draw[white,line width=.22pt] (16,0)--(16,13);
\draw[white,line width=.22pt] (17,0)--(17,13);
\draw[white,line width=.22pt] (18,0)--(18,13);
\draw[white,line width=.22pt] (19,0)--(19,13);
\draw[white,line width=.22pt] (20,0)--(20,13);
\draw[white,line width=.22pt] (21,0)--(21,13);
\draw[white,line width=.22pt] (22,0)--(22,13);
\draw[white,line width=.22pt] (23,0)--(23,13);
\draw[white,line width=.22pt] (24,0)--(24,13);
\draw[white,line width=.22pt] (25,0)--(25,13);
\draw[white,line width=.22pt] (0,0)--(25,0);
\draw[white,line width=.22pt] (0,1)--(25,1);
\draw[white,line width=.22pt] (0,2)--(25,2);
\draw[white,line width=.22pt] (0,3)--(25,3);
\draw[white,line width=.22pt] (0,4)--(25,4);
\draw[white,line width=.22pt] (0,5)--(25,5);
\draw[white,line width=.22pt] (0,6)--(25,6);
\draw[white,line width=.22pt] (0,7)--(25,7);
\draw[white,line width=.22pt] (0,8)--(25,8);
\draw[white,line width=.22pt] (0,9)--(25,9);
\draw[white,line width=.22pt] (0,10)--(25,10);
\draw[white,line width=.22pt] (0,11)--(25,11);
\draw[white,line width=.22pt] (0,12)--(25,12);
\draw[white,line width=.22pt] (0,13)--(25,13);
\draw[ink,line width=.32pt] (0,0)--(3,0);
\draw[ink,line width=.32pt] (5,0)--(7,0);
\draw[ink,line width=.32pt] (18,0)--(20,0);
\draw[ink,line width=.32pt] (22,0)--(25,0);
\draw[ink,line width=.32pt] (3,1)--(4,1);
\draw[ink,line width=.32pt] (21,1)--(22,1);
\draw[ink,line width=.32pt] (0,3)--(1,3);
\draw[ink,line width=.32pt] (4,3)--(5,3);
\draw[ink,line width=.32pt] (7,3)--(8,3);
\draw[ink,line width=.32pt] (17,3)--(18,3);
\draw[ink,line width=.32pt] (20,3)--(21,3);
\draw[ink,line width=.32pt] (24,3)--(25,3);
\draw[ink,line width=.32pt] (1,4)--(3,4);
\draw[ink,line width=.32pt] (8,4)--(17,4);
\draw[ink,line width=.32pt] (22,4)--(24,4);
\draw[ink,line width=.32pt] (0,5)--(3,5);
\draw[ink,line width=.32pt] (5,5)--(7,5);
\draw[ink,line width=.32pt] (18,6)--(20,6);
\draw[ink,line width=.32pt] (22,6)--(25,6);
\draw[ink,line width=.32pt] (0,7)--(3,7);
\draw[ink,line width=.32pt] (5,7)--(7,7);
\draw[ink,line width=.32pt] (18,7)--(20,7);
\draw[ink,line width=.32pt] (3,8)--(4,8);
\draw[ink,line width=.32pt] (22,8)--(25,8);
\draw[ink,line width=.32pt] (21,9)--(22,9);
\draw[ink,line width=.32pt] (4,13)--(21,13);
\draw[ink,line width=.32pt] (0,0)--(0,3);
\draw[ink,line width=.32pt] (0,5)--(0,7);
\draw[ink,line width=.32pt] (1,3)--(1,4);
\draw[ink,line width=.32pt] (3,0)--(3,1);
\draw[ink,line width=.32pt] (3,4)--(3,5);
\draw[ink,line width=.32pt] (3,7)--(3,8);
\draw[ink,line width=.32pt] (4,1)--(4,3);
\draw[ink,line width=.32pt] (4,8)--(4,13);
\draw[ink,line width=.32pt] (5,0)--(5,3);
\draw[ink,line width=.32pt] (5,5)--(5,7);
\draw[ink,line width=.32pt] (7,0)--(7,3);
\draw[ink,line width=.32pt] (7,5)--(7,7);
\draw[ink,line width=.32pt] (8,3)--(8,4);
\draw[ink,line width=.32pt] (17,3)--(17,4);
\draw[ink,line width=.32pt] (18,0)--(18,3);
\draw[ink,line width=.32pt] (18,6)--(18,7);
\draw[ink,line width=.32pt] (20,0)--(20,3);
\draw[ink,line width=.32pt] (20,6)--(20,7);
\draw[ink,line width=.32pt] (21,1)--(21,3);
\draw[ink,line width=.32pt] (21,9)--(21,13);
\draw[ink,line width=.32pt] (22,0)--(22,1);
\draw[ink,line width=.32pt] (22,4)--(22,6);
\draw[ink,line width=.32pt] (22,8)--(22,9);
\draw[ink,line width=.32pt] (24,3)--(24,4);
\draw[ink,line width=.32pt] (25,0)--(25,3);
\draw[ink,line width=.32pt] (25,6)--(25,8);
\draw[ink,dashed,line width=.6pt] (12.5,-.2)--(12.5,13.22);
\draw[rust,line width=.9pt] (3.14,8.14)--(3.86,8.86) (3.14,8.86)--(3.86,8.14);
\draw[rust,line width=.9pt] (5.14,5.14)--(5.86,5.86) (5.14,5.86)--(5.86,5.14);
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (1.5,3.5) {A};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (3.5,1.5) {B};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (3.5,7.5) {C};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (4.5,4.5) {D};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (7.5,3.5) {E};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (17.5,3.5) {E};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (20.5,5.5) {D};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (21.5,1.5) {B};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (21.5,8.5) {C};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (23.5,3.5) {A};
\end{tikzpicture}
\caption{Two adjacent tiles of $P_4$. The dashed line passes through
the shared column. Each tile has five marked cells $A,B,C,D,E$ in gold.
The two $C$'s and the two $D$'s lie at different heights across the seam.
The two missing cells marked $\times$ obstruct the respective pairs.
The teal and lavender regions are covered by the surrounding rectangles.}
\label{fig:cycle-seam}
\end{center}

\paragraph{Why shift the marks?}
If a single rectangle can cover one mark in each of two cycles,
the other four marks in each cycle can be covered in pairs.
Five rectangles then cover both sets of marks, losing a unit of the
intended lower bound. We align the shared rectangles but stagger the
marks as in Figure~\ref{fig:cycle-seam}. Section~\ref{sec:cycles}
rules out all visibility between marks of different tiles, even across
several seams. It also accounts for all unmarked cells. The $4k^2$
cycles then contribute two packing points and three rectangles apiece,
while $7k^2+6k+1$ additional rectangles contribute equally to both optima.

\clearpage
\subsection{Covering a polygon without holes}\label{intro:disk}

For polygons without holes, Franzblau's partition theorem
\citep[Theorem~1]{Franzblau1989} gives a cover of size at most $2\theta-1$.
Can the factor two be improved by allowing overlap? A related question
compares the optimum for the entire polygon with the optimum for its boundary.

Let $h$ be the number of holes. A \emph{boundary cover} consists of feasible
rectangles whose union contains $\partial P$, including all hole boundaries.
Write $\theta_\partial$ for the minimum size of such a family and
$z_\partial=\theta_\partial^*$ for the least total weight if each boundary
point only needs covering weight at least one. Thus
\[
  z_\partial\le\theta_\partial\le\theta,\qquad
  z_\partial\le z\le\theta .
\]

\begin{mainthm}[Two matching covers]\label{thm:two-sweeps}
For every nonrectangular $P$ a deterministic algorithm constructs a cover
$\mathcal D$ of the entire polygon satisfying
\[
 |\mathcal D|\ \le\ \left\lfloor\frac{3z_\partial}{2}\right\rfloor+h-1
 \ \le\ \left\lfloor\frac{3\theta}{2}\right\rfloor+h-1.
\]
It uses $O(n^3)$ operations on the coordinate grid. If $P$ is a rectangle
it returns $P$ itself. In particular, it is a $3/2$-approximation for
polygons without holes.
\end{mainthm}

\paragraph{Why look in both directions?}
Merge equal horizontal runs in consecutive rows into tiles.
A tile can have gaps in the neighboring row across its bottom or top.
If one rectangle covers the exposed parts of two tiles, we can often
use that rectangle in place of both. Narrower neighbors extend into the
two tiles and fill what remains. A bipartite matching finds disjoint
pairs. A rectangle with both ends on the same tile cannot represent
an edge in this matching. After a quarter turn its ends belong to two
different tiles, unless the polygon itself is a rectangle. Section~\ref{sec:sweep} accounts for both matchings together
against one fractional boundary cover. There is no need to solve the fractional program.

\begin{mainthm}[Sharp comparison with the boundary]\label{thm:beta}
Over all rectilinear polygons without holes,
\[
 \sup_P\frac{\theta(P)}{\theta_\partial(P)}
 =\sup_P\frac{\theta(P)}{z_\partial(P)}=\frac32 .
\]
\end{mainthm}

Basu Roy \citep[full version, \S7, Fig.~7]{BR2025} asked for the first supremum and
gave a family proving the lower bound $3/2$. Section~\ref{sec:beta} gives
coordinates and verifies both optima for that family. The algorithm is
optimal on those polygons. Section~\ref{sec:sweep-examples} separately
examines its output relative to $\theta$. No finite polygon without holes
can attain ratio $3/2$, because of the subtraction of one in
Theorem~\ref{thm:two-sweeps} and the exact solution for a rectangle.

\paragraph{What deletion can save.}
For $\theta=20$ and $h=0$, the partition bound is $39$ and ours is $29$.
Both sweeps attain $29$ even after deletion in
Section~\ref{sec:sweep-20}. A tie can also hide a saving. On the
$7\times9$ board in Section~\ref{sec:sweep-tie}, both lists have ten
entries but only one reduces to nine. With repetitions the worst-case
ratio approaches $3/2$ by Proposition~\ref{prop:sweep-bars}.
Whether it can do so after deletion, taking the worst permitted
execution as in Section~\ref{sec:sweep-examples}, remains open.

\clearpage
\subsection{Planar supports and local search}\label{intro:boundary-support}

Suppose that each boundary point must be covered. Can we draw a planar
graph on the available rectangles so that, for each boundary point $p$,
the rectangles containing $p$ form a connected part of the graph?

More precisely, let $\mathcal F$ be a family of containment-maximal
rectangles of $P$. Write
\[
   \mathcal F(p)=\{R\in\mathcal F:p\in R\}.
\]
A \emph{boundary support} is a graph $G$ on $\mathcal F$ such that
$G[\mathcal F(p)]$ is connected whenever $p\in\partial P$ and
$\mathcal F(p)\ne\varnothing$ \citep[Definition~9]{BR2025}.
The word \emph{induced} matters. A path between two rectangles containing
$p$ may use only rectangles that also contain $p$.

\begin{mainthm}[Loss of planarity after one deletion]\label{thm:support}
There is a simple orthogonally convex polygon $P$, a family $\mathcal F$
of 21 containment-maximal rectangles of $P$, and a rectangle
$D\in\mathcal F$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item $\mathcal F$ admits a planar boundary support.
\item Every boundary support of $\mathcal F\setminus\{D\}$ contains
a $K_{3,3}$ minor. This holds even if connectivity is required only
at convex corners of $P$.
\item The 20 remaining rectangles are the union of two minimum covers
of $P$, each of size 11. Both are also minimum boundary covers.
\end{enumerate}
\end{mainthm}

\synopsis{Use two staircases of the polygon to specify rows and columns
of an array of rectangles. Six corners on the first staircase force
six disjoint triples to be connected. Nine corners on the second
force the edges of a $K_{3,3}$ between those triples. With the extra
rectangle present, one crossing can be made a vertex. Deleting it
forces a nonplanar minor in \emph{every} possible support.}

\paragraph{Consequences for local search.}
Basu Roy \citep[Lemma~31 and Theorem~4]{BR2025} asserts that planar
boundary supports are inherited by subfamilies and that every family of
maximal rectangles of a simple polygon has such a support.
Theorem~\ref{thm:support} disproves both assertions.
Section~\ref{sec:obs32} also gives a direct counterexample to
Observation~32 in the proof of Lemma~31.

The conference paper uses Theorem~4 to derive three polynomial-time
approximation schemes (PTASs). The table uses the conference numbering \citep[pp.~2:19--2:20]{BR2025}.

\begin{center}
\small\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Result & Problem for which a PTAS is claimed & Results used\\
\midrule
Theorem 1 & Covering the boundary & Theorem 4 and Lemma 10\\
Theorem 2 & Covering the corners & Theorem 4 and Lemma 10\\
Theorem 3 & Maximum set of rectangles pairwise disjoint on the boundary & Theorem 4 and Lemma 11\\
\bottomrule
\end{tabularx}
\end{center}

Section~\ref{sec:ptas-impact} explains the gaps in the three proofs.
Theorem~\ref{thm:132scheme} below establishes approximation schemes for
both covering problems by a different algorithm. The independent set
question and the analysis of the proposed local search remain separate.

\clearpage

\subsection{Efficient approximation schemes without holes}\label{intro:132}
First suppose $h=0$. The three problems below differ only in the
points that the rectangles must cover. For Corner Cover we count
every genuine turn of the boundary. Collinear subdivision points
are omitted.
\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{.95\linewidth}{@{}lXc@{}}
\toprule
Problem & Required points & Optimum\\
\midrule
Interior Cover & All of $P$, including its boundary & $\theta$\\
Boundary Cover & All of $\partial P$ & $\theta_{\partial}$\\
Corner Cover & All convex and reflex corners & $\theta_c$\\
\bottomrule
\end{tabularx}
\end{center}

\noindent
For both approximation schemes, the coordinates and the accuracy
parameter $0<\varepsilon\le1$ are rational numbers, each given by
a binary integer numerator and a positive binary integer denominator.
The total binary input length $N$ includes the encoding of $\varepsilon$.

\begin{mainthm}[Efficient approximation scheme]\label{thm:132scheme}
Assume $h=0$. For each of the three problems let $k$ be its optimum. For
$0<\varepsilon\le1$ a deterministic algorithm returns a cover of size
at most $(1+\varepsilon)k$. Its running time is
$f(1/\varepsilon)N^{O(1)}$, where $N$ is the binary input length
and the polynomial exponent is independent of $\varepsilon$.
One can take $f(1/\varepsilon)=
\exp(O(\varepsilon^{-4}\log^3(2/\varepsilon)))$
by Corollary~\ref{cor:132fast}.
\end{mainthm}

\noindent
We call such an algorithm an \emph{efficient polynomial-time
approximation scheme} (EPTAS). Theorem~\ref{thm:two-sweeps} remains
useful for its cubic running time and its guarantee relative to the
fractional boundary optimum. Here the comparison is relative to the integral optimum
of the chosen problem. Even for a polygon without holes, a minimum
boundary cover can leave interior cells uncovered. Our algorithm handles
interior demands directly.

\paragraph{The obstacle.}
A small separator in a partition of the polygon need not cut few
rectangles. In a broad staircase, many rectangles can cross the same
row and continue through many more rows. Cutting all of them in two
could cost an appreciable fraction of the optimum. We instead separate
the demands and determine which parts of an optimal rectangle can be
paired again, possibly with different partners.

\paragraph{Which graph to separate.}
Instead of a graph on the chosen rectangles, we draw a graph on groups
of tiles. Its definition uses only the polygon. Opposite groups are
adjacent when they meet along the boundary. Two groups can intersect
deep inside the polygon without sharing any boundary interval. These
missing edges will tell us when different portions of a covering
rectangle can be recombined.

\clearpage

\clearpage
\subsection{How the approximation scheme works}\label{sec:132guide}

Partition $P$ into horizontal tiles by extending each horizontal run as
far as its width stays exactly the same. Repeat vertically. Each
partition has a tree of adjacent tiles. A point off the dividing lines
has a horizontal and a vertical label.

\steps{Leave at most two components in each direction}
Mark a small fraction of the tiles in each tree and cover the marked
tiles. Also cover the common strip between consecutive marks when it
exists. A remaining demand then lies near one end of its column and
near one end of its row. Any rectangle can serve remaining demands in
at most two components of each tree. It can therefore use at most four
pairs of component labels.

\steps{Represent only boundary contacts}
Join a horizontal component and a vertical component if they meet along
a positive length of the polygon boundary. The resulting graph is
planar. After grouping small branches, a separator leaves pieces with
bounded numbers of tiles. A rectangle's assigned demands belong to at
most two pieces, since all demands sharing a horizontal component stay
together.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small\sffamily]
\foreach \s in {0,7.3}{
\begin{scope}[shift={(\s,0)}]
\fill[water!55,rounded corners=7pt] (0,0) rectangle (2.13,2.45);
\fill[sand!50,rounded corners=7pt] (4.05,0) rectangle (6.18,2.45);
\foreach \x/\y/\t in {0.55/1.86/A,1.58/0.56/B,4.60/1.86/C,5.63/0.56/F}
 \node[draw=ink,fill=white,minimum size=6.7mm,circle,inner sep=0pt] (\t) at (\x,\y) {$\t$};
\draw[ocean,very thick] (A)--(B) (C)--(F);
\ifdim\s pt=0pt
 \draw[rust,densely dashed,thick] (A)--(F) (B)--(C);
 \node[ink] at (3.09,-.42) {Two tests for one shared box};
\else
 \draw[ink,thick] (2.13,1.24)--(2.62,1.24) (3.56,1.24)--(4.05,1.24);
 \node[draw=ink,rounded corners=2pt,fill=white] at (3.09,1.24) {$+1$};
 \node[ink] at (3.09,-.42) {One pair in the linear program};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Two parts of a rectangle lie in distinct pieces. Solid edges
are boundary contacts. The dashed pairs intersect inside the polygon
but have no boundary contact. We will prove that both dashed pairs
admit all the substitutions needed to combine the two parts.}
\label{fig:132story}
\end{center}

\steps{Use the missing contacts}
Consider the two pieces in Figure~\ref{fig:132story}. A rectangle serving
both certifies that $A$ meets $F$ and $C$ meets $B$ inside $P$. Neither
pair can be a boundary contact across the separation. Each intersection
therefore contains a complete grid. With this fact, the linear program
can record how many pairs to make, leaving their individual identities
undecided.

\steps{Use two consecutive scales}
There may still be too many different pairs of labels. We group them
more coarsely for the linear program than for the planar separator.
Coarsening can create new boundary contacts. Each particular contact
can appear for the first time only once, so trying sufficiently many
successive scales controls this loss. The other losses come from
preselection, separator tiles and rounding.

\clearpage

\subsection{Approximation with a fixed number of holes}\label{intro:hfixed}

We now allow holes and retain all three objectives from
Section~\ref{intro:132}. For Boundary Cover and Corner Cover the
demands include the boundary curves of the holes and their corners,
respectively.

\begin{mainthm}[Approximation with an additive cost per hole]\label{thm:hfixed}
For every $0<\varepsilon\le1$, a deterministic algorithm covers $P$
by at most
\[
                   (1+\varepsilon)\theta(P)+A(\varepsilon)h
\]
rectangles in time $f(1/\varepsilon)N^{O(1)}$, where $N$ is the binary
input length. The same conclusion holds for Boundary Cover and Corner
Cover with $\theta(P)$ replaced by the respective optimum. The function
$A$ is given explicitly in~\eqref{eq:hA}. For each of the three problems
one can obtain a $(1+\varepsilon)$-approximation in time
$F(h,1/\varepsilon)N^{O(1)}$.
\end{mainthm}

\noindent
The first estimate applies even when $h$ grows with the input.
Compared with the bound of Theorem~\ref{thm:two-sweeps}, it lowers the
coefficient of $\theta$ from $3/2$ to $1+\varepsilon$ for
$\varepsilon<1/2$, at the expense of a larger coefficient of $h$.
The second estimate gives an EPTAS for each fixed $h$. The polynomial
exponent is independent of both parameters.

\paragraph{What can go wrong when two blocks are paired?}
Consider a rectangular frame. Each of its four sides can contain
a long thin rectangle, yet the box spanned by the four corners
contains the hole. Thus the tests at the corners that suffice for
a disk can accept an infeasible box. We record the two marked tiles
through which a block must extend toward its partner. These two
\emph{gates} determine a corner of a smaller box. The local tests
fill the outer bands of the proposed rectangle. We check the box
between the two pairs of gates directly for holes. The check depends
only on the types, so we can still choose partners by matching counts.

\paragraph{Where the additive cost enters.}
Each tile graph has $h$ edges outside a spanning tree. We mark their
endpoints and keep the remaining paths in the tree. The contact graph
now lies on a surface of genus $h$. We pay for tiles at a set of
vertices whose deletion makes the graph planar. The cost includes a
term proportional to $\sqrt{Dhk}$ at scale $D$, where $k$ is the
chosen optimum. Since all scales are bounded in terms of the accuracy,
we can charge part of this term to $\varepsilon k$ and the rest to
a function of $\varepsilon$ times $h$.

\paragraph{How to choose the algorithm.}
A large number of turns forces $k$ to be large enough to absorb
$A(\varepsilon/2)h$ into $\varepsilon k/2$. Otherwise the number
of turns is bounded in terms of $h$ and $\varepsilon$, so we can
enumerate all covers on the compressed grid. The decision uses only
the number of turns and holes. Section~\ref{sec:hresult} gives the
threshold and proves both guarantees.

\clearpage

\subsection{Combining packings across different scales}\label{intro:scale}

\paragraph{Where the logarithm enters the sweep.}
Take one horizontal slice for each distinct rectangle produced by
Franzblau's sweep. A family of these slices is \emph{separated} if
we can choose vertical lines so that each slice meets exactly one
chosen line. From such a family we can pack at least half as many
points as there are slices. To handle a general family, one first
chooses at most $a$ lines meeting every slice. Indeed, for intervals
on the horizontal axis the minimum number of piercing points equals
the maximum number of disjoint projections, and disjoint projections
give a packing here. Taking the median
line and recursing to its left and right partitions the slices
into at most $1+\log a$ separated families, one per depth
\citep[Lemmas~5--7, pp.~314--315]{Franzblau1989}. Each depth can use the full
packing bound $a$. A point chosen at one depth may see a point
chosen at another.

\paragraph{Paying for several scales at once.}
Fix an integer $b\ge2$. We would like one group of $b$ consecutive
powers of two to cost $O(a)$ rectangles. We can do this for part
of the polygon, provided we handle the remaining cells separately.
We need only cover a set of representatives. If every maximal
rectangle through $x$ also contains $y$, covering $x$ by such a rectangle
takes care of $y$ as well. We keep one cell for each
inclusion-minimal set of maximal rectangles through a cell.

In a collection of disjoint vertical strips, extend a row segment
that reaches the right edge of its strip as far as possible up
and down. Look for a missing cell in the strip on one of the rows
of this extension. It must be to the left of the segment.
Such an omission is useful even outside the strip. It can prevent
a packing point on that row from seeing \emph{any} point in an
earlier strip. This lets two packings account for the selected
extensions across all strips together, at cost at most $2a$
(Lemma~\ref{lem:strip70}).

We apply this argument in both directions on each axis, using
shifted strips so that a nearby obstruction cannot always fall
just beyond a cut. Section~\ref{sec:reduce} shows that after
$O(1+L/b)$ rounds, every remaining representative cell has
scales $s,t$, powers of two, such that \emph{every} maximal
rectangle through the cell has
\[
       s\le \text{width}<2^{b+1}s,\qquad
       t\le \text{height}<2^{b+1}t .
\]
Each such rectangle also contains the entire aligned $s$-by-$t$
block of that cell. The lower scale measures how far we can move
inside a block that all these rectangles have in common. The upper
limit follows because the strip construction has already dealt
with cells whose runs extend much farther than this common region.

\paragraph{Why the local packing numbers add.}
If two width scales differ by a factor of at least $2^{b+1}$,
the two width ranges are disjoint. Any rectangle containing both
could be extended to a maximal one, contradicting these ranges.
The same argument works for height. At equal scales we put
sufficiently distant tiles together. We use tiles of size
$2^{b+1}s$ by $2^{b+1}t$. Sorting the exponents of $s,t$
modulo $b+1$ and tile indices modulo two gives
$4(b+1)^2$ classes. Within each class we can unite the packings
from its different tiles and scales. Compressing each block to a
cell leaves boards of side at most $2^{b+1}$.

We now require all crossings of the selected horizontal and
vertical runs in each tile. An added crossing inherits the width
limit from its row and the height limit from its column. The common
block is inherited as well. Thus even packings that use these new
crossings add up to at most $a$ within a class. If $F(u)$ bounds the cost of
covering crossings on a board of side at most $u$ relative to
their packing number, \eqref{eq:strip71} gives
\[
 \frac{|\mathcal A_b|}{a}
 \le O(1+L/b)+4(b+1)^2 F(2^{b+1}).
\]

\clearpage
\subsection{How two placements can share their survivors}\label{intro:four}

\paragraph{What one greedy step needs.}
Section~\ref{sec:product} reduces crossings to arrays of full lines
at a cost polynomial in $\log u$. Suppose a greedy step covers
$k$ of $M$ uncovered sites. To pay for it we seek a packing of
size comparable to $M/k$, allowing even sites already covered.

Sample $\lfloor M/k\rfloor$ uncovered sites uniformly with replacement.
The expected number of hits per permitted rectangle is at most one. The probability
of at least $D=8(1+\lceil\log u\rceil)$ hits is at most $1/D!$.
Since $u^4/D!<1$, some sample has fewer than $D$ hits per rectangle.
Keeping a hit and clearing its row and column removes at most $2D$
hits. The retained sites form a permutation in rank order
(Lemma~\ref{lem:sample}). Only the proof uses sampling.

\paragraph{Which pairs need to be ruled out?}
Move each mark weakly left on its own row, using distinct columns.
If the box spanned by two new sites contains more than $D$
\emph{original} marks, the sites cannot see each other. Call
all other pairs \emph{charged}. A set without a charged pair packs.

Bounding visibility from the left at every site would also let
us color in column order. But even after moving marks and discarding
half, the best uniform bound costs $2^{\Theta(\sqrt{\log u})}$
(Sections~\ref{sec:old}--\ref{sec:lift-ex-title}). At $u=2^{b+1}$
this limits $b$ to order $\lambda^2$ in Section~\ref{intro:scale}.
Unused sites can force this loss even when $\theta=\alpha$.

\paragraph{Matching two solutions.}
We bound the average number of charged neighbors in every subset of
the sites we retain. We can then remove vertices of low degree and
color in reverse order just once. Split a permutation of order $r$
into horizontal slabs and vertical bins of size $\lceil\sqrt r\rceil$.
If the slab procedure retains a fraction $p$ and the bin procedure
acts on its survivors, the final fraction may be only $p^2$.
Repeated squaring would undo the gain of a balanced split.

Instead run the bin procedure on original marks. Each output
offers a column, which we call a slot. In a slab, match the rows
of slab outputs to slots whose sources occur a little earlier
in column order. For example, if two lists of length $M$ each
supply about $pM$ items, we can match order $pM$ of them by
injecting both sets into order $pM$ positions and using coincidences.
A further shift spreads the columns evenly in short intervals.
This is what lets the next level use a short list again.

\paragraph{When many marks occupy one cell.}
A single cell might supply most of a list. Now the slot
count can fluctuate too much. We count the actual slots in
a packet of rows first. Only marks with a corresponding slot
can request a row. To protect a request from distant observers
we choose a split in the rows and a split in the bins.
Several choices can interfere. We activate them rarely and
give active requests many copies. A bound on the number of
surviving columns in every interval makes it possible to give
the surviving copies distinct real rows.

\paragraph{The sharper bound.}
The final step groups consecutive bins within each slab.
Groups spanning several bins have bounded mass. A bin of
larger mass forms its own group. We can now use the packet
construction almost everywhere, with one common set of
available columns. This keeps the individual rate fixed
throughout the recursion. For $J=1+\lceil\log u\rceil$
each of $O(\log J)$ levels costs $O(\log J)$ threshold
bits. Thus $\log F(u)=O((\log J)^2)$, allowing
$b=\lfloor2^{c\sqrt{\lambda}}\rfloor$ for small $c>0$.

\clearpage
\subsection{One threshold for all the smaller boards}\label{intro:round}

Why does the strip analysis give a square root? Kumar and Ramesh
\cite{KR1999} distinguish jumps in strip length by a factor of at
least $2^t$ from smaller changes. Their bound contains a term
$O((\log n)/t)$ for large jumps and a term $O(t)$ from counting
witnesses. Balancing the two gives $O(\sqrt{\log n})$. This
tradeoff limits the estimate. The strip algorithm may do better.

For Theorem~\ref{thm:newapprox} we let an optimal fractional cover
guide the choice of rectangles. A rectangle can serve parts of
many strips. The difficulty is to preserve that sharing across cuts.

\paragraph{One board for each slab and one for all slabs.}
Let $m$ be the number of rows and put $B=\lceil\sqrt m\rceil$.
Pad with empty rows to obtain $B$ slabs of $B$ rows each. Keep a
board for each slab and make one more board with a single row per
slab. A cell on this last board is occupied only if its column is
occupied throughout that slab. Thus we can expand each rectangle
chosen there through all the rows it represents.

\medskip
\noindent
\begin{minipage}[c]{.42\linewidth}
\centering
\begin{tikzpicture}[x=.47cm,y=.186cm,font=\footnotesize]
  \foreach \y in {0,5,10,15,20} {
   \fill[ink!4] (0,\y) rectangle (4,\y+5);
   \draw[ink!65] (0,\y) rectangle (4,\y+5);
  }
  \fill[land!65] (.8,5) rectangle (3.2,20);
  \foreach \y in {3,20}
    \fill[witnesscolor!28] (.8,\y) rectangle (3.2,\y+2);
  \foreach \y in {1,...,24}
    \draw[ink!23,very thin] (0,\y)--(4,\y);
  \draw[ink,thick] (.8,3) rectangle (3.2,22);
  \foreach \y in {5,10,15,20}
    \draw[ink!80] (0,\y)--(4,\y);
  \foreach \y/\t in {2.5/1,7.5/2,12.5/3,17.5/4,22.5/5}
     \node[anchor=east,text=ink] at (-.05,\y) {$\t$};
  \draw[witnesscolor] (3.2,21)--(4.45,21) node[right] {Rows 21--22};
  \draw[witnesscolor] (3.2,4)--(4.45,4) node[right] {Rows 4--5};
  \draw[ocean] (3.2,12.5)--(4.45,12.5) node[right,align=left] {Slabs 2--4\\in one piece};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}
\textbf{One rectangle of weight $w$.}
On a board with 25 rows, a rectangle spanning rows 4 through
22 contains three whole slabs. These form one rectangle on
the board of slabs. The two short pieces touch the top of
the first slab and the bottom of the last. All three pieces keep
weight $w$. Passing all three to the next round could triple
the weight. We show that at most one must continue.
\end{minipage}

\paragraph{Who covers a cell?}
Several fractional rectangles can meet a cell, some covering its
whole slab and others only part of it. Suppose they contribute
$0.6$ and $0.4$, respectively. Neither part alone supplies a full
unit. We could assign the cell to the board of slabs when $0<\tau\le0.6$ and to its own slab when
$0.6<\tau\le1$. Using one threshold $\tau$ everywhere lets
neighboring cells be covered by the same purchase. To continue
recursively, the assignments must agree along runs of cells.

We therefore give each horizontal run $C$ a value $p_C$ and each
vertical run $V$ a value $q_V$. Their intersection requires
coverage when $q_V<\tau\le p_C$. The available weight there must
be at least $p_C-q_V$. Initially $p_C=1$ and $q_V=0$ everywhere.

\paragraph{Why one split works along a whole run.}
Fix a horizontal run on the board of slabs. In the slab it
represents, let $p_i$ denote the horizontal value on row $i$
through this run and $q_x$ the vertical value in column $x$.
Extend each partial piece sideways as far as possible. If it
meets the run on row $i$, it now covers its full width there.
Thus the contribution $g_i$ from partial pieces is constant along
that row of the run. The weight $h_x$ from whole slabs is
constant down column $x$. At every intersection,
$p_i-q_x\le g_i+h_x$. Consequently the largest shortfall
\[
   r=\max\{0,\max_i(p_i-g_i)\}
   \qquad\text{satisfies}\qquad
   p_i-r\le g_i,\quad r-q_x\le h_x .
\]
For an original demand $q_x<\tau\le p_i$, use the board of slabs
if $\tau\le r$ and the individual slab otherwise. The two
inequalities give exactly the fractional guarantees needed on the
two boards. This is the transfer in~\eqref{eq:pass97}.

\clearpage
\subsection{Why only one piece continues}\label{intro:cost}

\paragraph{Rectangles that touch an end row.}
Consider a board with no column occupied from bottom to top.
Look up from the bottom and retain the columns that have been
occupied on every row so far. Their consecutive intervals can
shrink, split or disappear. They form a forest, and each interval
represents a full rectangle extending down to the bottom row.
A rectangle touching the bottom can put its entire weight on
one vertex, the component containing it at its last row.

For a cell on a vertical run reaching the bottom, a path in this
forest lists rectangles that all cover that cell. At each vertex
take the larger of its starting value and the value passed on by
its parent, using zero for any missing value. Subtract the assigned
weight, stopping at zero. Buy the vertex's rectangle if this
subtraction takes the value from at least $\tau$ to below $\tau$.
Between successive vertices the value can only increase. Thus a
path starting at or above the threshold and ending below it must
contain a purchase. For uniform $\tau$, the probability of
buying a vertex is at most its assigned weight. The reflected
forest handles the top. Section~\ref{sec:project97} takes care
of full columns by paying for some demands directly and transferring
the rest to neighboring columns.

\paragraph{Keeping the remainder in one piece.}
Call a rectangle that misses both end rows a \emph{middle}
rectangle. It may meet many components.
Only the components at its left and right edges can change
while we traverse its rows. We pay for those boundary pieces
directly. The interior components persist, so we can insert
separator rows where components change and keep the remaining
columns of the rectangle together. The separators let the
lower threshold on a vertical run change with its component. The surviving part of a middle
rectangle crosses only occupied separators. It therefore contributes
at most one rectangle of the same weight to a smaller problem
(Figure~\ref{fig:middle97}).

Now return to the slabs. A rectangle meeting more than one slab
has at most two partial pieces, each touching an end row.
Only the piece representing whole slabs can continue. A rectangle
inside one slab has only one piece to begin with. Hence the
\emph{sum} of the weights sent to all smaller boards is at most
the original weight. The number of boards does not multiply
the recursive cost.

\paragraph{The double logarithm.}
Let $K(m)$ be a rounding guarantee per unit weight on boards
with at most $m$ rows. Let $U$ and $M$ denote the total weights
of end and middle pieces on all boards of one round. For initial
weight $W$, we have $U+M\le3W$ and $M\le W$. The direct cost is
at most $2U+3M\le7W$ in expectation, and only $M$ enters the
recursive estimate. Including the separator rows,
Lemma~\ref{lem:split97} gives
\[
 K(m)\le 7+K(2\lceil\sqrt m\rceil-1)\quad(m>16),
 \qquad K(16)\le16 .
\]
Each round roughly halves the logarithm of the row count.
After $\log\log(2+m)+O(1)$ rounds the board is small enough
to cover row by row. At the root every occupied cell is required for every
$\tau\in(0,1]$. The same threshold is used in every branch, and
the purchases change only at polynomially many rational breakpoints.
Trying one threshold between successive breakpoints gives a
deterministic cover of size at most the mean. Finally, the shorter grid dimension satisfies
$m+1\le2a$ by~\eqref{eq:dimension}, so the factor is
$O(\log\log a)$ as $a\to\infty$.

\paragraph{Reading the proofs.}
After the grid reduction in Section~\ref{sec:grid},
Sections~\ref{sec:cuts}--\ref{sec:finish} prove Theorem~\ref{thm:packing},
Sections~\ref{ag97:coarea}--\ref{sec:rec97} prove Theorem~\ref{thm:newapprox}
and Section~\ref{sec:cycles} proves Theorem~\ref{thm:cycles}.
Sections~\ref{sec:sweep}--\ref{sec:counterexample} prove
Theorems~\ref{thm:two-sweeps}--\ref{thm:support}.
Sections~\ref{sec:132tiles}--\ref{sec:hresult} prove
Theorems~\ref{thm:132scheme} and~\ref{thm:hfixed} independently of
Theorem~\ref{thm:support}.

\clearpage
\subsection{How the proofs of Theorems A and B fit together}\label{sec:guide}

The proofs of Theorems~\ref{thm:packing} and~\ref{thm:newapprox} start with a grid whose shorter side has fewer than $2a$ cells.
The left branch compares a cover with a packing. The right branch rounds
a fractional cover.

\begin{center}
\begin{tikzpicture}[font=\small,box/.style={draw=ink!55,rounded corners=2pt,
 align=center,inner sep=3pt,text width=5.84cm,minimum height=9mm},
 endbox/.style={box,draw=ocean,fill=land!19},
 link/.style={-{Stealth[length=4.2pt]},thick,ink!80}]
\node[endbox] (g) at (0,0) {Grid model and dimensions\\Section~\ref{sec:grid}};
\node[box] (a) at (-3.47,-1.43) {Cut strips and separate scales\\Sections~\ref{sec:cuts}--\ref{sec:reduce}};
\node[box] (b) at (-3.47,-2.77) {Complete the product and sample\\Sections~\ref{sec:product}--\ref{sec:sample}};
\node[box] (c) at (-3.47,-4.11) {Match the rows to available columns\\Sections~\ref{sec:setup81}--\ref{sec:slots128}};
\node[box] (d) at (-3.47,-5.45) {Project charged pairs and color once\\Theorem~\ref{thm:sharp128}, Sections~\ref{sec:join14}--\ref{sec:sum81}};
\node[endbox] (e) at (-3.47,-6.79) {Theorem~\ref{thm:packing}, Section~\ref{sec:finish}\\Cover versus packing};
\node[box] (f) at (3.47,-1.43) {Choose one common threshold\\Section~\ref{ag97:coarea}};
\node[box] (h) at (3.47,-2.77) {Pay for the two ends\\Theorem~\ref{ag97:local}};
\node[box] (i) at (3.47,-4.11) {Pass on at most one piece per label\\Lemma~\ref{lem:split97}};
\node[box] (j) at (3.47,-5.45) {Iterate and choose a threshold\\Theorem~\ref{thm:round97}};
\node[endbox] (k) at (3.47,-6.79) {Theorem~\ref{thm:newapprox}, Section~\ref{sec:rec97}\\Cover versus fractional cover};
\draw[link] (g.south)--++(0,-.21)-|(a.north);
\draw[link] (g.south)--++(0,-.21)-|(f.north);
\foreach \p/\q in {a/b,b/c,c/d,d/e,f/h,h/i,i/j,j/k} \draw[link] (\p)--(\q);
\end{tikzpicture}
\end{center}

\paragraph{Further results.}
Section~\ref{sec:entropy97} adapts rounding to the distribution of rectangle heights.
\mbox{Sections~\ref{sec:old}--\ref{sec:lift-ex-title}} show why controlling visibility at every site limits the packing argument.

\paragraph{Computational model.}
Coordinates and, for the schemes, $\varepsilon$ are rational numbers
encoded as in Section~\ref{intro:132}. Time is measured in the total bit
length. Ranks preserve incidence, and covers lift to the original coordinates. The linear program in Section~\ref{sec:rec97}
has a zero-one matrix and unit costs and demands. A basic optimum has
polynomial bit length. Rounding uses rational arithmetic. Only the
analysis needs the packing.

\paragraph{Counting the staircase rectangles.}
Najman \citep[pp.~16, 32]{Najman2014} claims a factor of $8/3$ for horizontal
\textsc{Partition/Extend} with duplicates removed. For a coordinate realization
of Franzblau's staircase \citep[Fig.~5, p.~311]{Franzblau1989}, take $k\ge2$ layers of $k$ rectangles each, with layer $i$ formed by
\[
 R_{ij}=[2i+4j,\,2i+4j+3]\times[4ki-j,\,4ki-j+6k],
 \qquad 0\le i,j<k .
\]
The line $y=4ki+2k+\tfrac12$ meets only layer $i$. Mark the centers
of its $k$ intervals. Gaps separate marks on this line. The next layer
shifts two units right, so its marked line misses every marked column
of layer $i$. This separates each mark from all higher marks. Thus
$\theta=k^2$.

Sweep upwards, counting each maximal horizontal run once while its span
stays unchanged. Each layer gives $k$ runs of width three. Between
layers $i$ and $i+1$, measure $x$ from $2i$. The upper rectangles start
from right to left, creating runs $[4j,4k+1]$ for $j=k-1,\ldots,0$.
The lower rectangles then end from right to left, leaving runs
$[0,4j+1]$ for $j=k-1,\ldots,1$ and exposing the upper width-three runs.
These $2k-1$ wider spans are distinct. No wide run can extend through
a marked line, and a shifted layer separates repeated width-three spans.
Thus vertical extension leaves $k^2+(k-1)(2k-1)$ distinct rectangles.
At $k=9$ we have $\theta=81$ and $217>(8/3)\cdot81=216$. Deleting rectangles covered
by narrower ones is a separate variant \citep[pp.~319--320]{Franzblau1989}.
\clearpage

\section{Cells, widths and vertical runs}\label{sec:grid}

\subsection{The finite model}

Draw the vertical lines supporting vertical edges of the boundary of $P$
and the horizontal lines supporting horizontal edges. Use the distinct
coordinates of these lines, ignoring subdivisions of a straight edge.
Work inside the bounding box of $P$. Each open grid cell is wholly
inside $P$ or wholly outside it. Call a cell of the first kind
\emph{occupied}. Every other cell, including any cell beyond the
grid, is \emph{missing}. For containment we use the closure of an
occupied cell. Their union is $P$.

Number the columns from left to right and the rows from bottom to top,
starting at zero. A point of the board is a cell $p=(x_p,y_p)$.
All intervals of indices are inclusive. A \emph{full rectangle}
$X\times Y$ is a product of nonempty intervals of columns and rows
consisting entirely of occupied cells. All lengths on the board count
cells, even if grid lines in the polygon are unequally spaced.

\begin{lemma}[Grid reduction]\label{lem:grid}
The minimum number of full rectangles covering the occupied cells is
$\theta(P)$. The maximum number of occupied cells with no two in a
common full rectangle is $a$.
\end{lemma}
\synopsis{Use the vertex coordinates to round rectangles outwards.
For packings, pass from cells to their centers, or assign points
on grid lines to incident occupied cells.}
\begin{proof}
Round each side of a feasible rectangle out to the next grid line,
leaving a side on a grid line fixed. The enlarged rectangle consists
of the closures of the cells whose open interiors met the interior of
the original rectangle. Every such cell is occupied. This converts
any continuous cover to a grid cover of at most the same size.
Conversely a grid cover fills $P$, including its boundary.

The centers of a cell packing form a continuous packing, since
a rectangle containing two centers could be rounded to a full
rectangle containing both cells. In the other direction assign each
point of a continuous packing to any occupied cell whose closure
contains it. This applies also on interior grid lines. A full rectangle
containing two assigned cells would contain both points. Thus the
assignment is injective and gives a cell packing.
\end{proof}

Two occupied cells \emph{see} each other if their smallest spanning
box is full. This is equivalent to lying in some common full rectangle.
A packing is therefore a set of cells no two of which see each other.
A \emph{demand} is an occupied cell designated for coverage.
To cover any set of demands we may use every full rectangle of the board. Covering a cell
never removes it from the board. For the polygon, packing witnesses may be any occupied cells.
When we specify a local problem with a restricted packing set,
we say so explicitly.

\paragraph{Fractional covers.}
Let $\cR$ be the finite family of all full rectangles and $P_g$ the
set of occupied cells. A fractional cover assigns a nonnegative
weight $w_R$ to each $R\in\cR$. Its optimum is
\[
  z=\theta^*(P)=
   \min\left\{\sum_{R\in\cR} w_R \ \middle|\
       w_R\ge 0\ (R\in\cR),\quad
       \sum_{R\ni p}w_R\ge 1\ (p\in P_g)\right\}.
\]
Rounding rectangles outwards preserves every covered point, so the
same value is obtained by allowing finite weighted covers of the polygon.
Summing the constraints over a maximum packing counts each weight
at most once. An integral cover gives weights zero or one. Hence
\begin{equation}\label{eq:sandwich}
                     a\le z\le\theta(P).
\end{equation}

\Needspace{9\baselineskip}
\subsection{How many scales can occur?}

Let $g$ be the larger grid dimension, counting cells.
We claim that
\begin{equation}\label{eq:dimension}
                    g+1\le 2a,\qquad g+1\le n .
\end{equation}
\synopsis{Group the boundary segments by the side on which the
polygon lies. One witness per coordinate in a group gives a
packing, since the next witness has an obstruction just behind it.}
Consider each horizontal boundary coordinate having a segment with
interior immediately above it. Choose one cell immediately above
such a segment. Given two chosen cells, the cell immediately below
the higher one is missing and lies in their spanning box. Thus these
chosen cells pack. There are at most $a$ such coordinates, and at
most $a$ with interior below by reflection. Every horizontal grid
line is counted at least once. This argument includes edges of holes.

Exchanging the axes gives the same bound on the number of vertical grid lines. Each
grid coordinate occurs at a vertex, which proves the second inequality.
Thus a grid with $g$ rows or columns has at most $1+\lfloor\log g\rfloor
=O(L)$ powers of two up to that dimension.

\subsection{A width through a cell}

A \emph{width through $p$} is an interval $W$ of columns containing
$x_p$ that is full on row $y_p$. Fix $W$ and extend the whole interval
up and down until the first missing cell on either side. Denote the
resulting largest interval of rows by
$I(W,p)=[b_W,t_W]$. Each row immediately outside this interval,
if present, has a missing cell in $W$.
For $W=\{x_p\}$ we call $I(W,p)$ the \emph{vertical run} of $p$.

\section{One cut in each of several strips}\label{sec:cuts}

A \emph{strip} is an interval of columns with all rows available.
In each of several disjoint strips use the last column $t$ as a cut.
For a cell $p=(x,y)$ in the strip, test whether the segment $[x,t]$
is full on row $y$. If so, extend this whole segment vertically
as far as possible through $y$. Let $J$ be its row interval.
The cell \emph{qualifies} if some row of $J$ has a missing
cell in the strip. That omission is strictly to the left of $x$.

\begin{lemma}[Cuts at strip edges]\label{lem:strip70}
The qualifying cells in all strips together can be covered by at
most $2a$ full rectangles. The same holds with all cuts at the
first column of their strips and the test reversed, or with the
axes interchanged.
\end{lemma}
\synopsis{Sweep towards each cut. The selected row intervals form
a forest. Count leaves together with the parents that grow upwards.
Use the leaves again when counting those that grow downwards.}
\begin{proof}
\steps{Construct the cover}
Process qualifying cells in each strip in increasing column order,
breaking ties arbitrarily. If the current cell has not been covered
by the selections in this strip, select $[x,t]\times J$ as above.
The horizontal intervals of successive selections can only shrink.
Consequently, if a later row interval meets an earlier one, it
contains the entire earlier interval. The containment is strict,
since equality would mean that the new cell had already been covered.

In each strip organize the selected row intervals in a forest,
with parent the smallest strict superset when one exists.
For a selected interval $J$ write $W_J$ for its horizontal interval.
Choose $z_J\in W_J$ with a missing cell in row $\max J+1$.
Such a column exists by maximality, allowing the row above the board.
We call this missing cell the upper obstruction of $J$.

\steps{Place marks on the leaves and on parents with one child}
Let $l$ be the total number of leaves, and $b'$ the number of
nodes with at least two children. At a leaf $J$ choose a row
$e\in J$ having a strip omission and mark $(z_J,e)$. That
omission is strictly to the left of the mark.

For a node $J$ with only child $I$, the child was selected
earlier and $W_I\supseteq W_J$. The demand causing the selection
of $J$ must therefore be outside $I$. Let $u$ and $f$ count
these parents according as the new row is above or below $I$.
If above, mark $(z_J,\max I+1)$. This row lies in $J$. It has an
omission in $W_I$ by maximality of the child's row interval.
That omission is strictly to the left of $W_J$.

\steps{Combine the marks into two packings}
The $l+u$ marks form a packing. Across strips use the left
omission of the later mark. For disjoint intervals in one strip,
the upper obstruction of the lower mark separates the pair.
For nested intervals the larger must be a parent with one child
and the smaller lies in that child. The smaller interval's upper
obstruction is thus no higher than the larger interval's mark,
and lies inside the box of the two marks. Hence $l+u\le a$.

Choose new leaf marks using lower obstructions, keeping the same
dirty rows $e$. Reversing the vertical argument gives $l+f\le a$.
The leaves need not have the same columns in the two packings.
Counting forest edges gives $b'\le l$. The number of rectangles
is at most $l+b'+u+f\le2l+u+f\le2a$. Horizontal reflection
covers the other edge, and transposition exchanges the axes.
\end{proof}

The rectangles purchased in a strip may overlap. The saving is that
the cost is paid once for the whole family of disjoint strips.

\section{From the polygon to small crossing problems}\label{sec:reduce}

A \emph{complete run} is a maximal consecutive interval of occupied cells
on one row or one column. In the \emph{crossing problem} we have a
binary board of occupied and missing cells. Select some complete
horizontal runs and some complete vertical runs. Demand all cells
belonging to both a selected horizontal run and a selected vertical run.
The covering rectangles must be full and may extend beyond these cells.
The packing must consist entirely of demands.

Here is the reduction we will use. Let $g$ be the larger of the
dimensions of the grid of $P$. Suppose we can cover the crossings on
any board with at most $m$ rows and $m$ columns for at most $F(m)$
times the packing number of those crossings.
For every integer $b\ge2$, with $B=2^b$, we will construct a cover
$\mathcal A_b$ satisfying
\begin{equation}\label{eq:strip71}
 \frac{|\mathcal A_b|}{a}
 \le 16\left(1+\frac{\log g}{b-1}\right)+4(b+1)^2 F(2B).
\end{equation}
\synopsis{The first term pays for strips. To understand the second term,
imagine sorting the remaining demands into small boxes.
If a packing in one box can be combined with those in other boxes,
their total size is at most $a$. We arrange this by controlling
the dimensions of every maximal rectangle through each demand.
The main care is to preserve that control when new crossings are added.}

\subsection{Which cells have to be covered?}
Call a full rectangle \emph{maximal} if it is inclusion-maximal among
full rectangles. Every full rectangle extends to one by finiteness.

For an occupied cell $q=(x,y)$ let $\sigma(q)$ be its
\emph{signature}, the set of all inclusion-maximal full rectangles
containing it. Keep one representative of each inclusion-minimal
signature, with minimality tested against all occupied cells.
A cover of the representatives, extended to maximal rectangles,
covers the board. Indeed every signature contains a minimal one,
and the chosen maximal rectangle covering its representative
belongs to every signature containing it.

Write $H_q$ for the vertical extension of the complete horizontal
run through $q$ and $V_q$ for the horizontal extension of its
complete vertical run. Both are maximal. For instance, $H_q$ cannot be
widened on the original row, and its height was already extended
as far as possible. Write $X_R,Y_R$ for the
two index intervals of a rectangle. Every maximal rectangle
containing $q$ contains the \emph{core}
\[
                  K_q=X_{V_q}\times Y_{H_q}.
\]
Indeed its row interval lies in $Y_{V_q}$, so its columns can be
extended to include $X_{V_q}$ over that entire height. The two
intervals meet at $x$, and maximality gives the inclusion.
Transpose for the row interval. Conversely its width and height
cannot exceed $W_q=|X_{H_q}|$ and $T_q=|Y_{V_q}|$.

For an interval $[l,r]$ the inclusive distances of $x$ to
its ends are $x-l+1$ and $r-x+1$. Let $d_q$ be the smaller inclusive distance of $x$ to the ends
of $X_{V_q}$ and $e_q$ the analogous distance of $y$ in $Y_{H_q}$.
On a nearer horizontal side the first column outside $X_{V_q}$
is $x'=x\pm d_q$. It has an omission somewhere on $Y_{V_q}$.
Allow empty padding at all edges.

\begin{lemma}[Edge test]\label{lem:edge71}
Suppose $\sigma(q)$ is minimal. In any strip of at most $W_q$
consecutive columns containing $x$ and $x'$, the cell $q$ qualifies
for the cut at one of the two strip edges in Lemma~\ref{lem:strip70}.
\end{lemma}
\synopsis{Follow the column of $q$ to the first row with an omission.
If the run there reached neither edge, its signature would be
strictly smaller. The edge it reaches supplies the cut.}
\begin{proof}
If row $y$ has an omission in the strip, its complete run through
$x$ must still reach an edge, by its length. That edge works.
Otherwise move from $y$ along column $x$ toward the indicated
omission in column $x'$, within $Y_{V_q}$. Let $f$ be the first
row encountered with any omission in the strip.

Suppose the run at $(x,f)$ misses both strip edges. Every maximal
rectangle through $(x,f)$ then has all its columns in that strip.
All intervening rows through $y$ are full across the strip.
Consequently every such rectangle extends through $y$ and contains
$q$. But $H_q$ spans the strip and cannot contain $(x,f)$. Thus
$\sigma(x,f)$ would be strictly contained in $\sigma(q)$.
This is the only step requiring minimality.

Use an edge reached by the run at $(x,f)$. Between $x$ and this
edge all rows from $y$ through $f$ are full. The extension of that
width therefore includes the row $f$ with its omission, as required.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.44cm,y=.44cm,font=\small]
\foreach \shift in {0,15}{
 \begin{scope}[shift={(\shift,0)}]
 \fill[land!45] (0,0) rectangle (10,5);
 \draw[step=1,white,thin] (0,0) grid (10,5);
 \draw[ink!60,thin] (0,0) rectangle (10,5);
 \end{scope}
}
\fill[ink!80] (7,3) rectangle (8,4);
\draw[step=1,ink!40,thin] (0,0) grid (10,5);
\draw[ink,very thick] (0,3) rectangle (6,4);
\fill[witnesscolor] (5.5,3.5) circle (.17);
\node[below left,inner sep=1pt] at (5.22,3.00) {$q$};
\node[above] at (5,5.2) {Omission on the demand row};
\begin{scope}[shift={(15,0)}]
\fill[ink!80] (7,3) rectangle (8,4);
\draw[step=1,ink!40,thin] (0,0) grid (10,5);
\draw[ink,very thick] (0,1) rectangle (6,4);
\fill[witnesscolor] (5.5,1.5) circle (.17);
\node[below left,inner sep=1pt] at (5.22,1.01) {$q$};
\draw[->,witnesscolor,thick] (5.5,1.85)--(5.5,3.48);
\node[right] at (10,3.5) {$f$};
\node[above] at (5,5.2) {First omission above};
\end{scope}
\end{tikzpicture}
\caption{Two local edge tests. The shaded cells are occupied and
the dark cell is missing. In each panel the heavy outline shows
a full rectangle reaching the left cut and a row with an omission.
Only the portion of the board within the strip is shown.}
\label{fig:edge71}
\end{figure}

For comparison, put a full row of length three between two rows
containing just their middle cell. At the central cell either edge
cut sees only the clean middle row. Its signature properly contains
the signature of an end of the vertical bar.

\paragraph{Paying for the large ratios.}
If $W_q\ge Bd_q$, choose the least power $k$ of $B/2$ at least $d_q$,
including $1$. Then $d_q\le k$ and $2k\le Bd_q\le W_q$.
Use two partitions into strips of length $2k$, shifted by $k$
relative to one another. The $d_q$ consecutive boundary positions
between $x$ and $x'$ cannot contain a boundary of each partition,
as these boundaries are at least $k$ apart. One strip therefore
contains both columns. By Lemma~\ref{lem:edge71} one of its edge
cuts works. For each $k$ take both partitions and both edge choices.
Each is a one-sided application of Lemma~\ref{lem:strip70}, so the
total cost is at most $8a$ per power. Only strips meeting the
board are needed. The padding adds no occupied cells.

There are at most $1+\lfloor\log_2 g/(b-1)\rfloor$ powers, since
$k\le W_q/2\le g$. Transpose to treat $T_q\ge Be_q$. This proves the
first term of \eqref{eq:strip71}. Every remaining representative
satisfies $W_q<Bd_q$ and $T_q<Be_q$.

\subsection{Separating and compressing the remaining demands}

For each survivor choose powers of two $s,t$ with
$s\le d_q<2s$ and $t\le e_q<2t$. Every maximal rectangle through
it has width in $[s,2Bs)$ and height in $[t,2Bt)$, by the core
and run bounds. Classify the two exponents modulo $b+1$.
Different scale pairs in one class are mutually incompatible.
In a differing coordinate the larger scale is at least $2B$
times the smaller, so no common maximal rectangle is possible.

For each fixed $s,t$, partition into aligned tiles of width $2Bs$
and height $2Bt$, again padding as needed. Record both tile indices
modulo two. Distinct tiles of the same parity pair have a whole
tile between them on some axis. No maximal rectangle through a
survivor can reach the other tile. We have $4(b+1)^2$ classes.

\paragraph{Completing the crossings.}
In one tile take the original complete row and column runs of its
assigned representatives. Demand every intersection of these
chosen runs. Each lies in the tile because its two coordinates
come from representatives there. The width bound $W_q<2Bs$
is inherited from the row run and the height bound $T_q<2Bt$
from the column run. The margin $d_q$ is inherited from the
column run, since that run fixes $V_q$ and its column.
Similarly $e_q$ comes from the row run. All four estimates
therefore survive at each added intersection, even if its
signature is not minimal. As a result, packings of the enlarged
sets can be united across the tiles and scales of one class.

\begin{lemma}[Compression]\label{lem:compress71}
Split the tile into $2B$ by $2B$ blocks of width $s$ and height $t$.
Make a small cell occupied exactly when its whole block is full.
The images of the enlarged demands form a crossing set on this
small board, and both its cover and its packing numbers agree
with those of the enlarged set in the original board.
\end{lemma}
\synopsis{Every maximal rectangle covering a demand contains the demand's
whole block. This lets us project rectangles and lift them back
while preserving visibility. Then identify the runs whose
crossings give exactly the projected demands.}
\begin{proof}
The block of an enlarged demand lies in its core, since the
coordinate differences from that demand are at most $s-1$ and
$t-1$. Hence its image is occupied. A small full rectangle lifts
to a full rectangle. Conversely, extend any original full rectangle
to a maximal one. For each enlarged demand it covers, it contains
the entire corresponding block. The smallest rectangular array
spanning these blocks lies inside the extension and is full.
This proves equality of cover numbers and equivalence of pairwise
visibility. Two demands with the same image cannot both pack,
so the packing numbers agree as well.

Through the images of the assigned representatives select the
complete small row and column runs. At a crossing of such runs,
take the original row of the first representative and column
of the second. All intervening blocks along each run are full,
so the two original runs intersect there. Conversely an enlarged
demand shares an original row run with the representative
supplying its row. The preceding rectangle comparison puts their
blocks on the same small row run. The column argument is identical.
This gives exactly the required crossing set.
\end{proof}

\steps{Conclusion of the reduction}
Use $F(2B)$ in each compressed tile and lift the covers.
For a fixed class the local packing numbers sum to at most $a$
by the separation after completion. This gives the second term
of \eqref{eq:strip71}. Extend all purchases maximally to cover
every signature. Only demanded cells were counted in the local
packings. Arbitrary unmarked cells need not have the required
separation across scales.

\section{From crossings to products of full lines}\label{sec:product}

We need one further reduction. In a \emph{full-line problem}, selected
rows run all the way across the board and selected columns all the way
from bottom to top. Every intersection of a selected row and a selected
column is demanded. This makes a difference. In a general crossing
problem the row of one demand need not reach the column of another.

\begin{lemma}[Completing the lines]\label{lem:product71}
Suppose we have an algorithm for full-line problems on boards of
side lengths at most $m$ with cover size at most $C(m)$ times the
packing number of the demands. For the crossing problem of
Section~\ref{sec:reduce} we can use
\[
               F(m)=64(1+\lfloor\log m\rfloor)^2 C(m).
\]
\end{lemma}
\synopsis{Group the crossings by their distances to nearby ends of runs.
Inside a small box these runs span the box. Between suitably
spaced boxes a nearby run end blocks visibility, so local
packings can be combined.}
\begin{proof}
For each demand take its smaller inclusive distance to an end of
its horizontal run. Round down to a power of two $s$ and record
the nearer side, breaking ties consistently. Do the same for the
vertical run to obtain $t$ and a side. Partition the board into
boxes of width $s$ and height $t$, allowing shorter final boxes.
Classify demands by $s,t$, the two nearer sides, and the two box
indices modulo four.

Fix a class and a box. Every represented horizontal run crosses
the whole box. Indeed both of its inclusive distances are at least
$s$, and the box has width at most $s$. The same holds for the
represented vertical runs. Use all the intersections of these lines
in the box. Every added site belongs to the original demand set,
even if it had a different class. Two sites in this box see each
other locally exactly when they see each other globally, since
their smallest spanning box stays inside.

Consider two distinct boxes of this class separated horizontally.
The right box starts at least four box widths after the start of
the left box. If the nearer horizontal side is the right, then
each represented row in the left box has a representative at
inclusive distance less than $2s$ from its right run end. Thus
even an added site on that run cannot see the other box. If the
nearer side is the left, use the run in the right box. Apply
the same reasoning vertically for a vertical separation.

Consequently we can combine the local packings over all boxes of
one class. Sum the costs over at most $(1+\lfloor\log m\rfloor)^2$
scale pairs, four choices of sides and sixteen pairs of residues.
\end{proof}

\subsection{A rectangular array with obstructions between the lines}
In a full-line problem number the selected columns $1,\ldots,w$
and the selected rows $1,\ldots,v$ in order. Ignore the outer
margins. Call the $wv$ intersections \emph{sites}. For each pair of consecutive
selected columns and each pair of consecutive selected rows,
declare the pair of gaps \emph{obstructed} if there is a missing
cell strictly between both pairs of lines. An empty gap of physical
width or height zero contributes no obstruction.

An indexed rectangle $[l,r]\times[b,t]$ is \emph{permitted}
if no obstructed pair $(i,j)$, indexing the gaps after column
$i$ and row $j$, satisfies
\[
                        l\le i<r,\qquad b\le j<t .
\]
A permitted rectangle lifts to a full rectangle between the
corresponding lines, since no missing cell lies on a selected line.
Conversely, the sites in any full rectangle form a permitted
indexed rectangle if nonempty. This preserves covers and packings.

We call this a \emph{gap product}. To realize any obstruction
pattern, take a full $(2w-1)$ by $(2v-1)$ board numbered from $1$,
select its odd lines and remove $(2i,2j)$ for each obstructed pair.
A witness can take the row of one site and the column of another.

\section{Packing by moving marks on their rows}\label{sec:mark}

Consider an indexed product as above. The permitted rectangles
include every row and every column and are closed under taking
subrectangles. These are the only properties of the permission
test used in this section. Two sites \emph{see} each other if
their smallest spanning rectangle is permitted. This includes
a site seeing itself.

Place $M>0$ marks on sites of the product. Repetitions are allowed.
The \emph{depth} is the largest number of marks in a permitted
rectangle, counting multiplicities. A packing has no visible pair.
Suppose the depth is at most a positive integer $D$. Our goal is
a packing whose size is close to $M/D$. For instance, the marks
can be the uncovered sites in a greedy step. The packing may
use \emph{all} sites, including those already covered.

\paragraph{Why count visibility from the left?}
Suppose that we retain half of the marks, allowing them to move
left on their own rows. For each test site $q$, count the retained
marks weakly to its left that see it. If this count is at most $U$
at every site, then we can color the retained marks with $U$ colors
so that each color packs. Order them by increasing column, with
arbitrary tie breaking. At a mark, at most $U-1$ earlier visible
marks can forbid a color, since the count includes the mark itself.

We establish such a bound by repeatedly subdividing the columns.
For a site to see a later one beyond the end of its strip, it must
see the later site's row at the strip's right edge. We will limit how
often this is possible, then subdivide again without spoiling that limit.

\subsection{Visibility at a strip edge}\label{sec:setting72}

Take any strip of consecutive columns with last column $R$.
For $q=(x,y)$ in the strip put
\[
 I_R(q)=\{t:[x,R]\times[\min(y,t),\max(y,t)]\text{ is permitted}\}.
\]
This is an interval containing $y$ by closure under taking
subrectangles. Every row between $y$
and a visible row gives a subrectangle of the same permitted box.
We will only use rows above and below $y$ in separate tests. If $x'\le x$ is in
the same strip, then
\begin{equation}\label{eq:shrink72}
                    I_R(x',y)\subseteq I_R(x,y).
\end{equation}
Throughout, $I_R(x,y)$ abbreviates $I_R((x,y))$.

\subsection{Rearranging the marks in a single strip}
\label{sec:move72}

Partition the ordered rows into consecutive nonempty blocks.
Call a rectangle \emph{aligned} if its top row is the last row
of a block or its bottom row is the first row of a block.
It may meet several blocks. We use \emph{aligned depth} for the
maximum number of marks in a permitted aligned rectangle in the
strip. With singleton blocks this is ordinary depth. Merging
whole blocks can only restrict the collection tested.

\begin{lemma}[Moving marks in one strip]\label{lem:shift72}
Suppose $M$ marks in a strip have aligned depth at most the
positive integer $d$. Let $K\ge d$ be an integer and suppose
each input block contains at most $2K$ marks.
We can merge whole blocks, retain at least $(1-4d/K)M$ marks
and move each retained mark weakly left on its own row within
the strip so that
\begin{enumerate}
\item the aligned depth for the new blocks is at most $2d$,
\item each new block has fewer than $4K$ marks and all their
intervals $I_R$ stay in that block.
\end{enumerate}
In particular every row belongs to fewer than $4K$ new intervals.
Each new mark can also be assigned a distinct old mark on its
new column. Copies of the same mark are treated as distinct.
\end{lemma}

\synopsis{Group rows into blocks. For marks that see beyond a block,
color their intervals of possible rows and move a mark to the
preceding column in its color. This cuts off the unwanted view.
To check depth, trace new columns to old marks and control the
exceptions at the ends of the tested rectangle.}
\begin{proof}
When $M<K$, merge into one block and leave the marks as they
stand. Otherwise collect consecutive whole blocks until at least
$K$ marks have been collected, then start a new block. Each
such union has fewer than $3K$ marks. Merge a final short
union with its predecessor. Thus each resulting block has at
least $K$ and fewer than $4K$ marks. Its boundaries are inherited,
so the old marks have aligned depth at most $d$ for this partition.

Our aim is to keep every $I_R$ inside the mark's own block.
Keep unchanged the marks already satisfying this. Discard marks
whose intervals leave the block both above and below. At most
$2d$ are discarded this way in one block. In fact, let $(x,y)$
be a leftmost such mark. From $x$ to $R$, the part of the block at
or above $y$ forms a permitted rectangle, and so does the part at
or below $y$. Both rectangles are aligned and together
contain all the marks in question.

\paragraph{Marks reaching above their block.}
Consider just the marks in the block whose intervals leave it only
at the top. Write $t$ for the first row above the block. Every
one of these marks sees $(R,t)$. For a column $x$ let $\ell(x)$
be the least row $u\le t$ for which $[x,R]\times[u,t]$ is
permitted. Associate the interval $[\ell(x),y]$ to $(x,y)$.
It is nonempty, and $\ell(x)$ is nonincreasing in $x$.

At most $d$ of these intervals can contain the same row $u$.
Indeed take the least $x$ among the corresponding marks.
If the block occupies rows $[b,e]$, the permitted rectangle
$[x,R]\times[u,t]$ contains all of them. Intersect its rows
with $[b,e]$. The resulting rectangle is still permitted,
ends at $e$, and still contains all those marks, so the
aligned depth bound applies.
We may therefore color the intervals with $d$ colors so that
intervals of the same color are disjoint. Process them in order
of their left endpoints and give each a color unused at that
endpoint. Any earlier interval that overlaps it is present there.

In a single color list the marks $(x_i,y_i)$ by increasing $x_i$.
Ties cannot occur since equal columns give equal left endpoints.
Disjointness gives
\[
               y_{i+1}<\ell(x_i)\le y_i.
\]
For each consecutive pair replace the later mark by
\begin{equation}\label{eq:move72}
                    (x_{i+1},y_{i+1})\longmapsto(x_i,y_{i+1}).
\end{equation}
Use the original coordinates throughout this simultaneous
operation. Drop just the first mark of this color.
The new position exists in the product. It cannot see $(R,t)$
by the strict inequality, and its interval cannot start leaving
through the bottom by \eqref{eq:shrink72}. Figure~\ref{fig:move72}
illustrates the two uses of the original marks.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.53cm,y=.46cm,font=\small]
\begin{scope}
 \fill[land!20] (0,0) rectangle (10,8);
 \fill[land!50] (1,6.5) rectangle (10,9);
 \fill[land!50] (4,4) rectangle (10,9);
 \fill[land!50] (7,1.5) rectangle (10,9);
 \draw[ink,densely dashed] (0,8.25)--(10,8.25);
 \draw[ink!50] (0,0) rectangle (10,9);
 \draw[ink,thick] (1,9)--(1,6.5)--(4,6.5)--(4,4)--(7,4)--(7,1.5)--(10,1.5);
 \foreach \x/\y/\z/\k in {1/7.5/6.5/1,4/5/4/2,7/2.5/1.5/3}{
   \draw[ink,very thick] (\x,\y)--(\x,\z);
   \fill[ink] (\x,\y) circle (.14);
   \node[right] at (\x,\y) {$q_{\k}$};
 }
 \fill[ink] (10,9) circle (.13);
 \node[above] at (10,9) {$(R,t)$};
 \node at (5,-.85) {One color before the move};
\end{scope}
\begin{scope}[xshift=7.0cm]
 \fill[land!20] (0,0) rectangle (10,8);
 \fill[land!50] (1,6.5) rectangle (10,9);
 \fill[land!50] (4,4) rectangle (10,9);
 \fill[land!50] (7,1.5) rectangle (10,9);
 \draw[ink,densely dashed] (0,8.25)--(10,8.25);
 \draw[ink!50] (0,0) rectangle (10,9);
 \draw[ink,thick] (1,9)--(1,6.5)--(4,6.5)--(4,4)--(7,4)--(7,1.5)--(10,1.5);
 \foreach \x/\y/\u/\v in {1/7.5/4/5,4/5/7/2.5}{
   \draw[witnesscolor,->,thick] (\u-.15,\v)--(\x+.2,\v);
   \draw[ink,dotted,thick] (\x,\y-.2)--(\x,\v+.18);
   \fill[witnesscolor] (\x,\v) circle (.15);
 }
 \foreach \x/\y in {1/7.5,4/5,7/2.5}{\draw[ink] (\x,\y) circle (.14);}
 \fill[ink] (10,9) circle (.13);
 \node[above] at (10,9) {$(R,t)$};
 \node at (5,-.85) {Rows retained, columns reassigned};
\end{scope}
\end{tikzpicture}
\caption{The darker staircase is the region seeing $(R,t)$.
The dashed line marks the top of the row block. On the left the
vertical segments represent the disjoint intervals
$[\ell(x_i),y_i]$. On the right each filled point keeps the row
of the open point to its right and takes the column of the open
point above it. The arrows track the rows and the dotted lines
identify the old marks used for the depth count.}
\label{fig:move72}
\end{figure}

Reflect the row order for marks reaching only below the block.
The two one-sided operations together drop at most $2d$ marks
per block. Including the earlier discards gives at most $4d$
per block and at most $4dM/K$ overall. All surviving intervals
are now inside their blocks, proving the second property.

\paragraph{Depth after the moves.}
Use as the old mark assigned to $(x_i,y_{i+1})$ the mark $(x_i,y_i)$
on its column. For each unchanged mark use itself. These assignments
are injective, since the lists are disjoint and each old column
occurrence is used at most once.

Take a permitted rectangle $Q$ aligned for the new blocks. It is also aligned for the old ones. At most $d$ new
marks in it have their assigned old marks in $Q$. If an old mark
is above $Q$, the top row of $Q$ lies in $[y_{i+1},y_i-1]$ for
the move in \eqref{eq:move72}. These row intervals are disjoint
within each color, and each is inside a single row block.
Only the block containing that top row can contribute, at most
once per color. Thus there are at most $d$ such exceptions.
At most $d$ further old marks lie below $Q$ by reflection.
Now use alignment. If the top of $Q$
ends a block, \emph{no} assigned mark can lie above $Q$.
It belongs to the same block as its new mark. Likewise if
the bottom starts a block, there are no exceptions below.
At least one exception count therefore vanishes, giving
at most $2d$ marks in $Q$.
\end{proof}

\subsection{Keeping the earlier separations}
\label{sec:iterate72}

For a positive integer $w$ let $h=h(w)$ be the least positive
integer satisfying $2^{h(h+1)/2}\ge w$. Define
\[
                  H(w)=66 h^2 2^h .
\]
The choice of the constant is for convenience. The useful
estimate, as $w$ grows, is
\begin{equation}\label{eq:growth72}
   \log_2 H(w)\le \sqrt{2\log_2 w}
                     + O(\log_2\log_2(4+w)).
\end{equation}
Indeed $h\le 1+\sqrt{2\log_2 w}$.

\begin{theorem}[Packing on an ordered product]\label{thm:product72}
On a product of $w$ columns let $M$ marks have depth at most a positive integer $D$. We can keep some of the marks and move each weakly left on its own row to obtain
a packing of size at least
\[
                              \frac{M}{D H(w)} .
\]
The input may have repeated rows, columns and sites. Each output
has a different input occurrence on its row. Transposition gives
the analogous assertion with columns retained.
\end{theorem}

\synopsis{Subdivide each strip with fewer children at every new level.
Later left moves preserve earlier restrictions on seeing a
strip edge. At a test site, count visible neighbors at the first
level where their columns separate, then color in column order.}
\begin{proof}
At level
$i=1,\ldots,h$, split each current strip into at most
\[
                   B_i=2^{h-i+1}
\]
consecutive strips of nearly equal width, using exactly $B_i$
when possible and otherwise one per column. At the end every strip has one column, since its
width is at most $\lceil w/(B_1\cdots B_h)\rceil$.

At level $i$ use Lemma~\ref{lem:shift72} separately in every
new strip, with
\[
                 d_i=2^{i-1}D,\qquad K_i=8h d_i .
\]
Start with singleton row blocks. Each contains at most $D$ marks
because full rows are permitted. Every child inherits its
parent's final row blocks, though it merges them independently
of its siblings. At the start of a child's step each permitted aligned rectangle
there was also aligned in its parent at the end of the preceding step.
The aligned depth bound is therefore inherited. Moreover
the preceding block size bound is $4K_{i-1}=2K_i$ for $i>1$.
This verifies both input conditions of the lemma at every step.
We need no depth bound for rectangles spanning several children.
We lose at most a $1/(2h)$ fraction of the marks then present
at each step. Hence at least $M/2$ marks remain.

Fix any strip processed at level $i$. Every final mark in this
strip descends from a distinct mark present there just after its
rearrangement. Here we trace the mark on the retained \emph{row}.
The depth count used a different assignment by column. All later moves stay in
this strip and go weakly left. Equation~\eqref{eq:shrink72}
shows that every row still belongs to fewer than $4K_i$ of
its intervals to the strip's right edge.

Consider any test site $q$, whether marked or not. Count all
final marks weakly to its left that see it, including any
copies at $q$ itself. At level $i$ follow the child containing $q$
and examine one of its earlier siblings. If a final mark in this
sibling sees $q$, it sees the row of $q$ at the sibling's right
edge. This follows by taking a subrectangle of the pair box.
There are fewer than $4K_i$ such marks. Every strictly earlier
column occurs in exactly one of these siblings over all levels,
at the first separation from the column of $q$. On its own
column there are at most $2^hD$ marks, since an entire
column is permitted and aligned.

The count at every test site is thus at most
\begin{align}
   2^hD+\sum_{i=1}^h (B_i-1)4K_i
    &\le 2^hD+32hD\sum_{i=1}^h B_i2^{i-1}\notag\\
    &=(1+32h^2)2^hD\le 33h^2 2^hD .\label{eq:load72}
\end{align}
We will also use this intermediate conclusion separately. At
least half the marks remain, and \eqref{eq:load72} bounds the
count at \emph{every} site by $D H(w)/2$. If the original
columns were distinct, the columns are still distinct since
the column assignments in Lemma~\ref{lem:shift72} compose.

Order the final marks by column, breaking ties arbitrarily.
Give each a color unused by its earlier visible neighbors.
Since the count at a mark includes the mark itself,
$33h^2 2^hD$ colors suffice by \eqref{eq:load72}. The largest color is
the required packing, since at least $M/2$ marks remain.
Coincident copies cannot have the same color.
\end{proof}

\paragraph{Why the branching decreases.}
The aligned depth allowance is multiplied by two at each level.
Choosing the branching in reverse geometric order makes each
level cost the same in the last display. A binary tree with
the same rearrangement at every level would multiply the depth
too many times.

\section{From a greedy step to a permutation}\label{sec:sample}

Imagine that a greedy cover of a full-line problem has reached
a stage with $M>0$ uncovered sites. Let $k$ be the maximum
number of these sites in a permitted rectangle. We would like
a packing of size comparable to $M/k$, since a rectangle costing
one now covers $k$ sites. Section~\ref{sec:mark} guarantees
$M/(kH(m))$ on a product of side lengths at most $m$. The
factor $H(m)$ pays for a bound at \emph{every} test site.
We will obtain a smaller loss by counting conflicts only
between sites we plan to keep.

\subsection{A test that remembers the input}

A \emph{permutation of order $r$} is a set $S$ of $r$ marks on an
$r$-by-$r$ array, one in each row and column. We also use this term
when the two sets of coordinates have been put in increasing order
and replaced by their ranks. For sites $p,q$ write $[p,q]$ for their
smallest spanning box, including both endpoints and the boundary.
At an integer threshold $d\ge1$ we call two distinct output sites
a \emph{charged pair} if
\[
                         |S\cap[p,q]|\le d .
\]
The input $S$ stays fixed during this test. A mark that moves or
is discarded still counts at its original site. Inside a smaller
problem, we will specify a new input and threshold for that problem.
If $S$ has depth at most $d$ for a given permission test, every
visible pair is charged. Thus a set without a charged pair packs.

\paragraph{One-sided placements.}
Retain any subset of the input rows. On each retained row choose
one site at or to the left of the original mark, using distinct
columns for all the choices. We call this a one-sided placement.
We need distinct columns because in one application a column will
represent a possible choice of row in a larger problem.
Write $\mathcal L_d(m)$ for the maximum, over $1\le r\le m$
and permutations of order $r$, of
\[
 \frac{r}{\text{largest size of a one-sided placement with no charged pair}}.
\]
Any original mark alone is admissible, so the denominator is at least one.

\paragraph{What the earlier construction already gives.}
Permit a box precisely when it contains at most $d$ marks of $S$.
Every line is permitted and subboxes are permitted. Apply
Theorem~\ref{thm:product72} up to the step \emph{before coloring}.
We retain at least half the marks. By \eqref{eq:load72}, at each
test site $q$ at most $dH(r)/2$ surviving sites $p$ weakly to its
left satisfy $|S\cap[p,q]|\le d$, including $p=q$ if present.
The assignments to old column occurrences in
Lemma~\ref{lem:shift72} compose through the levels, giving distinct
output columns. This is a one-sided placement. We use both
properties, the number retained and the test at an arbitrary site.

\subsection{Sampling the uncovered sites}

\begin{lemma}[Sampling and covering]\label{lem:sample}
In a full product with each side at most $m$, all sites demanded,
write $p$ for the packing number, $J=1+\lceil\log m\rceil$ and
$D=8J$. Suppose every line is permitted and permission is closed
under taking subboxes. The greedy algorithm buys at most
\[
                  4D(1+2\ln m)\,\mathcal L_D(m)\,p
\]
rectangles.
\end{lemma}
\synopsis{Sample about $M/k$ of the uncovered sites. A fixed permitted rectangle
expects at most one hit. A logarithmic threshold controls all
rectangles at once. Thin to one hit per row and column and move
on those selected lines. A charge-free set is a packing even if
some of its sites have already been covered.}
\begin{proof}
At the current step make $s=\lfloor M/k\rfloor$ independent
uniform draws from the $M$ sites, with replacement. A given
permitted rectangle gets at least $D$ hits with probability at most
\[
    \binom{s}{D}(k/M)^D\le \frac{1}{D!}\le 2^{1-D}.
\]
Indeed we may specify the $D$ draws first, and the first term is
zero if $s<D$. There are at most $m^4$ indexed rectangles and
$m^4 2^{1-D}<1$. Some outcome therefore has fewer than $D$
hits in each permitted rectangle, in particular on each line.

Choose a hit and remove all hits on either of its lines, repeating
until none remain. Each choice removes at most $2D$ hits.
Since $M/k\ge1$, we have $s\ge M/(2k)$. The chosen sites have
distinct rows and distinct columns. They form a permutation on
the selected lines of order $r\ge M/(4Dk)$.

A one-sided placement without a charged pair on these lines
gives at least $r/\mathcal L_D(m)$ sites. Between any two of
them there are more than $D$ of the chosen hits in their closed
box. Restoring the physical coordinates preserves that inclusion.
Their spanning box cannot be permitted. All intersections of
the selected lines are available in the original product. Hence
\begin{equation}\label{eq:sampleprice}
                   M/k\le 4D\,\mathcal L_D(m)\,p .
\end{equation}
The greedy step covers $k$ new sites. Its cost is at most
\[
  4D\,\mathcal L_D(m)\,p\,\frac{k}{M}
  \le 4D\,\mathcal L_D(m)\,p\sum_{i=M-k+1}^{M}\frac1i .
\]
The ranges are disjoint over the steps. Their largest index is
at most $m^2$, giving the stated bound.
\end{proof}

\subsubsection*{Fractional consequence}
\synopsis{To bound the fractional optimum without the harmonic
sum, sample using the weights of a dual solution.} By finite linear programming
duality, the fractional optimum is the maximum total weight $W$
on the sites subject to nonnegative weights and weight at most one
in every permitted rectangle. For a nonempty product $W\ge1$.
Draw $\lfloor W\rfloor$ times with probabilities proportional to
the weights. Each rectangle has probability at most $1/W$ per draw.
Exactly the same proof through \eqref{eq:sampleprice} gives
$W\le 4D\mathcal L_D(m)p$. The proof of the integral bound above
uses only the elementary sampling calculation.

\paragraph{The estimate we need.}
For $J=1+\lceil\log m\rceil$ and $\ell=\lceil\log(2J)\rceil$
we will prove
\begin{equation}\label{eq:goal}
        \log\mathcal L_{8J}(m)=O\big(\ell^2\big).
\end{equation}
The threshold is measured on the input to each problem. Within
a problem that input stays fixed, even when the output moves.

\section{A balanced recursion for permutations}\label{sec:setup81}
\sectionmark{A balanced recursion}
We first prove an intermediate estimate by separating two
populations of marks. Section~\ref{sec:sharp128} then
combines them in one construction and obtains the sharper
estimate \eqref{eq:goal} in Theorem~\ref{thm:sharp128}.

\begin{theorem}\label{thm:perm81}
Write $J=1+\lceil\log m\rceil$ and $\ell=\lceil\log(2J)\rceil$.
For every fixed $\gamma\ge1$, every permutation of order
$1\le r\le m$ and integer threshold $1\le d\le J^\gamma$
admits a one-sided placement of at least
$r\,2^{-O_\gamma(\ell^3)}$ sites without a charged pair.
\end{theorem}

\synopsis{Two recursive calls might each keep only a small
fraction $a$ of their inputs. Feeding the output of one into
the other can leave just $a^2$. We run the two calls on
separate inputs and match their survivors in short lists.
When the survivors are spread evenly this gives order $a$
instead. The main work is to preserve the distribution needed
to repeat the argument.}

\subsection{The information passed through a join}

An input of order $r$ has one mark in each row and column.
Keep distinct rows, assigning distinct columns weakly to
the left of the original on each retained row. Count
\emph{all} input marks in the closed box between two sites,
even marks on discarded rows. A pair is charged if this count
is at most $d$. A placement has pair bound $Z$ if among
any $t$ of its sites at most $tZ$ pairs are charged. At a
test site count placed sites weakly to its left whose box
with it contains at most $d$ inputs. A boundary bound $T$
applies at every test site on the top, bottom and right edges.
These deterministic bounds survive deletion.

We now use $a$ for a probability, local to the permutation
proof. Say a distribution has parameters $(a,A,e)$ if
\begin{enumerate}
\item each row and column is used with probability at most $a$,
\item the expected size is at least $(1-e)ar$,
\item in every outcome the number of columns used in any
interval $I$ of input columns is at most $A|I|+32J$.
\end{enumerate}
The last condition prevents a whole list of requests from
being concentrated on too few donors. The first two imply
that for any partition of the columns, the deficits of the
expected counts below $a$ times the part sizes are nonnegative
and sum to at most $ear$. This also holds for rows. The
empty placement is allowed.

Use $h$ for the number of remaining levels of the recursion.
Starting at the leaves, set
\begin{equation}\label{eq:rate128}
 a_0=A_0=J^{-40},\qquad
 a_{h+1}=\frac{a_h^2}{32A_h},\qquad A_{h+1}=4a_h .
\end{equation}
For $0\le h\le\ell$,
\[
     A_h/a_h=128^h,\qquad
     \log(1/a_h)=40\log J+5h+7\binom h2=O(\ell^2).
\]
In particular $1/a_h$ is integral and $A_h\le4J^{-40}$.
At a join abbreviate $a=a_h$, $A=A_h$ and put
\[
       \varepsilon=J^{-3},\quad \tau=a/(16A),\quad
       c_*=a\tau=2a_{h+1}.
\]

\subsection{The split and its scales}

Take $v=\lceil\sqrt r\rceil$. Split the rows and columns
into consecutive slabs and bins, respectively, of size $v$
with possibly shorter last parts. A cell is their intersection.
Within each cell take consecutive packets of $R$ originals in
row order, leaving fewer than $R$ remainders. Write $n_1$
for the total number of remainders and $n_2$ for the number
of marks in all packets. The packet spans in one bin are
disjoint in row order. We use these integral scales, for all sufficiently large $J$.
\begin{equation}\label{eq:scales128}
\begin{aligned}
 D&=d+1,\quad H=3J,\quad G=J^5,\quad Q=J^{14},\quad
 F=\lfloor(1-\varepsilon)Q/a\rfloor,\\
 u&=J^{20}D/a^3,\quad b_*=au/J^6,\quad B=J^{20}u,
       \quad W=J^2 FB,\\
 s&=J^8W,\qquad R_0=J^{30}Fs/a,\qquad R=G R_0,\\
 M&=J^{10}R/a,\qquad N=16AM,\qquad
 d'=100(M+FR+d).
\end{aligned}
\end{equation}
All lengths and $N$ are integers since $1/a$ is integral and
$A/a=128^h$. In particular $W$ is large enough for $F$
copies of $B$ labels. The two long lengths $R_0$ and $M$
allow for concentration. The important fact about the
threshold is
\[
              \log(d'/d)=O(\log J+\log(1/a))=O(\ell^2).
\]
Indeed $u,B,W,s,R_0,R,M$ are each $D$ times a fixed
polynomially bounded function of $J$ and $1/a$.

\begin{lemma}[Matching two children]\label{lem:join128}
Suppose $0\le e\le1/2$, $v\ge M/a$, and every order at most $v$ admits a
distribution at threshold $d'$ with parameters $(a,A,e)$
and pair and boundary bounds $Z,T$, with $T\ge1$.
For any $P_0\ge1$ there is a distribution at threshold $d$
with individual bound $a_{h+1}$, interval bound
$A_{h+1}|I|+32J$, and expected size at least
\begin{equation}\label{eq:loss128}
  (1-2e-O(\varepsilon))a_{h+1}r
       -O\left(M(r/v+1)+Tr/v+rTJ^2/P_0+r2^{-10J}\right).
\end{equation}
Its pair and boundary bounds are, respectively,
\[
       2Z+O(TP_0 J^2+GHW),\qquad \max(2T,2GHW).
\]
\end{lemma}

Choose the remainders or the packets by one fair coin
for the entire problem. The two branches use disjoint
sets of physical rows and disjoint sets of physical
columns. We first prove conditional marginal bounds $c_*$
on the respective sets. One extra column shift in the
remainder case will be made with care at the end of that
case. Skip every recursive call with empty input, taking its
output to be empty. The next sections prove Lemma~\ref{lem:join128}.

\paragraph{A sampling estimate.}
For independent $0\le Y_i\le b$ with $\sum_i\mathbb E Y_i\le\mu$
and $0<\xi\le1$ we use
\begin{equation}\label{eq:tail128}
   \Pr\{\textstyle\sum_iY_i>(1+\xi)\mu\}
                  \le\exp(-\xi^2\mu/(3b)).
\end{equation}
Indeed with $t=\ln(1+\xi)$, convexity gives
$e^{tx}\le1+\xi x$ on $[0,1]$. Multiply the moment
estimates and use Markov's inequality and
$(1+\xi)\ln(1+\xi)-\xi\ge\xi^2/3$.
There are at most $2^{2J}$ intervals in any input and
$r\le2^J$. When a family of at most $2^{2J}$ tests each
fails with probability at most $2^{-32J}$, we may return
the empty placement on any failure at expected cost at
most $r2^{-30J}$. We never condition future estimates on
success without accounting for that conditioning.

\Needspace{10\baselineskip}
\section{Matching across consecutive lists}\label{sec:light128}
\sectionmark{Matching remainders}

\synopsis{Run one independent procedure in every slab and
another in every bin. A slab output supplies a row. A bin
output supplies a column. Match the two through the original
columns of a short interval, with a shift to ensure movement
to the left. A second shift (Figure~\ref{fig:offset128}) spreads the columns for the next
level.}

\subsection{The matching and its expected size}

Use only the remainders as inputs. Rank the coordinates of
the marks in each slab and apply the child distribution.
Independently do the same in each bin. A slab output names a
physical row and a provisional column. A bin output, called
a slot, names the row of a remainder and a column weakly to
the left of that remainder. Call the remainder the slot's
source. All coordinates are restored by the rank maps.

In each slab list its remainders in column order in stretches
of $M$ marks, ignoring a final incomplete stretch. Match
the slab outputs with provisional columns in stretch $j$
to slots with sources in stretch $j-1$, for $j\ge2$.
Use the row of the slab output and the column of the slot.
Both rows lie in the slab. The slot column precedes the
provisional column, so the placement is one-sided. Every
row and every column is used at most once.

The two sets in a match, of sizes $X,Y$, are to be injected
independently and uniformly into $N=16AM$ positions.
Use coincident positions. The slab set fits deterministically
since $X\le AM+32J\le N$. The slot count $Y$ has mean at
most $aM$. Its independent summands from the bins are each
at most $R$, since sources are in one slab. By
\eqref{eq:tail128} the probability of exceeding $2aM$
is at most $\exp(-J^{10}/3)\le2^{-32J}$. For the analysis
empty an overflowing slot set locally, before the injections.
All other matchings use independent random choices.

Conditional on the slot outputs, a particular slot is
matched with probability at most $\mathbb E X/N\le\tau$.
Conditional on the slab outputs a particular slab site
is matched with probability at most $\mathbb E Y/N\le\tau$.
In particular the individual bounds are $a\tau=c_*$.
If the means after the local overflow rule are $aM-x$ and
$aM-y$, respectively, independence gives expected overlap
\[
 \frac{(aM-x)(aM-y)}{N}\ \ge\ c_*M-\tau(x+y).
\]
The two sums of deficits before overflow are at most
$ean_1$ each. Here the slot deficits are grouped by source
rows, so one can sum them across stretches even though
these stretches are defined in the slabs. Overflow costs
at most $r2^{-30J}$ in expected size. Omitting the unused
stretches costs at most $2M$ per slab. Thus the expected size
is at least
\[
         (1-2e)c_* n_1-O(Mr/v+r2^{-30J}).
\]

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \y/\labeltext in {3.0/{Provisional columns},1.8/{Slot sources},.6/{Slot outputs},-.6/{Final columns}} {
  \node[anchor=east,ink] at (-.16,\y) {\labeltext};
  \foreach \i in {0,...,15}{
    \draw[ink!55] (.51*\i,\y-.19) rectangle +( .49,.38);
  }
}
\foreach \y in {3.0,1.8,.6,-.6}{
 \draw[ink,thick] (4.07,\y-.24)--(4.07,\y+.24);
}
\foreach \x/\y in {10/3,14/3,2/1.8,6/1.8,9/.6,12/.6,2/-.6,6/-.6}
  \fill[ink] (.51*\x+.245,\y) circle (.079);
\foreach \x/\z in {10/2,14/6}
 \draw[witnesscolor,thick,->] (.51*\x+.245,2.76)--(.51*\z+.245,2.04);
\foreach \x/\z in {9/2,12/6}
 \draw[witnesscolor,thick,->] (.51*\x+.245,.36)--(.51*\z+.245,-.36);
\node[ink] at (2.03,3.49) {stretch $j-1$};
\node[ink] at (6.11,3.49) {stretch $j$};
\node[ink] at (2.03,-1.09) {target block};
\node[ink] at (6.11,-1.09) {source block};
\node[ink!80] at (4.06,1.2) {\footnotesize Change from slab order to bin order};
\end{tikzpicture}
\caption{Two shifts in different orders. Above, two matches in
a slab use slots whose source marks are in the preceding stretch.
Below, two matched columns in a bin are spread evenly over
the preceding block. The two panels are separate examples.
The bin groups its slots by output column for the second shift.}
\label{fig:offset128}
\end{figure}

\subsection{Restoring the interval bound}

Within each bin list all its remainder columns in order.
Form consecutive blocks of $M$ such columns. In a full block
there are at most $AM+32J$ slot outputs, by the hard interval
bound in this bin. Condition on all slot solutions, with
the overflow rule fixed. The expected number of matched
columns of the block is at most $\tau(AM+32J)\le aM/8$.
The contributions from the different source slabs are
independent, because their first calls and injections are
independent. Each contribution is at most $R$. Applying
\eqref{eq:tail128} with $\mu=aM/8$ and $\xi=1$ shows
that we may reject if any full block exceeds $aM/4$,
at expected cost at most $r2^{-30J}$.

Drop outputs in the first block and in any incomplete
last block of each bin. Move the $k$ matched columns in
each remaining block to $k$ evenly spaced columns of the
preceding block, in order. To specify the random offset,
choose $U$ uniformly in $[0,1)$ and select local index $i$
when
\[
        \lfloor ik/M+U\rfloor-\lfloor(i-1)k/M+U\rfloor=1 .
\]
Each index has conditional probability $k/M$. Before the
move the expected count of each source block is at most
$c_*M$, so each new column has marginal at most $c_*$.
No row marginal increases. In any part of a target block
of length $t$ at most $at/4+1$ columns are used. Whole
blocks incur no additive error. The blocks are consecutive
in the order of remainder columns, apart from unused tails,
so a physical interval has at most two partial blocks.
This proves the required interval bound.

The first match assigns a slot to a slab output, possibly
in another bin than its provisional column. Only the second
shift moves the slot column, and it does so within that
slot's bin. Using remainder columns within each bin keeps
all packet columns available to the other branch.

\subsection{Pair and boundary comparisons}

For every survivor keep track of its two child outputs.
In one bin its row has changed from the slot row only within
the same slab, and its column has moved by at most $2M$
ranks among the bin's remainder columns. Thus a charge on
two survivors of this bin implies a charge between their
slots at threshold $d+2R+4M\le d'$. Indeed, count the
remainder inputs in the old slot box. Only the two endpoint
cells and the two strips swept by the columns need be
discarded. Every remaining input is a true original in
the final box. This argument does not require the two
row orders to agree.

In a slab the provisional column of any survivor lies
weakly to the right of its final column. Between these
columns there are at most $2M+R$ slab remainders. The
matched stretches cost at most $2M$ and the movement
within the slot bin costs at most $R$. Hence in one slab
and different bins a charge projects to the two slab
outputs at threshold at most $d+2(2M+R)\le d'$. These
two comparisons cost at most $2Z$ in the pair coefficient
on every subset.

For a physical cut at $x$ let $j$ count the child input columns
at or to the left of $x$. Thus $j$ may be zero. The final column
of a site need not itself be an input column of the slab.
In the compressed order test at rank $\min(n,j+\delta)$, where
$n$ is the child order and $\delta$ is the extension specified
below, zero unless stated. A zero test rank contributes nothing.
At a bin's right edge round the observer row towards the slot row,
using the nearest input row on that side. If the slot row
and the final row are on different sides of the observer,
they are both in the observer's slab. In either case only
the endpoint cells and the column shift can add inputs.
There are at most two such projected queries. At an extreme
height in the bin extend the cut by $2M$ bin input ranks
before testing, so that the slot column is included.
At an extreme height in a slab extend the cut by $2M+R$
slab ranks, to include the provisional column. The extra strips and endpoint
cells together cost at most $4M+2R$ in either test.
At the right edge of a slab use the unchanged output rows
and round towards the site, with at most two queries.
At a corner of a slab or bin only the appropriate extreme
row is needed.

\paragraph{Different slabs and different bins.}
For a rising pair from left to right let the bin and slab
differences lie in $[i,2i)$ and $[j,2j)$, respectively,
for powers of two $i,j$. Tile the grid by $i$ consecutive
bins and $j$ consecutive slabs, truncating the last groups.
The northeast corner of the earlier tile lies inside the
box. Thus the earlier site of a charged pair must count
at this corner. For each bin in the tile project to its
right edge at the corner height, and for each slab project
to its top edge at the corner column. These projections
shrink the physical box before the child comparisons above.
There are at most $2T\min(i,j)$ possible earlier sites
per tile. Falling pairs use the southeast corner instead.

There are $O(r/(ij))$ tiles, since both grid dimensions are
at most $v$ and $v^2=O(r)$. When $\max(i,j)>P_0$ delete
all these possible earlier sites at cost $O(rT/P_0)$.
Otherwise a later site has at most four possible earlier
tiles per direction, so the extra pair coefficient is
$O(TP_0)$. Sum over $O(J^2)$ scale pairs.

Finally delete all sites counted at either right corner
of their slab or of their bin, at cost $O(Tr/v)$. At a global
right-edge observer, sites outside its slab have thereby
been removed if they could count. Use the right-edge slab
test on the others. At a global top or bottom observer,
earlier bins have been dealt with by their corners, leaving
the extreme-height test in the observer bin. This gives
boundary bound $2T$. All deletions preserve the probability
upper bounds. The conditional expected size is at least
\begin{equation}\label{eq:light128}
    (1-2e)c_*n_1-O(Mr/v+Tr/v+rTJ^2/P_0+r2^{-30J}).
\end{equation}

\section{Finding donors in a crowded cell}\label{sec:pack128}
\sectionmark{Finding donors}

\synopsis{The source of a bin output is now in a packet.
We must be able to replace its row without losing the
witnesses for comparisons with other bins. We prepare
candidate labels with guards on both sides. Some can use
their own rows. The rest can draw on a pool in a later bin
and a suitable interval of rows. All lists in this section
are formed before any random choices.}

\paragraph{Packets and reserve columns.}
Use only the originals in complete packets. A packet
has $R=G R_0$ marks. In each packet sort the
originals by column and divide them into $G$ consecutive
groups of size $R_0$. For each $t=2,\ldots,G$ call the
marks of group $t$ its labels, and use the columns of
group $t-1$ as its reserve. Thus only the first group is
lost as labels. A mark of an intermediate group may supply
a label and also a reserve column for the next group.
These are separate uses
of the same original (Figure~\ref{fig:shift128}). No column belongs
to two reserves. Every label of a group is strictly to the
right of all its reserve columns.

\paragraph{Row nodes and both orientations.}
Use balanced binary trees on the row order and on the bin
order of each slab. Every path has at most $H$ nodes,
including the leaf. Within one label group of one packet,
sort by row and take consecutive groups of $s$, called chunks.
For each chunk descend the row tree, following a heavier
child in its label count, until both children have at least
$D$ labels of the chunk. This must happen, since at most
$HD$ labels can be set aside during descent, and a leaf
has at most one. Write $P$ for this stopping node.

Use each child in turn as the upper child, reversing the
row order for one of the choices. If the child holds fewer
than $J^4W$ chunk labels, ignore it as a source of candidates.
Keep its labels as witnesses. Otherwise take all chunk labels
in that child, declaring the top $W+D$ ineligible in the
chosen order. The total loss per chunk is at most
\[
              HD+2J^4W+2(W+D)=O(\varepsilon s).
\]
For each child that meets the size requirement, pool its labels, including the ineligible ones,
into lists indexed by slab, $t$, $P$ and orientation.
Use increasing physical row order for one orientation and
decreasing physical row order for the other. Each label
occurs in at most one list.

At a fixed $P$ and $t$ at most one chunk in a bin can
contribute. All such chunks straddle the same cut, while
their row spans in that bin are disjoint for this $t$.
This is why the group index is part of the list.

Divide each list into consecutive windows of $W$ labels.
A short tail costs at most $1/J^4$ of the list, since each
nonempty list has at least $J^4W$ labels. Ignore windows
with fewer than $W/2$ eligible labels. The eligible loss
there is at most the total number of ineligible labels.
We still have $(1-O(\varepsilon))n_2$ eligible labels.

A candidate can receive \emph{any} donor row of its own
or an earlier window in this list, subject to the column
condition checked below. The opposite child supplies $D$
labels of its chunk below the assigned row in oriented order.
Of the at least $W+D$ chunk labels above the candidate,
at most $W-1$ can be in its window. They all belong to
the list, so there are at least $D$ above the assigned row
as well. These guards belong to $P$ and to the receiving
group, strictly to the right of its reserve. In particular
the assigned row is in the receiving packet's span.

\paragraph{A shift in bin order.}
Within each retained window, set aside bins with at least $b_*$
eligible labels there. Omit the lowest and highest $D$ eligible
labels in each such bin, keeping the others as \emph{direct}
candidates. They can use their own rows. The omitted labels,
at most a fraction $2D/b_*$, are guards on both sides in the
same window, bin and receiving group by uniqueness of the chunk.

Exclude all bins set aside above, including their guards.
Sort the remaining eligible labels of the window by bin,
breaking ties arbitrarily. Let the length be $l$. For each
$1\le i\le l-B$ pair rank $i$ as candidate with rank $i+B$
as potential donor. The second bin is strictly later since
each remaining bin has fewer than $b_*<B$ labels. Assign the pair
to the smallest node $U$ in the bin tree containing both bins.
They lie in its left and right children respectively.

At most $B$ pairs belong to any one $U$ in this window,
since they must straddle its cut. At each depth at most
$l/B$ nodes are used, since each such node contains all $B+1$
ranks of some pair's interval. Discard the pairs at a node
if this window supplies fewer than $u$ there. The loss of
candidates in this list, including its last $B$ positions,
is at most
\[
                 B+(Hl/B)u=B+O(l/J^{19}) .
\]
This includes the case $l<B$. There are at most $n_2/W$
full windows, and $B/W=1/(J^2F)$. Counting direct and paired
candidates together leaves $(1-O(\varepsilon))n_2$ candidates.

For a retained node in this window the $m'$ potential
donors form a pool with $u\le m'\le B$. Exclude the highest
and lowest $D$ as available donors, keeping them as guards.
Each label belongs to at most one pool, since the rank shift
is injective. A label can be both a candidate and a potential
donor. As a candidate it requests a column in its reserve.
It makes no claim on its own row. A direct candidate's row
belongs to no pool.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
 \foreach \x/\n in {0/1,1.38/2,2.76/3,4.14/4}{
 \draw[ink,fill=land!35] (\x,2.35) rectangle +(1.23,.62);
 \node[ink] at (\x+.615,2.66) {$G_{\n}$};
 \draw[ink,fill=land!10] (\x,.55) rectangle +(1.23,.62);
 \node[ink] at (\x+.615,.86) {$G_{\n}$};
 }
 \node[above,ink] at (2.685,3.02) {Labels in column order};
 \node[below,ink] at (2.685,.45) {Reserve columns};
 \foreach \x in {1.38,2.76,4.14}
    \draw[witnesscolor,thick,->] (\x+.615,2.32)--(\x-.765,1.20);
 \draw[ink!60] (.1,2.43)--(1.13,2.89) (4.24,.63)--(5.27,1.09);
\end{scope}
\begin{scope}[shift={(7.0,0)}]
 \node[above,ink] at (2.54,3.02) {One window in bin order};
 \foreach \x in {1,...,9}{
   \filldraw[draw=ink,fill=land!40] (\x*.58-.35,1.45) circle (.083);
   \node[below,ink] at (\x*.58-.35,1.30) {\scriptsize \x};
 }
 \foreach \x in {1,3,5}{
   \draw[witnesscolor,thick,->] (\x*.58-.35,1.58)
       to[bend left=48] (\x*.58+1.39,1.58);
 }
 \foreach \x in {2,4,6}{
   \draw[witnesscolor,thick,->] (\x*.58-.35,1.58)
       to[bend left=69] (\x*.58+1.39,1.58);
 }
 \node[below,ink] at (2.54,.45) {Shift by three ranks};
\end{scope}
\end{tikzpicture}
\caption{Two uses of an original mark, illustrated with small
lists. At left, group $G_2$ requests columns of $G_1$ and
supplies columns to $G_3$. At right, rank 4 is paired as a
possible donor for rank 1 and as a candidate with rank 7.
The arrows define pools before guard exclusions. The final
donor depends on the assigned virtual column.}
\label{fig:shift128}
\end{figure}

\section{Allocating slots and supplying real rows}\label{sec:slots128}
\sectionmark{Allocating slots}

\synopsis{First find out how many columns the bin calls will
actually supply. Only a label with a corresponding slot can
generate a request. A rare activation and many copies then
make the expected number of requests almost equal to the
number of available slots. This order of choices avoids
assuming any concentration of the child row set.}

\subsection{What the bin solutions supply}

Run independent child procedures in the bins on the true
packet marks, compressing and restoring the coordinates.
Call each output a slot, with source the input on its row.
It has a column weakly to the left of its source, possibly
outside the source packet's column range. Group slots
according to their \emph{source}, never according to their
output column. The slots with sources in group $t-1$ of a
packet supply the labels of group $t$ there. Ignore slots
from the last group.

Fix any bijection from the $R_0$ labels of a receiving group
onto its reserve originals. Authorize a candidate if its
image is the source of a slot. Each candidate is authorized
with probability at most $a$ by the individual row bound.
All candidate images are distinct. Since only
$O(\varepsilon n_2)$ original rows are missed by these
bijections restricted to candidates, the expected number
authorized is at least
\[
                    (1-e-O(\varepsilon))a n_2 .
\]
If a receiving group has fewer than $\varepsilon a R_0$
slots, ignore all its authorizations. This costs at most
$\varepsilon a n_2$ even without any concentration.

In a pool of size $m'$ let $k'$ count authorized candidates
whose \emph{original} pairing was to this pool. Its mean
is at most $am'$. Each receiving bin contributes fewer than
$b_*$ such candidates, by the direct rule. These contributions
are independent over bins, including the small-group rule.
By \eqref{eq:tail128},
\[
 \Pr\{k'>2am'\}\le\exp(-am'/(3b_*))
                  \le\exp(-J^6/3).
\]
Reject on any such overflow. No independence inside a bin
was required.

\subsection{Virtual permutations and real donors}

Condition on the bin solutions. For each authorized direct
candidate make an independent request for its own row with
probability $1-\varepsilon$. For the paired candidates a
decision consists of a row list and a bin node $U$, covering
\emph{all} windows of this list assigned to $U$. Activate
decisions independently with probability $1/Q$, also
independently of the direct requests.

In an active decision give each authorized candidate $F$
copies. Their fixed coordinate, playing the role of row,
is ordered by candidate bin. Their movable coordinate, playing
the role of column, is ordered by window. Break ties by
distinct ranks on both axes. A window supplies at most
$FB\le W$ inputs, so the order is at most the row list
length and hence at most $v$. Run the child procedures
independently in these virtual permutations. Call these the
first procedures, since they determine the rows of the final
placement. The bin procedures were computed earlier.

Each surviving fixed rank identifies its receiving group.
Its assigned virtual column specifies a pool in the same
or an earlier window. The assigned pool supplies the actual
row. In a pool with $k'$ authorizations, $Fk'$ consecutive
virtual columns give at most
\[
      AFk'+32J \le 2AQm'+32J\le m'/2\le m'-2D
\]
requests, since $A\le4J^{-40}$, $Q=J^{14}$ and $m'\ge u$.
This holds also with zero authorizations. Use a uniform
injection into the available $m'-2D$ donor rows, independently
between pools. Each such row is in the right child of $U$,
strictly later in bin order than the receiving bin. Its
pool gives $D$ guards on each side within the assigned
window and in that right child.

There are two separate expectations here. Counting virtual
\emph{columns} and including activation, the expected
demand on a given pool conditional on the bin solutions is at
most $aFk'/Q\le(1-\varepsilon)k'$. Averaging and dividing
by the number of available rows gives a marginal of at most
\[
          \frac{(1-\varepsilon)am'}{m'-2D}\le a
\]
for any donor row, since $2D/m'\le\varepsilon$.
A direct row has probability at most $a$ as well. All rows
are distinct by the pool construction.

Counting the \emph{total} requests of a decision, its
conditional expectation is at least
$(1-e)aF/Q\ge(1-e)(1-2\varepsilon)$ times its authorized
count. This lower bound is used only in aggregate. Direct
requests meet it too. Thus before the remaining deletions
the expected total is at least
\[
      (1-2e-O(\varepsilon))a n_2-O(r2^{-30J}).
\]

\subsection{Which requests can coexist?}

Discard a request with assigned row $y$ and receiving bin
$i$ if another active decision contains both $y$ in its row
node and $i$ in its bin node. For a direct request test
every active decision. Use the full physical node spans.
At most $2GH^2$ possible decisions cover any given $(y,i)$,
allowing all group indices, row nodes, orientations and bin
nodes. Conditional on the bin solutions and one decision's
solution including donor choices, all other activations
still have probability $1/Q$. The same holds for a single
direct request. Thus the relative expected loss is at most
$2GH^2/Q=O(J^{-7})$. We have yet to test the joint demand
for slots.

For a receiving group with $S\ge\varepsilon aR_0$ slots,
count requests \emph{before} these conflict deletions.
By the individual virtual \emph{row} bound and activation,
each authorized paired label has expected contribution at
most $aF/Q\le1-\varepsilon$. A direct label satisfies
the same estimate. There are at most $S$ authorized labels.
Conditional on the bin solutions, contributions of different
decisions and single direct requests are independent.
A decision contributes at most $Fs$, by uniqueness of the
chunk in the receiving bin at its fixed row node and group
index. With $\mu=(1-\varepsilon)S$ and $\xi=\varepsilon$,
\eqref{eq:tail128} bounds the probability of exceeding $S$
by
\[
          \exp(-\varepsilon^2 S/(6Fs))\le
          \exp(-J^{21}/6).
\]
Reject on any failure, again at expected cost at most
$r2^{-30J}$. No concentration of the actual slot counts
$S$ was assumed.

Inject the surviving requests into the actual slots of their
own receiving group, in any order. The authorization bijection
was only for counting. The final column is that of the
assigned slot. It precedes every receiving label, so a direct
request moves left. A paired donor's own original is even
farther right, in a strictly later bin. Every assigned row
is within the receiving packet span and all output columns
are distinct.

\subsection{Restoring the rate and interval bound}

Keep each resulting site independently with probability
$\tau$. This gives individual row and column probabilities
at most $a\tau=c_*$, since the used columns were a subset of
the bin output columns. For a physical interval $I$, before
this last thinning the number of such columns is at most
\[
                          2A|I|+64J .
\]
Indeed a full bin of width $v$ contributes at most
$Av+32J\le2Av$, by $v\ge M/a$. At most the two end bins
need the additive allowance, including the possibly short
last bin. In every bin the compressed columns in $I$ are
consecutive.

Conditional on the placement before thinning, the new count
$Y(I)$ satisfies
\[
    \mathbb E\,2^{Y(I)}
    \le (1+\tau)^{2A|I|+64J}
    \le 2^{a|I|/4+8J},
\]
since $\tau\le1/16$. Reject if any interval exceeds
$4a|I|+32J$. Markov's inequality and the union bound over
$2^{2J}$ intervals give an expected cost at most $r2^{-22J}$.
Thus the packet branch has the required interval bound
and conditional expected size at least
\begin{equation}\label{eq:packets128}
        (1-2e-O(\varepsilon))c_* n_2-O(r2^{-20J}).
\end{equation}

\section{Projecting pairs back to the children}\label{sec:join14}
\sectionmark{Projecting pairs}

We verify the geometric claims for the packet branch.
Whenever a packet guard is used, it is a true original of the
parent. Its row need not survive either child procedure.

\paragraph{Different bins in the packet branch.}
Let $p$ be in bin $i$ and $q$ in bin $j>i$. The $D$ facing
guards of the receiving group of $p$ exclude a charge unless
the row of $q$ lies in the row node of $p$. Indeed they lie
after the column of $p$ in bin $i$ and within that node.

First count pairs for which the row of $q$ lies in the
physical span of the \emph{assigned} window of $p$. At most
$2GH$ row lists can matter, since at most $H$ row nodes
contain that row. In each list the window spans are disjoint,
and each window supplies at most $W$ distinct rows across all
decisions and direct requests. This costs at most $2GHW$ per
later endpoint on any subset. For all remaining pairs the
guards of the assigned donor facing $q$ lie between the rows.
If $p$ is direct these guards are in bin $i$ after the reserve
and certify the pair. Otherwise they lie in the right child
of the bin node $U$ of $p$. If $j$ is outside $U$, all of
them precede $j$ and certify the pair. If $j$ is inside $U$,
the row and bin of $q$ lie in the product of nodes of $p$.
Since $q$ survived the conflict discard, it must come
from the very same decision. In particular it cannot be direct.

Consider the box of the two corresponding outputs in that
first permutation. Remove inputs whose fixed ranks belong
to the two endpoint bins, costing at most $2Fs$ by uniqueness
of the chunk in each bin for the row list. Remove inputs
whose movable ranks belong to the two assigned endpoint
windows, costing at most $2FB$. Each remaining input
represents a candidate label strictly between the physical
bins and in a window strictly between the assigned windows.
Its mark lies in the physical box regardless of moves in the
bin procedure. Each candidate represents at most $F$
copies. A physical charge therefore implies that the virtual
box has at most
\[
                     2Fs+2FB+Fd\le d'
\]
inputs. Its outputs form a charged pair in the first permutation.

\paragraph{One bin and the edges.}
The old row of a slot and its new row are in the same
packet span, even when its output column is in a different
packet. That output column has not moved. Between the two
old slot rows only the two endpoint packets can lose input
witnesses when the rows change. Indeed all other packets
of this bin have disjoint spans, and reversal can occur
only inside one span. Thus at most $2R$ bin inputs are lost.
An actual charge gives a charge at $d+2R\le d'$.
Every site identifies its slot by its column and, for a
paired request, its first output by the assigned donor.
Upon restricting to any subset, the first outputs partition
the paired sites by decision, and the slots partition all
sites by bin. The total cost of the two child comparisons
in the pair coefficient is therefore at most $2Z$.

At a right-edge observer, the assigned donor guards in
the direction of the observer exclude every request unless
its assigned window spans the observer row. For a direct
request use its own window and same-bin guards. As above
this costs at most $2GHW$. At a top or bottom observer
the receiving group guards exclude earlier bins. In the
observer bin use the last included input column and the
corresponding extreme row, with zero contribution on an
empty prefix. The packet comparison again loses at most
$2R$ witnesses.

\paragraph{Which information must be saved?}
For clarity, a slot has three potentially different
columns. We know the column of its source mark, its own
output column and the final physical column. In the
packet branch the last two coincide. For remainders the
last can be earlier by up to $2M$ bin ranks. The following
table summarizes which records identify the witnesses.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Branch & Comparison & Child records used\\
\midrule
Remainders & Same bin & Slots before the last shift\\
Remainders & Same slab, different bins & Provisional slab sites\\
Packets & Same bin & Slots on their source rows\\
Packets & Same decision, different bins & Fixed ranks and assigned windows\\
\bottomrule
\end{tabular}
\end{center}

The last row applies after the window exceptions have been
counted. In that row it is important to trace the two outputs
to their exact virtual ranks, including the order among ties.
Only then can the inputs in their virtual box be counted.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:join128}]
The two branches have disjoint populations of physical
rows and columns. In the remainder branch this is why
we shifted among remainder columns of the same bin.
In the packet branch every donor is a packet row and
every column comes from a packet input. Thus each
individual probability is at most $c_*/2=a_{h+1}$.
The interval bound holds in both branches. Average
\eqref{eq:light128} and \eqref{eq:packets128} and use
$n_1+n_2=r$ to obtain \eqref{eq:loss128}. The two branches
never occur together, so the larger of their pair bounds
and the larger of their boundary bounds suffice.
\end{proof}

\section{The cost over all levels}\label{sec:sum81}
\sectionmark{The cost over all levels}

\synopsis{Each join takes a square root of the order. The
number of steps on a path is thus at most $\ell$. Each step
costs $O(\ell^2)$ in the logarithm of the threshold. We stop
at an order large enough to absorb every additive error,
but small enough to use a direct ordered-list estimate.}

\begin{lemma}[An ordered list]\label{lem:rectangle127}
Consider any permutation of order at most $n$ and an integer
$\Delta\ge1$. For integer $k\ge2$ we can keep at least a
$1-1/k$ fraction by a one-sided placement so that \emph{every}
test site counts at most $T(\Delta)$ sites at ordinary threshold
$\Delta$, where
\[
  H=\left\lceil\sqrt{\log(2+n)}\right\rceil,\qquad
  T(\Delta)=1+16kH^2\,2^{2H}\Delta .
\]
Each output column identifies a distinct input occurrence.
\end{lemma}
\begin{proof}
Permit boxes containing at most $\Delta$ input marks.
In the proof of Theorem~\ref{thm:product72} use $H$ levels,
each of branching at most $2^H$, dividing as evenly as possible.
Since $2^{H^2}\ge n$, every final strip has width one.
At level $i$ set $d_i=2^{i-1}\Delta$ and $K_i=4kH d_i$.
The inherited block condition of Lemma~\ref{lem:shift72} holds
because $4K_{i-1}=2K_i$. Each step loses at most a $1/(kH)$
fraction. The distinct column assignments compose. As in that
proof, an earlier sibling contributes at most $4K_i$ at a query,
and the query column contributes at most one. Summing over
the $H$ levels and at most $2^H$ siblings per level gives the
displayed bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:perm81}]
Assume $J$ sufficiently large. Consider first just the rates
and the thresholds, starting at height $\ell$ and threshold
$d\le J^\gamma$. Decrease the height by one at every split
and pass $d'$ to both children. Since $\log(1/a_h)=O(\ell^2)$,
equation~\eqref{eq:scales128} gives, on every such path, a
common integer bound
\[
    U=2^{\lceil C_\gamma\ell^3\rceil}
       \ \ge\ \max\{1/a_h,\ J^{10},\ d',\ M,\ 2GHW\}
\]
for a sufficiently large fixed $C_\gamma$. This bound
uses no information about the losses or pair counts.
An order at height $h$ may be as large as $V^{2^h}$, where
$V=U^{20}$, always subject to $r\le m$. At height $\ell$
this includes $m$. For $r>V$ the integer
$v=\lceil\sqrt r\rceil$ fits the next height and satisfies
$v>U^{10}\ge M/a$.

Whenever $r\le V$, including any early stop, use
Lemma~\ref{lem:rectangle127} with $k=J^3$ and the incoming
threshold $\Delta\le U$. Its bound is at most $U^2$ for
large $J$, since $\sqrt{\log(2+V)}=O(\sqrt{\log U})$.
It bounds the pair coefficient by counting at the later
site. Keep the sites whose output columns are in a uniformly
random residue class of the input column ranks modulo $1/a_h$.
Every surviving coordinate of the original placement has
probability $a_h$ of being selected, and an interval has
at most $a_h|I|+1$ selected columns. Thus the distribution
has parameters $(a_h,A_h,\varepsilon)$ with pair and
boundary bounds at most $U^2$. This also handles height zero.

For larger orders use Lemma~\ref{lem:join128}. The boundary
bound over all calls is at most $T_*=2^\ell U^2\le U^3$.
Choose $P_0=U^7$, independently of the pair bounds.
After division by $r a_{h+1}$ the error outside the first
term of \eqref{eq:loss128} is at most
\[
 O\left(U\left(\frac{U+U^3}{U^{10}}+
               \frac{U^3J^2}{U^7}+2^{-10J}\right)\right)
                   =o(\varepsilon).
\]
So it suffices to allow
$e_0=\varepsilon$, $e_{h+1}=2e_h+C_1\varepsilon$ for a
fixed sufficiently large $C_1$. Over all $\ell$ levels
this gives $e_h=O(2^\ell\varepsilon)=O(J^{-2})$.

For the pair coefficient, each level at most doubles the
previous bound and adds $O(U^{10}J^2+U)$. There is no factor
for the number of calls in a collection, because their
associated subsets partition the survivors they test. Thus
the root has pair bound $Z=2^{O_\gamma(\ell^3)}$ in every
outcome. Take an outcome with at least $a_\ell r/2$ sites.
In its graph of charged pairs every induced subgraph has
average degree at most $2Z$. Remove vertices of degree
at most $\lfloor2Z\rfloor$ and color in reverse order.
One color has size at least
\[
 \frac{a_\ell r}{2(1+\lfloor2Z\rfloor)}
                      =r\,2^{-O_\gamma(\ell^3)}
\]
and contains no charged pair. For bounded $J$ enlarge the
constant and keep one site.
\end{proof}

\subsection{A stronger join by grouping consecutive bins}
\label{sec:sharp128}

\begin{theorem}\label{thm:sharp128}
Under the hypotheses of Theorem~\ref{thm:perm81}, every such permutation
admits a one-sided placement of at least $r\,2^{-O_\gamma(\ell^2)}$
sites without a charged pair.
\end{theorem}

\synopsis{Keep the physical bins for assigning columns. To request rows,
group consecutive bins separately in each slab. A group spanning several
bins has few marks, and a bin with many marks in a slab forms its own
group there. We can now put almost all marks into packets in one
construction. This avoids the fair coin, the separate matching of
remainders and the final thinning. In particular the individual
probability bound stays fixed.}

\paragraph{The distribution at height $h$.}
For $0\le h\le\ell$ set
\[
  a=J^{-40},\quad \varepsilon=J^{-3},\quad
  A_h=(1+h\varepsilon)a,\quad B_h=2^h .
\]
Thus $A_h\le 2a$ and $B_h\le4J$ for sufficiently large $J$.
For a permutation of order $n$, use a distribution on one-sided
placements satisfying the following three conditions.
\begin{enumerate}
\item Each row and column is used with probability at most $a$.
\item The expected size is at least $(1-e)an$, where $e$ is the allowed deficit.
\item In every outcome at most $A_h|I|+B_h$ columns of any interval $I$
of input columns are used.
\end{enumerate}
We also require the deterministic pair and boundary bounds of
Section~\ref{sec:setup81}. Empty inputs are skipped.

\begin{groupedjoin}[Grouped join]
Let $J$ be sufficiently large, $0\le h<\ell$, $1\le r\le m$,
$d\ge1$ integral and $v=\lceil\sqrt r\rceil$.
Use \eqref{eq:scales128} with the fixed $a$ and $A=A_h$, omitting
$N$. Put $K=J^4R$. Suppose $v\ge M/a$, $0\le e\le1/2$ and every
permutation of order at most $v$ admits the height-$h$ distribution
at threshold $d'$ with deficit $e$, pair bound $Z$ and boundary
bound $T\ge1$.

For any $P_0\ge1$ and any permutation of order $r$, there is a
distribution at threshold $d$ with individual bound $a$, interval
bound $A_{h+1}|I|+B_{h+1}$ and expected size at least
\[
  (1-2e-O(\varepsilon))ar
  -O\left((R+T)r/v+rT'J^2/P_0+r2^{-20J}\right),
       \qquad T'=\max(T,K).
\]
Its pair and boundary bounds are respectively
\[
  2Z+O(T'P_0J^2+GHW+K),\qquad \max(2T,2GHW).
\]
\end{groupedjoin}

\begin{proof}
Use the packet construction of Sections~\ref{sec:pack128}--\ref{sec:join14}.
We give the changes needed when different slabs group the bins differently.

\paragraph{Partitioning a slab.}
In each slab isolate each physical bin with at least $K$ marks of
this slab. In each intervening run of other bins, including the initial
and final runs, accumulate consecutive whole bins until the total
first reaches $K$, then start again. Keep any last short group.
Every group of several physical bins has fewer than $2K$ marks
in the slab.

A slab with $l$ marks has at most $l/K$ groups of mass at least
$K$ and at most $1+l/K$ short groups. In each group take packets
of $R$ consecutive marks in \emph{row} order across the group.
Keep the short tails only as witnesses. Over all slabs these tails
cost at most $2r/J^4+O(Rr/v)$ marks. The first term is a relative
loss $O(\varepsilon)$.

\paragraph{One construction for all packets.}
Run independent child procedures on the packet originals in each
\emph{physical} bin. Within a slab the ordered tree, direct rule,
rank shift and virtual permutations use groups of bins in place
of bins. The $G$ label groups inside each packet are still formed
in column order. A slot is identified by its source row. Its output
column stays in the physical bin of its source, though it can precede
the entire packet.

A receiving packet can draw slots from several physical bins.
Every slot from the preceding label group lies to the left of all
receiving labels. A paired donor is in a strictly later group of
bins. The receiving guards place the assigned row within the packet
span. These spans are disjoint within each group of bins of the slab.
Thus at most one chunk contributes per row list and group of bins.
The candidate loss and the order bound $FB\le W$ per window are
unchanged, so every virtual permutation has order at most $v$.

\paragraph{Counting before filtering.}
Count authorizations in a pool of size $m'$ \emph{before} ignoring
receiving groups with too few slots. This count is a sum over
independent physical bin solutions. Each physical bin belongs to
a single group of bins in the slab of the pool, and contributes at
most $b_*$ since the direct rule removed larger contributions of
the entire group. The mean is at most $am'$. By \eqref{eq:tail128}
the probability of exceeding $2am'$ is at most $\exp(-J^6/3)$.
Reject on any overflow, at expected cost at most $r2^{-30J}$
by the union bound in Section~\ref{sec:setup81}. Ignoring small
receiving groups afterwards can only decrease this
count and costs at most $\varepsilon ar$ authorizations in total.

Condition on all physical bin solutions. The remaining decisions
are independent as before. For $k'$ authorizations in the pool,
its interval of virtual columns gives at most
\[
           A_hFk'+B_h\le2A_hQm'+4J\le m'/2
\]
requests since $k'\le 2am'$, $m'\ge u$ and $A_h\le2J^{-40}$.
The expected demand, including activation, is at most
$aFk'/Q\le(1-\varepsilon)k'$. Put $k'=0$ on rejection. Averaging
over the bin solutions gives $\mathbb E k'\le am'$, so uniform
injection among $m'-2D$ available rows gives each donor probability
at most $(1-\varepsilon)am'/(m'-2D)\le a$.

Each decision supplies at most $Fs$ requests to a receiving group. For the conflict test the receiving
group of bins is known before slot assignment, since every possible
slot has its column in this group. There is no conditioning on the
joint capacity test. A row belongs to just one slab, so at most
$2GH^2$ choices can interfere. The conflict and reserve overflow
estimates of Section~\ref{sec:slots128} therefore apply.

\paragraph{Keeping the rate fixed.}
Every row already has probability at most $a$. All columns are
a subset of the physical bin outputs, so their individual bound
is also $a$. A physical interval of $l$ columns meets at most
$2+l/v$ bins, selecting consecutive input ranks in each. Its
total use is at most
\[
  A_h l+(2+l/v)B_h\le A_{h+1}l+B_{h+1},
            \qquad B_h/v\le a\varepsilon
\]
by $v\ge M/a$. Thus we omit thinning and interval rejection.
The count before thinning in Section~\ref{sec:slots128}, allowing
for the short tails, gives expected size at least
\[
           (1-2e-O(\varepsilon))ar-O(Rr/v+r2^{-20J})
\]
before geometric deletions.

\paragraph{Pairs and queries in one physical bin.}
A slot keeps its column and moves its row within its source
packet span. Among inputs of this physical bin these spans are
disjoint or identical. Indeed, within a slab this bin belongs
to one group of bins, and different slabs are disjoint.
Only the two endpoint packets can lose witnesses in the pair
comparison, at cost at most $2R$.

For a right-edge test at height $y$, round $y$ toward the
\emph{old} slot row, to the first bin input row encountered,
possibly $y$ itself. This gives at most two queries for all
slots. Any input in the projected box but outside the physical
box lies between the old and new slot rows. Even if the row
crosses $y$, all such inputs lie in the source packet and
there are at most $R$. Thus the child test at $d'\ge d+2R$
counts the old slot. At extreme heights use the corresponding
extreme input row and the last included bin input column,
with zero contribution on an empty prefix.

\paragraph{Different physical bins in one slab.}
Inside the same group of bins there are fewer than $2K$
possibilities per later site, since each assignment uses a
distinct slot sourced in that group. Otherwise apply
Section~\ref{sec:join14} to the ordered groups. The receiving
guards of the earlier packet precede the later group.
Inputs strictly between endpoint groups and assigned windows
lie in the physical box, giving the bound $2Fs+2FB+Fd$
as before. The window exceptions cost $2GHW$ per later site.
On any subset, partitioning by physical bin and separately
by virtual decision costs at most $2Z$ in the pair coefficient.

\paragraph{Different slabs and different physical bins.}
Use the physical tiles of Section~\ref{sec:light128}.
For earlier sites counted at the appropriate tile corner,
projection to each physical bin's right edge gives at most
$2T$ per bin. In a fixed slab, consider any group ending at or before the
tile's right cut. The observer height is outside the slab or at
its extreme. Hence the receiving guards put at least $D=d+1$
inputs in the box, excluding all sites of that group.
Only a group straddling the cut can contribute. The cut is
a physical bin end, so such a group has several bins and
contributes fewer than $2K$ sites. Together the bounds give
at most $2T'\min(i,j)$ earlier sites per tile. Summed over
scale pairs, the large-scale deletions cost $O(rT'J^2/P_0)$
sites and the small scales add $O(T'P_0J^2)$ to the pair
coefficient.

At the global right edge the assigned-window argument gives
$2GHW$, since all guard columns are available. Delete sites
counted at either right corner of their physical bin, at
cost $O(Tr/v)$. This handles every earlier bin at extreme
heights. The current physical bin uses the slot test, giving
the stated boundary bound. Deletions preserve the marginal
and interval bounds.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp128}]
For large $J$ start at height $\ell$ and threshold $d\le J^\gamma$.
At each split decrease the height by one and pass $d'$ to every
child. With $a$ fixed, \eqref{eq:scales128} gives
$\log(d'/d)=O(\ell)$. Over at most $\ell$ steps we may take
\[
 U=2^{\lceil C_\gamma\ell^2\rceil}
 \ge\max\{1/a,J^{10},d',M,K,2GHW\}
\]
throughout, for a sufficiently large constant $C_\gamma$.
Put $V=U^{20}$ and $P_0=U^7$. An order at height $h$ can be
as large as $\min(m,V^{2^h})$. This includes $m$ at the root.
For $r>V$, the order $v$ fits the next height and $v>U^{10}\ge M/a$.

For $r\le V$, including every early stop, apply
Lemma~\ref{lem:rectangle127} with $k=J^3$ and incoming threshold
at most $U$. As above the resulting pair and boundary bounds are
at most $U^2$. Keep the sites whose output columns have input ranks in a
uniformly chosen residue class modulo $1/a$. This gives deficit $\varepsilon$,
individual bound $a$ and interval bound $a|I|+1$ at any height.

For larger orders use the grouped join. Its boundary recurrence
gives $T\le 2^\ell U^2\le U^3$, hence $T'\le U^3$.
Dividing the additive size loss by $ar$ gives at most
\[
 O\left(U\left(\frac{U+U^3}{U^{10}}
             +\frac{U^3J^2}{U^7}+2^{-20J}\right)\right)
       =o(\varepsilon).
\]
Thus $e_0=\varepsilon$ and $e_{h+1}=2e_h+C_1\varepsilon$
suffice for a fixed large $C_1$, giving
$e_h=O(2^\ell\varepsilon)=O(J^{-2})<1/2$ throughout.
Each level at most doubles the pair bound and adds
$O(U^{10}J^2+U)$, so the final bound is $Z=2^{O_\gamma(\ell^2)}$.
Take one outcome with at least $ar/2$ sites.
Coloring its graph of charged pairs as in Theorem~\ref{thm:perm81}
leaves at least $ar/(2+2\lfloor2Z\rfloor)$ sites in one color.
This proves the claim. For bounded $J$ keep a single site.
\end{proof}

In particular, taking $\gamma=2$ for $J\ge8$ proves \eqref{eq:goal}.

\clearpage
\section{Returning to the polygon}\label{sec:finish}

\synopsis{Taking the scale proportional to $2^{c\sqrt{\lambda}}$
makes the crossing problems small enough for the new permutation
theorem. The strip purchases then give the asserted order.
We can try every relevant scale without knowing the constants
in the proof.}
\begin{proof}[Proof of Theorem~\ref{thm:packing}]
Return to the notation of Section~\ref{sec:reduce}, with
$g$ the larger canonical dimension and $b$ the trial scale.
Here $F$ denotes the crossing estimate of that section.
By Lemmas~\ref{lem:sample} and~\ref{lem:product71} we may take
\[
 F(m)=64(1+\lfloor\log m\rfloor)^2
         \cdot4D(1+2\ln m)\,\mathcal L_D(m),
  \qquad J=1+\lceil\log m\rceil,\quad D=8J .
\]
All factors outside $\mathcal L_D(m)$ are polynomial in $J$.
Thus Theorem~\ref{thm:sharp128}, with $\gamma=2$ for $J\ge8$,
gives for an absolute $C$
\[
 \log F(m)\le C\ell^2,\qquad
 \ell=\lceil\log(2J)\rceil .
\]
In \eqref{eq:strip71} put $m=2^{b+1}$ and choose
\[
 b=\left\lfloor2^{c\sqrt{\lambda}}\right\rfloor,
 \qquad c>0\quad\text{fixed with}\quad Cc^2<1/2 .
\]
Then $J=b+2$ and $\ell=c\sqrt{\lambda}+O(1)$. The logarithm
of the second term in \eqref{eq:strip71} is at most
\[
   C\ell^2+O(\log(b+2))
       \le \big(Cc^2+o(1)\big)\lambda
       \le \lambda/2
\]
for all large $a$. Since $2^\lambda=2+L$, this term is at most
$\sqrt{2+L}=o(L/b)$. By \eqref{eq:dimension}, $\log g\le L+1$,
so the first term gives the asserted bound
$O(L/2^{c\sqrt{\lambda}})$.

\steps{Implementing the algorithm}
The random placements certify the packing inequality for
each greedy step. The algorithm itself uses only the deterministic
cover operations. It does not need $a$. Since $a\le g^2$, the displayed
choice of $b$ lies between $2$ and $\lceil\log(2g)\rceil+1$
for all sufficiently large $g$. Try every integer in this range
and return the smallest cover. In each trial do the following.
\begin{enumerate}
\item Enumerate the maximal rectangles and keep the representatives
of the minimal signatures. Perform the strip purchases on both axes.
\item Group the remaining representatives by scale and tile as in
Section~\ref{sec:reduce}, and compress each tile. Complete the
crossings to full-line problems as in Section~\ref{sec:product}.
\item Enumerate permitted rectangles to perform the greedy steps.
Lift the selected rectangles, undo both reductions and extend the
purchases to maximal full rectangles in the original board.
\end{enumerate}
The largest $2^{b+1}$ tried is $O(g)$. We need only tiles meeting
the board. Their side lengths are $O(g^2)$ and their number,
over all scales, is polynomial in $g\le n$.
For example a board with sides at most $g$ has at most $g^4$ full
rectangles. The packing construction is needed only in the analysis.
Every trial gives a cover, and the finitely many small grid sizes
can be absorbed into the absolute constant.
\end{proof}

\clearpage
\section{Rounding a family of thresholds}
\label{ag97:coarea}

Our goal is a cover of cost at most a double logarithm times
the fractional optimum. It is enough to count the rows.
The board may have holes or even be disconnected, and the
width will not appear in the bound. A horizontal or vertical
run means a maximal nonempty interval of consecutive occupied
cells on one row or column. We number rows and columns from 1
in this argument.
\paragraph{Notation for the rounding argument.}
We now work with weighted rectangles. The parameters of the
permutation proof play no further role here.
\fieldguide{
\textbf{Symbols} & \textbf{Meaning in Sections~\ref{ag97:coarea}--\ref{sec:entropy97}}\\
\midrule
$m,B$ & Row count for the recurrence and row count of a local board.\\
$C(v),V(v)$ & Horizontal and vertical runs at the cell $v$.\\
$p_C,q_V,\tau$ & Upper endpoint, lower endpoint and shared threshold.\\
$R,w_R$ & A rectangle label and its weight. Coincident labels may be distinct.\\
$W,U,M$ & Input weight, end weight and middle weight, respectively.\\
$K$ & Expected cost bound per unit of weight.\\
$H$ & Entropy of the original height classes in Section~\ref{sec:entropy97}
}

\paragraph{Why introduce thresholds?}
Suppose two parts of a construction supply weights $0.6$ and
$0.4$ at a cell. Paying once in each part would double the
cost. Instead let one part handle thresholds in $(0,0.6]$
and the other thresholds in $(0.6,1]$. Using the same
threshold at every cell will let neighboring cells share a
purchase. We must choose the cut points consistently. To do
this, we allow a number on each horizontal run and a number
on each vertical run. Their difference determines how much
coverage the cell requires.

\paragraph{Proof outline.}
Theorem~\ref{ag97:local} deals cheaply with rectangles that
touch an end row. A forest records how the connected
intervals of columns change as more rows are included.
Inserting separator rows lets us pass on what is left of
each other rectangle in a single piece. Lemma~\ref{lem:full97}
treats columns that reach both ends. Finally, in
Section~\ref{sec:rec97} we group $m$ rows into about
$\sqrt m$ slabs with about $\sqrt m$ rows each. The first
two results imply that only one piece of a given rectangle
can continue into the next round. This is the step that
turns a logarithmic number of row scales into a double
logarithm in the cost.

\subsection{The local statement}
\label{ag97:statement}

Consider a finite board on $B\ge2$ rows, numbered from the
bottom. For now assume that no column is full from bottom
to top. At an occupied cell $v$ write $C(v)$ and $V(v)$ for its maximal horizontal
and vertical runs. Give each horizontal run $C$ a number
$p_C\in[0,1]$ and each vertical run $V$ a number
$q_V\in[0,1]$. A label $R=X_R\times Y_R$ is a full
rectangle with nonnegative weight $w_R$. Assume that
\begin{equation}\label{ag97:pressure}
       p_{C(v)}-q_{V(v)}
           \le \sum_{R\ni v}w_R
       \qquad\text{at every occupied cell }v.
\end{equation}
An end label meets the bottom or the top row. All other
labels are middle labels. Denote the total end weight
by $U$ and the total middle weight by $M$.

\paragraph{The rule for the residual problem.}
Suppose we have a rule for boards of $2B-1$ rows without a
full column, with run values and nonnegative label weights
satisfying~\eqref{ag97:pressure}. For every fixed $\tau\in[0,1]$
the rule must cover all cells with $q_{V(v)}<\tau\le p_{C(v)}$
by full rectangles. Only the cost is averaged. For $\tau$ uniform
on $[0,1]$, the expected number of rectangles must be at most $K$
times the total label weight. We pass the original threshold
to this rule.

\begin{theorem}\label{ag97:local}
There is a rule that, for every fixed $\tau\in[0,1]$, covers
each occupied cell $v$ satisfying
\[
                 q_{V(v)}<\tau\le p_{C(v)} .
\]
For $\tau$ uniform on $[0,1]$, the expected cost is at most
\[
                        U+(2+K)M .
\]
One may buy any full rectangle. The construction uses
at most one call to the given rule. For rational inputs
the extra work is polynomial, with polynomially many
additional comparisons of $\tau$ to rational values
computed independently of $\tau$.
\end{theorem}

\synopsis{A vertical run can reach at most one end of the
board. For runs reaching the bottom, group columns by how
long they remain connected in the consecutive rows starting
at the bottom. A bottom label needs just one payment in this
tree. Apply the reflected argument from the top. A middle
label pays directly for at most two boundary groups across
the two trees together. The groups it still meets stay
unchanged throughout its rows. This permits us to insert
separator rows and handle both ends and the interior in a
single call. This last detail gives coefficient one on $K$.}

\subsection{A price rule for paths}
\label{ag97:path}

Consider a finite directed acyclic graph. Its vertices
have nonnegative prices and represent full rectangles.
A start is a vertex together with an initial value
$p\in[0,1]$. An end is a vertex together with a final
value $q\in[0,1]$. A vertex may have both roles or occur
with several values. Suppose every path from a start to
an end has total price at least $p-q$, including the
prices of both vertices, counting a common vertex only
once.

In increasing topological order compute two numbers at
each vertex. Its value before payment is the maximum of
zero, all its initial values and the values after payment
at all its predecessors. Its value after payment is this
maximum minus the vertex price, truncated below at zero.
The value after payment at any end is at most its final
value. Indeed, a positive value is the initial value of
some start minus the total price of a path from that
start, as follows by tracing back a maximizing choice.

Buy a vertex if its value before payment is at least
$\tau$ and its value after payment is less than $\tau$.
Every path with $q<\tau\le p$ then has a purchase, since
a pass to the next vertex cannot lower the value.
The expected number of purchases is at most the sum of
all prices. To cover a cell by this rule it suffices to
exhibit one such path whose rectangles all contain it.

\subsection{The components that survive from the bottom}
\label{ag97:prefix}

We now prove Theorem~\ref{ag97:local}. Call a maximal
vertical run a bottom run if it starts in row 1, a top
run if it ends in row $B$, and an interior run otherwise.
There is no overlap between these classes since there is
no full column. A label meeting a given vertical run
does so in a column in which its entire row interval is
contained in that run. In particular, end labels cannot
meet interior runs.

Consider now the bottom runs. For $1\le i\le B$ put
\[
 S_i=\{x:(x,j)\text{ is occupied for every }1\le j\le i\}.
\]
These sets decrease with $i$. Consider their components,
the maximal intervals of consecutive columns in $S_i$.
Use one vertex $Q$ for each distinct component interval
that occurs. The indices at which $Q$ occurs form an
interval $[a_Q,b_Q]$. Indeed, once a column of $Q$ is
lost it cannot return, and no new neighbor can enter
$S_i$. The vertex represents the full rectangle
$Q\times[1,b_Q]$.

Follow each column from its first component until the
column disappears, contracting consecutive occurrences
of the same vertex. The union is a forest directed toward
smaller components. In detail, if $a_Q>1$, the component
of $S_{a_Q-1}$ containing $Q$ is its unique predecessor.
For each column $x$ put an end on the last vertex visited
by that column, with final value $q_{V_x}$ for its bottom
run $V_x$, whenever this run exists. Consequently a path
from $Q$ to an end at $x$ is exactly the later part of
the component sequence for $x$ starting at $Q$.
All vertices on it cover every $(x,i)$ with
$a_Q\le i\le b_Q$.

\paragraph{Prices at the vertices.}
For a bottom label $R=X\times[1,b]$, add its weight to
the component of $S_b$ containing $X$. A top label
cannot meet a bottom run and contributes nothing.

For a middle label $R=X\times[a,b]$ observe that
\begin{equation}\label{ag97:unchanged}
                       S_i\cap X=S_b\cap X
                    \qquad(a\le i\le b).
\end{equation}
This holds because $X$ is full on all these rows.
Among the component intervals of $S_b\cap X$, take
those containing the left or the right endpoint of $X$.
These are the boundary pieces, at most two. For each
such piece add $w_R$ to the component of $S_b$ containing
it.

Every other component interval of $S_b\cap X$ has its
two immediate neighbors inside $X$ missing from $S_b$.
By~\eqref{ag97:unchanged} these neighbors are absent
from $S_i$ throughout the same indices. Such an interval is therefore
itself a component $Q$ of $S_i$ for every $i\in[a,b]$,
with $[a,b]\subseteq[a_Q,b_Q]$. We call it an interior
piece of $R$. This is where the two boundary payments
are used. A boundary piece could be part of a larger
component that changes during $[a,b]$.

\paragraph{Choosing the initial values.}
For each $i\in[a_Q,b_Q]$ let $p_{Q,i}$ be the number on
the horizontal run containing $Q$ in row $i$. Let
\[
 m_{Q,i}=\sum_{\substack{R:\ Q\text{ is an interior piece of }R\\
                              i\in Y_R}} w_R,\qquad
 d_Q=\max\left(0,\ \max_{a_Q\le i\le b_Q}
                              (p_{Q,i}-m_{Q,i})\right).
\]
Make $Q$ a start of value $d_Q$. For a path from $Q$ to
an end at $x$, consider $(x,i)$ for any of these rows $i$.
A bottom label through the cell pays on the path, since
its final row $b$ satisfies $b\ge i$ and its payment
is at the component of $x$ at index $b$. The same
holds for a middle label if $x$ is in a boundary piece.
Otherwise $x$ lies in an interior piece, necessarily $Q$
by~\eqref{ag97:unchanged} and the maximality of the
component at $i$. Its weight is included in $m_{Q,i}$.
Thus the path price is at least
\[
                        p_{Q,i}-q_{V_x}-m_{Q,i}
\]
for every such $i$. Nonnegativity gives price at least
$d_Q-q_{V_x}$. By the path rule we can cover all cells
of bottom runs with $q_{V_x}<\tau\le d_Q$ at expected
cost at most the total price of this forest.

\paragraph{Using the two ends together.}
Reflect the construction to treat top runs. Distinguish
the two forests even if a component interval happens to be
the same in each. The sum of their prices is at most
$U+2M$. Indeed each end label pays in just one forest.
For a given middle label $X\times[a,b]$, each column of
$X$ meets a single vertical run over those rows. An
endpoint of $X$ thus belongs to a boundary piece in at
most one forest. The pieces from the two forests are
disjoint and together number at most two.

\subsection{Inserting separators for the residual requirements}
\label{ag97:separators}

On an end run, use $Q$ from its own forest at the row
in question. The interval $[a_Q,b_Q]$ denotes the rows
on which this particular component occurs, expressed in
the original row numbering also for the reflected case.
After the path purchases there remains at most the
requirement
\begin{equation}\label{ag97:remainder}
                         d_Q<\tau\le p_{Q,i}.
\end{equation}
The lower endpoint is fixed for the whole interval
$[a_Q,b_Q]$. The upper endpoint can change from row to row.
If $d_Q<q_{V_x}$, the residual problem can require $(x,i)$
even when the original problem did not, namely when
$d_Q<\tau\le\min\{q_{V_x},p_{Q,i}\}$. This causes no deficit.
By the definition of $d_Q$, the weight $m_{Q,i}$ of the interior
pieces is at least $\max\{0,p_{Q,i}-d_Q\}$, the length of the
entire residual interval.
Interior runs still have their original requirement and
all the weight there comes from middle labels.

\paragraph{The new rows.}
At an occupied $(x,i)$ write $Q_i(x)$ for the vertex of
the appropriate end forest at that column and row if the
cell belongs to an end run. Use the symbol $\bot$ for
interior runs. Keep every original row and insert a
separator row between each consecutive pair $i,i+1$.
At $x$ this separator is occupied precisely when both
adjacent original cells are occupied and
\[
                         Q_i(x)=Q_{i+1}(x).
\]
In the new board the cells in a fixed column $x\in Q$
on the original rows $[a_Q,b_Q]$ and their intervening
separators form a maximal vertical run. At either end
a separator is absent or the board ends. Give this run
number $d_Q$. Each original interior run stays together
with its intervening separators and keeps its old number
$q_V$. These are all vertical runs, since every occupied
separator cell has two occupied original neighbors in
its column. The new board has no full column. Keep the
old numbers on original horizontal runs and give horizontal
runs in separator rows number zero.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.49cm,y=.49cm,font=\small]
\foreach \x in {0,1,2,4,5,7,9,10}{
  \fill[land!60] (\x,0) rectangle ++(1,1);
}
\foreach \x in {3,6,8}{
  \fill[witnesscolor!20] (\x,3) rectangle ++(1,1);
}
\foreach \x in {0,1,2,4,5,7,9,10}{
  \fill[land!60] (\x,1) rectangle ++(1,2);
}
\foreach \x in {3,6,8}{
  \fill[witnesscolor!20] (\x,1) rectangle ++(1,2);
}
\foreach \x in {0,10} \fill[white] (\x,2) rectangle ++(1,1);
\draw[step=1,gray!60,thin] (0,0) grid (11,4);
\foreach \x in {1,...,11}
  \node[below] at (\x-.5,0) {\scriptsize \x};
\foreach \i in {1,...,4} \node[left] at (0,\i-.5) {\scriptsize \i};
\draw[ink,very thick] (1,1) rectangle (10,3);
\draw[witnesscolor,thick] (1,1) rectangle (3,3);
\draw[witnesscolor,thick] (9,1) rectangle (10,3);
\draw[ink,thick,->] (11.6,2) -- (12.9,2);
\begin{scope}[xshift=6.664cm]
\foreach \x in {0,1,2,4,5,7,9,10}{
 \fill[land!60] (\x,.25) rectangle ++(1,2.5);
}
\foreach \x in {3,6,8}{
 \fill[witnesscolor!20] (\x,1.25) rectangle ++(1,2.5);
}
\foreach \x in {0,10} \fill[white] (\x,2.25) rectangle ++(1,.5);
\foreach \x in {0,1,2,9,10} \fill[white] (\x,1.75) rectangle ++(1,.5);
\foreach \i in {1,2,3}{
  \draw[ink!75,thin,densely dashed] (0,\i-.25) rectangle (11,\i+.25);
  \node[right,ink,font=\scriptsize] at (11.05,\i) {$s_{\i}$};
}
\foreach \i in {1,2,3,4} \node[left,font=\scriptsize] at (0,\i-.5) {\i};
\foreach \x in {0,...,11} \draw[gray!60,thin] (\x,.25) -- (\x,3.75);
\foreach \i in {.25,3.75}
  \draw[gray!60,thin] (0,\i) -- (11,\i);
\foreach \x in {1,...,11}
  \node[below] at (\x-.5,0) {\scriptsize \x};
\draw[ink,very thick] (3,1.25) rectangle (9,2.75);
\end{scope}
\node[above,ink] at (5.5,4.15) {Original label};
\node[above,ink] at (19.1,4.15) {One surviving rectangle};
\end{tikzpicture}
\caption{A middle label on columns 2 through 10 and rows
2 and 3. Teal columns reach the bottom and ochre columns
reach the top. White cells are missing. The boundary pieces
are columns 2--3 and column 10. On the right the original
rows alternate with separator rows $s_1,s_2,s_3$ (dashed). Columns 4--9 survive as
one rectangle although some of them belong to each of the two
forests. At column 2 the bottom component shrinks when row 3 is reached, so its separator between rows 2 and 3 is missing.}
\label{fig:middle97}
\end{figure}

\paragraph{Keeping just one copy of a middle label.}
See Figure~\ref{fig:middle97}.
For each middle label delete from $X_R$ its boundary
pieces in both forests. What remains is an interval,
possibly empty, since the pieces deleted were at the ends.
If nonempty, use this interval on all rows from the first
to the last original row of the label, including the
intervening separators, and give it weight $w_R$. This
is a full rectangle. In each retained column either the
same forest vertex persists throughout $Y_R$, by
\eqref{ag97:unchanged} or its reflection, or the symbol
is always $\bot$. The original cells of the label are
occupied in all cases, so every intervening separator
there is occupied as well.

At $(x,i)$ in either end forest all terms of $m_{Q,i}$
survive. Indeed the corresponding columns of these
labels lie in interior pieces of that forest and cannot
belong to boundary pieces of the opposite forest. In
each interior vertical run every original contribution
survives, since no boundary piece contains its cells.
This proves~\eqref{ag97:pressure} on all original rows
with the new numbers, and on each separator row the
inequality follows from the zero horizontal value.

The given rule on $2B-1$ rows now covers
\eqref{ag97:remainder} and the required cells of interior
runs with expected cost at most $KM$. Delete the separator
rows from each purchase, discarding purchases left empty.
The remaining original rows of each rectangle are
consecutive, and the rectangles are full on the original
board. Adding the expected costs of the two forest cuts
gives the asserted bound. The new input to the rule is
independent of $\tau$. Both forests have polynomial size,
and their only threshold tests use values computed by
sums, maxima and differences of rational numbers. The
bit lengths are polynomial, as one can use the product
of the input denominators as a common denominator.
This proves Theorem~\ref{ag97:local}.

\subsection{Removing the restriction on full columns}
\label{sec:project97}

A rule has \emph{factor $K$} on at most $h$ rows if, on every
such board satisfying~\eqref{ag97:pressure}, it covers all demands
for each fixed $\tau\in[0,1]$ and uses at most $K$ times the total
label weight in expectation for uniform $\tau$. We allow any number
of columns, including full columns. Every call uses the same $\tau$.

\begin{lemma}\label{lem:full97}
Suppose a rule of factor $K$ is available on at most $2B-1$
rows. On $B$ rows, with full columns allowed, we can cover the
threshold demands at expected cost at most
\[
                         2U+(3+K)M .
\]
The construction requires at most one call to the given rule,
using total weight at most $M$.
\end{lemma}

\synopsis{At a full column, a label arrives from the left or
starts here. The latter weights pay for an interval of thresholds
directly. For the rest, move the requirement one step to the
left and merge it with the requirements already there. We can
then erase every full column before rounding.}

\begin{proof}
First enlarge each label horizontally as far as possible on
its own rows. This preserves its weight and its status as an
end or a middle label. It can only help~\eqref{ag97:pressure}.
Let $F=[l,r]$ be a maximal interval of full columns. Every
horizontal run meeting $F$ contains it, and the same is true
of the column interval of any enlarged label meeting $F$.
Put
\[
 q_F=\min_{x\in F} q_{V_x},\qquad
 e_F=\sum_{R:\ \min X_R\in F} w_R,\qquad
 q'_F=\min(1,q_F+e_F),
\]
where $V_x$ is the entire column. Buy $F$ on all rows when
$q_F<\tau\le q'_F$. The expected number of these purchases
is at most $\sum_F e_F\le U+M$, since each label has only one
left endpoint.

If $l>1$ in one-based column numbering, let $x=l-1$.
This column is not full. Lower the value of \emph{each}
vertical run $V$ in column $x$ to $\min(q_V,q'_F)$.
To check the inequality, take any occupied cell $(x,i)$
of such a run. Its horizontal run $C$ includes $F$.
On row $i$, the labels meeting $F$ supply weight at least
$p_C-q_F$ by testing at a column that attains the minimum.
All but weight at most $e_F$ also cover $(x,i)$. Hence they
supply at least $p_C-q'_F$ there if $q'_F<1$, and if $q'_F=1$
this inequality is automatic. Together with the original
inequality this justifies the new minimum.

Conversely, if row $i$ has an outstanding demand in $F$, then
\[
                       q'_F<\tau\le p_C .
\]
The weight meeting $F$ there is strictly greater than $e_F$.
Some such label starts strictly to the left, so $l>1$ and
$(l-1,i)$ is occupied. It is a demand with the new values.
This also handles $F$ at the left boundary, where an outstanding
demand is impossible.

Delete all full columns simultaneously, preserving the order
of the other columns. The retained vertical runs are unchanged.
A horizontal run in the new board is the restriction of a unique
old run, since only columns occupied on every row were removed.
Use that run's value. Project each label to its retained
columns and drop empty projections. The projections are intervals
and each label is used at most once. If there are no columns
left, we are done. Otherwise apply the preceding result for
boards without full columns. In lifting each purchase, restore
all intervening deleted columns and extend horizontally as far
as possible on its rows. Every purchase covering a cell
$(l-1,i)$ extends through $F$ on those rows, so it covers the
outstanding demand there. Adding the direct cost $U+M$ to
$U+(2+K)M$ gives the claimed estimate.
\end{proof}

\clearpage
\section{A double logarithm from two levels of slabs}\sectionmark{The recurrence}
\label{sec:rec97}

\subsection{One large problem gives several small ones}
\label{sec:split97}

We now allow arbitrary boards and arbitrary values on the
runs. In particular a vertical run need not reach an end.
For clarity we use row and column indices starting at 1.
The inequality at each cell is still~\eqref{ag97:pressure}.

\begin{lemma}\label{lem:split97}
Let $m>16$ and $B=\lceil\sqrt m\rceil$. A rule of factor $K$
for at most $2B-1$ rows gives a rule of factor $7+K$ on
$m$ rows. The total weight given to the smaller calls is at
most the input weight $W$.
\end{lemma}

\synopsis{Cut the board into $B$ slabs. Read one board inside
each slab, then read one board in which a row represents an
entire slab. The first boards account for parts of labels,
the last board for whole slabs of labels. A number computed
for each horizontal run on the last board decides where to
cover a cell. A label can have a middle piece on only one
of the boards. This fact keeps the coefficient of $K$ equal
to one.}

\begin{proof}
Pad at the top with empty rows to $B^2$ rows. Each of the
$B$ consecutive slabs $J$ has $B$ rows. Use the following
boards, each with the original column order.
\begin{itemize}
\item There is one \emph{lower board} for each slab, consisting
of its original rows.
\item A single \emph{upper board} has one row for each $J$.
Cell $(x,J)$ is occupied exactly when column $x$ is occupied
throughout $J$. A horizontal run $D$ on this row is thus a
maximal interval of columns full throughout $J$.
\end{itemize}

\paragraph{Splitting labels.}
For a label $R=X\times Y$, give the upper board a label on
$X$ and the consecutive slabs contained in $Y$, if any.
For each slab $J$ with $\varnothing\ne J\cap Y\subsetneq J$,
give its lower board a label on $X\times(Y\cap J)$. In particular,
if $Y\subsetneq J$, the entire label goes to that lower board.
Give each piece weight $w_R$. Enlarge lower labels horizontally as far as possible
on their own rows. This ensures that, on row $i$ in a slab,
a lower label meeting a column of $D$ covers all of $D$ there.
Write $g_i(x)$ for the total lower weight at $(x,i)$, and
$g_i(D)$ for its constant value across $D$. Write $h_J(x)$
for the upper weight at $(x,J)$ when this cell exists.

\paragraph{Passing a number between the boards.}
Retain $p_C$ on every lower horizontal run. For each upper
run $D$ on slab $J$, let $C(i,D)$ be the horizontal run on
row $i$ containing $D$. Define
\begin{equation}\label{eq:pass97}
      r_D=\max\left(0,\ \max_{i\in J}
                     \{p_{C(i,D)}-g_i(D)\}\right).
\end{equation}
Give $D$ the horizontal value $r_D$ upstairs. Give each
column of $D$ the vertical value $r_D$ on the entire lower
slab. All other lower vertical runs inherit the original
$q_V$ from the vertical run containing them. Each upper
vertical run also inherits $q_V$, since consecutive occupied
slabs of a column are in a single original vertical run.

We check the inequalities on the two boards. If column $x$
is not full throughout $J$, every label reaching $(x,i)$
with $i\in J$ contributes there on the lower board. This
gives the lower inequality with the inherited value.
If $x\in D$, then~\eqref{eq:pass97} gives
\[
                  p_{C(i,D)}-r_D\le g_i(D).
\]
On the other hand, each original label through $(x,i)$
contributes either to $g_i(D)$ or to $h_J(x)$. Hence,
for the original run $V$ through this column of the slab,
\[
                p_{C(i,D)}-g_i(D)\le q_V+h_J(x)
                       \quad\text{for every }i\in J.
\]
Maximizing gives $r_D-q_V\le h_J(x)$, the upper inequality.
Here we used that $g_i(D)$ is constant across $D$ for each
fixed $i$. Thus the maximum gives a single value for the
entire upper horizontal run.

\paragraph{Recovering a cover.}
Use Lemma~\ref{lem:full97} on all $B+1$ boards with one and
the same $\tau$. Expand each upper purchase through all rows
of its slabs. These rectangles are full by the definition
of the upper board. Lower purchases already are full.
Take an original demand $q_V<\tau\le p_C$. In a column
not full on its slab it is a lower demand. Otherwise let
$D$ contain its column on this slab. If $\tau>r_D$ it is
a lower demand. If $\tau\le r_D$ its upper cell is required
because $q_V<\tau$. This covers every case, including ties.

\paragraph{The accounting.}
There are at most two partial slabs and at most one upper
piece for each label. If $Y$ meets more than one slab, each
partial piece touches an end of its lower board. If $Y$ meets
only one slab there is just one piece in total. Thus each
label contributes at most three pieces, at most one of which
is a middle label. Let $U_{\rm all}, M_{\rm all}$ denote
the end and middle weights summed over these boards. Then
\[
         U_{\rm all}+M_{\rm all}\le 3W,\qquad M_{\rm all}\le W.
\]
Lemma~\ref{lem:full97} gives total expected cost at most
\[
   2(U_{\rm all}+M_{\rm all})+(1+K)M_{\rm all}
                   \le (7+K)W .
\]
Only middle labels can reach the smaller calls. Their total
weight is at most $W$, as claimed.
\end{proof}

\subsection{The recurrence and the algorithm}
\label{sec:rate97}
\begin{theorem}[Threshold rounding]\label{thm:round97}
On an arbitrary board of $m\ge1$ rows with label weight $W$
satisfying~\eqref{ag97:pressure}, all requirements
$q_{V(v)}<\tau\le p_{C(v)}$ can be covered for every $\tau$.
For a uniform threshold the expected cost is at most
\[
 (16+7d(m))W,\qquad
 d(m)=
 \begin{cases}
  0 & m\le16,\\
  1+d(2\lceil\sqrt m\rceil-1)&m>16.
 \end{cases}
\]
Here $d(m)\le \log_2\log_2(2+m)+O(1)$.
With rational input the rule is deterministic given $\tau$
and has polynomially many computable threshold intervals.
One can find a threshold attaining at most the mean cost in
polynomial time.
\end{theorem}

\synopsis{At most sixteen rows can be paid for separately.
Above that size the number of rows falls nearly to its square
root at each round, so the logarithm of the row count roughly
halves. We verify that enumerating thresholds for all branches
together takes polynomial time.}

\begin{proof}
On at most sixteen rows buy a horizontal run $C$ if it
contains any demand. The event is
$\min_{v\in C}q_{V(v)}<\tau\le p_C$. Its probability is
at most the label weight at a cell attaining the minimum,
by~\eqref{ag97:pressure}. On one row a label meets at most
one run, so the expected cost is at most $16W$.
The function $d$ is nondecreasing, since the smaller row
count is nondecreasing and is strictly below $m$ for $m>16$.
Induction using Lemma~\ref{lem:split97} proves the estimate.
For the depth, $m'=2\lceil\sqrt m\rceil-1\le 3\sqrt m$
gives
\[
                \log_2(m'/9)\le \tfrac12\log_2(m/9).
\]
Once this quantity is at most $\log_2(16/9)$ we are in
the base case. This proves the depth bound.

Discard zero weights. An instance with no labels needs no
purchases, by~\eqref{ag97:pressure}. Before testing any threshold,
construct the entire recursion tree, including every child with
positive total label weight. A child stays in the tree even if it
has no demands for a particular $\tau$. Thus every trial uses the
same tree and the same set of purchase intervals.

At each depth the number
of nonempty recursive instances is bounded by the original
number of labels. Indeed each original label gives at most
one surviving label at the next depth, even when its weight
is arbitrarily small. The width never increases, and all
local boards, forests and projections at one instance can be
constructed in polynomial time. The values used in the tests
are independent of $\tau$. All arithmetic on weights and run
values uses addition, subtraction and comparisons with each
other or with 0 and 1. A common denominator is the product
of the input denominators, and even doubling a numerator at
each operation gives only polynomial bit length.

Record the endpoints of every purchase interval in the entire
construction. Use their union with 0 and 1 to subdivide
$[0,1]$. Inside any open subinterval all purchases are
unchanged, including their lifts. Trying one midpoint per
subinterval and keeping a smallest family attains at most the
mean, since individual endpoints have measure zero. The same
threshold is used everywhere. In particular we never multiply
the numbers of trials in two branches.
\end{proof}

\subsection{Selected intersections and the polygon}
\label{sec:selected97}
\begin{corollary}\label{cor:selected97}
On a board of $m$ rows choose any family of maximal horizontal
runs and any family of maximal vertical runs. Require precisely
their occupied intersections. From a fractional cover of weight
$W$ of these intersections alone we can obtain an integral cover
of size at most
\[
       (16+7d(m))W=O\bigl(W\log_2(2+\log_2(2+m))\bigr).
\]
One may use all full rectangles of the board.
\end{corollary}

\synopsis{Encode the two selections at opposite ends of
the unit interval. Then the required cells stay the same
at every positive threshold.}
\begin{proof}
Use $p_C=1$ on selected horizontal runs and 0 elsewhere.
Use $q_V=0$ on selected vertical runs and 1 elsewhere.
Only a selected intersection gives positive difference in
\eqref{ag97:pressure}, and there the difference is one.
For all $\tau\in(0,1]$ these and only these cells are
required. Apply Theorem~\ref{thm:round97} and choose the
best midpoint.
\end{proof}

For $m=2^\ell$ rows the factor is $O(\log_2(2+\ell))$.
In particular it is $o(\sqrt{\ell})$ as $\ell$ tends to
infinity. Selected full columns are a special case. No
condition on weight shared across a gap has been used.
The conclusion also applies to selected vertical runs that
have different starting rows and a common end, and to runs
that reach neither end.

\Needspace{12\baselineskip}
\paragraph{The polygon guarantee.}
Use the grid of the polygon with the shorter dimension
as the row count $m$. Write $a=\alpha(P)$, $z=\theta^*(P)$,
$L=\log_2(2+a)$ and $\lambda=\log_2(2+L)$.

\synopsis{Select all runs. The bound in terms of the number
of rows then gives the bound in terms of the packing number,
since the grid coordinates have packing witnesses.}
\begin{proof}[Proof of Theorem~\ref{thm:newapprox}]
Find a minimum fractional cover of the occupied cells.
There are polynomially many rectangles, specified by pairs
of row and column endpoints, so the linear program has
polynomial size with zero-one constraint matrix and admits
a rational optimal solution of polynomial bit length.
Use polynomial-time linear programming and apply
Corollary~\ref{cor:selected97} with both selections full.
For the resulting cover $\mathcal C$,
\[
   \frac{|\mathcal C|}{\theta(P)}
    \le \frac{|\mathcal C|}{z}
    \le 16+7d(m)
    \le 7\log_2\log_2(2+m)+O(1).
\]
Indeed $z\le\theta(P)$, and $m+1\le2a$ by~\eqref{eq:dimension}. Consequently the ratio is $O(\lambda)$.
Finally $a$ is at most the number of cells, which is at most
$(n-1)^2$ for $n$ vertices. This also gives
$O(\log_2(2+\log_2(2+n)))$. No packing number is required
by the algorithm.
\end{proof}

\paragraph{What the bound leaves open.}
Writing $\rho=z/a$ gives
\[
                   \frac{\theta(P)}{a}=O(\rho\lambda).
\]
This improves the order in Theorem~\ref{thm:packing} when
\[
       \rho=o\!\left(\frac{L}{\lambda\,2^{c\sqrt{\lambda}}}\right).
\]
The rounding argument leaves $\rho$ uncontrolled in general. A fixed power saving $\rho=O(L^{1-\eta})$ for
some $\eta>0$ would now give a power saving for the integral
ratio, with only a factor $\lambda$ lost in the conversion.

\clearpage
\section{When the fractional weight uses few height scales}\sectionmark{Height scales}
\label{sec:entropy97}

The preceding proof uses only the row count to choose the slab
height. This section gives an optional refinement. Some rectangles
may be extremely tall or short without affecting the guarantee
very much if together they carry little weight.

Discard labels of zero weight. If none remain, the run inequalities
give $p_{C(v)}\le q_{V(v)}$ everywhere, so the empty cover suffices.
For the remaining positive total weight $W$, give height 1 its own class
and put the remaining labels into bands according to their
\emph{original} height $h_0$. The band indexed by $P=2^j$, $j\ge0$,
is
\[
                  P\le h_0-1<2P .
\]
Let $W_j$ be the initial weight of a class, using index $-1$ for
height 1. Use only indices with $W_j>0$ in all calculations. Put $\mu_j=W_j/W$. Define the entropy of the classes
by
\[
             H=\sum_{j:\,\mu_j>0}\mu_j\log_2(1/\mu_j).
\]
This measures how widely the weight is distributed over
the height scales. If only $r$ classes are nonempty, concavity
of the logarithm gives $H\le\log_2 r$.

\begin{theorem}\label{thm:entropy97}
The threshold problem of Theorem~\ref{thm:round97} admits a
polynomial-time rule of expected cost at most
\[
                         (71+7H)W .
\]
In particular, bounded entropy of the height classes of a given
fractional cover suffices for a constant factor relative to that
cover. The same applies to width classes upon exchanging the axes.
\end{theorem}

\synopsis{Use a weighted median of the original bands. A piece
below the median can survive in a slab. A piece above it can
survive in the board of whole slabs. Pieces near the median
become short enough to pay for directly. The difficulty is that
separator rows and partially occupied slabs change heights, so
a test on an original band need not describe the current height
exactly. We keep an explicit error bound to make the two surviving
ranges disjoint.}

\begin{proof}
We give the algorithm and track each original label through its successive calls.

\paragraph{Paying for short labels.}
At the start of every call remove all labels of current height
at most 64. On each horizontal run $C$ let $u_C$ be the weight
of removed labels meeting $C$. Lower $p_C$ to
$p'_C=\max(0,p_C-u_C)$ and buy the whole run when
$p'_C<\tau\le p_C$. This accounts for every demand lost in
lowering the value. The removed weight at a cell of $C$ is at
most $u_C$, so the remaining labels satisfy the inequality
with the new values. Each removed label costs at most 64 times
its weight, since it meets at most one run on each of at most
64 rows. A label has at most one surviving copy at any depth,
and once removed it disappears for good. The total expected
cost here is at most $64W$.

\paragraph{Keeping track of height changes.}
If no labels remain, stop. Otherwise, for each current label
put $d=h-1$, where $h$ is its current height. It descends from
a unique original label with $D=h_0-1$. We use separate copies
for coincident labels. In each call, after removing the short
labels, we have common parameters $A>0,E\ge0$ with
\begin{equation}\label{eq:invariant97}
     0\le AD-d\le E,\qquad E/A\le P_{\min}/2,
\end{equation}
where $P_{\min}$ is the least left endpoint of an original
band still represented in this call. Initially $A=1,E=0$.

Choose a weighted median among the represented original bands,
using the \emph{initial} weight $W_j$ once for each band present.
Thus the sum of these weights strictly on either side is at
most half of their sum here. Write $P$ for the left endpoint
of the median band. A surviving member of this band has
$64\le d\le AD<2AP$, so $AP>32$. Take slab height
\[
                       s=\lfloor AP/8\rfloor .
\]
Then $s\ge4$ and $AP/10\le s\le AP/8$. The lower estimate
follows from $\lfloor u\rfloor\ge4u/5$ for $u\ge4$.
Every label with $D\ge P$ has
$d\ge AP-E\ge AP/2\ge4s$. In particular the current board
has at least $4s+1$ rows.

\paragraph{The split.}
Perform the construction of Lemma~\ref{lem:split97} with slabs
of $s$ rows, padding just the last one. There are now
$\lceil m/s\rceil$ rows in the upper board for current row
count $m$. Nothing in the splitting proof used equality of
these two sizes. Apply the forest and full-column constructions
on each local board with its own row count. Charge their direct
cost now and pass on the residual instances. As before the
expected direct cost is at most seven times the current label
weight. Both $2s-1$ and $2\lceil m/s\rceil-1$ are smaller
than $m$.

\paragraph{Which original bands can continue?}
We check~\eqref{eq:invariant97} for each branch that still
has labels after the next removal of short labels.
Horizontal extension, deletion of full columns and horizontal
trimming never change the height of a surviving piece. Inserting
the separators replaces height $b$ by $2b-1$.

A label continuing from a lower board was wholly inside
one slab. Otherwise its partial piece touched an end. It
must have $D<P$ since $D\ge P$ implies $d\ge4s$.
The new $d'$ equals $2d$, so use $A'=2A,E'=2E$. The least
represented band cannot decrease and the invariant holds.

A label continuing from the upper board covered $k\ge1$ whole
slabs. Write $h=ks+r$ where $0\le r\le 2s-2$ counts partial
rows. Now $d'=2k-2$ and
\[
            0\le 2d/s-d'=2+2(r-1)/s\le6 .
\]
Take $A'=2A/s$ and $E'=2E/s+6$. This gives
$0\le A'D-d'\le E'$. If $D<2P$, then
\[
           k\le (AD+1)/s < (2AP+1)/s\le 21,
\]
so the height $2k-1$ would be at most 41, and this label
would have been removed. Thus all survivors have $D\ge2P$.
The new least band is at least $2P$, and
\[
               E'/A'=E/A+3s/A\le P/2+3P/8<P.
\]
This proves the invariant.

\paragraph{The cost for a single label.}
After each split a child with surviving labels represents
bands strictly on just one side of the median. The sum of
their \emph{initial} weights is at most half the corresponding
sum at the parent. A band may be represented in several calls,
but follow a single original label in band $j$. Its chain
of calls is unique, and while it is present the sum is at
least $W_j$. It therefore pays for at most
$1+\log_2(W/W_j)$ splits. Multiplying by seven times each
label weight, summing, and adding $64W$ proves the theorem.

The depth is at most the number of bands plus one, since
the median band disappears at each split. There are at most
as many nonempty calls per depth as original labels. The
parameters $A,E$ have polynomial bit lengths, since each
step uses only doubling, division by an integer no larger
than the original row count and addition of a fixed constant.
The common-threshold argument of Theorem~\ref{thm:round97}
therefore still gives a polynomial-time algorithm.
\end{proof}

For transposition of the general threshold problem, assign
$1-q_V$ to the new horizontal run and $1-p_C$ to the new
vertical run. The difference stays the same. Under
$\tau\mapsto1-\tau$ the open and closed ends of each interval
interchange. For covers of selected intersections one can
simply exchange the two selections. For general run values
one obtains the original endpoint convention by using, at
each positive breakpoint, the purchases immediately to its
left in the original threshold order. At $\tau=0$ there is
no demand. This changes no expectation.

The estimate concerns the fractional cover supplied to the
algorithm. We have not assumed that one can find a
minimum-entropy optimal fractional cover.

\subsection{Both coordinate directions can require many scales}
\label{sec:rooms97}

Does every polygon at least have \emph{some} inexpensive
fractional cover concentrated on a few height or width scales?
We can let each rectangle choose its own direction and still
obtain a negative answer. The next result concerns the
distribution of scales, without giving a lower bound on the
approximation ratio.

\begin{proposition}\label{prop:rooms97}
There are simple rectilinear polygons without holes with
$\theta=\alpha=a\to\infty$ having the following property.
Fix any constant $C\ge1$. In every fractional cover on the
canonical grid of cost at most $Ca$, assign to each rectangle
either its height or its width. Form the classes above using
the assigned lengths. Their entropy satisfies
\[
                        H=\Omega_C(\log_2\log_2 a).
\]
\end{proposition}

\synopsis{Place equal numbers of square rooms at each scale.
A rectangle cannot enter two rooms. A cover of small total
weight must cover a substantial part of the rooms by rectangles
with both sides comparable to the room size. Small teeth on the
two outer edges ensure that the grid of the polygon really
counts the intended rows and columns.}

\begin{proof}
We describe the cells first and then check their sizes on the canonical grid.

\paragraph{A polygon whose grid is fixed by the boundary.}
For $k\ge2$ set
\[
   D=2^k+4,\qquad N=D^2,\qquad
   X=1+kND,\qquad Y=1+(N+1)D .
\]
Use closed unit cells with integer lower left corners
$(x,y)$. The following indices denote cells, with both
endpoints of every interval included.
\begin{itemize}
\item Use a vertical strip in column 1 from row 1 to row $Y$.
Add horizontal strips on rows $y_i=1+iD$, $0\le i\le N$,
from column 1 to column $X$.
\item For each $1\le i\le N$ use $kN$ slots numbered
$t=0,\ldots,kN-1$. In slot $t$ put a square of side
$s=2^j+1$, with $j=1+(t\bmod k)$. It occupies
\[
       [3+tD,\,2+tD+s]\times[y_i+1,\,y_i+s] .
\]
This is one room. There are $R=kN^2$ rooms, exactly $N^2$
of each size.
\item Add a single cell in row 0 at each even column from 2
to $X-1$. Add a single cell in column 0 at each even row
from 2 to $Y-1$.
\end{itemize}
The strips meet along the vertical strip. Each room attaches
to its horizontal strip along its bottom edge, with free
space on the other three sides, since $s\le D-3$. The small
teeth each attach along one edge and are separated from
one another. Starting with the vertical strip, attach the
remaining parts of the horizontal strips, then the rooms
and then the teeth. Each attachment is along a single
boundary segment, so the polygon is simple and has no hole.
The two vertical sides of every bottom tooth supply the
consecutive grid coordinates $2,3,4,5,\ldots,X$.
The other coordinates $0,1,X+1$ occur on the boundary as
well. The left teeth give the corresponding horizontal
lines. Thus the canonical board has precisely the unit
cells used here.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.405cm,y=.405cm,font=\scriptsize]
\fill[ink!80] (1,1) rectangle (2,16);
\foreach \y in {1,3,9} {\fill[ink!80] (1,\y) rectangle (26,\y+1);}
\foreach \x in {2,4,...,24} {\fill[witnesscolor!70] (\x,0) rectangle (\x+1,1);}
\foreach \y in {2,4,...,14} {\fill[witnesscolor!70] (0,\y) rectangle (1,\y+1);}
\foreach \y in {4,10} {
 \foreach \x/\s in {3/2,9/4,15/2,21/4}{
  \fill[land!80] (\x,\y) rectangle (\x+\s,\y+\s);
  \draw[ink!50,line width=.4pt] (\x,\y) rectangle ++(\s,\s);
  \foreach \a in {1,...,\s}{
   \draw[ink!40,line width=.3pt] (\x+\a,\y) -- ++(0,\s);
   \draw[ink!40,line width=.3pt] (\x,\y+\a) -- ++(\s,0);
  }
  \fill[witnesscolor] (\x+.5,\y+.5) circle (.12);
 }
}
\foreach \y in {1,3,9}{\fill[white] (25.5,\y+.5) circle (.13);}
\fill[white] (1.5,15.5) circle (.13);
\foreach \y in {2,4,...,14}{\fill[white] (.5,\y+.5) circle (.1);}
\foreach \x in {2,4,...,24}{\fill[white] (\x+.5,.5) circle (.1);}
\draw[ink,->] (8,15.3) node[left]{room} -- (10.5,13.2);
\draw[ink,->] (18.5,15.3) node[left]{strip} -- (18.5,9.5);
\draw[ink,->] (12,-1.25) node[right]{teeth fixing the grid} -- (10.5,.5);
\end{tikzpicture}
\caption{Schematic layout with fewer rooms and smaller
sizes than in the construction. Each dot marks a packing cell.
The horizontal and vertical strips support the rooms and the
outer teeth. The latter fix grid lines throughout the polygon.}
\label{fig:rooms97}
\end{figure}

\paragraph{The optima agree.}
See Figure~\ref{fig:rooms97}.
Take one rectangle for each strip, room and tooth. There is
a packing of the same size. Mark each tooth, one cell of
each room, the rightmost cell of every horizontal strip and
the topmost cell of the vertical strip. To verify this,
observe that every rectangle meeting a room in a cell
is confined to the width of that room and the rows of the
room together with its supporting strip row. In the room
row it cannot go past either side. In a room column it
cannot pass the empty row just above the room or just
below its supporting strip. Thus no other mark can be
reached. Two different rightmost marks have a missing
cell between them in column $X$. The cell $(X,Y)$
separates each from the topmost mark. On either edge,
two teeth have a gap between them. Teeth on opposite
edges have $(0,0)$ in their spanning box. Finally
$(1,0),(X,0),(0,1),(0,Y)$ are missing, and the strip
rows $y_i$ are odd, so $(0,y_i)$ is missing as well.
These omissions separate the teeth from the strip marks.
Consequently
\[
    a=\theta=R+N+2+(X-1)/2+(Y-1)/2=(1+o(1))R .
\]
In particular $a\le 2R$ for large $k$, and
$\log_2 a=\Theta(k)$.

\paragraph{The weight cannot concentrate.}
Let $W\le Ca$ be the cover weight. For each room divide
the sum of the cell coverage constraints there by its
area $s^2$. Each room thus needs normalized total
contribution at least one. Call a rectangle meeting the
room small if its shorter side is less than $s/(8C)$.
Its intersection with the room has area at most
$s^2/(8C)$. No rectangle meets two rooms, so the total
normalized contribution of small rectangles over all the
rooms is at most
\[
                         W/(8C)\le R/4 .
\]
For each room retain a subweight of the other rectangles
meeting it, of total equal to the smaller of one and their
available weight. The retained amount is at least one
minus the normalized small contribution in this room,
since each unit of weight contributes at most one there.
Thus at least $3R/4$ weight is retained altogether.

For every retained rectangle from a room of side $s$,
\emph{both} possible lengths $b$ are in $[s/(8C),s+1]$.
If $b=1$ this restricts $s\le8C$. If
$P\le b-1<2P$, then $P\le s\le16CP$. Thus a given length
class receives retained weight from only $O_C(1)$ of the
room sizes $2^j+1$. Each size contributes at most $N^2$
because each room retained at most one unit. After
normalizing just the retained weight, every class has
probability at most $c_C/k$ for a constant $c_C$, so its
distribution has entropy at least $\log_2(k/c_C)$.

The original distribution gives the retained part a
mixing weight at least $(3R/4)/W\ge3/(8C)$. By concavity
of $-x\log_2 x$ and nonnegativity of entropy, its entropy
is at least $(3/(8C))\log_2(k/c_C)$ for large $k$.
This proves the proposition.
\end{proof}

The example is easy to cover by handling the rooms separately.
It suggests using \emph{local} distributions of scales. To
obtain a general improvement this way one would have to pay
for the rectangles meeting several regions and to bound
the resulting total, in addition to the costs inside them.

\clearpage
\section{An independent bound from visibility}\label{sec:old}
\sectionmark{The visibility bound}

We return to the geometric reduction for Theorem~\ref{thm:packing}
and to its notation $a,L,\lambda$. Our aim here is to understand
the cost of testing visibility from every site.
This argument is independent of Sections~\ref{sec:sample}--\ref{sec:finish}.

\begin{proposition}[Covering by uniform visibility]\label{prop:old}
The same covering algorithm gives $O(aL/\lambda^2)$ rectangles
using only the estimates of Sections~\ref{sec:grid}--\ref{sec:mark}.
\end{proposition}
\synopsis{Use every uncovered site as a mark and pay directly for the
visibility bound at all sites. A harmonic sum accounts for the
greedy steps. The square root in the logarithm of $H$ allows
a polygon scale of order $\lambda^2$.}
\begin{proof}

\steps{The price of a greedy step}
Let $p$ be the maximum packing size among \emph{all} sites of
an indexed product with at most $m$ rows and $m$ columns.
At one step of the greedy cover let $M>0$ sites be uncovered, and
let $k$ be the largest number of them in a permitted rectangle.
Place one mark at each of the $M$ sites. Their depth is exactly $k$.
Theorem~\ref{thm:product72} and the monotonicity of $H$ give
\begin{equation}\label{eq:greedy}
                p\ \ge\ \frac{M}{kH(m)} .
\end{equation}
The left side does not depend on the stage of the algorithm.
A moved mark may occupy a previously covered intersection.
It is still an original demand of the full-line problem and
counts towards the same packing bound.

Buy a rectangle realizing $k$. Its unit cost is at most
\[
      H(m)p\,\frac{k}{M}
        \le H(m)p\sum_{j=M-k+1}^{M}\frac1j .
\]
The next stage starts with $M-k$ sites. Thus the ranges of indices
in these sums are disjoint and their largest index is at most $m^2$.
Using $\sum_{j=1}^r 1/j\le 1+\ln r$, we may take
\begin{equation}\label{eq:costs}
 \begin{aligned}
    C(m)&=(1+2\ln m)H(m),\\
    F(m)&=64(1+\lfloor\log m\rfloor)^2(1+2\ln m)H(m).
 \end{aligned}
\end{equation}
The second line uses Lemma~\ref{lem:product71}. These greedy steps
are performed only on the local products of full lines.

\steps{Choosing the size of the local problems}

Substitute \eqref{eq:costs} in \eqref{eq:strip71}. For each $b\ge2$,
\begin{equation}\label{eq:finite72}
 \frac{|\mathcal A_b|}{a}
 \le 16\left(1+\frac{\log g}{b-1}\right)
     +P_0(b)\,H(2^{b+1}),
 \quad
 P_0(b)=256(b+1)^2(b+2)^2\bigl(1+2(b+1)\ln 2\bigr).
\end{equation}
By \eqref{eq:growth72}, the base-two logarithm of the second term
is at most
\[
                        \sqrt{2(b+1)}+O(\log(2+b)).
\]
This square root accounts for the
square in the denominator of the preceding bound. We can take $b$ proportional to
$\lambda^2$ while keeping the second term smaller than $L/\lambda^2$.

More precisely fix $0<\eta<1$ and take
\[
   b=\max\{2,\lfloor(1-\eta)^2\lambda^2/2\rfloor\}.
\]
The second term is at most $2^{(1-\eta)\lambda+O(\log\lambda)}$,
which is $o(L/\lambda^2)$ since $2^\lambda=2+L$.
By \eqref{eq:dimension}, $g\le2a$, so the first term is
$O(L/\lambda^2)$. In fact, after division by $L/\lambda^2$
its limit superior is at most $32/(1-\eta)^2$. Letting $\eta$
decrease to zero gives
\[
      \limsup_{a\to\infty}\frac{\theta(P)\lambda^2}{aL}\le32 .
\]
This is a limit over polygons with unbounded packing number.

As $a\le g^2$, this choice of $b$ lies in the range from $2$
to $\lceil\log(2g)\rceil+1$ for large $g$. Trying all these integers
keeps the algorithm polynomial and removes its dependence on $a$.
\end{proof}

\section{How sharp is the visibility estimate?}\label{sec:limit}

We isolate the cost of the uniform test in Section~\ref{sec:old}. For a
column $R$ and a row $t$ of the indexed product, call
\[
       S(R,t)=\{(x,y):x\le R,\ t\in I_R(x,y)\}
\]
the \emph{shadow} of $(R,t)$. A shadow consists of all sites that
see the test site from its weak left. It can be much larger than any
one permitted rectangle through the test site.

Let $\Delta(m)$ be the least number with the following property
on every gap product of side lengths at most $m$. Given $M$ marks
of depth $D$, retain at least $M/2$ of them, moving each weakly
left on its own row, so that every shadow contains at most
$D\Delta(m)$ of the resulting marks. Write $p,\tau$ for the
packing and rectangle cover numbers of \emph{all sites} of the
product.

\begin{theorem}[Uniform visibility]\label{thm:sharp}
As $m\to\infty$,
\[
                 \log\Delta(m)=\sqrt{2\log m}
                          +O(\log\log(4+m)).
\]
The lower estimate holds on products with $p=\tau$, even if
retained marks can be placed at arbitrary sites of the product.
\end{theorem}

\synopsis{Construct a large packing on a product that can be covered by
few shadows. To build those shadows we let row intervals expand
over time. Each row that fails to be covered will supply a gap
obstruction separating a packing mark. A count over the shadows
then works for any relocation of half the marks.}
\begin{proof}
The upper estimate follows from \eqref{eq:load72}, which gives
$\Delta(m)\le H(m)/2$. For the converse we construct a product
with $q$ columns, $p=\tau=q$, and a cover of its sites by just
$K$ shadows. Starting with a packing of $q$ marks gives depth one.
Wherever we put $q/2$ marks, one of those $K$ shadows contains at
least $q/(2K)$. It will suffice to make $q/K$ large.

\steps{Why use expanding intervals?}
For a fixed test site $(R,t)$, the rows in its shadow at column
$x$ form an interval containing $t$. As $x$ increases towards $R$
the interval expands. Indeed obstructions can only disappear when
we shorten the column span $[x,R]$.
We first construct a family of expanding intervals abstractly.
We then place actual obstructions so that each interval family
is contained in a shadow. A row missed even once will be deleted,
and the gap between its surviving neighbors will certify one
member of a packing.

\paragraph{An auxiliary array.}
We regard the columns as successive times, read from left to right.
A record consists of a consecutive interval $J$ of times,
a fixed row $t$ and, for every $x\in J$, a row interval $Y(x)$
containing $t$. We require $Y(x)\subseteq Y(x')$ for $x\le x'$
in $J$. At time $x$ it covers the rows of $Y(x)$.
Call a row successful if it is covered at every time. All
other rows will fail at exactly one time each. We maintain
that each failed row has two immediately adjacent successful
rows, and every record's fixed row is successful.

At height zero use one time and three rows. Use two records,
each consisting of a single outer row. The middle row fails.
Let $q_j,N_j,K_j$ be the numbers of failed rows, total rows
and records at height $j$. Initially these are $1,3,2$.

\paragraph{From height $j-1$ to height $j$.}
Set $B=2^j$ and concatenate $B$ copies of the old times.
Keep the successful rows in their order, replacing each failed
row by $4B+1$ rows, denoted locally by $[c-2B,c+2B]$ with
a different center $c$ for each such row.

In copy $i$, $1\le i\le B$, assign to each old failed row the
block $[c-2i,c+2i]$. Give the unused lower tail to its successful
neighbor immediately below and the unused upper tail to its
successful neighbor immediately above. Each old successful row
keeps its own position as well. This gives a partition into
consecutive blocks even when a successful row receives two
tails.

Copy the old records separately into each copy of the times.
Replace every old row interval by the union of its blocks,
keeping its fixed successful row. Within each copy the partition
is fixed, so expansion in time is preserved. At the inherited
failure time, the whole block $[c-2i,c+2i]$ is missed by these
records. At other times it is covered.

For each center $c$ add one record lasting through all copies,
fixed at $c$, whose interval in copy $i$ is
\[
                            [c-2i+1,c+2i-1].
\]
These intervals expand. The only failures left in this block
of copy $i$ are the two rows $c-2i$ and $c+2i$ at the inherited
failure time. The failed rows are different in different
copies. Both neighbors of each failed row are successful and
all new centers are successful. This proves the induction.
Figure~\ref{fig:shadow72} shows the first step.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.60cm,y=.37cm,font=\small]
\begin{scope}
  \foreach \x/\bot/\top in {1/4/8,4/2/10}{
    \fill[land!65] (\x,0.5) rectangle (\x+2,\bot-.5);
    \fill[land!65] (\x,\top+.5) rectangle (\x+2,11.5);
    \fill[ink!35] (\x,\bot+.5) rectangle (\x+2,\top-.5);
    \draw[ink!65] (\x,.5) rectangle (\x+2,11.5);
    \foreach \a in {1,...,10}{\draw[white] (\x,\a+.5)--(\x+2,\a+.5);}
    \foreach \a in {\bot,\top}{\node[witnesscolor] at (\x+1,\a) {$\times$};}
  }
  \foreach \y in {1,...,11}{\node[left,font=\scriptsize] at (1,\y) {\y};}
  \node at (2,-.35) {Copy 1};
  \node at (5,-.35) {Copy 2};
\end{scope}
\begin{scope}[xshift=6.8cm,yshift=.25cm,y=.53cm,x=.86cm]
  \foreach \y/\lab in {1/1,2/3,3/5,4/6,5/7,6/9,7/11}{
    \draw[ink!35] (1,\y)--(4,\y);
    \node[left,font=\scriptsize] at (1,\y) {\lab};}
  \foreach \x in {1,...,4}{\draw[ink!35] (\x,1)--(\x,7);}
  \foreach \x/\y in {1/2,2/5,3/1,4/6}{\fill[ink] (\x,\y) circle (2.5pt);}
  \foreach \x/\y in {1.5/2.5,1.5/5.5,2.5/5.5,2.5/1.5,3.5/1.5,3.5/6.5}
   {\node[witnesscolor] at (\x,\y) {$\times$};}
  \node at (2.5,.03) {Surviving rows};
\end{scope}
\end{tikzpicture}
\caption{At height one, the two outer intervals in each copy
come from the old records. The middle interval comes from
the new record. The crosses on the left show the four failed
rows. Repeat each time twice and assign rows $4,8,2,10$ in
that order to the four columns. On the right the crosses
mark obstructed gap pairs and the dots form a packing.
Row labels retain their original values.}
\label{fig:shadow72}
\end{figure}

\paragraph{Counting.}
At each step there are twice as many failures at a given time
as at the preceding height. The recurrences are
\[
 q_j=2Bq_{j-1},\qquad N_j=N_{j-1}+4Bq_{j-1},\qquad
 K_j=B K_{j-1}+q_{j-1}.
\]
Consequently
\[
 q_j=2^{j(j+3)/2},\qquad N_j\le 4q_j,\qquad
 \frac{K_j}{q_j}=\frac{4+j}{2^{j+1}} .
\]
For the last identity divide the record recurrence by $q_j$
and multiply by $2^j$. The resulting quantity increases by
$1/2$ at every step.

\paragraph{Installing actual gap obstructions.}
Stop at height $s$ and write $q=q_s$. Repeat each time
$2^s$ times with unchanged intervals, extending the records
through the repetitions. Number the expanded columns from $1$ onwards.
Since $2^s$ rows fail at each old
time and each failed row fails at just one old time, there
are now $q$ columns. Assign the failed rows at each old time
bijectively to its new columns. Denote by $x_u$ the column
assigned to failed row $u$.

Delete every failed row. In the gap between rows $u-1$ and
$u+1$ place obstructions at the column gaps immediately to
the left and right of $x_u$, whenever present. There are at
most $3q$ surviving rows.

For a record with fixed row $t$, put $R=\max J$. For $x\in J$
the rectangle $[x,R]\times Y(x)$ in the expanded array contains
no failure, by expansion in time. Restrict its rows to the
surviving ones. It still contains $t$. Were it to span an
obstruction belonging to $u$, the original rectangle would
have contained both rows $u-1,u+1$ and column $x_u$, hence
the failure $(x_u,u)$. This is impossible. Therefore the
shadow $S(R,t)$ contains all surviving sites of the record.
This proves that $K_s$ shadows suffice.

\paragraph{The packing.}
For every failed row $u$ choose $(x_u,u-1)$. For $u<v$
the second chosen row satisfies $v-1\ge u+1$. The columns
are distinct. Thus the pair box spans the obstruction at $u$
on the side of $x_u$ toward $x_v$. The $q$ sites pack, and
the $q$ columns give a cover. In particular
\[
          \tau=p=q,\qquad \Delta(m)\ge q/(2K_s)=2^s/(4+s)\quad(m\ge3q).
\]
For large $m$ choose the largest $s$ with $3q_s\le m$.
Since $3q_s\le m<3q_{s+1}$ and $q_s=2^{s(s+3)/2}$,
we have $s=\sqrt{2\log m}+O(1)$. Thus
$\log\Delta(m)\ge s-\log(4+s)$, as required.
\end{proof}

\steps{Comparing two kinds of covers}
Let $\sigma$ be the fewest shadows covering the product. With $M$
marks of depth $D$, sum the final counts over these shadows to get
$M/2\le\sigma D\Delta(m)$. Apply this first to a packing and then at
every greedy step of Section~\ref{sec:old}. Thus
$p\le 2\sigma\Delta(m)$ and $\tau\le 2(1+2\ln m)\sigma\Delta(m)$.
In our examples $p=\tau=q$ and $\sigma\le K_s$. Hence the maxima of
$p/\sigma$ and $\tau/\sigma$ over these products both have logarithm
$\sqrt{2\log m}+O(\log\log(4+m))$.

\clearpage
\section{The squared iterated logarithm and a polygon example}\label{sec:lift-ex-title}\sectionmark{The squared iterated logarithm}

\subsection{The best estimate from this particular argument}
To connect the example to the bound of Proposition~\ref{prop:old}, suppose we replace
the uniform bound $H(m)/2$ in \eqref{eq:load72} by the best possible
factor $\Delta(m)$. Keeping at least half of the marks and using
the same coloring gives a packing of size at least $M/(2D\Delta(m))$.
Thus exactly the same calculation, using $\log g\le L+1$, would give
an upper bound $U(a,b)$ to minimize over integers $b\ge2$, where
\[
   U(a,b)=16\left(1+\frac{L+1}{b-1}\right)
                 +2P_0(b)\Delta(2^{b+1}).
\]
The factor $P_0$ is defined in \eqref{eq:finite72}. In fact
\begin{equation}\label{eq:ceiling}
       \min_{b\ge2}U(a,b)=(32+o(1))\,\frac{L}{\lambda^2}.
\end{equation}
\synopsis{Compare the two terms on either side of the scale
$\lambda^2/2$. Below that scale the strip term is expensive.
Above it the example forces the uniform test to be expensive.}
For the upper estimate use $\Delta\le H/2$ and the choice from
Section~\ref{sec:old}. For the lower estimate fix $\eta>0$.
When $b\le(1+\eta)^2\lambda^2/2$, the first summand alone is at
least $32L/((1+\eta)^2\lambda^2)$. For larger $b$,
Theorem~\ref{thm:sharp} gives
\[
           \log\Delta(2^{b+1})\ge
           \sqrt{2(b+1)}-O(\log(b+2))\ge(1+\eta/2)\lambda
\]
for all sufficiently large $a$, uniformly in this range of $b$.
The last inequality follows since the error divided by $\sqrt b$
tends to zero. The second summand then exceeds $32L/\lambda^2$.
Let $\eta$ decrease to zero to obtain \eqref{eq:ceiling}.

This is a lower bound on a \emph{formula for an upper bound}.
It does not give a lower bound of this order on the algorithm's
output or on $\theta/\alpha$. In the product example the original
marks already pack. At those marks the visibility count is one.
The loss comes from testing every site, including unmarked ones.

\subsection{An actual polygon with equal optima}\label{sec:lift-ex}

There is a distinction between the selected intersections in the
preceding example and all the occupied cells of a polygon. In
general, filling in the regions between selected lines changes both
optima. Here we can realize the example and certify equality also
for the whole polygon.

\begin{proposition}\label{prop:polygon-lift}
For every height $s\ge1$ of the preceding construction there is
a rectilinear polygon $P_s$ with $2q-2$ holes and
\[
                     \theta(P_s)=\alpha(P_s)=N_s+2q .
\]
It contains $q$ pairwise invisible marks. If at least half of
these are kept and each moves weakly left on its own row to
any occupied cell, some occupied test cell sees at least
$2^s/(4(s+4))$ of the retained marks from its weak left.
\end{proposition}

\synopsis{Turn failed rows into rows with holes and extend the sides
to force additional witnesses. Exhibit a cover and a packing
of equal size. Supplement the old shadows with tests on intervening even
columns to detect many of the moved marks.}
\begin{proof}
Use unit cells, numbering rows from $1$ through $N_s$ in the
order \emph{before} failed rows were deleted. Put $W=2q-1$.
The central rectangle consists of columns $1,\ldots,W$.
Let its odd columns $2i-1$ represent the $q$ indexed columns.
Remove from each failed row $u$ just the cells
\[
                  (2x_u-2,u),\qquad (2x_u,u)
\]
whose columns belong to $[1,W]$. These are precisely the
obstructed gaps on the two sides of indexed column $x_u$.
All successful rows are full across the central rectangle.
Between any two sites on successful rows and odd columns, the
box test is now exactly the original gap test.

Make three additions to the outside of this rectangle.
\begin{enumerate}
\item Above each odd column add one cell in row $N_s+1$.
\item On every row $y=1,\ldots,N_s$ extend the right end
through column $W+y$, forming a staircase.
\item On each failed row add one cell in column $0$ on the left.
\end{enumerate}
Every removed cell has four occupied neighbors. The closures of the removed cells
are pairwise disjoint since their columns on a row differ by two
and different failed rows are separated by successful rows. The first and
last rows are successful. The additions have a simple rectilinear
outer boundary, and the occupied region is connected through the
odd columns and the successful rows. Thus the removed cells give
exactly $2q-2$ disjoint holes. Figure~\ref{fig:polygon-lift} shows
the first example.

The unit cells are canonical. The sides of the top teeth give all
vertical grid lines across the central rectangle. The left additions
give the outer left line. The staircase supplies the remaining vertical
lines and all row boundaries up to the teeth, whose tops give the last one.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.53cm,y=.43cm,font=\small]
\foreach \y in {1,...,11}{
  \fill[land!25] (1,\y) rectangle (8,\y+1);
  \fill[ink!10] (8,\y) rectangle (8+\y,\y+1);
  \foreach \x in {1,3,5,7}{\fill[land!65] (\x,\y) rectangle (\x+1,\y+1);}
  \pgfmathtruncatemacro{\lastcol}{7+\y}
  \foreach \x in {1,...,\lastcol}{\draw[white,thin] (\x,\y) rectangle (\x+1,\y+1);}
  \node[left,font=\scriptsize,text=ink] at (-.12,\y+.5) {\y};
  \fill[ink] (7.5+\y,\y+.5) circle (2.2pt);
}
\foreach \x in {1,3,5,7}{
 \filldraw[fill=land!65,draw=white,thin] (\x,12) rectangle (\x+1,13);
 \fill[ink] (\x+.5,12.5) circle (2.2pt);
}
\foreach \y in {2,4,8,10}{
 \filldraw[fill=land!25,draw=white] (0,\y) rectangle (1,\y+1);
 \fill[ink] (.5,\y+.5) circle (2.2pt);
}
\foreach \x/\y in {2/4,2/8,4/8,4/2,6/2,6/10}{
  \filldraw[fill=white,draw=witnesscolor,line width=.55pt] (\x+.02,\y+.02) rectangle (\x+.98,\y+.98);
  \draw[witnesscolor,thick] (\x+.2,\y+.2)--(\x+.8,\y+.8) (\x+.2,\y+.8)--(\x+.8,\y+.2);
}
\foreach \x/\y in {1/3,3/7,5/1,7/9}{
 \draw[witnesscolor,line width=1.1pt] (\x+.5,\y+.5) circle (3pt);
}
\draw[ink!70,densely dashed] (8,1)--(8,12);
\foreach \x in {1,...,7}{\node[below,font=\scriptsize,ink] at (\x+.5,1) {\x};}
\draw[ink!80,thin] (1,1)--(9,1) \foreach \j in {1,...,10}{--(8+\j,\j+1)--(9+\j,\j+1)}
 --(19,12)--(8,12)--(8,13)--(7,13)--(7,12)--(6,12)--(6,13)--(5,13)--(5,12)
 --(4,12)--(4,13)--(3,13)--(3,12)--(2,12)--(2,13)--(1,13)--(1,11)--(0,11)
 --(0,10)--(1,10)--(1,9)--(0,9)--(0,8)--(1,8)--(1,5)--(0,5)--(0,4)--(1,4)--(1,3)--(0,3)--(0,2)--(1,2)--cycle;
\fill[ink] (13.3,4.7) circle (2.2pt);
\node[right,ink,font=\footnotesize] at (13.7,4.7) {Packing for equality};
\draw[witnesscolor,line width=1.1pt] (13.3,3.5) circle (3pt);
\node[right,ink,font=\footnotesize] at (13.7,3.5) {Marks for visibility};
\end{tikzpicture}
\caption{The polygon at height one, with $q=4$ and $N_1=11$.
Crosses indicate the six holes. The dashed line ends the central
rectangle. The $19$ filled dots certify optimality of the cover.
The four open circles on the darker columns are the marks used
in the visibility argument. These are two separate packings.}
\label{fig:polygon-lift}
\end{figure}

\Needspace{6\baselineskip}
\steps{A cover}
Use the $q$ entire odd columns of the central rectangle with their
top cells. Use the rightmost horizontal run on every row up through
$N_s$, and also the leftmost run on every failed row. On a successful
row the rightmost run covers the whole row. On a failed row the
only possible run between the two missing cells is a single odd
column, already covered. This uses $q+N_s+q$ rectangles.

\steps{A matching packing}
Mark every top addition, every right endpoint $(W+y,y)$, and
each left addition $(0,u)$. Two top marks are separated by an
empty position between their columns in the top row. For two
right endpoints the farther one has a column absent on the lower
row. Two left marks have an empty position between them in
column $0$. A top mark and a side mark are separated in the
top row at the column of the side mark. Finally, a left mark
and a right mark span a missing cell on the failed row of the
left mark. This proves equality of the two optima.

\steps{The test-site obstruction survives}
For this assertion use the original $q$ marks
$(2x_u-1,u-1)$, a different packing from the boundary packing.
Their rows are successful, so movement to the left never takes
one outside the central rectangle.

The $K_s$ original shadows cover the successful rows on the odd
columns. We show that $4K_s$ shadows suffice on those rows even
when all intermediate columns are allowed. At an even column
$2i$ look one cell to the left, at $2i-1$ on the same row.
If a covering shadow there has indexed endpoint $R>i$, the
site in column $2i$ sees the same test site by containment of
boxes. The only remaining possibility is that $i$ itself is
an endpoint of one of the $K_s$ shadows. There are at most
$K_s$ such intervening columns. Each contains just two missing
cells, one for each adjacent indexed column, and hence has at
most three occupied runs. One test site in each run sees the
whole run on its own column.

Thus at least $q/2$ retained marks are covered by at most $4K_s$
shadows. Some test site sees at least $q/(8K_s)=2^s/(4(s+4))$
marks from its weak left, as claimed.
\end{proof}

Since $q\le a_s:=\alpha(P_s)=N_s+2q\le 6q$ and
$q=2^{s(s+3)/2}$, the logarithm of this forced count is at least
\[
                  \sqrt{2\log a_s}-O(\log\log(4+a_s)).
\]
Thus the example still has the relevant scale when measured in
the packing number of the polygon itself. There are two different
quantifiers here. In the indexed product, the lower bound allowed
arbitrary relocation to its sites. In the polygon, the marks may
move weakly left on their own rows, including to columns between
the selected ones.

\paragraph{Why equality is consistent with the obstruction.}
A packing only requires that no two \emph{members} see one another.
An unmarked site can see many members. In particular the assertion
about the $q$ distinguished marks does not require a large rectangle
cover relative to $\alpha(P_s)$. This is exactly where the proof of
Theorem~\ref{thm:perm81} has more freedom. It bounds the average number of charged partners in every subset
of retained sites. Sites that were discarded can have many contacts.

\Needspace{17\baselineskip}
\paragraph{Checking the small cases.}
In Figure~\ref{fig:polygon-lift} the four failed rows in column
order are $4,8,2,10$. For instance the failure in row $8$
belongs to the second indexed column, represented by column $3$.
Hence we remove the two cells in columns $2$ and $4$ of row $8$
and put the open circle in column $3$ of row $7$.
The cover consists of four vertical rectangles, eleven rightmost
runs and four leftmost runs. The same counts for larger examples
follow from $N_j=N_{j-1}+2q_j$ and $N_0=3$.

\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{r|rrrrr}
Height $s$ & Marks $q$ & Rows $N_s$ & Records $K_s$ & Holes & $\theta=\alpha$\\
\hline
 $1$ & $4$ & $11$ & $5$ & $6$ & $19$\\
 $2$ & $32$ & $75$ & $24$ & $62$ & $139$\\
 $3$ & $512$ & $1{,}099$ & $224$ & $1{,}022$ & $2{,}123$\\
 $4$ & $16{,}384$ & $33{,}867$ & $4{,}096$ & $32{,}766$ & $66{,}635$
\end{tabular}
\end{center}
Here $N_s$ excludes the added top row. These small cases
illustrate the construction. The forced visibility becomes
large only as $s$ grows.

\clearpage
\section{A lower bound from shifted five-cycles}\label{sec:cycles}
\sectionmark{Shifted five-cycles}

We prove Theorem~\ref{thm:cycles}. The argument uses only the grid
model in Section~\ref{sec:grid}. Its proof applies on any refinement
of the boundary grid, so we may use unit cells throughout. In particular
an interior packing point on a grid line can be assigned to an incident
occupied cell, and fractional covers can be rounded outwards without
increasing their cost.

\subsection{The polygon}\label{sec:cycle-grid}

Fix $k\ge1$ and set $N=k+7$. Arrange $2k$ columns and $2k$ rows of
tiles, numbered from zero. Each tile uses local cell indices $-1,\ldots,N$
on both axes. In tile $(i,j)$ send local cell $(x,y)$ to cell
$(f_i(x),f_j(y))$, where
\[
 f_i(x)=(N+1)i+
 \begin{cases}1+x & i\ \text{even},\\ N-x & i\ \text{odd}.\end{cases}
\]
A cell $(X,Y)$ in the resulting grid represents the closed unit square
with lower left corner $(X,Y)$. Neighboring tiles share one line of cells,
called a \emph{seam}. Its local index on the two sides is the same,
either $-1$ or $N$. The whole grid has side $2k(k+8)+1$.

The local parameters of a tile are
\[
\begin{array}{llll}
 s=6+\lfloor j/2\rfloor,& e=s+(j\bmod2),&
 u=s\bmod2,& p=3+(e\bmod2),\\
 t=6+\lfloor i/2\rfloor,& c=t+(i\bmod2),&
 v=t\bmod2,& q=3+(c\bmod2).
\end{array}
\]
Thus $u,v\in\{0,1\}$, $p,q\in\{3,4\}$ and $6\le s,t\le N-2$.
The polygon $P_k$ is the union of the cells specified in
Figure~\ref{fig:cycle-grid}. All intervals are inclusive and a range
with its lower endpoint above its upper endpoint is empty.
\begin{center}
\captionsetup{type=figure}
\begin{minipage}[c]{.57\linewidth}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Local rows & Occupied columns\\\midrule
$-1,\ldots,v-1$ & $[-1,1]\cup[p+1,e-1]$\\
$v,\ldots,1$& $[-1,2]\cup[p+1,e-1]$\\
$2$& $[u,e]$\\
$3,\ldots,q$& $[2,N]$\\
$q+1,\ldots,t-1$& $[-1,p]\cup[s,N]$\\
$t,\ldots,c-1$& $[-1,N]$\\
$c$& $[2,N]$\\
$c+1,\ldots,N$& $[3,N]$\\\bottomrule
\end{tabular}
\end{minipage}%
\begin{minipage}[c]{.41\linewidth}\centering
\begin{tikzpicture}[x=0.32cm,y=0.32cm]
\fill[plum] (0,0) rectangle (3,1);
\fill[water] (5,0) rectangle (7,1);
\fill[plum] (0,1) rectangle (3,2);
\fill[sand] (3,1) rectangle (4,2);
\fill[water] (5,1) rectangle (7,2);
\fill[plum] (0,2) rectangle (3,3);
\fill[sand] (3,2) rectangle (4,3);
\fill[water] (5,2) rectangle (7,3);
\fill[sand] (1,3) rectangle (5,4);
\fill[water] (5,3) rectangle (7,4);
\fill[sand] (7,3) rectangle (8,4);
\fill[sand] (3,4) rectangle (5,5);
\fill[water] (5,4) rectangle (7,5);
\fill[sea!55] (7,4) rectangle (13,5);
\fill[water] (0,5) rectangle (5,6);
\fill[sea!55] (7,5) rectangle (13,6);
\fill[water] (0,6) rectangle (5,7);
\fill[sea!55] (7,6) rectangle (13,7);
\fill[sand] (3,7) rectangle (4,8);
\fill[sea!55] (4,7) rectangle (7,8);
\fill[sea!80] (7,7) rectangle (13,8);
\fill[sea!55] (4,8) rectangle (7,9);
\fill[sea!80] (7,8) rectangle (13,9);
\fill[sea!55] (4,9) rectangle (7,10);
\fill[sea!80] (7,9) rectangle (13,10);
\fill[sea!55] (4,10) rectangle (7,11);
\fill[sea!80] (7,10) rectangle (13,11);
\fill[sea!55] (4,11) rectangle (7,12);
\fill[sea!80] (7,11) rectangle (13,12);
\fill[sea!55] (4,12) rectangle (7,13);
\fill[sea!80] (7,12) rectangle (13,13);
\draw[white,line width=.22pt] (0,0)--(0,13);
\draw[white,line width=.22pt] (1,0)--(1,13);
\draw[white,line width=.22pt] (2,0)--(2,13);
\draw[white,line width=.22pt] (3,0)--(3,13);
\draw[white,line width=.22pt] (4,0)--(4,13);
\draw[white,line width=.22pt] (5,0)--(5,13);
\draw[white,line width=.22pt] (6,0)--(6,13);
\draw[white,line width=.22pt] (7,0)--(7,13);
\draw[white,line width=.22pt] (8,0)--(8,13);
\draw[white,line width=.22pt] (9,0)--(9,13);
\draw[white,line width=.22pt] (10,0)--(10,13);
\draw[white,line width=.22pt] (11,0)--(11,13);
\draw[white,line width=.22pt] (12,0)--(12,13);
\draw[white,line width=.22pt] (13,0)--(13,13);
\draw[white,line width=.22pt] (0,0)--(13,0);
\draw[white,line width=.22pt] (0,1)--(13,1);
\draw[white,line width=.22pt] (0,2)--(13,2);
\draw[white,line width=.22pt] (0,3)--(13,3);
\draw[white,line width=.22pt] (0,4)--(13,4);
\draw[white,line width=.22pt] (0,5)--(13,5);
\draw[white,line width=.22pt] (0,6)--(13,6);
\draw[white,line width=.22pt] (0,7)--(13,7);
\draw[white,line width=.22pt] (0,8)--(13,8);
\draw[white,line width=.22pt] (0,9)--(13,9);
\draw[white,line width=.22pt] (0,10)--(13,10);
\draw[white,line width=.22pt] (0,11)--(13,11);
\draw[white,line width=.22pt] (0,12)--(13,12);
\draw[white,line width=.22pt] (0,13)--(13,13);
\draw[ink,line width=.32pt] (0,0)--(3,0);
\draw[ink,line width=.32pt] (5,0)--(7,0);
\draw[ink,line width=.32pt] (3,1)--(4,1);
\draw[ink,line width=.32pt] (0,3)--(1,3);
\draw[ink,line width=.32pt] (4,3)--(5,3);
\draw[ink,line width=.32pt] (7,3)--(8,3);
\draw[ink,line width=.32pt] (1,4)--(3,4);
\draw[ink,line width=.32pt] (8,4)--(13,4);
\draw[ink,line width=.32pt] (0,5)--(3,5);
\draw[ink,line width=.32pt] (5,5)--(7,5);
\draw[ink,line width=.32pt] (0,7)--(3,7);
\draw[ink,line width=.32pt] (5,7)--(7,7);
\draw[ink,line width=.32pt] (3,8)--(4,8);
\draw[ink,line width=.32pt] (4,13)--(13,13);
\draw[ink,line width=.32pt] (0,0)--(0,3);
\draw[ink,line width=.32pt] (0,5)--(0,7);
\draw[ink,line width=.32pt] (1,3)--(1,4);
\draw[ink,line width=.32pt] (3,0)--(3,1);
\draw[ink,line width=.32pt] (3,4)--(3,5);
\draw[ink,line width=.32pt] (3,7)--(3,8);
\draw[ink,line width=.32pt] (4,1)--(4,3);
\draw[ink,line width=.32pt] (4,8)--(4,13);
\draw[ink,line width=.32pt] (5,0)--(5,3);
\draw[ink,line width=.32pt] (5,5)--(5,7);
\draw[ink,line width=.32pt] (7,0)--(7,3);
\draw[ink,line width=.32pt] (7,5)--(7,7);
\draw[ink,line width=.32pt] (8,3)--(8,4);
\draw[ink,line width=.32pt] (13,4)--(13,13);
\node[font=\tiny\sffamily] at (0.5,-.6) {-1};
\node[font=\tiny\sffamily] at (-.68,0.5) {-1};
\node[font=\tiny\sffamily] at (1.5,-.6) {0};
\node[font=\tiny\sffamily] at (-.68,1.5) {0};
\node[font=\tiny\sffamily] at (2.5,-.6) {1};
\node[font=\tiny\sffamily] at (-.68,2.5) {1};
\node[font=\tiny\sffamily] at (3.5,-.6) {2};
\node[font=\tiny\sffamily] at (-.68,3.5) {2};
\node[font=\tiny\sffamily] at (4.5,-.6) {3};
\node[font=\tiny\sffamily] at (-.68,4.5) {3};
\node[font=\tiny\sffamily] at (5.5,-.6) {4};
\node[font=\tiny\sffamily] at (-.68,5.5) {4};
\node[font=\tiny\sffamily] at (6.5,-.6) {5};
\node[font=\tiny\sffamily] at (-.68,6.5) {5};
\node[font=\tiny\sffamily] at (7.5,-.6) {6};
\node[font=\tiny\sffamily] at (-.68,7.5) {6};
\node[font=\tiny\sffamily] at (8.5,-.6) {7};
\node[font=\tiny\sffamily] at (-.68,8.5) {7};
\node[font=\tiny\sffamily] at (9.5,-.6) {8};
\node[font=\tiny\sffamily] at (-.68,9.5) {8};
\node[font=\tiny\sffamily] at (10.5,-.6) {9};
\node[font=\tiny\sffamily] at (-.68,10.5) {9};
\node[font=\tiny\sffamily] at (11.5,-.6) {10};
\node[font=\tiny\sffamily] at (-.68,11.5) {10};
\node[font=\tiny\sffamily] at (12.5,-.6) {11};
\node[font=\tiny\sffamily] at (-.68,12.5) {11};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (1.5,3.5) {A};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (3.5,1.5) {B};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (3.5,7.5) {C};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (4.5,4.5) {D};
\node[font=\sffamily\bfseries\scriptsize,text=ink] at (7.5,3.5) {E};
\end{tikzpicture}
\end{minipage}
\caption{The row table for every tile and the example $(i,j)=(0,0)$
in $P_4$. In local coordinates the marks are
$A=(u,2)$, $B=(2,v)$, $C=(2,c)$, $D=(p,q)$ and $E=(e,2)$.
Transposition exchanges $(u,p,e,s)$ with $(v,q,c,t)$ and $i$ with $j$.}
\label{fig:cycle-grid}
\end{center}

\steps{Agreement along the seams}
At $x=-1$ the occupied rows are $[-1,1]\cup[q+1,c-1]$.
The adjacent indices $2r-1,2r$ at such a seam have the same $c=6+r$
and hence the same $q$. At $x=N$ the occupied rows are always $[3,N]$.
The column table, obtained by transposing Figure~\ref{fig:cycle-grid},
gives the same check for horizontal seams. A neighbor therefore never
fills a missing cell of the tile.

\clearpage
\steps{Boundary and connectivity}
In a tile each row consists of one or two runs. Adjacent rows with two
runs have overlapping left runs, overlapping right runs and a common
gap column. At a transition between one and two runs, the single run
overlaps both. Consecutive single runs also overlap. This proves
edge connectivity and rules out a $2\times2$ block with exactly two
diagonally opposite occupied cells. Each such block in the grid lies
in a tile because adjacent tiles share a line. The seams are nonempty,
so the entire board is edge-connected. At a vertex on the boundary
there are exactly two incident boundary edges, since the diagonal
configuration is absent. The boundary therefore consists of disjoint
simple closed curves, with one outer curve. In each tile the nonempty
gap $[p+1,s-1]\times[q+1,t-1]$ is surrounded on all four sides by
occupied cells, so it forms a hole.

\subsection{Rectangles shared by the tiles}\label{sec:cycle-supports}

The table below gives five full rectangular pieces in each tile.
Join like pieces across the indicated seams, stopping at the boundary
of the grid. Call the resulting rectangles \emph{supports}.
A witness of a support will be a cell in it that sees no cell outside it.
\begin{center}
\small\renewcommand{\arraystretch}{1.19}
\begin{tabular}{@{}llllr@{}}
\toprule
 & Local piece & Join across & Witness & Number\\\midrule
$U$&$[-1,1]\times[-1,1]$& both $-1$ seams &$(-1,-1)$& $(k+1)^2$\\
$W$&$[-1,p]\times[q+1,c-1]$& $x=-1$&$(-1,q+1)$&$2k(k+1)$\\
$S$&$[p+1,e-1]\times[-1,q]$& $y=-1$&$(p+1,-1)$&$2k(k+1)$\\
$H$&$[3,N]\times[t,N]$& both $N$ seams&$(5,N)$&$k^2$\\
$V$&$[s,N]\times[3,N]$& both $N$ seams&$(N,5)$&$k^2$\\
\bottomrule
\end{tabular}
\end{center}
For $H,V$ take the indicated witness in the tile with even $i,j$ in each
group of four. For $U,W,S$ the copies of the indicated witness coincide
when the pieces are joined.

\begin{center}
\captionsetup{type=figure}
\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}[x=0.265cm,y=0.265cm]
\fill[plum] (0,0) rectangle (3,1);
\fill[water] (5,0) rectangle (7,1);
\fill[water] (12,0) rectangle (14,1);
\fill[plum] (16,0) rectangle (19,1);
\fill[plum] (0,1) rectangle (3,2);
\fill[sand] (3,1) rectangle (4,2);
\fill[water] (5,1) rectangle (7,2);
\fill[water] (12,1) rectangle (14,2);
\fill[sand] (15,1) rectangle (16,2);
\fill[plum] (16,1) rectangle (19,2);
\fill[plum] (0,2) rectangle (3,3);
\fill[sand] (3,2) rectangle (4,3);
\fill[water] (5,2) rectangle (7,3);
\fill[water] (12,2) rectangle (14,3);
\fill[sand] (15,2) rectangle (16,3);
\fill[plum] (16,2) rectangle (19,3);
\fill[sand] (1,3) rectangle (5,4);
\fill[water] (5,3) rectangle (7,4);
\fill[sand] (7,3) rectangle (8,4);
\fill[sand] (11,3) rectangle (12,4);
\fill[water] (12,3) rectangle (14,4);
\fill[sand] (14,3) rectangle (18,4);
\fill[sand] (3,4) rectangle (5,5);
\fill[water] (5,4) rectangle (7,5);
\fill[sea!55] (7,4) rectangle (12,5);
\fill[water] (12,4) rectangle (14,5);
\fill[sand] (14,4) rectangle (16,5);
\fill[water] (0,5) rectangle (5,6);
\fill[sea!55] (7,5) rectangle (12,6);
\fill[water] (12,5) rectangle (14,6);
\fill[sand] (14,5) rectangle (16,6);
\fill[water] (0,6) rectangle (5,7);
\fill[sea!55] (7,6) rectangle (12,7);
\fill[water] (14,6) rectangle (19,7);
\fill[sand] (3,7) rectangle (4,8);
\fill[sea!55] (4,7) rectangle (7,8);
\fill[sea!80] (7,7) rectangle (12,8);
\fill[sea!55] (12,7) rectangle (14,8);
\fill[sea!80] (14,7) rectangle (15,8);
\fill[water] (15,7) rectangle (19,8);
\fill[sea!55] (4,8) rectangle (7,9);
\fill[sea!80] (7,8) rectangle (12,9);
\fill[sea!55] (12,8) rectangle (15,9);
\fill[sand] (15,8) rectangle (16,9);
\fill[sea!55] (4,9) rectangle (7,10);
\fill[sea!80] (7,9) rectangle (12,10);
\fill[sea!55] (12,9) rectangle (15,10);
\fill[sea!55] (4,10) rectangle (7,11);
\fill[sea!80] (7,10) rectangle (12,11);
\fill[sea!55] (12,10) rectangle (15,11);
\fill[sand] (15,10) rectangle (16,11);
\fill[sand] (3,11) rectangle (4,12);
\fill[sea!55] (4,11) rectangle (7,12);
\fill[sea!80] (7,11) rectangle (12,12);
\fill[sea!55] (12,11) rectangle (13,12);
\fill[sea!80] (13,11) rectangle (15,12);
\fill[water] (15,11) rectangle (19,12);
\fill[water] (0,12) rectangle (6,13);
\fill[sea!55] (7,12) rectangle (12,13);
\fill[water] (13,12) rectangle (19,13);
\fill[water] (0,13) rectangle (6,14);
\fill[sea!55] (7,13) rectangle (11,14);
\fill[sea!80] (11,13) rectangle (12,14);
\fill[water] (12,13) rectangle (13,14);
\fill[sand] (13,13) rectangle (16,14);
\fill[sand] (3,14) rectangle (6,15);
\fill[water] (6,14) rectangle (7,15);
\fill[sea!80] (7,14) rectangle (8,15);
\fill[sea!55] (8,14) rectangle (11,15);
\fill[sea!80] (11,14) rectangle (12,15);
\fill[water] (12,14) rectangle (13,15);
\fill[sand] (13,14) rectangle (16,15);
\fill[sand] (1,15) rectangle (6,16);
\fill[water] (6,15) rectangle (8,16);
\fill[sand] (8,15) rectangle (9,16);
\fill[sand] (10,15) rectangle (11,16);
\fill[water] (11,15) rectangle (13,16);
\fill[sand] (13,15) rectangle (18,16);
\fill[plum] (0,16) rectangle (3,17);
\fill[sand] (3,16) rectangle (4,17);
\fill[water] (6,16) rectangle (8,17);
\fill[water] (11,16) rectangle (13,17);
\fill[sand] (15,16) rectangle (16,17);
\fill[plum] (16,16) rectangle (19,17);
\fill[plum] (0,17) rectangle (3,18);
\fill[sand] (3,17) rectangle (4,18);
\fill[water] (6,17) rectangle (8,18);
\fill[water] (11,17) rectangle (13,18);
\fill[sand] (15,17) rectangle (16,18);
\fill[plum] (16,17) rectangle (19,18);
\fill[plum] (0,18) rectangle (3,19);
\fill[water] (6,18) rectangle (8,19);
\fill[water] (11,18) rectangle (13,19);
\fill[plum] (16,18) rectangle (19,19);
\draw[white,line width=.22pt] (0,0)--(0,19);
\draw[white,line width=.22pt] (1,0)--(1,19);
\draw[white,line width=.22pt] (2,0)--(2,19);
\draw[white,line width=.22pt] (3,0)--(3,19);
\draw[white,line width=.22pt] (4,0)--(4,19);
\draw[white,line width=.22pt] (5,0)--(5,19);
\draw[white,line width=.22pt] (6,0)--(6,19);
\draw[white,line width=.22pt] (7,0)--(7,19);
\draw[white,line width=.22pt] (8,0)--(8,19);
\draw[white,line width=.22pt] (9,0)--(9,19);
\draw[white,line width=.22pt] (10,0)--(10,19);
\draw[white,line width=.22pt] (11,0)--(11,19);
\draw[white,line width=.22pt] (12,0)--(12,19);
\draw[white,line width=.22pt] (13,0)--(13,19);
\draw[white,line width=.22pt] (14,0)--(14,19);
\draw[white,line width=.22pt] (15,0)--(15,19);
\draw[white,line width=.22pt] (16,0)--(16,19);
\draw[white,line width=.22pt] (17,0)--(17,19);
\draw[white,line width=.22pt] (18,0)--(18,19);
\draw[white,line width=.22pt] (19,0)--(19,19);
\draw[white,line width=.22pt] (0,0)--(19,0);
\draw[white,line width=.22pt] (0,1)--(19,1);
\draw[white,line width=.22pt] (0,2)--(19,2);
\draw[white,line width=.22pt] (0,3)--(19,3);
\draw[white,line width=.22pt] (0,4)--(19,4);
\draw[white,line width=.22pt] (0,5)--(19,5);
\draw[white,line width=.22pt] (0,6)--(19,6);
\draw[white,line width=.22pt] (0,7)--(19,7);
\draw[white,line width=.22pt] (0,8)--(19,8);
\draw[white,line width=.22pt] (0,9)--(19,9);
\draw[white,line width=.22pt] (0,10)--(19,10);
\draw[white,line width=.22pt] (0,11)--(19,11);
\draw[white,line width=.22pt] (0,12)--(19,12);
\draw[white,line width=.22pt] (0,13)--(19,13);
\draw[white,line width=.22pt] (0,14)--(19,14);
\draw[white,line width=.22pt] (0,15)--(19,15);
\draw[white,line width=.22pt] (0,16)--(19,16);
\draw[white,line width=.22pt] (0,17)--(19,17);
\draw[white,line width=.22pt] (0,18)--(19,18);
\draw[white,line width=.22pt] (0,19)--(19,19);
\draw[ink,line width=.32pt] (0,0)--(3,0);
\draw[ink,line width=.32pt] (5,0)--(7,0);
\draw[ink,line width=.32pt] (12,0)--(14,0);
\draw[ink,line width=.32pt] (16,0)--(19,0);
\draw[ink,line width=.32pt] (3,1)--(4,1);
\draw[ink,line width=.32pt] (15,1)--(16,1);
\draw[ink,line width=.32pt] (0,3)--(1,3);
\draw[ink,line width=.32pt] (4,3)--(5,3);
\draw[ink,line width=.32pt] (7,3)--(8,3);
\draw[ink,line width=.32pt] (11,3)--(12,3);
\draw[ink,line width=.32pt] (14,3)--(15,3);
\draw[ink,line width=.32pt] (18,3)--(19,3);
\draw[ink,line width=.32pt] (1,4)--(3,4);
\draw[ink,line width=.32pt] (8,4)--(11,4);
\draw[ink,line width=.32pt] (16,4)--(18,4);
\draw[ink,line width=.32pt] (0,5)--(3,5);
\draw[ink,line width=.32pt] (5,5)--(7,5);
\draw[ink,line width=.32pt] (12,6)--(14,6);
\draw[ink,line width=.32pt] (16,6)--(19,6);
\draw[ink,line width=.32pt] (0,7)--(3,7);
\draw[ink,line width=.32pt] (5,7)--(7,7);
\draw[ink,line width=.32pt] (12,7)--(14,7);
\draw[ink,line width=.32pt] (3,8)--(4,8);
\draw[ink,line width=.32pt] (16,8)--(19,8);
\draw[ink,line width=.32pt] (15,9)--(16,9);
\draw[ink,line width=.32pt] (15,10)--(16,10);
\draw[ink,line width=.32pt] (3,11)--(4,11);
\draw[ink,line width=.32pt] (16,11)--(19,11);
\draw[ink,line width=.32pt] (0,12)--(3,12);
\draw[ink,line width=.32pt] (6,12)--(7,12);
\draw[ink,line width=.32pt] (12,12)--(13,12);
\draw[ink,line width=.32pt] (12,13)--(13,13);
\draw[ink,line width=.32pt] (16,13)--(19,13);
\draw[ink,line width=.32pt] (0,14)--(3,14);
\draw[ink,line width=.32pt] (6,14)--(7,14);
\draw[ink,line width=.32pt] (1,15)--(3,15);
\draw[ink,line width=.32pt] (9,15)--(10,15);
\draw[ink,line width=.32pt] (16,15)--(18,15);
\draw[ink,line width=.32pt] (0,16)--(1,16);
\draw[ink,line width=.32pt] (4,16)--(6,16);
\draw[ink,line width=.32pt] (8,16)--(9,16);
\draw[ink,line width=.32pt] (10,16)--(11,16);
\draw[ink,line width=.32pt] (13,16)--(15,16);
\draw[ink,line width=.32pt] (18,16)--(19,16);
\draw[ink,line width=.32pt] (3,18)--(4,18);
\draw[ink,line width=.32pt] (15,18)--(16,18);
\draw[ink,line width=.32pt] (0,19)--(3,19);
\draw[ink,line width=.32pt] (6,19)--(8,19);
\draw[ink,line width=.32pt] (11,19)--(13,19);
\draw[ink,line width=.32pt] (16,19)--(19,19);
\draw[ink,line width=.32pt] (0,0)--(0,3);
\draw[ink,line width=.32pt] (0,5)--(0,7);
\draw[ink,line width=.32pt] (0,12)--(0,14);
\draw[ink,line width=.32pt] (0,16)--(0,19);
\draw[ink,line width=.32pt] (1,3)--(1,4);
\draw[ink,line width=.32pt] (1,15)--(1,16);
\draw[ink,line width=.32pt] (3,0)--(3,1);
\draw[ink,line width=.32pt] (3,4)--(3,5);
\draw[ink,line width=.32pt] (3,7)--(3,8);
\draw[ink,line width=.32pt] (3,11)--(3,12);
\draw[ink,line width=.32pt] (3,14)--(3,15);
\draw[ink,line width=.32pt] (3,18)--(3,19);
\draw[ink,line width=.32pt] (4,1)--(4,3);
\draw[ink,line width=.32pt] (4,8)--(4,11);
\draw[ink,line width=.32pt] (4,16)--(4,18);
\draw[ink,line width=.32pt] (5,0)--(5,3);
\draw[ink,line width=.32pt] (5,5)--(5,7);
\draw[ink,line width=.32pt] (6,12)--(6,14);
\draw[ink,line width=.32pt] (6,16)--(6,19);
\draw[ink,line width=.32pt] (7,0)--(7,3);
\draw[ink,line width=.32pt] (7,5)--(7,7);
\draw[ink,line width=.32pt] (7,12)--(7,14);
\draw[ink,line width=.32pt] (8,3)--(8,4);
\draw[ink,line width=.32pt] (8,16)--(8,19);
\draw[ink,line width=.32pt] (9,15)--(9,16);
\draw[ink,line width=.32pt] (10,15)--(10,16);
\draw[ink,line width=.32pt] (11,3)--(11,4);
\draw[ink,line width=.32pt] (11,16)--(11,19);
\draw[ink,line width=.32pt] (12,0)--(12,3);
\draw[ink,line width=.32pt] (12,6)--(12,7);
\draw[ink,line width=.32pt] (12,12)--(12,13);
\draw[ink,line width=.32pt] (13,12)--(13,13);
\draw[ink,line width=.32pt] (13,16)--(13,19);
\draw[ink,line width=.32pt] (14,0)--(14,3);
\draw[ink,line width=.32pt] (14,6)--(14,7);
\draw[ink,line width=.32pt] (15,1)--(15,3);
\draw[ink,line width=.32pt] (15,9)--(15,10);
\draw[ink,line width=.32pt] (15,16)--(15,18);
\draw[ink,line width=.32pt] (16,0)--(16,1);
\draw[ink,line width=.32pt] (16,4)--(16,6);
\draw[ink,line width=.32pt] (16,8)--(16,9);
\draw[ink,line width=.32pt] (16,10)--(16,11);
\draw[ink,line width=.32pt] (16,13)--(16,15);
\draw[ink,line width=.32pt] (16,18)--(16,19);
\draw[ink,line width=.32pt] (18,3)--(18,4);
\draw[ink,line width=.32pt] (18,15)--(18,16);
\draw[ink,line width=.32pt] (19,0)--(19,3);
\draw[ink,line width=.32pt] (19,6)--(19,8);
\draw[ink,line width=.32pt] (19,11)--(19,13);
\draw[ink,line width=.32pt] (19,16)--(19,19);
\fill[ink] (1.5,3.5) circle[radius=1.28pt];
\fill[ink] (1.5,15.5) circle[radius=1.28pt];
\fill[ink] (3.5,1.5) circle[radius=1.28pt];
\fill[ink] (3.5,7.5) circle[radius=1.28pt];
\fill[ink] (3.5,11.5) circle[radius=1.28pt];
\fill[ink] (3.5,17.5) circle[radius=1.28pt];
\fill[ink] (4.5,4.5) circle[radius=1.28pt];
\fill[ink] (5.5,14.5) circle[radius=1.28pt];
\fill[ink] (7.5,3.5) circle[radius=1.28pt];
\fill[ink] (8.5,15.5) circle[radius=1.28pt];
\fill[ink] (10.5,15.5) circle[radius=1.28pt];
\fill[ink] (11.5,3.5) circle[radius=1.28pt];
\fill[ink] (13.5,13.5) circle[radius=1.28pt];
\fill[ink] (14.5,5.5) circle[radius=1.28pt];
\fill[ink] (15.5,1.5) circle[radius=1.28pt];
\fill[ink] (15.5,8.5) circle[radius=1.28pt];
\fill[ink] (15.5,10.5) circle[radius=1.28pt];
\fill[ink] (15.5,17.5) circle[radius=1.28pt];
\fill[ink] (17.5,3.5) circle[radius=1.28pt];
\fill[ink] (17.5,15.5) circle[radius=1.28pt];
\fill[rust] (0.21,0.21) rectangle (0.79,0.79);
\fill[rust] (0.21,5.21) rectangle (0.79,5.79);
\fill[rust] (0.21,13.21) rectangle (0.79,13.79);
\fill[rust] (0.21,18.21) rectangle (0.79,18.79);
\fill[rust] (5.21,0.21) rectangle (5.79,0.79);
\fill[rust] (6.21,9.21) rectangle (6.79,9.79);
\fill[rust] (6.21,18.21) rectangle (6.79,18.79);
\fill[rust] (9.21,6.21) rectangle (9.79,6.79);
\fill[rust] (12.21,18.21) rectangle (12.79,18.79);
\fill[rust] (13.21,0.21) rectangle (13.79,0.79);
\fill[rust] (18.21,0.21) rectangle (18.79,0.79);
\fill[rust] (18.21,6.21) rectangle (18.79,6.79);
\fill[rust] (18.21,12.21) rectangle (18.79,12.79);
\fill[rust] (18.21,18.21) rectangle (18.79,18.79);
\end{tikzpicture}
\end{minipage}%
\begin{minipage}[c]{.51\linewidth}
\caption{The four tiles of $P_1$. Small squares indicate the
fourteen witnesses and dots the twenty cycle marks. The lavender $U$
pieces are at the corners. Four such pieces join at an interior meeting
of two type-$(-1)$ seams in a larger array. The light teal pieces are
$W,S$. The two central rectangles $H,V$ overlap in dark teal.
Neither of their witnesses belongs to the intersection.}
\label{fig:cycle-group}
\end{minipage}
\end{center}

\steps{Counting the supports}
On each axis there are $k+1$ lines of type $-1$, including the two
exterior lines, and $k$ seams of type $N$. The seam agreement above
aligns the $W$ and $S$ pieces. At each crossing of two type-$N$ seams
the four tiles have $i\in\{2r,2r+1\}$ and $j\in\{2h,2h+1\}$.
Thus $t=6+r$ and $s=6+h$ are constant on the four tiles.
The four $H$ pieces form a rectangle, and the same holds for $V$.
The number of supports is
\[
             G=(k+1)^2+4k(k+1)+2k^2=7k^2+6k+1.
\]

\clearpage
\steps{Why the witnesses are private}
Every full rectangle through a cell lies in the product of the
complete horizontal and vertical runs through that cell. For each
listed witness this product is exactly its support. We verify this
directly.

\begin{itemize}
\item For $U$ the two runs through $(-1,-1)$ stop at local index 1
because $(2,-1)$ and $(-1,2)$ are missing. They extend by reflection
when there is a neighbor.
\item For $W$ the run on column $-1$ containing the witness consists of
rows $q+1,\ldots,c-1$. On row $q+1<t$ the run from $-1$ stops at $p$,
since $p+1<s$. If there is another tile across the seam the other end
is given by reflection.
\item For $H$ the run on row $N$ begins at 3 and continues into the
reflected tile. On column 5 the cells from $t$ to $N$ are full, but
$(5,t-1)$ is missing, since $p<5<s$ and $t-1\ge q+1$. The tile across
the horizontal seam has the same $t$ and gives the other end.
\end{itemize}
Transposition proves the assertions for $S,V$.

Each witness belongs to just one support. Only $U$ contains $(-1,-1)$.
At $(-1,q+1)$ the column excludes $S,H,V$ and the row excludes $U$.
At $(5,N)$ the row excludes $U,W,S$ and $5<s$ excludes $V$.
Transposition covers the other two cases. These checks hold on both
sides of any shared seam containing the witness. The witnesses are
therefore pairwise invisible, and no rectangle through a witness can
cover a cell outside the union of the supports.

\subsection{The five groups of remaining cells}\label{sec:cycle-residual}

Remove the supported cells from the demands, leaving them occupied
for all visibility tests. The cells that remain in each tile are
exactly the following disjoint groups, each containing the corresponding mark.
\[
\begin{array}{ll}
 A'=[u,1]\times\{2\}, & B'=\{2\}\times[v,1],\\
 C'=\{(2,c)\}, &D'=[2,p]\times[2,q],\\
 E'=\{(e,2)\}.&
\end{array}
\]
Indeed, below row 2 the pieces $U,S$ leave only $B'$. On row 2,
$S$ covers $[p+1,e-1]$ and leaves $[u,p]$ and $\{e\}$. On rows
$3,\ldots,q$, $S$ and $V$ together leave exactly $[2,p]$.
Above row $q$ the pieces $W,H,V$ leave only $(2,c)$. All five groups
avoid the seams. This accounts for every cell of $P_k$.

The five consecutive pairs in the cycle $A',B',C',D',E',A'$ lie
respectively in the following full rectangles.
\[
 [u,2]\times[v,2],\quad \{2\}\times[v,c],\quad
 [2,p]\times[2,c],\quad [2,e]\times[2,q],\quad [u,e]\times\{2\}.
\]
For the five marks the remaining pairs are invisible. The missing
cell $(1,3)$ obstructs $AC,AD$, the missing cell $(3,1)$ obstructs
$BD,BE$, and $(p+1,q+1)$ obstructs $CE$. Hence the visibility graph
induced by the five marks is exactly a five-cycle.

\clearpage
\subsection{No rectangle meets marks of different tiles}\label{sec:cycle-separate}

Suppose the box between two marks in different tiles were full.
For each seam it crosses on leaving an endpoint tile, the box must
reach that seam along the row or column of the endpoint mark.
Reading the complete runs in Figure~\ref{fig:cycle-grid} gives
\[
\begin{array}{c|cccc}
 \text{seam}& x=-1&x=N& y=-1&y=N\\\hline
 \text{marks able to reach it}&B&C,D&A&D,E
\end{array}
\]
For example, the two marks on row 2 reach neither vertical seam.
The mark $B$ reaches the left seam but the gap at column 3 stops it
from reaching the right seam. The rows of $C,D$ start at column 2
and extend to $N$.

\steps{Both tile indices change}
Only $D$ can reach seams on both axes. The box must extend from
$D=(p,q)$ towards $x=N$ and $y=N$. This puts the missing cell
$(p+1,q+1)$ in the box.

\steps{Different columns in the same tile row}
All local heights in this row of tiles have the same orientation.
There are three cases.
\begin{enumerate}
\item \emph{One seam of type $-1$.}
Both marks must be $B$. The adjacent indices $2r-1,2r$ have consecutive
$t$'s, so the two values of $v$ are 0 and 1. The tile with $v=1$ lacks
$(2,0)$, which is in the box of the pair.

\item \emph{One seam of type $N$.}
Here $i=2r,2r+1$. The tiles have a common $t$, so their $H$ pieces
align. The two $c$'s are $t,t+1$ and the two $q$'s are 3 and 4 in
some order. For a pair $C,C$ the tile with smaller $c$ lacks $(2,c+1)$.
For $D,D$ the tile with smaller $q$ lacks $(p+1,q+1)$.
For a pair $C,D$ in either order use $(p+1,q+1)$ in the tile of $D$,
since the other mark has height at least 6. Each indicated cell lies
in the spanning box. Figure~\ref{fig:cycle-seam} illustrates this case.

\item \emph{More than one seam.}
The seams alternate in type. An endpoint facing a type-$(-1)$ seam
would have to be $B$, whose height is at most 1. Its row cannot reach
a type-$N$ seam even in another tile, since every such seam has occupied
rows $[3,N]$. Thus the first and last seams are both of type $N$.
At least two consecutive tiles lie entirely between the endpoint tiles
in the horizontal direction. One has even $i$, hence $c=t$. In its
row table the only possible full row interval $[-1,N]$ has disappeared,
since the range $t,\ldots,c-1$ is empty. No row crosses that tile
from seam to seam, a contradiction.
\end{enumerate}

\steps{Different rows in the same tile column}
Transpose the preceding argument. This exhausts all positions of
the two marks and proves that the visibility graph on the marks is a
disjoint union of $4k^2$ five-cycles.

\clearpage
\subsection{Counting the three optima}\label{sec:cycle-count}

\begin{proof}[Proof of Theorem~\ref{thm:cycles}]
Write $r=4k^2$ for the number of tiles and recall that
$G=7k^2+6k+1$ supports suffice for all the cells outside the five
groups in each tile.

\steps{Packing}
Assign each packing cell in the union of the supports to one support
containing it. Each support receives at most one cell. In a tile, a
packing can meet any one of the five remaining groups at most once
and cannot meet consecutive groups. At most two groups can therefore
contribute. This gives at most $G+2r$ cells in all. The witnesses of the
supports, together with $A,C$ in every tile, attain this number.
Indeed the witnesses see no mark, $A$ and $C$ are invisible to each
other, and Section~\ref{sec:cycle-separate} excludes all contacts
between marks of different tiles. Thus
\[
                         \alpha(P_k)=G+2r=15k^2+6k+1.
\]

\steps{Integral cover}
The witnesses require $G$ distinct rectangles and none of these can
contain a mark. Every other rectangle can contain marks in at most one
tile and at most two there, since a five-cycle has no triangle.
The five marks of each tile therefore need at least three more
rectangles. The supports and the full boxes of $E'\cup A'$, $B'\cup C'$
and $D'$ in each tile cover every occupied cell, proving
\[
                         \theta(P_k)=G+3r=19k^2+6k+1.
\]

\steps{Fractional cover}
Assign weight one to each support and weight one half to each of the
five consecutive-pair rectangles in Section~\ref{sec:cycle-residual}
in each tile. Each residual cell belongs to a group covered by two of
those rectangles. Conversely, put unit mass on every support witness
and half a unit on every cycle mark. The preceding separation argument
shows that any full rectangle contains mass at most one. Summing
the fractional cover constraints against these masses gives the matching
lower bound. Hence
\[
                         \theta^*(P_k)=G+\tfrac52r=17k^2+6k+1.
\]
Finally,
\[
  \frac{\theta(P_k)}{\alpha(P_k)}
  =1+\frac{4}{15+6/k+1/k^2}\ \longrightarrow\ \frac{19}{15}
\]
as $k$ tends to infinity. The denominator in the second term strictly
decreases, so the ratio strictly increases. For the earlier benchmark we get
\[
  17\theta(P_k)-21\alpha(P_k)=8k^2-24k-4,
\]
which is positive precisely for integers $k\ge4$.
\end{proof}

On this family $\theta^*/\alpha$ tends to $17/15$ and
$\theta/\theta^*$ tends to $19/17$. The integral lower bound thus
uses the additional half unit per tile forced by the odd cycle.
The fractional estimate alone would fall short of $21/17$.

\clearpage
\subsection{The first member above the benchmark}\label{sec:cycle-example}

For $k=4$ the array has $8$ rows and $8$ columns of tiles, with
$137$ supports. Its $64$ cycles contribute $128$ to the packing
and $192$ to the integral cover. The polygon has $136$ holes.
\begin{center}
\captionsetup{type=figure}

\caption{The $97\times97$ grid of $P_4$. White cells are outside the
polygon. Of the $6{,}697$ occupied cells, $5{,}977$ are in the union of
the supports (teal), and $720$ are in the five residual groups of the
tiles (gold). Squares indicate the $137$ private witnesses and dark dots
the $320$ marks. The optimal values are $\alpha=265$, $\theta^*=297$
and $\theta=329$.}
\label{fig:cycle-whole}
\end{center}

\begin{center}
\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$k$& Side & $\alpha$& $\theta^*$& $\theta$& $17\theta-21\alpha$& $\theta/\alpha$\\\midrule
1&19&22&24&26&$-20$&1.181818\\
2&41&73&81&89&$-20$&1.219178\\
3&67&154&172&190&$-4$&1.233766\\
4&97&265&297&329&28&1.241509\\
5&131&406&456&506&76&1.246305\\
10&361&1561&1761&1961&556&1.256246\\\bottomrule
\end{tabular}
\end{center}

\clearpage
\section{Two matching covers}\label{sec:sweep}
\sectionmark{Two matching covers}

We prove Theorem~\ref{thm:two-sweeps} using only the grid of
Section~\ref{sec:grid}. The two sweeps, horizontal and vertical, return
lists of rectangles of lengths $C_\Hh$ and $C_\Vv$. We count every
entry, including repeated rectangles. For every nonrectangular polygon
we will prove
\begin{equation}\label{eq:sweep-sum}
 C_\Hh+C_\Vv\le 3z_\partial+2h-2.
\end{equation}
Taking the shorter list gives the theorem. Deletions can only help.

\subsection{The boundary demands and the two partitions}\label{sec:sweep-grid}

\paragraph{Boundary cells.}
A cell is a \emph{boundary cell} if it is occupied and one of its
sides lies on $\partial P$. To compute $\theta_\partial$ or $z_\partial$
we may use full rectangles and require just these cells.
Indeed, round every rectangle outwards as in Lemma~\ref{lem:grid}.
Each rectangle covering the midpoint of an elementary boundary edge
then contains the adjacent occupied cell. Conversely the closures of
the boundary cells contain every boundary point, including the vertices.
Both arguments preserve the covering inequalities for fractional weights.

Enlarge the full rectangles to inclusion-maximal ones. We fix an optimum
fractional boundary cover with masses $x_R$ on these maximal rectangles.
Combining equal rectangles and capping their weights at one gives
$0\le x_R\le1$ and $\sum_R x_R=z_\partial$. The weights are used
only in the proof.

\paragraph{Horizontal tiles.}
Merge identical maximal occupied runs in consecutive rows as long as
their column intervals agree. The resulting rectangles are the
$\Hh$-tiles. Write $X(T)$ and $Y(T)$ for the column and row intervals
of a tile $T$. Its bottom and top are its two \emph{faces}.
On a face $F$ let $E(F)$ be the columns where the adjacent cell across
the face is missing. A face is \emph{exposed} if $E(F)$ is nonempty.

Two tiles sharing a horizontal segment of positive length meet along a
\emph{seam}. Their column intervals differ. A seam is \emph{incomparable}
if neither interval contains the other. Call a face \emph{eligible}
if it is exposed and meets no incomparable seam. Every neighbor across
an eligible face has a strictly smaller column interval contained in
that of the present tile. Indeed, a containing neighbor would leave
nothing exposed. Interchanging the axes gives the $\Vv$-tiles and the
corresponding definitions for the other sweep.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.53cm,y=.51cm,font=\small\sffamily]
\begin{scope}
\draw[fill=pool,draw=ink] (0,0) rectangle (7,1.35);
\draw[fill=stone,draw=ink] (1,1.35) rectangle (3,2.7);
\draw[fill=stone,draw=ink] (4,1.35) rectangle (6,2.7);
\foreach \i in {0,3,6}\draw[line width=2pt,coral] (\i,1.35)--++(1,0);
\node[ink] at (3.5,-.65){Eligible top face};
\end{scope}
\begin{scope}[shift={(10.1,0)}]
\draw[fill=pool,draw=ink] (0,0) rectangle (5,1.35);
\draw[fill=stone,draw=ink] (2,1.35) rectangle (7,2.7);
\draw[line width=2pt,coral] (0,1.35)--(2,1.35) (5,1.35)--(7,1.35);
\draw[very thick,dashed,ink] (2,1.35)--(5,1.35);
\node[ink] at (3.5,-.65){Incomparable seam};
\end{scope}
\begin{scope}[shift={(20.2,0)}]
\draw[fill=pool,draw=ink] (1,0) rectangle (6,1.35);
\draw[fill=stone,draw=ink] (0,1.35) rectangle (7,2.7);
\draw[line width=2pt,coral] (0,1.35)--(1,1.35) (6,1.35)--(7,1.35);
\node[ink] at (3.5,-.65){Unexposed top face};
\end{scope}
\end{tikzpicture}
\caption{The red segments are exposed. At left the narrower neighbors
can extend into the lower tile. In the middle neither face at the seam
is eligible. At right the lower tile has an unexposed top.}
\label{fig:sweep-faces}
\end{center}

\clearpage
\subsection{Omit, match and extend}\label{sec:sweep-alg}

\steps{1. Classify the tiles}
Keep every tile with no eligible face. If both faces are eligible, omit
the tile when their exposed sets are disjoint. Otherwise keep it.
In the latter case a common exposed column prevents extension in either
vertical direction. The row prevents horizontal extension. Thus the only
maximal rectangle covering the top cell in that column is the tile itself.
Call such a tile \emph{forced}.

\steps{2. Find disjoint pairs}
Each remaining tile has exactly one eligible face. Put tiles with an
eligible bottom on one side of a bipartite graph, and tiles with an
eligible top on the other. For a bottom tile $B$ and a top tile $U$,
require that all rows of $B$ lie below those of $U$. Take the smallest
column interval containing the exposed sets of both eligible faces and
the row interval from the bottom of $B$ to the top of $U$. Join $B$
to $U$ if this box is full. Find a maximum matching, select the box of
each matched pair, and keep all unmatched tiles.

\steps{3. Extend at fixed width}
Extend each selected box and each kept tile vertically as far as possible.
With $t_\Hh$ tiles, $p_\Hh$ omissions and matching size $M_\Hh$, this gives
\[
 C_\Hh=t_\Hh-p_\Hh-M_\Hh .
\]
Repeat after interchanging the axes. Return a shorter list, breaking
ties arbitrarily. One may fix the order of the tiles and the searches
for augmenting paths and prefer the horizontal sweep on a tie.
All guarantees hold for every choice of maximum matchings and tied list.

\steps{Optional deletion}
Discard duplicates and remove a rectangle whenever all its cells
remain covered, until none can be removed. In practice, apply this
step to \emph{both} lists before returning the smaller result.
Section~\ref{sec:sweep-tie} shows why this can help even on a tie.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.56cm,y=.48cm,font=\sffamily\small]
\foreach \dx in {0,10.2,20.4}{
\begin{scope}[shift={(\dx,0)}]
\fill[stone] (0,0)--(2,0)--(2,1)--(5,1)--(5,2)--(7,2)--(7,5)--(5,5)--(5,4)--(2,4)--(2,3)--(0,3)--cycle;
\end{scope}}
\fill[pool] (0,1) rectangle (5,2) (2,3) rectangle (7,4);
\draw[ink] (0,1)--(2,1) (5,4)--(7,4) (0,2)--(5,2) (2,3)--(7,3);
\node[ink] at (2.5,1.5){\(B\)};\node[ink] at (4.5,3.5){\(U\)};
\node[ink] at (3.5,2.5){\(T\)};
\begin{scope}[shift={(10.2,0)}]
\fill[honey] (2,1) rectangle (5,4);
\draw[coral,thick] (2,1) rectangle (5,4);
\fill[pool] (0,0) rectangle (2,1) (5,4) rectangle (7,5);
\end{scope}
\begin{scope}[shift={(20.4,0)}]
\fill[honey] (2,1) rectangle (5,4);
\fill[pool] (0,0) rectangle (2,3) (5,2) rectangle (7,5);
\draw[sea,thick] (0,0) rectangle (2,3) (5,2) rectangle (7,5);
\end{scope}
\foreach \dx in {0,10.2,20.4}{
\begin{scope}[shift={(\dx,0)}]
\draw[ink,thick] (0,0)--(2,0)--(2,1)--(5,1)--(5,2)--(7,2)--(7,5)--(5,5)--(5,4)--(2,4)--(2,3)--(0,3)--cycle;
\end{scope}}
\draw[coral,line width=2pt] (2,1)--(5,1) (2,4)--(5,4);
\node[ink] at (3.5,-.77){Five tiles};
\node[ink] at (13.7,-.77){Omit \(T\), pair \(B,U\)};
\node[ink] at (23.9,-.77){Extend the two ends};
\end{tikzpicture}
\caption{The two exposed portions in red fit in the gold box.
Extending the green end tiles fills the omitted middle tile $T$ and
the remaining parts of the paired tiles $B$ and $U$.}
\label{fig:sweep-alg}
\end{center}

\begin{lemma}[Coverage]\label{lem:sweep-cover}
In each column of each tile, some extended rectangle spans the entire
height of the tile. Consequently the selected rectangles cover $P$.
\end{lemma}
\begin{proof}
Induct on the width of the tile. Kept tiles and exposed columns of
paired faces satisfy the assertion directly. In any other column of
a paired tile use the narrower neighbor across its eligible face.
For an omitted tile, disjointness ensures a narrower neighbor on
at least one of its two faces in the given column. By induction an
extended rectangle spans this neighbor there. Its entire width lies
in the neighbor's run, hence in the present tile. Its extension at that
width must therefore span the present tile as well. Taking closures
gives coverage at every point of $P$.
\end{proof}

In Figure~\ref{fig:sweep-alg}, $t_\Hh=5$, $p_\Hh=M_\Hh=1$, so three
rectangles suffice. Three are also necessary. There are three exposed
top faces at different heights, and a rectangle touching an exposed cell
at its top cannot continue into any higher row.

\clearpage
\subsection{The count before matching}\label{sec:sweep-count}

Let $a_\Hh$ be the number of exposed faces and $e_\Hh$ the number of
incomparable seams. We first relate $t_\Hh$ to these two counts.

\begin{lemma}[Tile count]\label{lem:sweep-tiles}
There are $t_\Hh+h-1$ horizontal seams, and
$a_\Hh=t_\Hh+1-h+e_\Hh$.
\end{lemma}
\begin{proof}
Regard the closed tiles as cell complexes on the coordinate grid.
Each has Euler characteristic one. Two tiles that meet share a single
closed seam. Indeed, runs in a row have positive gaps, and a contact
at a point alone across consecutive rows would be a diagonal pinch,
excluded by the boundary hypothesis. At most one run on each side of
a horizontal grid line can contain a given point, so no three tiles
meet. Subtracting one per seam from $t_\Hh$ gives the Euler characteristic
$1-h$ of $P$.

Every comparable seam accounts for one unexposed face, that of the
narrower tile. Conversely, a single neighbor covers each unexposed
face since distinct neighboring runs have a gap. Subtracting the number
of comparable seams from $2t_\Hh$ gives the claimed face count.
\end{proof}

\paragraph{Running time.}
The grid has $O(n^2)$ cells. Every horizontal seam has a reflex endpoint
because the runs differ. A reflex vertex ends at most one horizontal
seam. Hence the number of seams and, by Lemma~\ref{lem:sweep-tiles},
the number of tiles are $O(n)$. Precompute two-dimensional prefix sums
of missing cells for constant-time box tests and record the extreme
exposed columns of each face. There are $O(n^2)$ candidate pairs.
An augmenting path search costs $O(n^2)$ per augmentation and there are
$O(n)$ augmentations. Scanning the grid for each extension gives
$O(n^3)$ operations overall after coordinate compression. The optional
deletion step fits the same bound by maintaining cell multiplicities.

\paragraph{Counting a rectangle at its two ends.}
Each side of a maximal rectangle meets the boundary in positive length,
since otherwise it would extend across the next grid band. The last row
of $R$ is contained in one horizontal run. Its tile ends at that row
because $R$ cannot extend upwards. Say that $R$ \emph{owns} the top
face of that tile. It also owns one bottom face. These are the two
\emph{ends} of $R$ in this sweep.

For each exposed face $F$, let $m_F$ be the total mass of its owners.
Every rectangle covering any exposed cell there must own $F$, so
$m_F\ge1$. Counting every rectangle twice and using
Lemma~\ref{lem:sweep-tiles} gives
\[
 u_\Hh:=\sum_F(m_F-1)=2z_\partial-a_\Hh,\qquad
 t_\Hh=2z_\partial+h-1-u_\Hh-e_\Hh .
\]
The vertical count is identical after rotation. Adding gives
\begin{equation}\label{eq:sweep-savings}
 C_\Hh+C_\Vv=4z_\partial+2h-2-
 \sum_{D\in\{\Hh,\Vv\}}(u_D+e_D+p_D+M_D).
\end{equation}

\synopsis{To prove~\eqref{eq:sweep-sum} we need $z_\partial$ units
of savings. For each rectangle we divide its mass between the sweeps.
Ideally the two ends give an edge and the assigned mass contributes to
a fractional matching. When an end cannot be used, we bound the loss
by excess mass on its face, by an incomparable seam or by a tile
already omitted. The difficulty is that a rectangle equal to a tile
has both ends on the same tile and therefore supplies no edge.}

\clearpage
\subsection{When a maximal rectangle is a tile}\label{sec:sweep-heavy}

A maximal rectangle owns both faces of the same horizontal tile exactly
when it equals that tile. Indeed, owning both faces fixes its
row interval to that of the tile, so it can widen to the whole tile. Unless $P$ is a rectangle, no rectangle
is a tile in both orientations. Its whole perimeter would then belong
to $\partial P$, precluding any further part of the connected interior.

\paragraph{Splitting the mass.}
Assign a coefficient to each rectangle in each sweep and multiply it by
$x_R$. If $R$ is a tile in neither orientation, give it coefficient $1/2$
in each sweep. If $R$ equals a tile, give it coefficient zero in that
orientation and use the following rule.
\begin{itemize}
\item If the tile has no incident incomparable seam, give $R$ coefficient
one in the opposite sweep. Call it \emph{heavy} there.
\item Otherwise give $R$ coefficient $1/2$ in the opposite sweep.
Reserve the remaining $x_R/2$ on the tile's side of one incident
incomparable seam in its own sweep.
\end{itemize}
In the horizontal sweep, for example, the possible coefficients are
zero for a horizontal tile, one for a heavy vertical tile and $1/2$
for every other maximal rectangle.
The weighted masses and reserves together account for $z_\partial$.
Each incomparable seam will pay at most $1/2$ on each of its two sides,
including any reserve.

\begin{lemma}[The end of a heavy rectangle]\label{lem:sweep-heavy}
Suppose a heavy vertical tile $L$ owns the top face $F$ of a horizontal
tile $T$. Its entire top is exposed. If $X(L)=X(T)$, then $L$ is the
only maximal owner of $F$ and the bottom of $T$ is unexposed.
If $X(L)\subsetneq X(T)$, owners that are not vertical tiles cover
the entire top of $L$ with mass at least one. The bottom case is symmetric.
\end{lemma}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.53cm,y=.48cm,font=\small]
\begin{scope}
\draw[fill=pool,draw=ink] (0,0) rectangle (3,4.5);
\draw[fill=stone,draw=ink] (3,0) rectangle (5,2.3);
\draw[dashed,ink] (0,2.3)--(3,2.3);
\node at (1.5,3.35){\(T\)};\node at (1.5,1){\(L\)};
\draw[coral,line width=2pt] (0,4.5)--(3,4.5);
\node[ink] at (2.5,-.76){Full width};
\end{scope}
\begin{scope}[shift={(9,0)}]
\draw[fill=pool,draw=ink] (0,0) rectangle (3,4.5);
\draw[fill=stone,draw=ink] (3,1.8) rectangle (5.7,4.5);
\fill[honey,opacity=.8] (0,1.8) rectangle (5.7,4.5);
\draw[thick,coral] (0,1.8) rectangle (5.7,4.5);
\draw[ink,dashed] (3,1.8)--(3,4.5);
\node at (1.5,1){\(L\)};\node at (4.35,3.3){\(J\)};\node at (1.5,3.3){\(R\)};
\node[ink] at (2.85,-.76){Neighbor ends at \(F\)};
\end{scope}
\begin{scope}[shift={(19,0)}]
\draw[fill=pool,draw=ink] (0,0) rectangle (3,4.5);
\draw[fill=stone,draw=ink] (3,1.8) rectangle (5.7,5.5);
\draw[very thick,dashed,coral] (3,1.8)--(3,4.5);
\node at (1.5,2){\(L\)};\node at (4.35,3.35){\(J\)};
\node[ink] at (2.85,-.76){Incomparable seam};
\end{scope}
\end{tikzpicture}
\caption{A vertical tile $L$ at a horizontal face. In the middle,
a maximal rectangle $R$ covering the top cell of the adjoining column
must extend across $L$. The last case is excluded for a heavy rectangle.}
\label{fig:sweep-heavy}
\end{center}
\begin{proof}
Every column of $L$ is a full vertical run, so its top is exposed.
In the equal-width case every owner lies inside $L$, since no column
continues below it. Maximality forces equality. As $L\ne T$, it extends
below $T$ across its full width.

Otherwise take a column of $T$ just beyond an internal end of $X(L)$.
Its vertical tile $J$ reaches $F$. The interval $Y(J)$ cannot contain
$Y(L)$, since $L$ would extend sideways. The seam is comparable, so
$Y(J)\subsetneq Y(L)$ and $J$ ends at $F$. The top cell there receives
mass at least one. None comes from a vertical tile rectangle because
$J$ can extend into $L$. Every maximal rectangle covering that cell has
its height interval in $Y(J)$, so it extends across all of $L$ at the top.
\end{proof}

\clearpage
\subsection{From fractional contacts to integral savings}\label{sec:sweep-charge}

\begin{proof}[Proof of Theorem~\ref{thm:two-sweeps}]
We analyze the horizontal coefficients. At each end of $R$ start with
mass $x_R$. Its \emph{weight} is this mass times its coefficient.
We account for losses at the two ends separately, then use the smaller
of the two retained masses.

\steps{Retain at most one unit at each face}
At each exposed face $F$ discard all heavy owners whose width is strictly
smaller than the tile width. By Lemma~\ref{lem:sweep-heavy} each of
their exposed intervals is already covered to mass one by owners that
are not vertical tiles. Thus all these removals can be made simultaneously.
Let $m'\ge1$ be the remaining mass at $F$. The lost weight is $m_F-m'$.

Call an owner \emph{full at $F$} if it covers every exposed column of $F$.
Let $f$ be the remaining mass of such owners. The two extreme exposed
columns each have coverage at least one. An interval containing both
contains all intervening columns. Inclusion-exclusion gives $f\ge2-m'$,
also when the extremes coincide. Retain $\min(1,f)$ units of full mass,
giving priority to the tile itself if present, and discard the rest.
A remaining heavy owner is the sole owner and its unit mass is retained.
Otherwise every remaining coefficient is at most $1/2$. The total weight
lost at $F$ is at most
\[
 m_F-m'+\tfrac12\bigl(m'-\min(1,f)\bigr)
 \le m_F-m'+(m'-1)=m_F-1 .
\]
This accounts for at most $u_\Hh$ over all faces.

\steps{Remove ends that cannot be matched}
If $F$ is ineligible, charge its remaining weight to one incomparable
seam incident to $F$ on its tile $T$. No retained heavy end can occur
there, since an equal-width heavy end is entirely exposed. Write $x_T=0$
if $T$ is not maximal. The priority rule retained $x_T$ units at
coefficient zero. The charge is at most $(1-x_T)/2$, so even with the
reserve it is at most $1/2$ on that side. No other face charges that side.

A forced tile has mass one and takes both faces at coefficient zero.
On an omitted tile neither face can retain a heavy end, since the other
face is exposed. Discarding both ends there costs at most $1/2$ per face,
or at most $p_\Hh$ in total.

\steps{Use the matching}
For a rectangle of positive coefficient retain the smaller of the
two surviving masses. The loss on the rectangle is the larger of the
two end losses, hence at most their sum. Any survivor has ends on
distinct tiles, since a horizontal tile has coefficient zero.
Its width lies in both tile spans, so the tiles have disjoint row
intervals. It spans both heights and covers both exposed sets.
Thus it certifies an edge. The surviving masses give a fractional
matching, with at most one unit per vertex. By K\H{o}nig's theorem a
vertex cover of size $M_\Hh$ bounds this mass and hence its weight.

The same argument applies vertically. Including the reserves within
the seam bounds gives
\[
 z_\partial\le\sum_{D\in\{\Hh,\Vv\}}(u_D+e_D+p_D+M_D).
\]
Equation~\eqref{eq:sweep-savings} now gives~\eqref{eq:sweep-sum}.
Since the two lengths are integers, the shorter list has length at most
$\lfloor 3z_\partial/2\rfloor+h-1$. A rectangle is recognized and
covered by itself.
\end{proof}

\clearpage
\section{The sharp boundary comparison}\label{sec:beta}
\sectionmark{The boundary comparison}

\begin{proof}[Proof of Theorem~\ref{thm:beta}]
For a nonrectangular polygon without holes,
Theorem~\ref{thm:two-sweeps} gives
\[
  \theta\le|\mathcal D|\le \tfrac32 z_\partial-1
             \le \tfrac32\theta_\partial-1 .
\]
Both ratios in Theorem~\ref{thm:beta} are one for a rectangle.
For the reverse inequalities we give coordinates for the staircase
of Basu Roy \citep[full version, \S7, Fig.~7]{BR2025} and check the fractional value
as well.

Fix $m\ge1$ and put $N=2m+2$. In geometric coordinates take the bars
\[
 H_i=[0,\min(2i+4,N)]\times[2i+1,2i+2]\qquad(0\le i\le m),
\]
their transposes $V_i$, and the $m$ unit squares $[2j,2j+1]^2$
for $1\le j\le m$. Let $Q_m$ be their union.

\begin{center}
\captionsetup{type=figure}
\begin{minipage}[c]{.41\linewidth}\centering
\begin{tikzpicture}[x=.43cm,y=-.43cm]
\foreach \i in {0,...,5}{
\pgfmathtruncatemacro{\l}{min(2*\i+4,12)}
\fill[pool] (0,2*\i+1) rectangle (\l,2*\i+2);
\fill[stone] (2*\i+1,0) rectangle (2*\i+2,\l);
}
\foreach \i in {1,...,5}{
\fill[honey] (2*\i,2*\i) rectangle +(1,1);
\fill[coral] (2*\i+.5,2*\i+.5) circle[radius=1.25pt];}
\foreach \i in {0,...,5}{
\pgfmathtruncatemacro{\l}{min(2*\i+4,12)}
\draw[sea!65,line width=.45pt] (0,2*\i+1) rectangle (\l,2*\i+2);
\draw[dusk!85,line width=.45pt] (2*\i+1,0) rectangle (2*\i+2,\l);
\fill[ink] (.45,2*\i+1.5) circle[radius=1.3pt];
\fill[ink] (2*\i+1.5,.45) circle[radius=1.3pt];
}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}
\caption{The staircase $Q_5$, drawn with the second coordinate increasing
downward. Each dark point forces a bar. The twelve bars cover the boundary
but miss five interior cells in gold. No rectangle covers two red points.}
\label{fig:sweep-stair}
\[
 \begin{aligned}
 z_\partial(Q_5)=\theta_\partial(Q_5)&=12,\\
 \theta(Q_5)&=17.
 \end{aligned}
\]
\end{minipage}
\end{center}

\steps{No holes}
The central part is the union of the squares $[2j-1,2j+2]^2$
for $1\le j\le m$. Consecutive squares overlap in a unit square and
nonconsecutive ones are disjoint. The remaining portions of the bars
extend from the top and left sides of this staircase. Each attaches
along one interval, and the extensions are separated. The union is a disk.

\steps{The boundary}
The tip cell of $H_i$ at the left is flanked above and below by missing
cells. Its only maximal covering rectangle is $H_i$. The top tips
similarly force all $V_i$. Each bar is therefore required with unit mass
even in a fractional boundary cover. Each added diagonal cell has all four
neighbors in the bars. Hence $z_\partial=\theta_\partial=2m+2$.

\steps{The interior}
The bars miss precisely the $m$ added cells. Two of these cannot fit
in one rectangle because the cell $(2j,2k)$ is absent for $j\ne k$.
Consequently
\[
 \theta(Q_m)=3m+2=\tfrac32 z_\partial(Q_m)-1,\qquad
 \frac{\theta(Q_m)}{\theta_\partial(Q_m)}=\frac{3m+2}{2m+2}\ \longrightarrow\ \frac32 .
\]
\end{proof}

Equality in the additive bound forces the matching algorithm to be optimal
on every $Q_m$. Its approximation ratio on this family is exactly one.

\clearpage
\section{How close can the algorithm come to three halves?}\label{sec:sweep-examples}
\sectionmark{Examples for the matching algorithm}

Throughout this section $P$ has no holes. Put $C=\min(C_\Hh,C_\Vv)$,
counting repetitions. To define $C'$ first choose a list of length $C$,
then remove duplicates and delete redundant rectangles until none
remain. Let $C'$ be the \emph{largest} final count over all maximum
matchings, tied choices of sweep and deletion orders. This defines
a worst-case measure of the algorithm. Computing the maximum is
unnecessary. Pruning both lists before comparing them also returns
at most $C'$ rectangles. For every nonrectangular polygon
\[
  \frac{C'}{\theta}\le\frac C\theta\le \frac32-\frac1\theta<\frac32 .
\]
For a rectangle both ratios are one. No finite input attains $3/2$.

\begin{proposition}[Counting extensions]\label{prop:sweep-bars}
For every $m\ge1$ there is a simple polygon with $\theta=2m$ and
$C_\Hh=C_\Vv=3m-1$. Hence the supremum of $C/\theta$ is $3/2$.
\end{proposition}
\begin{proof}
Use the union of the following bars, for $0\le i<m$,
\[
 V_i=[3i,3i+1]\times[3i-1,3i+5],\qquad
 H_i=[3i-1,3i+5]\times[3i+3,3i+4].
\]
Their intersection graph is the path $V_0,H_0,V_1,H_1,\ldots,V_{m-1},H_{m-1}$.
Each new bar meets the preceding union in a single crossing rectangle, so the union is a disk. A tip of each
bar forces that bar in any maximal cover. Hence $\theta=2m$.

In the horizontal sweep the $m$ horizontal bars are forced tiles.
Each crossing cuts a vertical bar once, giving $m+(2m-1)$ fragments.
The end fragments of each vertical bar pair with one another.
No pair can cross between different vertical bars, since the exposed
end of a fragment spans its full width. Intermediate fragments have
no exposed face. There are no omissions, giving $4m-1-m=3m-1$
extensions. Interchanging the directions gives the same count.
Every fragment of a vertical bar extends back to that bar, so removing
duplicates leaves an optimum cover in either orientation.
\end{proof}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.241cm,y=.23cm,font=\small\sffamily]
\foreach \i in {0,1,2}{
\filldraw[fill=pool,draw=sea] (3*\i+1,3*\i) rectangle +(1,6);
\filldraw[fill=stone,draw=dusk] (3*\i,3*\i+4) rectangle +(6,1);}
\node[anchor=west,align=left,ink] at (14,7){Six bars\\Eight extensions\\Six distinct boxes};
\begin{scope}[shift={(34,1)}]
\foreach \j in {0,...,9}{
\pgfmathtruncatemacro{\l}{max(0,\j-2)}
\pgfmathtruncatemacro{\r}{min(10,\j+3)}
\filldraw[pool,draw=sea] (\l,\j) rectangle (\r,\j+1);
}
\foreach \i in {0,...,7}\fill[coral] (\i+.5,\i+2.5) circle[radius=1.55pt];
\node[anchor=west,align=left,ink] at (12,5){Eight red witnesses\\Ten extensions\\All indispensable};
\end{scope}
\end{tikzpicture}
\caption{At left, the crossing bars with $m=3$. Two extensions repeat
an existing rectangle. At right, the diagonal staircase with $d=3$.
The eight dots certify the optimum, and all ten extensions survive deletion.}
\label{fig:sweep-two-families}
\end{center}

\paragraph{A different question after deletion.}
Repeated rectangles explain the entire difference between $C$ and
$\theta$ in Proposition~\ref{prop:sweep-bars}. A certificate that
deletion is powerless is a \emph{private cell} for every output
rectangle, meaning a cell in that rectangle and in no other rectangle
of the same output. We give an infinite family with this property
and then a finite example with ratio $29/20$.

\clearpage
\subsection{Examples with private cells}\label{sec:sweep-private}

\begin{proposition}[An infinite family surviving deletion]\label{prop:sweep-stairs}
For each integer $d\ge2$ there is a simple polygon with
$\theta=3d-1$ and $C'=C=4d-2$. In particular $C'/\theta$ tends to $4/3$.
\end{proposition}
\begin{proof}
Set $k=3d-1$ and $N=k+d-1$. Take the union of the $k$ squares
$[i,i+d]^2$, $0\le i<k$. The union is an orthogonally convex disk.
The occupied cells in row $y$ for $0\le y<N$ have column indices
\[
 \max(0,y+1-d)\ \le x<\min(N,y+d).
\]
The $k$ cells $(i,i+d-1)$ are pairwise invisible. If $i<j$, the
cell $(i,j+d-1)$ is missing. Thus $\theta=k$.

Each row gives a different tile. Eligible bottoms occur only in
the first $d$ rows and eligible tops only in the last $d$ rows.
All other transitions shift both endpoints, giving incomparable seams.
The first group lies to the left of the line $x=2d-1$ and the last to
its right since $k-d=2d-1$. No pair can span a common column.
There are no omissions either.

A different row can extend to row $y$ only if its column interval
is contained in that of row $y$. Each of the first $d$ rows keeps
its rightmost cell private and each of the last $d$ keeps its leftmost
cell private. No other row interval fits inside a middle row. Thus
all $N$ extensions are indispensable. Symmetry gives the vertical claim.
\end{proof}

\paragraph{Equality in the additive bound.}
The following hole-free examples have $C'=C=3\theta/2-1$. In each sweep the triple
$(t,p,M)$ counts tiles, omissions and matched pairs, respectively.
Here $M=0$, so the examples are independent of all matching choices.
Figure~\ref{fig:sweep-private} gives a certificate for the last row.

\begin{center}
\small\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}cccccc@{}}
\toprule
\(\theta\)& Grid& Horizontal & Vertical & Output & Ratio\\
\midrule
\(8\)&\(9\times11\)&\((12,1,0)\)&\((11,0,0)\)&\(11\)&\(11/8\)\\
\(10\)&\(10\times13\)&\((15,1,0)\)&\((14,0,0)\)&\(14\)&\(7/5\)\\
\(12\)&\(12\times13\)&\((17,0,0)\)&\((18,1,0)\)&\(17\)&\(17/12\)\\
\(14\)&\(14\times15\)&\((20,0,0)\)&\((21,1,0)\)&\(20\)&\(10/7\)\\
\(16\)&\(16\times17\)&\((24,1,0)\)&\((24,1,0)\)&\(23\)&\(23/16\)\\
\(18\)&\(19\times19\)&\((28,2,0)\)&\((27,1,0)\)&\(26\)&\(13/9\)\\
\(20\)&\(22\times22\)&\((30,1,0)\)&\((30,1,0)\)&\(29\)&\(29/20\)\\
\bottomrule
\end{tabular}
\end{center}

The last row implies $29/20\le\sup_P C'/\theta\le3/2$. The finite
examples do not determine the supremum after deletion.

\clearpage
\subsection{A polygon with optimum 20 and output 29}\label{sec:sweep-20}

The polygon in Figure~\ref{fig:sweep-private} is the union of the
following twenty closed rectangles. A tuple $(l,b,r,t)$ denotes
$[l,r]\times[b,t]$. The origin is the lower left corner of the grid.
\begingroup\small
\[
%
\caption{The same $22\times22$ board in all three panels.
At left, twenty pairwise invisible cells certify the optimum.
Each of the two other panels marks one private cell for each
of the twenty-nine rectangles of that sweep.}
\label{fig:sweep-private}
\end{center}

The twenty marked packing cells have lower left corners
\begingroup\small
\[
\begin{array}{@{}l@{}}
(0,0),\quad (10,1),\quad (12,2),\quad (21,2),\quad (14,3),\quad (17,4),\quad (2,7)\\ (20,8),\quad (0,9),\quad (19,9),\quad (5,10),\quad (6,12),\quad (4,13),\quad (16,13)\\ (6,15),\quad (7,16),\quad (17,18),\quad (3,19),\quad (16,20),\quad (15,21)
\end{array}
\]
\endgroup
For each of the $\binom{20}{2}=190$ pairs the spanning box contains a
missing cell. This can be checked from the intervals of the rectangles
above. Together with the displayed cover the packing proves $\theta=20$.

\paragraph{Checking the outputs.}
The horizontal partition is connected and has thirty tiles and
twenty-nine seams. There is no diagonal pinch, so
Lemma~\ref{lem:sweep-tiles} gives $h=0$. The omitted horizontal tile
is $[17,22]\times[5,6]$. Its exposed bottom and top columns are $18$
and $17$, respectively. The omitted vertical tile is $[5,6]\times[12,21]$.
Its exposed left and right rows are $12$ and $13$, respectively.
Each direction gives thirty tiles, one omission and no matching edge.
Extend the remaining twenty-nine tiles at fixed width in the first sweep
and at fixed height in the second. In each panel on the right the marked
cells have covering multiplicity one and belong to distinct output
rectangles. Deleting a rectangle would leave its marked cell uncovered.
Thus
\[
   \frac{C'}{\theta}=\frac{29}{20}=1.45 .
\]
The accompanying verification files contain the input boards, both lists
of output rectangles and a private cell for each rectangle. They also
check the packing, the topology and the counts in both sweeps.

\clearpage
\subsection{A tie on a \texorpdfstring{$7\times9$}{7 by 9} board}\label{sec:sweep-tie}

Both sweeps on the polygon below produce ten rectangles. Deletion
leaves ten in the horizontal sweep and nine in the vertical sweep.
Each maximum matching is unique. We use zero-based cell indices and
write $(l,b,r,t)$ for $[l,r]\times[b,t]$.

\begin{center}
\begin{minipage}[c]{.44\linewidth}
\centering
\begin{tikzpicture}[x=.67cm,y=.67cm,font=\scriptsize\sffamily]
\foreach \y in {0,...,8} \node[ink] at (-.45,\y+.5) {\y};
\foreach \x/\y in {3/0,6/0,
 0/1,1/1,3/1,5/1,6/1,
 1/2,2/2,3/2,4/2,5/2,
 1/3,2/3,3/3,4/3,5/3,6/3,
 0/4,1/4,2/4,3/4,4/4,5/4,6/4,
 1/5,2/5,3/5,4/5,5/5,6/5,
 1/6,2/6,3/6,4/6,
 0/7,1/7,2/7,3/7,4/7,
 0/8,1/8,2/8,3/8,4/8,5/8}
 \filldraw[fill=water,draw=white,line width=.55pt] (\x,\y) rectangle ++(1,1);
\foreach \x in {0,...,6} \node[ink] at (\x+.5,-.4) {\x};
\foreach \x/\y in {6/0,0/1,3/1,0/4,6/5,0/7,5/8}
 \fill[ink] (\x+.5,\y+.5) circle[radius=2.6pt];
\foreach \x/\y in {5/1,1/2}
 \fill[rust] (\x+.5,\y+.5) ++(-2.5pt,-2.5pt) rectangle ++(5pt,5pt);
\end{tikzpicture}

\small Nine packing cells
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}
\centering
\small
\renewcommand{\arraystretch}{1.09}
\begin{tabular}{@{}lll@{}}
\toprule
Sweep & Box $(l,b,r,t)$ & Private cell\\
\midrule
Both & $(0,1,2,2)$ & $(0,1)$\\
     & $(0,4,7,5)$ & $(0,4)$\\
     & $(0,7,5,9)$ & $(0,7)$\\
     & $(0,8,6,9)$ & $(5,8)$\\
     & $(1,2,5,9)$ & $(1,6)$\\
     & $(3,0,4,9)$ & $(3,0)$\\
     & $(6,0,7,2)$ & $(6,0)$\\
\midrule
$\Hh$ only & $(1,2,6,6)$ & $(5,2)$\\
     & $(5,1,7,2)$ & $(5,1)$\\
     & $(5,3,7,6)$ & $(6,3)$\\
\midrule
$\Vv$ only & $(1,3,7,6)$ & $(6,3)$\\
     & $(5,1,6,6)$ & $(5,1)$\\
\bottomrule
\end{tabular}

\smallskip
Distinct boxes after deletion
\end{minipage}
\end{center}

\steps{The two lists}
The shaded cells form a connected board with no diagonal pinch.
The eleven horizontal tiles have ten seams, so there are no holes
by Lemma~\ref{lem:sweep-tiles}. In this sweep no tile is omitted.
The only matching edge joins the runs $[1,7]$ in rows 3 and 5.
Its box is $[5,7]\times[3,6]$. The vertical sweep has eleven tiles,
omits $[1,2]\times[1,9]$ and has no matching edge. Thus
$(t,p,M)$ is $(11,0,1)$ horizontally and $(11,1,0)$ vertically.

\steps{The effect of deletion}
Extend the selected rectangles as in Section~\ref{sec:sweep-alg}.
The vertical tiles in columns 2 and 4 both extend to
$[1,5]\times[2,9]$. Removing one copy gives the nine distinct
vertical boxes in the table. Every listed box has a private cell
in its own sweep after duplicates are removed. In particular all
ten horizontal boxes must remain.

\steps{Optimality}
For each of the seven dots, take the product of the horizontal and
vertical runs through its cell. Each such product contains no other
marked cell, as can be checked directly in the drawing. Every feasible
rectangle covering that cell lies in the product. The two squares
at $(5,1)$ and $(1,2)$ cannot be covered together because $(2,1)$ is
missing. Thus the nine marks form a packing. The vertical cover proves
$\alpha=\theta=9$. The two possible ratios are $10/9$ and $1$, so
$C'=10$ under the worst-case convention. Comparing the two lists
after deletion returns the optimum.

\steps{A deterministic implementation}
The accompanying program visits tiles by the first row of their run,
then by its left endpoint, using transposed coordinates in the vertical
sweep. It uses this order for the roots and neighbors in breadth-first
augmenting path searches. With deletion enabled, it keeps the first
copy of each box in each list and tests distinct boxes in lexicographic
order of $(l,b,r,t)$. One pass suffices since a private cell stays
private under further deletions. It then compares the reduced lists,
preferring the horizontal one on a tie.

\clearpage

\section{Planar boundary supports under deletion}\label{sec:counterexample}
\sectionmark{Planar boundary supports}

We prove Theorem~\ref{thm:support} and examine the deletion argument of
Basu Roy \citep[pp.~2:18--2:20]{BR2025}. Throughout this section the
numbers of results attributed to Basu Roy refer to the conference paper.
For a family $\mathcal U$, the \emph{trace} of $p$ is the set
$\mathcal U(p)$ of its rectangles containing $p$. A boundary support
must connect each nonempty trace using only its own vertices.

\subsection{Two staircases specify an array}\label{sec:array19}

Let $P$ be the union of the following closed horizontal bands.
\[
\begin{array}{@{}lll@{}}
 \text{Lower bands}   &[0,10+i]\times[i-1,i] &0\le i\le6\\
 \text{Central band}  &[0,17]\times[6,7] &\\
 \text{Upper bands}   &[j,17]\times[6+j,7+j] &1\le j\le10
\end{array}
\]
Consecutive bands overlap along a segment of positive length. They widen
towards the central band from each end. Thus both horizontal and vertical
sections are intervals whenever nonempty, and $P$ is a disk.

Index rectangles by a row $i$ and a column $j$ of an array. Set
\begin{equation}\label{eq:array19}
 R_{i,j}=[j,10+i]\times[i-1,7+j],
 \qquad 0\le i\le7,\quad 0\le j\le10,\quad j<10+i .
\end{equation}
The last inequality excludes $(0,10)$. Each rectangle fits in $P$.
Its lowest band fixes its right side and its highest band fixes its left
side. A further band at either end would lose some of its width or leave
$P$. Thus each is containment-maximal.

\begin{center}
\captionsetup{type=figure}
\begin{minipage}[c]{.51\linewidth}
\centering
\begin{tikzpicture}[x=.364cm,y=.364cm,font=\scriptsize]
\def\stairs{(0,-1)--(10,-1)
 \foreach \i in {0,...,6}{--(10+\i,\i)--(11+\i,\i)}
 --(17,17)--(10,17)
 \foreach \j in {10,9,...,1}{--(\j,6+\j)--(\j-1,6+\j)} --cycle}
\fill[stone!76] \stairs;
\fill[water!85] (0,-1) rectangle (10,7);
\fill[water!85] (10,6) rectangle (17,17);
\fill[sand!90] (5,1) rectangle (12,12);
\draw[ink!65,densely dashed] (0,-1) rectangle (10,7) (10,6) rectangle (17,17);
\draw[very thick,ink] \stairs;
\draw[very thick,rust] (5,1) rectangle (12,12);
\foreach \i in {1,...,6} \fill[rust] (10+\i,\i-1) circle[radius=1.95pt];
\foreach \j in {1,...,9} \fill[ocean] (\j,7+\j)
  ++(-.16,-.16) rectangle ++(.32,.32);
\foreach \i in {1,2,6}\node[rust,anchor=west,inner sep=2pt] at (10+\i,\i-1.26) {$p_{\i}$};
\foreach \j in {1,5,9}\node[ocean,anchor=east,inner sep=2pt] at (\j,7+\j+.32) {$q_{\j}$};
\node[ink] at (2.5,3.3) {\small $A$};
\node[ink] at (14,12.5) {\small $B$};
\node[ink,fill=sand!90,inner sep=1.5pt] at (8.5,6.5) {\small $D=R_{2,5}$};
\node[anchor=north,ink] at (0,-1) {$(0,-1)$};
\node[anchor=south,ink] at (17,17) {$(17,17)$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.46\linewidth}
\caption{Two staircases define the polygon. Every red dot selects one row
of the array and every green square selects one column. The extra
rectangle $D$ has opposite corners $p_2$ and $q_5$. The end rectangles
$A$ and $B$ are outlined by dashed lines along their interior sides.}
\label{fig:stair-support}
\medskip

\small
For instance, $p_2=(12,1)$ belongs to all rectangles of row 2, and
$q_5=(5,12)$ belongs to all rectangles of column 5.
Their only common rectangle in the array is $D$.
\end{minipage}
\end{center}

For any point $(x,y)$ the membership test is
\begin{equation}\label{eq:trace19}
 (x,y)\in R_{i,j}\quad\Longleftrightarrow\quad
 x-10\le i\le y+1,\qquad y-7\le j\le x .
\end{equation}
In particular the convex corners
\[
 p_i=(10+i,i-1)\quad(1\le i\le6),\qquad
 q_j=(j,7+j)\quad(1\le j\le9)
\]
select exactly row $i$ and column $j$, respectively, in any subfamily.
The two end rectangles $A=R_{0,0}$ and $B=R_{7,10}$ contain none
of these fifteen corners.

\clearpage
\subsection{A planar support and a nonplanar subfamily}\label{sec:one-delete}

Let $e_1,\ldots,e_9$ be the edges of the complete bipartite graph with
parts $\{1,3,5\}$ and $\{2,4,6\}$, in the order shown below.
\begin{center}
\small
\begin{tabular}{@{}c*{9}{c}@{}}
\toprule
$j$ &1&2&3&4&5&6&7&8&9\\
$e_j$ & $12$ & $23$ & $36$ & $34$ & $14$ & $45$ & $25$ & $56$ & $16$\\
\bottomrule
\end{tabular}
\end{center}
Here $ab$ denotes $\{a,b\}$. Use one rectangle for each incidence, and put
\[
 \mathcal S=\{A,B\}\cup\{R_{i,j}:1\le j\le9,\ i\in e_j\},
 \qquad D=R_{2,5},\qquad \mathcal F=\mathcal S\cup\{D\}.
\]
Thus $|\mathcal S|=20$ and $|\mathcal F|=21$, since $2\notin e_5$.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.79cm,y=.64cm,font=\small\sffamily]
\foreach \j in {1,...,9} \node[ink] at (\j,7.12) {\j};
\foreach \i in {1,...,6} \node[ink] at (-.02,7-\i) {\i};
\foreach \i/\l/\r in {1/1/9,2/1/7,3/2/4,4/4/6,5/6/8,6/3/9}
 \draw[very thick,ink] (\l,7-\i)--(\r,7-\i);
\foreach \j/\a/\b in {1/1/2,2/2/3,3/3/6,4/3/4,5/1/4,6/4/5,7/2/5,8/5/6,9/1/6}{
 \draw[very thick,ocean] (\j,7-\a)--(\j,7-\b);
 \foreach \i in {\a,\b}
 \filldraw[draw=white,line width=.38pt,fill=ink] (\j,7-\i) circle[radius=2.9pt];}
\draw[ink,thick] (.35,6.72)--(1,6) (9,1)--(9.65,.28);
\foreach \a/\x/\y in {A/.35/6.72,B/9.65/.28}
 \node[fill=white,draw=ink,circle,inner sep=1.65pt,font=\scriptsize] at (\x,\y) {$\a$};
\filldraw[fill=sand,draw=rust,very thick] (5,5) circle[radius=4pt];
\node[rust,anchor=south west,inner sep=2.3pt] at (5,5) {$D$};
\begin{scope}[shift={(11.75,0)}]
\foreach \i/\y in {1/6,3/3.5,5/1}{
 \foreach \j/\z in {2/6,4/3.5,6/1}
 \draw[ink!72,thick] (0,\y)--(3.95,\z);}
\foreach \i/\y in {1/6,3/3.5,5/1} \node[fill=water,circle,draw=ocean,inner sep=3pt] at (0,\y) {\i};
\foreach \j/\z in {2/6,4/3.5,6/1} \node[fill=sand,circle,draw=ink,inner sep=3pt] at (3.95,\z) {\j};
\end{scope}
\node[ink] at (5,-.5) {A support with $D$};
\node[ink] at (13.73,-.5) {Forced minor without $D$};
\end{tikzpicture}
\caption{The array on the left is a graph drawing. Each filled point
represents one rectangle. On the right, contracting the connected triples
in the six rows leaves all the edges of $K_{3,3}$. Crossings on the
right are not vertices.}
\label{fig:array19}
\end{center}

\steps{Why every support of $\mathcal S$ is nonplanar}
The trace of $p_i$ consists of three rectangles, one for each edge
incident to $i$. The six triples are disjoint and each must induce a
connected subgraph. The trace of $q_j$ consists of the two rectangles
corresponding to the endpoints of $e_j$. They must be adjacent.
Contract each triple, discard $A,B$ and delete any unwanted edges.
The nine forced edges give $K_{3,3}$ as a minor. This uses only
convex corners.

\steps{A planar drawing for $\mathcal F$}
Place $R_{i,j}$ at column $j$ in row $i$. Join successive entries along
each row and along each column, skipping vacant positions. Attach $A$
and $B$ as leaves at $R_{1,1}$ and $R_{6,9}$, respectively.
The six horizontal spans are
\[
 [1,9],\ [1,7],\ [2,4],\ [4,6],\ [6,8],\ [3,9].
\]
Only columns $3,5,7,9$ span nonconsecutive rows. Their vertical spans
are $[3,6],[1,4],[2,5],[1,6]$, respectively. The only point interior
to both a horizontal and a vertical span is $(i,j)=(2,5)$. There $D$
subdivides both spans. All other contacts occur at the prescribed
incidences. Thus the drawing is planar. We next verify the support
condition along the entire boundary.

\clearpage
\subsection{All boundary traces and two optimal covers}\label{sec:support-covers}

\steps{Why the drawing is a support}
Count $A$ as row 0 and column 0, and $B$ as row 7 and column 10.
On the lower right staircase, $x\ge10$ and $y\le6$ make the column
inequalities in~\eqref{eq:trace19} automatic. Along the vertical step
$x=10+i$, $i-1\le y\le i$, we see row $i$ and, just at the upper
endpoint, also row $i+1$. Along the next horizontal step we see
row $i+1$ and, just at its left endpoint, also row $i$.

On the upper left staircase, $x\le10$ and $y\ge7$ make the row
inequalities automatic. The same calculation with $y-7\le j\le x$
gives one column or two consecutive columns. On the four outer sides
$x=0$, $y=-1$, $x=17$ and $y=17$, the trace is just $A$ or $B$.

Every single row or column is connected. Consecutive interior rows
$1,2$ through $5,6$ share entries in columns
$1,2,4,6,8$, respectively. Consecutive interior columns
$1,2$ through $8,9$ share entries in rows
$2,3,3,4,4,5,5,6$, respectively. Each shared index gives an edge
between the two paths in question. The two leaf edges handle the
pairs involving $A$ or $B$. This proves connectivity for every boundary
trace of $\mathcal F$.

\steps{Why the smaller family occurs in comparisons of optimum covers}
In $\mathcal S$ color the odd endpoint of column $j$ red for
$j\in\{1,4,8\}$ and the even endpoint red otherwise. Color the other
endpoint blue. Each interior column has one entry of each color and
each interior row has both colors. Add $A,B$ to each color class.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.93cm,y=.40cm,font=\scriptsize\sffamily]
\foreach \i in {1,...,6}{
 \draw[ink!18] (.6,7-\i)--(9.4,7-\i);
 \node[ink] at (0,7-\i) {\i};}
\foreach \j/\r/\b in {1/1/2,2/2/3,3/6/3,4/3/4,5/4/1,6/4/5,7/2/5,8/5/6,9/6/1}{
 \node[ink] at (\j,7) {\j};
 \draw[ink!45] (\j,7-\r)--(\j,7-\b);
 \fill[rust] (\j,7-\r) circle[radius=3pt];
 \fill[blue!70!ink] (\j,7-\b) ++(-.11,-.25) rectangle ++(.22,.5);}
\fill[rust] (10.2,5.4) circle[radius=3pt];
\fill[blue!70!ink] (10.2,3.6) ++(-.11,-.25) rectangle ++(.22,.5);
\node[anchor=west,ink,font=\small] at (10.45,5.4) {First cover};
\node[anchor=west,ink,font=\small] at (10.45,3.6) {Second cover};
\node[anchor=west,ink,font=\small] at (10,1.65) {Both include $A,B$.};
\end{tikzpicture}
\caption{The two covers of size eleven. The extra rectangle $D$ is absent.
In each column the two markers represent the endpoints of one edge.}
\label{fig:colors19}
\end{center}

In each lower band $1\le i\le6$, $A$ covers the part up to $x=10$.
Every rectangle of row $i$ covers $[10,10+i]\times[i-1,i]$, so either
color covers the rest. In each upper band $1\le j\le9$, $B$ covers the
part from $x=10$ onwards. Both entries of column $j$ cover
$[j,10]\times[6+j,7+j]$. The end bands and the central band are covered
by $A,B$. Thus either color, together with $A,B$, covers $P$.

The eleven corners $(0,-1),(17,17),q_1,\ldots,q_9$ are pairwise
incompatible. For $j<k$ the point $(j,7+k)$ is outside $P$, so no
feasible rectangle covers $q_j$ and $q_k$. The two end corners force
$A$ and $B$ after maximal extension, and neither contains any $q_j$.
Thus even the boundary requires eleven rectangles. This completes the
proof of Theorem~\ref{thm:support}.\hfill$\square$

\clearpage
\subsection{A counterexample to Observation 32}\label{sec:obs32}

The proof of Lemma~31 in \citep[pp.~2:18--2:19, Fig.~12]{BR2025} roots a
depth-first search (DFS) tree of a planar support at the vertex $v$ to
be removed. If $w$ is a child of $v$, a nontree edge from a descendant
of $w$ to $v$ is redirected to $w$. The proof then connects the children
of $v$ to one another. Observation~32 asserts that whenever a boundary
trace meets two different child subtrees, the trace contains the roots
of both subtrees.

\begin{proposition}\label{prop:obs32}
Observation~32 fails for the support in Figure~\ref{fig:array19}.
\end{proposition}
\begin{proof}
Use the same family $\mathcal F$, now rooting the search at $v=R_{1,1}$.
Deleting $v$ leaves the isolated leaf $A$ and a connected remainder.
Indeed, rows 2 through 6 remain connected by the shared columns above,
and $R_{1,5},R_{1,9}$ reach them through columns 5 and 9. A DFS can
therefore take $A$ and $w=R_{2,1}$ as its two children at $v$.

At the boundary point $p=(10,0)$, formula~\eqref{eq:trace19} gives
\[
  \mathcal F(p)=\{A,R_{1,1},R_{1,5},R_{1,9}\}.
\]
The trace meets both subtrees, at $A$ and $R_{1,5}$, but excludes $w$.
Indeed the support path $A,v,R_{1,5}$ enters the second subtree by
a nontree edge, bypassing its root.
The nontree edge $vR_{1,5}$ was the only connection from $v$ into the
rest of row 1. Redirecting it to $w$ cannot preserve that connection
within the trace. If $R_{1,5}$ is chosen as the second child instead,
$p'=(1,7)$ gives the trace $\{A,R_{1,1},R_{2,1}\}$ and the same failure.
\end{proof}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \d in {0,8}{
\begin{scope}[shift={(\d,0)}]
 \fill[water!46,rounded corners=5pt] (2.45,-.48) rectangle (6.55,1.96);
 \node[ink,font=\scriptsize\sffamily] at (4.48,-.19) {Subtree rooted at $w$};
 \node[fill=water!46,draw=ocean,rounded corners=2pt,minimum width=12mm,minimum height=7mm] (W) at (3.3,.66) {$R_{2,1}$};
 \node[fill=sand,draw=ink,rounded corners=2pt,minimum width=12mm,minimum height=7mm] (A) at (.62,1.47) {$A$};
 \node[fill=sand,draw=ink,rounded corners=2pt,minimum width=12mm,minimum height=7mm] (X) at (4.22,1.47) {$R_{1,5}$};
 \node[fill=sand,draw=ink,rounded corners=2pt,minimum width=12mm,minimum height=7mm] (Y) at (5.83,1.47) {$R_{1,9}$};
 \draw[ink,thick] (X)--(Y);
 \ifnum\d=0
  \node[fill=sand,draw=ink,rounded corners=2pt,minimum width=12mm,minimum height=7mm] (V) at (2.36,2.73) {$R_{1,1}$};
  \draw[ink,thick] (A)--(V)--(W);
  \draw[rust,very thick,dashed] (V)--(X);
  \node[ink,font=\small\sffamily] at (3.35,-.89) {Before deletion};
 \else
  \node[ink!65,font=\small] at (2.36,2.73) {$R_{1,1}$ deleted};
  \draw[ink!65,densely dotted,thick] (A)--(W);
  \draw[rust,very thick,dash pattern=on 3pt off 1.8pt]
    (W.east) .. controls +(1.12,-.08) and +(.90,-.20) .. (X.south);
  \node[ink,font=\small\sffamily] at (3.35,-.89) {After redirection};
 \fi
\end{scope}}
\end{tikzpicture}
\caption{The relevant edges at $p=(10,0)$. Gold vertices contain $p$.
The red dashed edge is redirected to $w$, which does not contain $p$.
Even adding the dotted edge to $A$ leaves $A$ isolated in the graph
induced by the surviving gold vertices. The shaded box indicates
subtree membership. Other vertices and edges are omitted.}
\label{fig:dfs19}
\end{center}

\paragraph{The deletion in Theorem~\ref{thm:support}.}
For the root $D$ itself there is a separate problem even with one child.
Removing $D$ leaves a connected graph. Rows $1,3,4,5,6$ remain linked
by columns $9,3,4,6$, and the two pieces of row 2 attach via columns
1 and 7. Hence any DFS from $D$ has a single child. If the child is
a row-2 neighbor, redirecting through it leaves $R_{1,5}$ and $R_{4,5}$
disconnected in the trace of $q_5$. If it is a column-5 neighbor, the
two pieces of row 2 remain disconnected in the trace of $p_2$.
There are no other choices and no pair of children to join.

\clearpage
\subsection{Consequences for the three local search proofs}\label{sec:ptas-impact}

\paragraph{The structural assertions.}
The proof of Theorem~4 in \citep[\S6, p.~2:19]{BR2025} starts with
Lemma~33, which concerns the complete family of maximal rectangles.
It then invokes Lemma~31 to pass to any subfamily. The pair
$\mathcal S\subset\mathcal F$ refutes Lemma~31. The family $\mathcal S$
itself refutes Theorem~4, even with demands restricted to convex corners.

This example is consistent with Lemma~33. In fact, every maximal rectangle
of this polygon occurs in~\eqref{eq:array19}. A rectangle lying strictly
below or above the central band can extend towards it, and one meeting
its interior can extend through its full height. Thus a maximal rectangle
spans that band. Its lowest and highest bands then determine its widest
possible horizontal interval. This gives exactly the $8\cdot11-1=87$
array entries. The full grid with the corner $(0,10)$ removed is a planar
support, since~\eqref{eq:trace19} selects a rectangular subgrid, possibly
minus that corner, which stays connected whenever nonempty.

\paragraph{Why a support for the complete family alone does not suffice.}
One might try to apply the abstract statement of Lemma~10
\citep[p.~2:8]{BR2025} directly to the complete family. As written,
its hypothesis asks only for a planar support of the whole hypergraph.
For the exchange rule of Algorithm~1 on an abstract hitting set instance,
this hypothesis alone gives no approximation guarantee.

Fix an exchange bound $k\ge1$ and integers $m>n\ge k$. On the grid
$\{0,\ldots,m\}\times\{0,\ldots,n\}$ take one hyperedge for each
$1\le i\le m$, $1\le j\le n$,
\[
 F_{ij}=\{(i,b):0\le b\le j\}\cup\{(a,j):0\le a\le i\}.
\]
The grid is a planar support since each hyperedge is an L-shaped path.
Starting with all vertices, successive single deletions can leave just
the $m$ vertices $(i,0)$ with $i>0$. Remove any $t$ of these,
$1\le t\le k$, and add fewer than $t$ vertices. Some removed first
coordinate $i$ and some positive second coordinate $j$ are both absent
among the additions. Then $F_{ij}$ is missed. Thus this local optimum
can be arbitrarily larger than the hitting set of $n$ vertices $(0,j)$,
$j>0$. This is an abstract hypergraph example only.

\paragraph{What remains for the three proofs.}
The dependencies in Section~\ref{intro:boundary-support} affect the two
covering arguments and the packing argument in different ways.

\steps{Boundary and corner covers}
For the two optimum covers in Figure~\ref{fig:colors19}, remove demands
already met by the common rectangles $A,B$. Choose one red--blue edge
in every interior row and the unique red--blue edge in every interior
column. Each of the two edge sets is a matching. Their union has maximum
degree two and is planar. Every remaining boundary trace contains one
of these edges, since it contains an entire row or column. This weaker
condition can hold even though the trace need not induce a connected
subgraph. Thus the obstruction to a support does not by itself rule
out a local exchange argument.

\steps{Discrete independent sets}
The union of two solutions each using at most one rectangle per boundary
point has at most two rectangles there. The six triples at $p_i$ are
therefore impossible in such a union. In this case every pair sharing a boundary point
forces an edge and all other edges may be discarded. To apply Lemma~11
one needs planarity of this conflict graph for the two solutions.
The published proof invokes Theorem~4 for that step.

\medskip
\noindent
These proofs leave gaps for all three problems.
We now give an independent algorithm for the two covering problems
and for the entire polygon.

\clearpage
\clearpage
\section{Two tile trees and the rectangle test}\label{sec:132tiles}

We prove Theorem~\ref{thm:132scheme}. Throughout the proof $P$ has no
holes and $k$ denotes the optimum for the chosen covering problem.
First suppress every collinear subdivision point. The remaining
vertices are precisely the convex and reflex turns, and these are
the demands for Corner Cover. Use the grid of their distinct
coordinates. In a horizontal grid band, take the maximal occupied runs. Merge identical runs in consecutive bands.
These rectangles are the horizontal tiles. Write $T_H$ for their
adjacency graph, counting only common sides of positive length.
Interchanging the axes gives $T_V$. Tiles are closed, and a meeting of
one tile of each kind means that their interiors intersect.

\begin{lemma}\label{lem:132trees}
Both graphs are trees. If $t=|T_H|+|T_V|$ counts their vertices,
then $t\le8k$ for any of the three problems.
\end{lemma}
\begin{proof}
A seam between consecutive horizontal tiles is the common interval of
the two runs at that level. Its ends are on the boundary and its open
segment lies in the interior. These disjoint crosscuts of a disk give a
tree, since each cut separates one current region into two. Each seam
has a reflex endpoint because the runs differ. A reflex vertex can
supply only one horizontal seam. Thus with $u$ reflex vertices there
are at most $u+1$ tiles per orientation.

There are $u+4$ convex vertices by the total turning angle. Each is a
corner of any feasible rectangle covering it, and every problem
requires covering them all. Consequently $u+4\le4k$ and
$t\le 2u+2\le8k$.
\end{proof}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.515cm,y=.515cm,font=\scriptsize\sffamily]
\def\outline{(0,0)--(3,0)--(3,1)--(6,1)--(6,5)--(5,5)--(5,3)--(3,3)--(3,6)--(1,6)--(1,3)--(0,3)--cycle}
\foreach \x in {0,9.6,19.2}{
\begin{scope}[shift={(\x,0)}]
\fill[stone!60] \outline;
\ifdim\x pt=0pt
 \fill[water!90] (0,1) rectangle (6,3);
 \draw[thick,ocean] (0,1)--(3,1) (1,3)--(3,3) (5,3)--(6,3);
 \foreach \a/\b/\s in {1.5/.5/1,3/2/2,2/4.5/3,5.5/4/4}
  \node at (\a,\b) {$h_{\s}$};
 \node[ink,font=\small\sffamily] at (3,-.88) {Horizontal tiles};
\else
 \ifdim\x pt<10pt
 \fill[sand!90] (1,0) rectangle (3,6);
 \draw[thick,rust] (1,0)--(1,3) (3,1)--(3,3) (5,1)--(5,3);
 \foreach \a/\b/\s in {.5/1.5/1,2/3/2,4/2/3,5.5/3/4}
  \node at (\a,\b) {$v_{\s}$};
 \node[ink,font=\small\sffamily] at (3,-.88) {Vertical tiles};
 \else
 \fill[water!90] (1,1) rectangle (3,3);
 \draw[thick,ink!60,dashed] (0,1)--(3,1) (1,3)--(3,3) (5,3)--(6,3)
 (1,0)--(1,3) (3,1)--(3,3) (5,1)--(5,3);
 \node[ink] at (2,2){$(h_2,v_2)$};
 \node[ink,font=\small\sffamily] at (3,-.88) {Pixels};
 \fi
\fi
\draw[ink,very thick] \outline;
\end{scope}}
\end{tikzpicture}
\caption{The shaded tiles on the left intersect in the highlighted
pixel on the right. Along $v_2$ the horizontal tiles are
$h_1,h_2,h_3$ in that order.}
\label{fig:132tiles}
\end{center}

\steps{Pixels}
Write $h\sim v$ if the horizontal tile $h$ meets the vertical tile $v$.
Denote their intersection by the \emph{pixel} $(h,v)$. It is the full
product $X(v)\times Y(h)$ of the horizontal interval of $v$ and the
vertical interval of $h$. Indeed, on a line through a common interior
point the horizontal run contains the full width of $v$ and the
vertical run contains the full height of $h$.

Consequently the tiles meeting $v$ occur on a single path of $T_H$ in
increasing height, independent of the chosen interior column of $v$.
Likewise each $h$ gives a path of $T_V$ ordered from left to right.

\clearpage
\subsection{Which pixels fit in a box?}\label{sec:132pixels}

We may enlarge every rectangle to an inclusion-maximal grid rectangle.
First enlarge to the grid lines of the open elementary cells its
interior meets. Their closures fill this enlargement and they are all
occupied. A further maximal enlargement exists in the finite grid.

If such a maximal rectangle meets a pixel $(h,v)$ in positive area,
it contains the whole pixel. Indeed, its horizontal extent lies in
$X(h)$ and its vertical extent in $Y(v)$ by the two maximal runs
through an interior intersection point. Extending across $X(v)$ is
therefore possible inside $v$, and extending across $Y(h)$ is possible
inside $h$. Maximality forces both inclusions.

\begin{lemma}[Rectangle test]\label{lem:132test}
A nonempty set of pixels fits in one feasible rectangle if and only if
every horizontal label used by the set meets every vertical label used
by the set. When the test succeeds the bounding box is feasible.
\end{lemma}
\begin{proof}
For necessity, take an interior horizontal line of one pixel and an
interior vertical line of another. Their crossing lies in the containing
rectangle. The horizontal segment to the first pixel lies in its run,
and the vertical segment to the second lies in its run.

Conversely, all the horizontal labels occur along a common column and
are ordered by height. Likewise the vertical labels are ordered by
abscissa. The bottommost and topmost horizontal tiles each meet both
extreme vertical tiles. Thus their intervals contain the entire
horizontal span of the box. The analogous statement holds on the left
and right. All four sides of the box belong to $P$. Since the complement
of a closed polygonal disk is connected and unbounded, no point of the
box can be outside $P$.
\end{proof}

\steps{Encoding the demands}
For Interior Cover require every pixel. For Boundary Cover require every
pixel with a positive-length interval on the boundary. A rectangle that
covers an interior point of such an interval away from grid lines
transverse to the interval must, after maximal enlargement, cover the
adjacent pixel. Conversely coverage of these pixels includes the whole
boundary by closure.

For Corner Cover each vertex gives a demand that can be met by
\emph{any one} of its incident pixels. At a convex vertex there is one.
At a reflex vertex there are three. Any positive-area rectangle covering
the vertex meets at least one of those pixels in positive area. This
gives equivalence after enlargement. In particular, one must retain the
choice at a reflex vertex.

\begin{center}
\captionsetup{type=figure}
\begin{minipage}{.35\linewidth}
\centering
\begin{tikzpicture}[x=.84cm,y=.59cm,font=\small]
\fill[stone] (0,0) rectangle (4,2);
\fill[stone] (2,2) rectangle (4,4);
\fill[water] (2,0) rectangle (4,2);
\draw[ink!55,dashed] (2,0)--(2,2)--(4,2);
\draw[very thick,ink] (0,2)--(2,2)--(2,4);
\fill[rust](2,2)circle[radius=2.4pt];
\node at (1,1){$(h,v)$};\node at (3,1){$(h,w)$};
\node at (3,3){$(g,w)$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.61\linewidth}
\caption{The three choices at a reflex vertex. The middle pixel
$(h,w)$ shares one tile with each of the other two. This will keep all
choices for a surviving demand in one piece of a planar graph.}
\label{fig:132or}
\end{minipage}
\end{center}

\clearpage
\section{Marking the two trees}\label{sec:132marks}

We shall use integers $b,Q,m\ge 1$, with $Q\ge4$. The scales are
\[
             D_i=bQ^i\qquad (0\le i\le m).
\]
The smallest scale $b$ controls a fixed initial purchase of rectangles.
We will try each consecutive pair of scales $D$ and $E=QD$. At $D$ we
separate the demands. At $E$ we specify which parts of a rectangle can
be paired without remembering the original rectangle.

\begin{lemma}[Nested marks]\label{lem:132marks}
In either tree $T$ we can mark a set $S_D$ at each scale $D$ so that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $S_{QD}\subseteq S_D$ whenever both scales occur,
\item $|S_D|\le 4|T|/D$,
\item each component of $T-S_D$ contains at most $D$ tiles and has at
most two marked neighbors.
\end{enumerate}
The construction takes polynomial time per scale.
\end{lemma}

\begin{proof}
Proceed from largest to smallest scale. To obtain fresh marks at $D$,
root $T$ and work upwards. Count a vertex together with its descendants
still being counted. When the count exceeds $D$, mark the vertex
and pass a count of zero to its parent. Each mark accounts for at least
$D+1$ distinct vertices. Each unmarked component has size at most $D$,
as witnessed by the count at its highest vertex.

Adjoin all marks of the preceding, coarser step. Finally mark every
branch vertex of the minimal subtree joining the current marks, if
there are at least two. The number of branch vertices is at most the
number of leaves, all of which were marked. Thus by induction
\[
 |S_D|\le 2\left(\frac{|T|}{D+1}+\frac{4|T|}{QD}\right)
          \le \frac{4|T|}{D}.
\]
For the largest scale omit the second term. Three marked neighbors of
an unmarked component would force a branch vertex of the joining
subtree inside that component. All such vertices have been marked.
\end{proof}

\steps{Components and bridges}
Call a component of $T-S_D$ a $D$-component, or a fine component when
$D=b$. In a component $A$ with two marked neighbors the path between
them consists of the two marks and a nonempty path of unmarked tiles
in $A$. We call the latter path the \emph{bridge} $I(A)$. It need not
include the branches attached to it inside $A$.

When there are $s>0$ marks, at most $s-1$ components have bridges.
Contract the unmarked components in the tree, discard the leaves that
represent components and suppress each degree-two component vertex.
The remaining tree on the marks has $s-1$ edges. A component with a
bridge contributes one of them.

\clearpage
\subsection{The fixed initial cover}\label{sec:132fixed}

At scale $b$ buy the marked tiles in both orientations. In the
horizontal tree, inspect each bridge together with its two marked
ends. If the path is monotone in height and its tiles have a common
horizontal interval of positive length, buy that whole interval across
the full height of the path. This rectangle lies in $P$. Use the
transposed rule in the vertical tree. Enlarge these purchases maximally.
Their total number is at most
\begin{equation}\label{eq:132initial}
 2\bigl(|S_b(T_H)|+|S_b(T_V)|\bigr)
       \le 8t/b\le 64k/b .
\end{equation}
Remove demands already served. A pixel is \emph{residual} if it is
still an option for some remaining demand. In particular none of the
three options at a remaining reflex vertex has been bought.

\begin{center}
\captionsetup{type=figure}
\begin{minipage}[c]{.48\linewidth}
\centering
\begin{tikzpicture}[x=.62cm,y=.56cm,font=\small]
\foreach \y/\l/\r/\col in {0/1/6/sand,1/0/6/stone,2/1/7/stone,3/2/7/stone,4/2/8/sand}{
 \filldraw[fill=\col!77,draw=ink] (\l,\y) rectangle (\r,\y+1);}
\fill[water,opacity=.90] (2,0) rectangle (6,5);
\draw[very thick,ocean] (2,0) rectangle (6,5);
\draw[ink,thin] (2,1)--(6,1) (2,2)--(6,2) (2,3)--(6,3) (2,4)--(6,4);
\node at (1.5,.5) {$s$};\node at (7.5,4.5) {$t$};
\node[ink] at (4,2.5) {bought};
\fill[rust] (1.5,2.5) circle[radius=2pt];
\draw[->,very thick,rust] (1.5,2.5)--(1.5,3);
\node[rust,anchor=east] at (.96,2.5) {$p$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.49\linewidth}
\caption{The two gold tiles are marked. The green strip covers every
point between the marks whose column passes through both. At $p$ the
upward ray stops before the upper mark. The diagram illustrates the
horizontal purchases before any further enlargement.}
\label{fig:132pre}
\end{minipage}
\end{center}

\begin{lemma}[Two ends]\label{lem:132two}
Every residual pixel has a vertical ray to the boundary staying in its
fine horizontal component and a horizontal ray staying in its fine
vertical component. There are at most $2b$ residual pixels per tile.
One feasible rectangle can serve residual pixels in at most two fine
components of each orientation.
\end{lemma}
\begin{proof}
Take an interior point of the pixel away from grid lines. If its two
vertical rays both met marks, the first marks would be distinct
neighbors of its fine component. The column gives a monotone path
between them. Its entire width in the vertical tile belongs to every
horizontal tile along this path. Thus the bridge purchase covers the
pixel. The horizontal argument is identical.

In any vertical tile a residual pixel must occur among the first or
last $b$ horizontal tiles on its path. Interchange the axes for the
other bound. Finally a rectangle covering the pixel must start or end
vertically in its fine horizontal component, by the ray that never
leaves. Its bottom and top interior rows each use just one horizontal
tile. Thus at most two components occur. Transposition proves the
vertical assertion.
\end{proof}
\clearpage
\subsection{Why long links cannot simply be split}\label{sec:132long}

Consider the union of the $a$ squares
\[
  Q_i=[i,i+a]\times[i,i+a],\qquad 0\le i<a ,
\]
where $a$ is a positive integer. This is a simple staircase polygon.
Call the bottom right and top left corners of $Q_i$ respectively
$u_i=(i+a,i)$ and $w_i=(i,i+a)$. These are convex polygon vertices.
For $i<j$, the point $(j+a,i)$ is outside the polygon. Thus no
rectangle covers both $u_i$ and $u_j$. The transposed argument applies
to the $w_i$. All three optima are $a$, and any optimum must pair the
$u_i$ bijectively with the $w_j$.

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.46cm,y=.46cm,font=\small]
\def\stair{(0,0)--(6,0)--(6,1)--(7,1)--(7,2)--(8,2)--(8,3)--(9,3)--(9,4)--(10,4)--(10,5)--(11,5)--(11,11)--(5,11)--(5,10)--(4,10)--(4,9)--(3,9)--(3,8)--(2,8)--(2,7)--(1,7)--(1,6)--(0,6)--cycle}
\foreach \s in {0,15}{
 \begin{scope}[shift={(\s,0)}]
 \fill[stone!40] \stair;
 \begin{scope}
 \clip \stair;
 \draw[step=1,white,thin] (0,0) grid (11,11);
 \foreach \i in {2,5,8} \fill[sand!80](0,\i)rectangle(11,\i+1);
 \end{scope}
 \ifdim\s pt=0pt
   \filldraw[draw=ocean,very thick,fill=water,fill opacity=.58](1,1)rectangle(7,7);
   \filldraw[draw=rust,very thick,fill=coral!30,fill opacity=.40](4,4)rectangle(10,10);
 \else
   \filldraw[draw=ocean,very thick,fill=water,fill opacity=.58](4,1)rectangle(7,10);
   \filldraw[draw=rust,very thick,fill=coral!30,fill opacity=.40](1,4)rectangle(10,7);
 \fi
 \draw[ink,thick]\stair;
 \foreach \i in {1,4}{
   \fill[ink](\i+6,\i)circle[radius=2pt] node[below right]{$u_{\i}$};
   \fill[ink](\i,\i+6)circle[radius=2pt] node[above left]{$w_{\i}$};
 }
 \end{scope}}
\end{tikzpicture}
\caption{Two squares on the staircase with $a=6$. The gold bands
illustrate marked rows. Exchanging the top left corners produces two
feasible rectangles. The exchange preserves these four corner demands.
It need not preserve arbitrary interior demands.}
\label{fig:132long}
\end{center}

\steps{Many long links survive}
Both tile trees are paths with one tile per unit band. After the
fixed purchase of $p\le64a/b$ rectangles, at least $a-2p$ of the
original squares still have both indicated corners to cover. Each
of those squares crosses $a$ tiles in each direction. Among these,
at least $\lfloor a/(b+1)\rfloor$ are marked in each tree, since
every $b+1$ consecutive tiles contain a mark. Thus even for a fixed
large $b$, a linear number of assignments in this optimum can each
traverse arbitrarily many marks.

\steps{What can be exchanged?}
For any $i,j$ the box
$[j,i+a]\times[i,j+a]$ joining $u_i$ to $w_j$ is feasible. Between
the two heights, the left endpoint of each row is at most $j$ and its
right endpoint at least $i+a$. The issue is whether the same freedom
survives when each end has many other pixels to serve. We next give a
condition that ensures it does.

\clearpage
\section{What a missing boundary contact implies}\label{sec:132contacts}

At any scale $D$, let $A$ be a horizontal $D$-component and $B$ a
vertical $D$-component. Say $A$ and $B$ have a \emph{boundary contact}
if some positive-length elementary interval of $\partial P$ has, just
inside it, a pixel $(h,v)$ with $h\in A$ and $v\in B$. Subdivide at the
grid lines to make the two labels constant on each open interval.
A shared vertex alone does not count.

\steps{Two useful observations}
Every residual pixel witnesses a pair of components with a boundary
contact. In fact one can follow its vertical ray from
Lemma~\ref{lem:132two} to the boundary. The vertical tile stays fixed
and the horizontal tile stays in the same fine component. The endpoint
can be chosen in an open boundary interval. Furthermore, as $D$ increases,
an unmarked component lies inside a unique coarser unmarked component.
A boundary interval witnessing a contact still witnesses the coarser
contact. These statements concern the components before any grouping.

\begin{lemma}[The complete grid]\label{lem:132grid}
Suppose $A,B$ have no boundary contact, but some $h\in A$ meets
$v\in B$. Then both components have bridges, and
\[
 \{(u,w)\in A\times B:u\sim w\}=I(A)\times I(B).
\]
In particular the original $h,v$ both lie on their bridges.
\end{lemma}
\begin{proof}
Run a generic column through $v$. Its horizontal tile path contains $h$.
Neither end can be in $A$, since an end in $A$ gives a boundary
interval with the fixed vertical label $v\in B$. The path must leave
$A$ in both directions. A path in a tree meets a connected subtree in
an interval, so the two exits lead to distinct marked neighbors. There
are at most two. Hence the part inside $A$ is exactly $I(A)$.

Now fix \emph{any} $u\in I(A)$. Its row meets $v$. Neither end of this
row can be in $B$, again by absence of contact. The row therefore
passes through the whole bridge $I(B)$. This proves that every entry
of the product is present. Applying the first argument to any other
meeting pair, in both orientations, excludes entries outside the product.
\end{proof}

\steps{Why this helps}
Consider two demands served by one rectangle. The test in
Lemma~\ref{lem:132test} guarantees that the horizontal label of either
meets the vertical label of the other. If a mixed pair has no boundary
contact, Lemma~\ref{lem:132grid} gives freedom to change \emph{both}
labels at once within the respective bridges. This simultaneous
substitution is essential. Knowing that each label could be changed
while keeping the other fixed would not suffice.

\clearpage
\subsection{A four-pixel example and a planar graph}\label{sec:132clusters}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\scriptsize\sffamily]
\def\poly{(1,0)--(3,0)--(3,1)--(5,1)--(5,2)--(4,2)--(4,3)--(3,3)--(3,4)--(2,4)--(2,5)--(1,5)--(1,3)--(0,3)--(0,1)--(1,1)--cycle}
\foreach \s in {0,7.7,15.4}{
\begin{scope}[shift={(\s,0)}]
\fill[stone!50]\poly;
\ifdim\s pt=0pt
 \fill[sand] (1,0)rectangle(3,1) (1,3)rectangle(3,4);
 \fill[water](0,1)rectangle(5,2) (0,2)rectangle(4,3);
 \draw[ink!75] (1,1)--(3,1) (0,2)--(4,2) (1,3)--(3,3) (1,4)--(2,4);
 \foreach \i in {0,...,4}\node at (1.5,\i+.5){$h_{\i}$};
 \node[ink,font=\small\sffamily] at (2.5,-.7){$A=\{h_1,h_2\}$};
\else
 \ifdim\s pt<10pt
 \fill[sand] (0,1)rectangle(1,3) (3,1)rectangle(4,3);
 \fill[water](1,0)rectangle(2,5) (2,0)rectangle(3,4);
 \draw[ink!75](1,1)--(1,3) (2,0)--(2,4) (3,1)--(3,3) (4,1)--(4,2);
 \foreach \i in {0,...,4}\node at (\i+.5,1.5){$v_{\i}$};
 \node[ink,font=\small\sffamily] at (2.5,-.7){$B=\{v_1,v_2\}$};
 \else
 \fill[water](1,1)rectangle(3,3);
 \draw[ink!65] (1,1) rectangle (3,3) (1,2)--(3,2) (2,1)--(2,3);
 \foreach \x in {1,2}\foreach \y in {1,2}
  \fill[ocean](\x+.5,\y+.5)circle[radius=2.3pt];
 \node[ink,font=\small\sffamily] at (2.5,-.7){$I(A)\times I(B)$};
 \fi
\fi
\draw[very thick,ink]\poly;
\end{scope}}
\end{tikzpicture}
\caption{Gold tiles are marked. Both components are paths. Their
intersection contains four pixels and no positive length of the boundary.
The two mixed pixels used in a rectangle test can occur in such grids
even though the assigned pixels themselves have boundary contacts.}
\label{fig:132product}
\end{center}

\steps{Why group components?}
A marked tile can have many small branches on one side. A separator
bound in terms of their number would charge too much for covering
the tiles at a separator. We aggregate them to get a graph whose
number of vertices decreases in proportion to the scale.

At a fixed scale $D$, keep every component with a bridge as a cluster
by itself. In a tree with no marks use the entire tree. Otherwise every
remaining component has a unique marked neighbor. List its attachment
in the cyclic order of seams around that marked tile. Break the cyclic
list at each attachment to another mark or to a component with a
bridge. If there is no break, start at any attachment.

In each resulting run group consecutive components until their total
size reaches $D$, then start a new cluster. Keep any final nonempty
remainder as one cluster. Every cluster has at most $2D$ tiles. The
grouping is only used for the planar graph at this scale.

\begin{lemma}\label{lem:132size}
In a tree $T$ there are at most $13|T|/D+1$ clusters.
\end{lemma}
\begin{proof}
Let $s=|S_D|>0$. At most $|T|/D$ groups reach size $D$. The tree on
the marks from Section~\ref{sec:132marks} has $2(s-1)$ edge ends.
These give exactly the breaks in the cyclic lists. There are at most
$2s$ runs, including the case of one isolated mark. Add at most $s-1$
components with bridges. The result follows from $s\le 4|T|/D$.
The unmarked case needs one cluster.
\end{proof}

\clearpage
\subsection{Why the graph is planar}\label{sec:132plane}

Let $G_D$ be the simple bipartite graph of horizontal and vertical
clusters. Join two clusters whenever some pair of their constituent
components has a boundary contact. In particular every residual pixel
specifies an edge of this graph.

\begin{lemma}\label{lem:132plane}
The graph $G_D$ is planar and has at most $104k/D+2$ vertices. The
number of boundary contacts between pairs of components both having
bridges, counting each pair once, is at most $96k/D$.
\end{lemma}
\begin{proof}
Choose a distinct point in a witnessing open boundary interval for
each graph edge. Glue two copies of $P$ along their boundary, giving
a sphere. Use the horizontal partition in one disk. In each unmarked
tile join an interior point by straight segments to the chosen boundary
points on that tile and to the midpoints of seams needed to connect
its component. The segments within the tile meet only at the interior
point. A component with one marked neighbor also connects to the
midpoint of its attachment seam.

Within each marked tile connect the attachment midpoints of each
group by paths drawn just inside the perimeter, using only the arc
occupied by that consecutive group. Distinct groups can use disjoint
arcs. No boundary witness lies on a marked tile in this disk. We thus
have pairwise disjoint connected drawings for the horizontal clusters.
Make the transposed drawing in the other disk. At each witness leave
a short edge between the two drawings, trimming the two segments
near their common endpoint. Contract the connected drawings. This
embeds $G_D$ on the sphere.

The size bound follows by summing Lemma~\ref{lem:132size}. Components
with bridges have their own vertices, at most
$|S_D(T_H)|+|S_D(T_V)|\le4t/D$ in total. The subgraph they induce is
simple and planar, so has at most $3(4t/D)\le96k/D$ edges.
\end{proof}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.64cm,y=.49cm,font=\scriptsize\sffamily]
\filldraw[fill=sand!80,draw=ink,thick] (0,0)rectangle(12,1.7);
\foreach \x/\s in {0/1,1.6/2,3.2/3,8/5,9.6/6,11.2/7}{
 \filldraw[fill=stone!90,draw=ink](\x,1.7)rectangle(\x+.8,3.4);
 \draw[ink,thick](\x+.4,2.55)--(\x+.4,1.7);
 \fill[ink](\x+.4,2.55)circle[radius=1.8pt];}
\foreach \x/\c in {0/ocean,1.6/ocean,3.2/ocean,8/rust,9.6/rust,11.2/rust}
 \draw[\c,very thick](\x+.4,1.7)--(\x+.4,1.16);
\draw[ocean,very thick](.4,1.16)--(3.6,1.16);
\draw[rust,very thick](8.4,1.16)--(11.6,1.16);
\node[ink] at (6,.6){Marked tile};
\fill[stone!90](5.5,1.7)rectangle(6.3,3.73);
\draw[ink] (5.5,3.73)--(5.5,1.7)--(6.3,1.7)--(6.3,3.73);
\draw[ink,dashed](5.5,3.73)--(6.3,3.73);
\draw[->,thick,ink] (5.9,2.1)--(5.9,3.54);
\node[ink,anchor=south,align=center] at (5.9,3.77){To another mark};
\node[ocean,anchor=south] at (2,3.48){One cluster};
\node[rust,anchor=south] at (10,3.48){Another cluster};
\end{tikzpicture}
\caption{A mark with many incident branches. The middle attachment
leads to a component with a bridge. Connecting each consecutive group
separately avoids crossings and avoids identifying the groups.}
\label{fig:132cluster}
\end{center}

\noindent
This graph depends only on the two partitions. Its vertices represent
clusters of tiles. It makes no assertion about the existence of a
planar support on an arbitrary family of covering rectangles.

\clearpage
\section{Separating demands and rejoining rectangles}\label{sec:132separate}

Consider a trial with two consecutive scales $D$ and $E=QD$. The
algorithm will take the smallest cover among all $m$ trials. It uses
no optimum solution and need not know $k$.

\begin{lemma}[Separator cost]\label{lem:132sep}
For an integer $r\ge4$, one can buy at most $9000k/\sqrt r$ additional
tiles so that the remaining demands are partitioned among pieces of
$G_D$ on at most $r$ vertices each. Each piece involves at most $2Dr$
tiles and at most $4bDr$ distinct residual pixels.
\end{lemma}

\begin{proof}
If $G_D$ has $n_D\le r$ vertices, keep each connected component. Otherwise
apply the planar separator theorem of Lipton and Tarjan~\cite{LT132}
recursively. At a call on $s>r$ vertices delete at most $3\sqrt s$
vertices, leaving parts of size at most $2s/3$ with no edges between
parts. Charge each vertex of the call $3/\sqrt s$. Along any chain
of calls containing it the charges sum to at most
\[
  \frac{3}{\sqrt r}\sum_{j\ge0}(2/3)^{j/2}<\frac{20}{\sqrt r}.
\]
At most $20n_D/\sqrt r$ vertices are deleted. Buy all the tiles of
each deleted cluster, at most $2D$ per vertex. For $n_D>r\ge4$,
Lemma~\ref{lem:132plane} gives $n_D\le208k/D$, so the cost is at most
$8320k/\sqrt r$.

Use as pieces the connected components that remain. A surviving pixel
has both cluster vertices present and they are adjacent. All choices
for a surviving vertex demand belong to the same piece. Indeed the
three incident pixels of a reflex vertex give three edges linked
through their common endpoints as in Figure~\ref{fig:132or}. If any
one option has been bought, the demand is already served. There are
at most $2Dr$ tiles in a piece, and each horizontal tile has at most
$2b$ residual pixels by Lemma~\ref{lem:132two}.
\end{proof}

\steps{What separation tells us}
Suppose a feasible rectangle covers two remaining pixels
$p=(h,v)$ and $q=(u,w)$ in different pieces. The two mixed incidences
$h\sim w$ and $u\sim v$ hold by Lemma~\ref{lem:132test}. Neither pair
can have a boundary contact between its $D$-components. Such a contact
would join two surviving vertices by an edge of $G_D$, putting both
pixels in the same piece. The same argument shows that pixels sharing
a fine component in either orientation stay in one piece.

The pieces are graph components. They impose no geometric restriction
on how far a chosen rectangle can extend in $P$.

\clearpage
\subsection{The information sent between pieces}\label{sec:132types}

Inside a piece, a \emph{block} is a nonempty set of pixels fitting in
one feasible rectangle. A block can be covered separately for cost one.
We can sometimes save a rectangle by pairing two blocks. We call a
block offered for such a pairing a \emph{terminal}.

\steps{Types at the larger scale}
Use the $E$-components, before grouping. A \emph{type} is a pair
$\tau=(A,B)$ of a horizontal and a vertical component with a boundary
contact, both having bridges. Let $g$ be the number of types. By
Lemma~\ref{lem:132plane},
\begin{equation}\label{eq:132types}
                 g\le96k/E.
\end{equation}
A block can be a terminal of this type if all its horizontal labels
lie in $I(A)$ and all its vertical labels lie in $I(B)$. It has at
most one such type. A terminal still has to pass the rectangle test
for its own pixels.

For paths $I,J$ of horizontal and vertical tiles write $I\sim J$ if
every tile of $I$ meets every tile of $J$. Distinct types
$\tau=(A,B)$ and $\sigma=(C,F)$ are \emph{compatible} when
\begin{equation}\label{eq:132sub}
              I(A)\sim I(F)\qquad\text{and}\qquad I(C)\sim I(B).
\end{equation}
These are finite tests on the two trees, computable before any block
is chosen.

\begin{lemma}[Substitution]\label{lem:132sub}
Any terminal of type $\tau$ can be paired with any terminal of a
compatible type $\sigma$. Their union fits in a single rectangle.
\end{lemma}
\begin{proof}
The two blocks pass the rectangle test separately.
Condition~\eqref{eq:132sub} supplies every mixed incidence between
the two blocks. Apply Lemma~\ref{lem:132test} to the union.
\end{proof}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.45cm,y=.39cm,font=\scriptsize\sffamily]
\foreach \x/\y/\c in {0/3/stone,5/3/water,0/0/water,5/0/stone}{
 \fill[\c] (\x,\y)rectangle(\x+4,\y+3);
 \foreach \i in {0,...,3}\foreach \j in {0,...,2}{
  \draw[white,thin](\x+\i,\y+\j)rectangle ++(1,1);}
 }
\foreach \x/\y in {.5/4.5,2.5/5.5,7.5/.5,6.5/1.5}
 \fill[ink](\x,\y)circle[radius=2.4pt];
\node[ink] at (2,6.65){$I(B)$};
\node[ink] at (7,6.65){$I(F)$};
\node[ink] at (-1,4.5){$I(A)$};
\node[ink] at (-1,1.5){$I(C)$};
\node[ocean] at (2,1.5){complete};
\node[ocean] at (7,4.5){complete};
\node[anchor=west,text width=8.4cm,align=left,font=\small] at (11,3.2)
{The gray blocks need only contain the products required by the chosen
terminals. In the green blocks every entry must be present.};
\end{tikzpicture}
\caption{The incidence matrix for a substitution. Dots denote selected
pixels. Row and column groups denote tile labels.}
\label{fig:132sub}
\end{center}

\clearpage
\subsection{Why one trial captures almost all savings}\label{sec:132gap}

Fix an optimum of size $k$ and enlarge it maximally. For every demand
left after the fixed purchase, choose one pixel that serves it in the
optimum. Give each distinct chosen pixel one owner, an optimum rectangle
containing it. All demands using the same pixel have the same owner.
These choices precede
\emph{all} trials. They will only be used for analysis.

\begin{lemma}[Two consecutive scales]\label{lem:132gap}
For at least one trial the surviving demands can be covered using ordinary
blocks and pairs of compatible terminals at total cost at most
$k+4k/m$. An ordinary block costs one and a pair costs one. Every
individual block lies in one piece.
\end{lemma}
\begin{proof}
For each optimum rectangle $R$ list the fine horizontal components and
the fine vertical components of its chosen pixels. Each list has size
at most two. Track the at most four pairs in the Cartesian product of
these lists, including the mixed pairs. At each scale record whether
their containing components have a boundary contact. Since marks are
nested, each record can change only once, from absent to present.

Call an owner exceptional in a trial if any record changes between $D$
and $E$. There are at most $4k$ changes in total, so there is a trial
with at most $4k/m$ exceptional owners. Fix that trial. Ignore the
demands already served by its separator purchase, keeping the original
choice of pixel and owner for every other demand.

For one owner, all surviving chosen pixels with a common fine horizontal
component lie in one piece. Hence the owner uses at most two pieces.
If there is just one, use one ordinary block. If there are two and the
owner is exceptional, use one ordinary block in each, costing one extra
rectangle. Empty owners cost nothing.

It remains to consider a nonexceptional owner using two pieces.
Each part uses a single fine horizontal component, different from
the other's. Otherwise some fine component would occur in both pieces.
The same holds vertically. Denote the $E$-component pairs of the parts
by $(A,B)$ and $(C,F)$.

Choose one pixel from each part. Both mixed incidences exist because
the two pixels have the same owner. Neither mixed pair has a boundary
contact at $D$, by separation. Neither has one at $E$, by the choice
of owner. Lemma~\ref{lem:132grid} applied twice gives
\eqref{eq:132sub}. Varying the two pixels shows that every label in
either part lies on the required bridge.

Each unmixed pair has a boundary contact, since its part contains a
residual pixel. Thus both pairs are types. They are distinct, for
otherwise a mixed pair too would have a boundary contact. The parts
fit separately and can be paired as compatible terminals for cost one.
Summing proves the bound.
\end{proof}

\noindent
Only the original component contacts were tracked. Neither the grouping
of branches nor the choice of separators needs to agree between trials.

\clearpage
\section{Choosing the blocks by linear programming}\label{sec:132lp}

The algorithm knows the pieces and the types. It does not know which
rectangles of an optimum would join the pieces. To avoid guessing this
matching we count the terminals of each type.

\steps{Local configurations}
In every nonempty piece $i$ enumerate the following choices.
\begin{enumerate}
\item Select a subset of the residual pixels in that piece meeting all
its remaining demands. In particular a surviving corner demand requires
at least one of its options.
\item Partition the selected pixels into nonempty blocks. Test that
each block fits in a rectangle.
\item Designate each block as ordinary or, if eligible, as a terminal
of its unique type. Give each terminal a tag $0$ or $1$.
\end{enumerate}
The tags are bookkeeping. Either end of an intended pair can take tag
$0$, with the other taking tag $1$. This allows ordinary bipartite
matching after rounding. A configuration always exists since single
pixels are allowed. When several demands use a common pixel,
select it only once, as in Lemma~\ref{lem:132gap}.

\steps{Balance equations}
Let $\mathcal C_i$ be the configurations in piece $i$.
For $c\in\mathcal C_i$, let $a_{ic}$ be its ordinary block count and
$d_{ic,u}$ its terminal count of tagged type $u$. Make a bipartite graph
$J$ with the tag-$0$ types on one side and tag-$1$ types on the other.
Join opposite tags exactly when the underlying types are compatible.
A variable $x_{ic}$ gives the weight on configuration $c$, and $y_e$
the number of pairs on edge $e$, initially fractional. Solve
\begin{equation}\label{eq:132lp}
\begin{aligned}
 \text{minimize}\qquad &\sum_i\sum_{c\in\mathcal C_i}a_{ic}x_{ic}
                     +\sum_{e\in E(J)}y_e\\
 \text{subject to}\qquad
 &\sum_{c\in\mathcal C_i}x_{ic}=1 &&\text{for each piece }i,\\
 &\sum_{e\ni u} y_e=\sum_i\sum_{c\in\mathcal C_i}d_{ic,u}x_{ic}
                    &&\text{for each tagged type }u,\\
 &x_{ic},y_e\ge0 .
\end{aligned}
\end{equation}
Each pair accounts for two terminals and costs one. Ordinary blocks
incur their own unit costs. Lemma~\ref{lem:132gap} gives an integral
feasible solution of value at most $k+4k/m$ in at least one trial,
by assigning opposite tags to each of its pairs. The linear program
may have an even smaller optimum.

\clearpage
\subsection{Rounding without guessing the partners}\label{sec:132round}

\begin{lemma}[Rounding]\label{lem:132round}
From a basic optimum of \eqref{eq:132lp} of value $Z$ one can cover
the remaining demands at cost at most
\[
                    Z+4Drg\ \le\ Z+\frac{384r}{Q}\,k .
\]
\end{lemma}
\begin{proof}
Let $p$ be the number of pieces in the program. There are at most
$p+2g$ independent equations. At a basic solution the columns
corresponding to positive variables are linearly independent.
Each piece needs at least one positive configuration variable, so at
most $2g$ pieces can have two or more. Set these pieces aside and keep
the unique positive configuration in every other piece. Its weight
is one.

Buy all the horizontal tiles of each piece set aside. They cover all
its remaining pixels, including every option for each vertex demand.
The cost is at most $2Dr$ per piece, or $4Drg$ in total. By
\eqref{eq:132types} and $E=QD$ this is at most $384rk/Q$.

\steps{What happens to the abandoned partners}
Write $F=\sum_e y_e$ in the basic optimum. Its terminal mass is $2F$.
Let $\ell_u$ be the terminal mass lost at tagged type $u$ when we set
aside pieces. Put $M=\sum_u\ell_u$. The retained configurations have
integer terminal counts $n_u$, totaling $2F-M$.

Reduce the edge weights until every tagged type has incident weight at
most $n_u$. Process each vertex once, removing only its current excess.
At vertex $u$ this removes at most $\ell_u$, since the original incident
weight was $n_u+\ell_u$. Previous reductions only help. The remaining
fractional matching has size at least $F-M$.

The graph is bipartite with integer capacities $n_u$. By integral
maximum flow there is an integer matching with these capacities of
size at least $F-M$. Explicitly, connect the source to the tag-$0$
vertices and the tag-$1$ vertices to the sink with the given capacities.
Direct each compatibility edge from tag $0$ to tag $1$ with capacity
at least the total number of terminals. Successive augmentations find
an integer maximum flow.

Use distinct available terminals for the incidences matched at each
vertex. Lemma~\ref{lem:132sub} makes every resulting pair feasible.
Cover each unmatched terminal by its own box. The terminal cost is at
most
\[
                 (2F-M)-(F-M)=F.
\]
Retained ordinary blocks cost at most their original contribution to
$Z$. Only the direct purchase for pieces set aside adds to $Z$.
\end{proof}

\clearpage
\section{Guarantee and running time of the scheme}\label{sec:132guarantee}

\begin{proof}[Proof of Theorem~\ref{thm:132scheme}]
Use the following integers for $0<\varepsilon\le1$.
\begin{equation}\label{eq:132par}
 b=\left\lceil\frac{256}{\varepsilon}\right\rceil,\quad
 m=\left\lceil\frac{16}{\varepsilon}\right\rceil,\quad
 r=\left\lceil\left(\frac{36000}{\varepsilon}\right)^2\right\rceil,\quad
 Q=\left\lceil\frac{1536r}{\varepsilon}\right\rceil .
\end{equation}
Compute both tile trees, the nested marks and the fixed cover.
For each $i=0,\ldots,m-1$ perform a fresh trial.
\begin{enumerate}
\item At $D=bQ^i$ build $G_D$ and buy the tiles of its separator
clusters. Discard every demand served by a purchase, including a
corner if any of its options is served. Keep the remaining pieces
of size at most $r$.
\item At $E=QD$ list the types and test compatibility. Enumerate
configurations in the pieces of the first graph.
\item Solve \eqref{eq:132lp}, apply Lemma~\ref{lem:132round}, and take
the union with the fixed and separator purchases. Empty residual
instances require no linear program.
\end{enumerate}
Output the smallest cover found. Only the proof selects a favorable
trial. In that trial the four error terms give
\begin{equation}\label{eq:132bound}
 |{\cal R}|\ \le\
 k\left(1+\underbrace{\frac{64}{b}}_{\text{initial}}
 +\underbrace{\frac{9000}{\sqrt r}}_{\text{separator}}
 +\underbrace{\frac{4}{m}}_{\text{changes}}
 +\underbrace{\frac{384r}{Q}}_{\text{rounding}}\right)
 \ \le\ (1+\varepsilon)k .
\end{equation}

\steps{Complexity}
All geometry uses comparisons of vertex coordinates and the compressed
grid. The graph constructions, separator calls and tests of products are
polynomial. A piece has at most $s=4bDr$ distinct candidate pixels.
It has at most $(6s)^s$ configurations, by selecting a subset, labeling
its blocks and choosing the status of each block. Each eligible block
has at most one untagged type. All tests on a configuration are
polynomial in the input and in $s$.

The linear program has rational data of polynomial encoding length in
the resulting description. A basic optimum can be found in polynomial
time by exact linear programming~\citep{Schrijver132}. One may
fix the optimal value and successively minimize coordinates on the
optimal face to obtain a vertex. The feasible region is bounded and
vertex coordinates have polynomial bit length by determinant bounds.
The flow step is polynomial as well. Since $D\le bQ^m$, these bounds
give $f(1/\varepsilon)N^{O(1)}$, as claimed.
\end{proof}

\noindent
Direct enumeration gives a double exponential upper bound on $f$ in
$O(\varepsilon^{-1}\log(2/\varepsilon))$, since $\log(4bDr)$ is at most
of this order. Theorem~\ref{thm:two-sweeps} avoids this dependence.

\clearpage
\section{A faster implementation}\label{sec:132fast}

The direct enumeration has a large dependence on the accuracy, since
even the number of pixels in one piece can be exponential in
$1/\varepsilon$. We can enumerate the pixels only at the smallest
scale. At higher scales we keep counts of terminals. We round these
counts during the computation and charge the resulting extra rectangles
separately from the rounding of the final linear program.

\begin{corollary}\label{cor:132fast}
The guarantee of Theorem~\ref{thm:132scheme} can be obtained in time
\[
 \exp\!\left(O\!\left(\varepsilon^{-4}
          \log^3(2/\varepsilon)\right)\right)N^{O(1)}.
\]
\end{corollary}

\steps{Where to make cuts}
We retain the trials $D=bQ^i$ and $E=QD$, $0\le i<m$, but take
$Q=4^s$ and include marks for every intermediate scale $b4^j$,
$0\le j\le ms$. Put $L=ms$. In a trial we separate at
\emph{every} scale from $b$ through $D$, at most $L$ levels.
The last step, from $D$ to $E$, still uses the linear program.
The parameters are given at the end of the proof.

\steps{Controlling the number of bridges}
Use the following version of Lemma~\ref{lem:132marks}. When refining
from $4d$ to $d$, work separately in each unmarked $4d$-component $C$.
The bottom-up rule in $C$ gives $a\le |C|/(d+1)$ fresh marks.
Close under branches of the subtree joining these and the $q\le2$
old marked neighbors of $C$. This adds at most
$\max(0,a+q-2)\le a$ marks, since the leaves are among the specified
vertices. If there are fewer than two specified vertices, no closing
is needed. At the largest scale use the full tree with $q=0$.
As before every component has at most two marked neighbors and the
size bound holds. In particular
\[
 |S_d|\le |S_{4d}|+2|T|/d\le 4|T|/d.
\]

In $C$ the number of child components with bridges is at most
$2a+1$ when $q=2$ and at most $2a$ otherwise. Indeed the tree on the
new marks and the $q$ old neighbors, obtained by pruning and
suppressing as in Section~\ref{sec:132marks}, has at most that many
edges. If there are no marks, there are no bridges. The extra one
in this bound is needed only for a component that is itself a bridge
component at the parent scale.

\clearpage
\subsection{Nested pieces and the promotion of terminals}\label{sec:132nested}

At each cut level use Lemma~\ref{lem:132sep} on the clustered graph
with threshold $r_0$ at $b$ and $r\ge r_0$ above it. Buy all separator
tiles at all these levels. After each purchase discard the demands it serves.
Compute the tables only after all cuts. At every level a block needs
only the pixels selected for surviving demands.

\steps{Return to the original components}
For the tables use one vertex per unmarked component, with edges for
boundary contacts. Remove every component in a deleted cluster and
every component contained in a component removed at a coarser cut
level. The latter removals cost nothing extra. Take the connected
components of this remaining graph as pieces. A piece is contained in
one piece of the clustered graph, since every edge maps to an edge of
that graph. It therefore contains at most $2dr$ tiles at scale $d$
and at most $2br_0$ at $b$.

Every surviving component has a unique surviving parent, and every
contact persists. A child piece consequently lies in a unique parent
piece. No nesting of the cluster groupings is needed. All options of
a surviving demand still lie together at the finest level by the
shared labels of the incident pixels. They stay together at higher
levels. A component used by any surviving option cannot have been
removed, since the corresponding tile would have been bought.

\steps{Promotion depends only on type}
Use the type definition of Section~\ref{sec:132types} at each level.
A child bridge is either wholly on the parent bridge or disjoint from
it. If the parent has no bridge, regard its bridge as empty. Otherwise
consider the path formed by the parent bridge together with its two
marked neighbors. Its endpoints remain marked at the child scale.
If the path enters the unmarked child component, it must leave through
a different marked neighbor. Its intersection with that component
is therefore exactly the child bridge. Since the endpoints of the
parent path are marked, this intersection lies on the unmarked
parent bridge itself.

Thus a terminal can be passed to the parent precisely when both its
bridges lie on the corresponding parent bridges. The parent's contact
persists from the child. Either \emph{every} terminal of a type is
eligible for the same parent type or none is. The same argument
applies to the final jump from $D$ to $E$.

\steps{How many child types matter?}
In a parent piece at $4d$ there are at most $8dr$ tiles and at most
$r$ components having bridges, since each of the latter occupies its
own cluster. Summing the preceding bound on child bridges gives at most
$16r+r=17r$ child components with bridges. Their induced planar graph
has at most $51r$ contact edges. Each such edge defines one untagged
child type, occurring in at most one child piece because its endpoints
are adjacent. The number of pieces carrying no type can be large.

\clearpage
\subsection{Computing a table in each piece}\label{sec:132table}

A table entry specifies counts of unpaid terminals by tagged type, the
least cost already incurred for these counts, and a choice realizing
that cost. Tags are assigned at the finest scale. They remain unchanged
when a terminal is promoted. A terminal incurs cost only when it is
paired or covered separately. For equal counts one cheapest choice
suffices. Indeed every subsequent pairing test and promotion depends
only on the tagged type. Extra coverage outside the assigned pixels
is never required.

\steps{The finest pieces}
At scale $b$ enumerate the configurations in Section~\ref{sec:132lp}
with types taken at $b$. Charge ordinary blocks one each and store
the tagged terminal counts. Two parts of one rectangle already in a
common finest piece can be represented by a single ordinary block.

\steps{From $d$ to $4d$}
For a parent piece, choose one table entry for each of its children.
Children without types contribute only their scalar minima. For every
tagged child type choose the number of terminals to promote, requiring
it to be a nonnegative multiple of
\[
                z_d=1+\left\lfloor\frac{\varepsilon d}{960 L}\right\rfloor .
\]
It must be at most the available count and must be zero if promotion
is impossible. Sum these chosen numbers by tagged parent type to get
the new counts. Use any terminals of the indicated types to realize
them.

Pool the remaining terminals from these children. Match as many as
possible by the bipartite flow of Lemma~\ref{lem:132round}, using
compatibility at $d$. This last detail matters. Two pieces can merge
at $4d$ just when a mixed contact appears. We can still use the
previous types to join their terminals. Charge one per pair and one
per leftover terminal. Add the children's costs and retain one least
cost realization of each new vector.

\steps{From $D$ to $E$}
Promote every eligible terminal and close each ineligible one
separately. For a table entry $c$ of piece $i$, let $C_{ic}$ be its
stored cost at $D$ and let $q_{ic}$ count terminals that cannot be
promoted to $E$. The column in the final linear program has cost
\[
                      a_{ic}=C_{ic}+q_{ic}.
\]
Only the promoted terminals contribute to the new counts $d_{ic,u}$,
where $u$ is a tagged type at $E$. Their cost is still unpaid.

Along with the pair variables of~\eqref{eq:132lp}, allow a singleton
variable $w_u\ge0$ for each tagged type. Add $w_u$ to the incident
edge sum in the balance equation for $u$, and add $W=\sum_u w_u$
to the objective. Each promoted terminal is thus paid for exactly
once, either in a pair or as a singleton.

The number of equations is unchanged. After setting aside fractional
pieces, there are $2F+W-M$ retained terminals in the notation of
Lemma~\ref{lem:132round}. Deleting at most $M$ edge mass still suffices
because the original incident weights are at most the original
terminal counts. Matching at least $F-M$ pairs gives terminal cost at
most $F+W$. The same $384rk/Q$ rounding bound follows.

\clearpage
\subsection{Cost of rounding the counts}\label{sec:132quant}

\begin{proof}[Proof of Corollary~\ref{cor:132fast}]
Fix the comparison assignments before the trials as in
Lemma~\ref{lem:132gap}. Choose a trial with at most $4k/m$ exceptional
owners for the jump $D$ to $E$. Now ignore all demands served by any
separator purchase in that trial.

\steps{An intended schedule of pairings}
Each owner uses at most two finest pieces, since all its surviving
pixels with a common fine horizontal component stay together. A single
piece requires only an ordinary block. In the two-piece case each
part uses a single fine component of each orientation. The parts
remain intact as we move up the hierarchy. Their pieces can merge
but never separate again.

While the two parts occupy different pieces at a level, both mixed
contacts are absent there. By Lemma~\ref{lem:132grid} the parts are
compatible terminals at that level. Give them opposite tags. If the
pieces first merge at $4d$, match them at that update using their
$d$-types. If still separated at $4d$, both can be promoted because
their labels belong to the requisite parent bridges. Continue up to
$D$. For a pair still separated there, a nonexceptional owner permits
a match at $E$ by Lemma~\ref{lem:132gap}. An exceptional owner can
always pay for its two parts individually, using singleton variables
for any promoted parts. Without count restrictions the total cost
is at most $k+4k/m$.

\steps{Prematurely closed terminals}
At each intermediate update round down each intended promotion count
among still available terminals to a multiple of $z_d$. Cover the
omitted terminals separately. A surviving mate may continue on its
original schedule until the intended match, when it too can be covered
singly. No second pair is disturbed. A pair broken this way costs at
most one extra rectangle in total, even if both ends were omitted.

To see why retaining one cheapest entry per vector suffices,
argue up the hierarchy. Replacing a child entry by a cheaper one
with the same counts gives a bijection of unpaid terminals within
each tagged type. Transfer every pending promotion or match along
these bijections. Eligibility and the parent type depend only on
the child type, and Lemma~\ref{lem:132sub} preserves every scheduled
pair. The new child already serves its own demands. Thus the
schedule remains feasible, and maximizing the number of pairs among
the nonpromoted terminals can only lower the cost.

At each cut
level $d$ through $D$, a tagged type occurs in at most one piece
because its contact edge belongs to that piece. Thus we round at
most once per tagged type in the update from $d$ to $4d$ for $d<D$.
By~\eqref{eq:132types} there are at most $192k/d$ tagged types.
The loss at such an update is at most
\[
          \frac{192k}{d}(z_d-1)\le\frac{\varepsilon k}{5L}.
\]
There are at most $L$ such updates. A tagged type at $E$ can
occur in several $D$-pieces. This causes no extra loss because the
final jump from $D$ to $E$ uses the linear program without rounding
the promotion counts.

\clearpage
\steps{Parameters for the faster implementation}
Set
\[
 b=\lceil320/\varepsilon\rceil,\quad m=\lceil20/\varepsilon\rceil,
 \qquad r_0=\left\lceil(90000/\varepsilon)^2\right\rceil .
\]
Choose the smallest positive integer $s$ for which
\[
 Q=4^s\ge1920r/\varepsilon,\qquad
 r=\left\lceil(90000ms/\varepsilon)^2\right\rceil .
\]
Such an $s$ is $O(\log(2/\varepsilon))$, since the right side of the
inequality for $4^s$ is at most a constant times $s^2/\varepsilon^5$.
Recall $L=ms$. Combining the fixed purchase, all separator purchases,
changes of contacts, count restrictions and final rounding, the
relative excess is at most
\[
 \frac{64}{b}+
 \left(\frac{9000}{\sqrt{r_0}}+\frac{9000L}{\sqrt r}\right)
 +\frac4m+\frac{\varepsilon}{5}+\frac{384r}{Q}
 \ \le\ \varepsilon .
\]

\steps{Table size}
A finest piece contains at most $4b^2r_0$ candidate pixels. Direct
enumeration costs $\exp(O(b^2r_0\log(2br_0)))$ times a polynomial.
At scale $d$ a single tagged type can have at most $2bd$ terminals,
since its horizontal component has at most $d$ tiles and each terminal
uses a distinct residual pixel. At $b$ this is at most $2b^2$.
At $4d$ the count is a multiple of $z_d$ and is at most $8bd$.
Consequently each stored count, and likewise the number of promotion
choices for a given tagged type, has at most
\[
               1+2b^2+7680bL/\varepsilon
\]
possible values. This is polynomial in $1/\varepsilon$.

Since the $O(r)$ relevant child types each occur in at most one child
piece, choosing entries from \emph{all} children and choosing the
promotion counts takes $\exp(O(r\log(2/\varepsilon)))$ possibilities
per parent piece. The children having no types require only polynomial
work. Each update uses polynomial-time matching, and the final linear
program is polynomial in its explicit size. Actual counts are bounded
by the input grid size. Back pointers recover the boxes. Substituting
$r=O(\varepsilon^{-4}\log^2(2/\varepsilon))$ and
$b^2r_0=O(\varepsilon^{-4})$ gives the claimed time bound.
\end{proof}

\clearpage
\section{A fixed number of holes}\label{sec:hresult}

We prove Theorem~\ref{thm:hfixed} from Section~\ref{intro:hfixed}.
Let $P$ have $h$ holes and write $k$ for $\theta(P)$, $\theta_\partial(P)$
or $\theta_c(P)$ according to the objective. We seek a cover of size
at most $(1+\varepsilon)k+A(\varepsilon)h$. A feasible rectangle may
touch the boundary of a hole but may not enter its open interior.

\paragraph{Why the rectangle test needs a change.}
Let $P=[0,3]^2\setminus(1,2)^2$. Consider the bottom left and top
right unit squares. The horizontal tiles through them are the bottom
and top strips of the frame. The vertical tiles are the left and right
strips. Both horizontal tiles meet both vertical tiles. Yet the smallest
box containing the two squares is all of $[0,3]^2$, and its center
is outside $P$. This is exactly where the sufficiency direction of
Lemma~\ref{lem:132test} used the disk assumption.

\synopsis{We use the direct algorithm of
Sections~\ref{sec:132tiles}--\ref{sec:132guarantee}. Three steps
require additional arguments.}

\begin{enumerate}
\item \textbf{Paths.} Mark both ends of the seams outside a spanning
tree. Although a row or column may leave an unmarked component and
return, the paths used in the mixed products cannot do so.
Sections~\ref{sec:hmarks} and~\ref{sec:hgrid} establish this fact.
\item \textbf{Pairings.} Add directions to the types of blocks. The
directions specify which exits, or gates, a rectangle uses. The four
outer bands and a box between the gates together certify that the
rectangle lies in $P$. Sections~\ref{sec:htest}--\ref{sec:hnecess}
show both that this test suffices and that it preserves the pairings
needed for the comparison with an optimum.
\item \textbf{Separation.} Draw the graph of boundary contacts on the
double of $P$. Sections~\ref{sec:hgraph} and~\ref{sec:hplanar}
bound the number of vertices we delete to obtain a planar drawing.
The planar separator argument then applies to the remaining graph.
\end{enumerate}

\noindent
Section~\ref{sec:hcost} combines the costs, gives an explicit value
of $A(\varepsilon)$ and converts the additive bound into the
multiplicative guarantee for fixed $h$.

\clearpage

\subsection{Cutting the cycles of the tile graphs}\label{sec:hmarks}

Keep the definitions of horizontal and vertical tiles and pixels from
Section~\ref{sec:132tiles}. Distinguish the two \emph{tile graphs},
with a seam for each common side interval of positive length, from
the spanning trees we will select in them. The product description
of a pixel, the maximal enlargement argument, and the encoding of the
three demand sets in Section~\ref{sec:132pixels} use only runs. They
hold without change. We suppress collinear subdivision points and count
the vertices at which the boundary turns.

\begin{lemma}\label{lem:hmarks}
Each tile graph has exactly $h$ edges outside a spanning tree. The
total number $t$ of tiles satisfies $t\le8k+8h$. For the scales
$D=bQ^i$, $0\le i\le m$, $Q\ge4$, nested marking can be arranged so
that the total number $s_D$ of marks satisfies
\[
              s_D\le24k/D+32h .
\]
Each unmarked component is a tree of at most $D$ tiles, with at most
two edges to marked tiles, and all these edges belong to its chosen
spanning tree.
\end{lemma}
\begin{proof}
The seams of a fixed orientation are disjoint cuts between boundary
points. Each cut raises Euler characteristic by one, whether or not it
disconnects the current region. Equivalently, gluing the rectangular
tiles back along one closed interval per seam subtracts one per
gluing. Thus $v$ tiles and $e$ seams give $v-e=1-h$, and the graph
is connected. For $c$ convex and $u$ reflex vertices we have
$c-u=4-4h$ by turning angles. As in Lemma~\ref{lem:132trees},
$c\le4k$ and $e\le u$ in each orientation. This gives the bound on $t$.

Choose a spanning tree $T$ in each orientation. Mark both endpoints
of each omitted edge at all scales. Mark also the branch vertices
of the subtree spanning these mandatory marks. This costs at most
$4h$ marks per tree in total. No edge incident to an unmarked vertex
can now be a nontree edge.

Refine from coarse to fine as in Section~\ref{sec:132fast}, starting
with the mandatory marks and their branch vertices. In a current
unmarked component $C$, the bottom-up rule gives at most
$|C|/(D+1)$ fresh marks. Joining these to the at most two old adjacent
marks and closing under branches adds at most as many again.
The size and two-neighbor conclusions follow as in
Lemma~\ref{lem:132marks}. Summing the geometric series, the number per
tree is at most
\[
       4h+\frac{2|T|}{D}\sum_{j\ge0}Q^{-j}
       \le 4h+3|T|/D .
\]
Sum over the two trees and use $D\ge1$. The two attachment edges
of a component, when present, go to distinct marks since they are
tree edges.
\end{proof}

\clearpage
\subsection{Columns and rows in the presence of cycles}\label{sec:hgrid}

At the finest scale $b$ buy the marked tiles and the common strips
of the monotone paths between neighboring marks as in
Section~\ref{sec:132fixed}. The bridges are defined in the spanning
trees. In each tree their number is at most the number of marks, so
the initial purchase costs at most
\begin{equation}\label{eq:hpre}
                   2s_b\le48k/b+64h .
\end{equation}

\steps{Which paths are still contiguous?}
Run a generic column through one vertical tile, from its bottom to
its top. This is a simple path in the horizontal tile graph because
it cannot visit a rectangle twice. A simple path that leaves an
unmarked component and comes back must use both attachment edges in
that excursion. It can do so only if both endpoints are in the
component. In particular its intersection with the component is
contiguous if at least one endpoint is outside. This argument applies
also to subpaths and to horizontal rows in the other graph.

\steps{The two ends}
If the first marks above and below a pixel both exist, the intervening
column segment uses only tree edges and follows the unique bridge
between the two marks. Its common interval contains the width of the
pixel. Hence the initial purchase covers the pixel. The transposed
argument applies to rows. Lemma~\ref{lem:132two} follows as before.
In particular there are at most $2b$ residual pixels per tile, one
rectangle can have residual pixels in at most two fine components per
orientation, and every residual pixel has a boundary contact between
its components at every scale.

\begin{lemma}[Products extending to the marks]\label{lem:hprod}
Suppose a horizontal component $A$ and a vertical component $B$ meet
in a pixel but have no boundary contact. Both have bridges, monotone
including their marked ends. Their meeting pairs are precisely
$I(A)\times I(B)$. In addition, every tile of $I(A)$ meets both
marked ends of $I(B)$, and every tile of $I(B)$ meets both marked
ends of $I(A)$.
\end{lemma}
\begin{proof}
A generic column of the meeting pixel has neither endpoint in $A$,
since an endpoint there witnesses a boundary interval. It traverses
$I(A)$ and both of its marked neighbors. From each row on that bridge
the same argument now gives $I(B)$ and both of its marks. Repeating
the column argument for each tile of $I(B)$ gives the other extension.
Starting with any meeting pair shows that neither label can be off
its bridge. The traversals certify monotonicity.
\end{proof}

\noindent
The lemma gives no guarantee about a pair of two marked ends.

\clearpage
\subsection{The test for pairing two blocks}\label{sec:htest}

A bounding rectangle that surrounds a hole can pass the incidence test
of Lemma~\ref{lem:132test} but be infeasible. The necessity direction
still holds. For each block separately, always check that its entire
bounding box lies in $P$. This is a finite grid test.

\steps{A signed type}
As before, let $D$ be the scale of separation and $E=QD$ the scale
of the types. Start with a contacting pair $(A,B)$ of horizontal and
vertical $E$-components with bridges. Require both bridges, including
their marked ends, to be monotone in the respective coordinates.
Choose an outgoing vertical direction and an outgoing horizontal
direction. The two signs form part of the type. The corresponding
marked ends are its horizontal gate $a_A$ and vertical gate $b_B$.

The labels of a terminal of this type must be on $I(A)$ and $I(B)$.
Let $U_A$ be the portion from its selected horizontal tile farthest
from $a_A$ up to and including $a_A$, in the path order toward the
gate. Define $V_B$ in the same way toward $b_B$. Require
\[
                    U_A\sim V_B .
\]
Here the relation means that all tile pairs in the product meet. The
two paths have consecutive coordinate intervals, so this product
tiles a full rectangle containing the block and the gate pixel
$(a_A,b_B)$. Discard any putative type whose gate pixel does not exist.

\steps{Compatibility depends only on the types}
Take two signed types with component pairs $(A,B)$ and $(C,F)$.
Require opposite signs in both coordinates, $A\ne C$ and $B\ne F$.
Reflect coordinates so the first points up and right. Require $a_A$
to lie below $a_C$ or be the very same tile, and $b_B$ to lie to the
left of $b_F$ or be the very same tile. Strict order means disjoint
open height or width intervals in the given order. For any component
$X$ let $I^+(X)$ denote its entire unmarked bridge together with its
one outgoing gate. Require both
\begin{equation}\label{eq:hmix}
       I^+(A)\sim I^+(F),\qquad I^+(C)\sim I^+(B)
\end{equation}
and
\begin{equation}\label{eq:hcenter}
 \operatorname{box}\bigl((a_A,b_B),(a_C,b_F)\bigr)\subseteq P .
\end{equation}
The box in~\eqref{eq:hcenter} spans both \emph{whole} gate pixels.
It is checked directly, including its interior. None of the tests
between types depends on which terminal of a type is ultimately used.

\clearpage
\subsection{Why the gate test suffices}\label{sec:hsuff}

\begin{lemma}[Substitution with holes]\label{lem:hsub}
Any two terminals of compatible signed types fit in one feasible
rectangle.
\end{lemma}
\begin{proof}
Use the orientation of Section~\ref{sec:htest}. Let $Y_A,Y_C$ be
the vertical ranges of $U_A,U_C$, and $X_B,X_F$ the horizontal
ranges of $V_B,V_F$. Each is an interval, since its path is monotone
and consecutive. Let $X$ be the interval hull of $X_B$ and $X_F$,
and $Y$ the analogous hull of $Y_A$ and $Y_C$.

The two individual tests give $X_B\times Y_A$ and $X_F\times Y_C$.
The two mixed products in~\eqref{eq:hmix} give $X_F\times Y_A$
and $X_B\times Y_C$. For a row of $Y_A$, both corner rectangles
use the \emph{same horizontal tile} on that row. Thus the interval
between them is filled. The same holds for $Y_C$ and, by transposition,
for the columns in $X_B$ and $X_F$. One may use generic lines and
then take closures. We have covered
\[
       X\times(Y_A\cup Y_C) \quad\text{and}\quad
       (X_B\cup X_F)\times Y .
\]
Any point of $X\times Y$ still unaccounted for lies between the
gate intervals in both directions, hence in the box
of~\eqref{eq:hcenter}. If the two gates coincide in either direction,
there is no such gap in that direction. The entire rectangle is
therefore in $P$, and it contains both terminals.
\end{proof}

\begin{center}
\captionsetup{type=figure}
\begin{tikzpicture}[x=.67cm,y=.50cm,font=\small\sffamily]
\fill[stone] (0,0) rectangle (10,8);
\fill[water] (0,0) rectangle (3.3,2.6) (6.7,5.4) rectangle (10,8);
\fill[plum!65] (0,5.4) rectangle (3.3,8) (6.7,0) rectangle (10,2.6);
\fill[sand!80] (3.3,2.6) rectangle (6.7,5.4);
\draw[ink!45,thin] (0,2.6)--(10,2.6) (0,5.4)--(10,5.4)
 (3.3,0)--(3.3,8) (6.7,0)--(6.7,8);
\draw[rust,very thick,densely dashed] (2.5,1.8) rectangle (7.5,6.2);
\foreach \x in {2.5,6.7}\foreach \y in {1.8,5.4}
 \filldraw[fill=white,draw=rust] (\x,\y) rectangle ++(.8,.8);
\draw[ink,thick](0,0)rectangle(10,8);
\node at (1.53,1.05){local};
\node at (8.47,6.95){local};
\node at (1.53,6.95){mixed};
\node at (8.47,1.05){mixed};
\node[align=center] at (5,4){possible\\gap};
\node at (1.65,-.58){$X_B$};\node at (8.35,-.58){$X_F$};
\node at (-.68,1.3){$Y_A$};\node at (-.68,6.7){$Y_C$};
\node[anchor=west,text width=5.7cm,align=left,font=\small] at (11,4)
{The four white pixels are formed by the two horizontal and two
vertical gates. The dashed box is tested in full, even when its
sides already lie in the polygon.};
\end{tikzpicture}
\caption{The four corner products fill the outer bands by the interval
property of each tile. A hole in the middle would escape those tests.}
\label{fig:hgate}
\end{center}

\clearpage
\subsection{Why an optimum can use the test}\label{sec:hnecess}

Form the cluster graph at $D$ as in Section~\ref{sec:132plane}, using
the two spanning trees. In grouping the attachments at each marked
tile, include a break at every incident omitted seam. Assume that some
clusters have been deleted, their tiles purchased, and the remaining
graph divided into connected components. These are our pieces. We
bound the cost of such a separation below.

\begin{lemma}\label{lem:howner}
Fix the comparison assignments before the trials as in
Lemma~\ref{lem:132gap}. A nonexceptional owner with surviving pixels
in two pieces can be represented by two terminals of compatible
signed types.
\end{lemma}
\begin{proof}
At most two fine components of each orientation occur. Pixels sharing
one of those components stay together. Thus there is just one fine
pair per part. Write $(A,B)$ and $(C,F)$ for their pairs at $E$.
The mixed pairs meet by necessity in Lemma~\ref{lem:132test}.
They cannot have contacts at $D$, by separation, or at $E$, by
nonexceptionality. The two actual pairs have contacts. Hence
$A\ne C$ and $B\ne F$. Applying Lemma~\ref{lem:hprod} to both mixed
pairs places every selected label on its required monotone bridge.

Pick one selected pixel from each part. In the owner's rectangle $R$
their two horizontal labels occur along a common column. Indeed,
the horizontal segments from the pixels to the column remain in
their respective runs. Their heights are disjoint in their interiors.
Choose the first part to be lower. The path up this column from the
lower row to the upper row leaves $A$ through its upper mark $a_A$
and enters $C$ through its lower mark $a_C$. To see this, each path
portion inside an end component runs along its tree from a bridge
tile to an attachment, and height increases. An excursion returning
to that component is excluded by Section~\ref{sec:hgrid}.

This orders the \emph{entire} unmarked bridges, since all of $I(A)$
lies below $a_A$, which precedes or equals $a_C$, below all of $I(C)$.
The row argument orders the two vertical bridges. Reflect horizontally
if necessary. These orders give the same signs for all selected pixels.

It remains to check the \emph{full} gate pixels. The owner $R$ was
enlarged maximally before the assignments, so it contains every
selected pixel in its entirety. In particular its vertical projection
contains the full height intervals of the lowest and highest selected
pixels, including the extreme labels of $U_A$ and $U_C$ farthest
from the gates. The monotone order just proved places every intervening
band, including the full bands of $a_A$ and $a_C$, between those
extremes. The same argument for the leftmost and rightmost selected
pixels places the full width intervals of $V_B$ and $V_F$, including
both vertical gates, in the horizontal projection of $R$.

Fix a column in the interior of $R$ off the grid lines.
At the height of each selected pixel the horizontal segment to
this column stays in $R$, so the column visits its horizontal label.
From the lowest selected label to $a_A$ the column follows the unique
tree path, and likewise from $a_C$ to the highest selected label.
It therefore visits all of $U_A$ and $U_C$. A fixed generic row
similarly visits every label in $V_B$ and $V_F$.

For any such horizontal and vertical labels, take an interior height
of the first and an interior abscissa of the second. Their crossing
lies in $R$. The horizontal and vertical segments to the fixed column
and row stay in the respective runs, so the crossing has exactly
those labels. Varying both coordinates and taking closures puts
the entire pixel in $R$. This proves both individual product tests
and gives all four gate crossings. The central box lies in $R$,
and Lemma~\ref{lem:hprod} supplies the remaining mixed incidences
in~\eqref{eq:hmix}, including those with one marked end.
\end{proof}

\clearpage

\subsection{The contact graph on a surface}\label{sec:hgraph}

\begin{lemma}\label{lem:hsurface}
At scale $D$ the cluster graph $G_D$ has a computable embedding in a
closed orientable surface of genus $h$. Its vertex count $n_D$ and the
number $g_E$ of signed types at scale $E$ satisfy
\[
 n_D\le80k/D+108h+2,\qquad
 g_E\le288k/E+408h .
\]
\end{lemma}
\begin{proof}
Each cluster consists of at most $2D$ tiles. In an orientation with
$s>0$ marks, the tree compressed to these marks has $s-1$ edges.
Its edge ends account for $2(s-1)$ breaks in the cyclic lists.
The omitted seams add at most $2h$ breaks, since both endpoints of
each omitted seam are marked. Thus there are at most $2s+2h$ runs,
allowing also for a single mark with no breaks. There is at most
one incomplete group per run. There are at most $s-1$ components
with bridges. Groups reaching weight $D$, here measured in tiles,
number at most $|T|/D$. Allowing one extra cluster for a tree with
no marks, summing gives
\[
       n_D\le t/D+3s_D+4h+2\le80k/D+108h+2 .
\]

Draw the clusters as in Lemma~\ref{lem:132plane} in two copies of $P$.
The additional breaks ensure that a pendant group never has to cross
an omitted attachment in its cyclic interval. The omitted edges
connect marked tiles and need no drawing. Gluing the copies along
\emph{all} corresponding boundary curves produces a closed orientable
surface. Each copy has Euler characteristic $1-h$ and the attaching
circles have characteristic zero. The double has characteristic
$2-2h$ and hence genus $h$. The same contractions give an embedded
simple bipartite graph. The cyclic orders around the tile centers
and at the attachment arcs give its embedding by finite operations
on the coordinate grid.

At $E$ each component with a bridge occupies a cluster of its own.
There are at most $s_E$ such vertices. The induced simple graph has
at most $3s_E+6h$ edges by Euler's inequality. For completeness one
can cap a small regular neighborhood of each connected component
as below and use $3v-6+3g$ for a component with $v\ge3$ vertices
and Euler genus $g$. This follows by summing face lengths, each at
least three. Components of order one or two satisfy the weaker
bound $3v$. The sum of Euler genera is at most $2h$.
Each contact edge contributes at most four signed types, so
$g_E\le4(3s_E+6h)$, as asserted.
\end{proof}

\clearpage
\subsection{Deleting vertices to obtain a planar graph}\label{sec:hplanar}

We give the surface argument to specify the dependence on $h$.
The Euler genus of a connected closed orientable surface of genus $j$
is $2j$. For a disjoint union add the Euler genera.

\begin{lemma}\label{lem:hplanar}
Given a graph with $n$ vertices embedded in a closed orientable
surface of Euler genus $g$, and an integer $d\ge1$, we can find in
polynomial time at most $n/d+3dg$ vertices whose deletion leaves a
planar graph.
\end{lemma}

\begin{proof}
For a subgraph take small disks at its vertices and thin strips along
its edges. Cap each boundary circle of this regular neighborhood by
a disk. Call the resulting total Euler genus the \emph{drawing genus}.
The subgraph is cellularly embedded on the capped surface, meaning
that its faces are open disks. Its drawing genus is at most $g$.
Indeed, decompose the original surface into the neighborhood and
the closure of its complement. In gluing the pieces along circles,
the first gluings connecting different components add their genera
and any remaining gluings add handles. Capping the pieces separately
therefore cannot increase total genus.

Adding vertices and edges to a drawing cannot decrease its drawing
genus. An isolated disk contributes zero. A strip joining distinct
components adds zero to the sum, a strip joining distinct boundary
circles of the same component adds two, and a strip attached twice
on one circle adds zero. These counts follow by capping before and
after the attachment and using orientability.

\steps{Layers}
Choose a root and breadth-first layers in each connected component.
Delete a smallest residue class of layer indices modulo $d$, costing
at most $n/d$ vertices. Consider a component $H$ of the remaining
graph, and denote its drawing genus by $g_H$. If it contains the
root, put $q_H=1$. Otherwise let $q_H$ count the distinct boundary
circles of its neighborhood at which an edge to the preceding
deleted layer was attached. At least one exists. These circles
specify $q_H$ faces in the capped embedding of $H$.

Every vertex of $H$ lies within $d-1$ steps in $H$ of an incident
vertex of a specified face, or of the root in the root case. Follow
a shortest path toward the original root up to the first such vertex.
The following inequality charges both the genus and the number of
different faces needing access.
\begin{equation}\label{eq:hcharge}
             \sum_H\bigl(g_H+2(q_H-1)\bigr)\le g .
\end{equation}

\clearpage
\steps{Proof of the charge}
Build each original connected drawing in order of its blocks of
consecutive retained layers. Before adding a nonroot block, the
prefix through the preceding deleted layer is connected, by shortest
paths to the root. Add each $H$ of the block as a separate drawing,
then add one edge from each specified circle to the prefix. The first
edge joins components. Each subsequent edge has one end on a previously
untouched circle of $H$ and its other end on a different boundary
circle of the now connected drawing. It therefore adds two to the
drawing genus. The remaining edges and the next deleted layer
cannot reduce the total. A component containing the root contributes
$g_H$ directly. This proves~\eqref{eq:hcharge}.

\steps{A short cut graph}
Skip any $H$ with $g_H=0$. Otherwise, in each specified face insert
an auxiliary center and draw spokes from it to the incident vertices,
using the disk of the face. A vertex repeated on a face boundary
needs only one such spoke in that face. For a root component use
the root itself as the only center and add no spokes.

A simultaneous breadth-first search from the $q_H$ centers gives a
spanning forest of depth at most $d$, with one tree per center. Extend
it by $q_H-1$ joining edges to a spanning tree $T$. Among the edges
outside $T$, choose edges whose duals form a spanning tree of the
faces. Such a choice exists because a small neighborhood of the
embedded tree $T$ is a disk with connected complement. Curves between
faces can thus avoid $T$. Euler's formula leaves exactly $g_H$ edges
in neither tree.

The union of $T$ and those $g_H$ edges has disk complement after
taking a small regular neighborhood. Indeed the original face disks
are joined along a tree of dual adjacencies. Keep the leftover edges,
the joining edges and the paths in the forest from their endpoints
to their centers. This connected subgraph is obtained by pruning
unused tree branches. Pruning a leaf edge and its leaf disk preserves
the disk complement of a regular neighborhood. Deleting the original
vertices of the retained subgraph leaves a planar drawing, since
the remaining original graph avoids a sufficiently small such
neighborhood.

There are at most $2(g_H+q_H-1)$ paths. Each uses at most $d$
original vertices apart from a possible original root, counted once
more in the root case. There are at most $g$ positive-genus components.
By~\eqref{eq:hcharge} the extra cost is at most $2dg+g\le3dg$.
Together with the layer deletion this proves the lemma. Face walks,
forest construction, selection of the dual tree and pruning all
use polynomial time in the given embedding.
\end{proof}

\clearpage
\subsection{The cost of separating and recombining}\label{sec:hcost}

\begin{proof}[Proof of Theorem~\ref{thm:hfixed}]
Use the fixed purchase of~\eqref{eq:hpre}. As in the disk algorithm,
try every pair of consecutive scales $D,E=QD$ and take the smallest
cover obtained. We first bound the costs in one trial.

\steps{The separator}
Write $n=n_D$ and let $C_{\rm sep}$ be the number of tiles bought
for the separator. If $n\le r$, keep the connected components as
pieces and set $C_{\rm sep}=0$.

Suppose now that $n>r\ge4$. Lemma~\ref{lem:hsurface} gives
$n\le160k/D+216h$. For $0<h\le n$, apply Lemma~\ref{lem:hplanar}
with Euler genus $2h$ and $d=\lceil\sqrt{n/h}\rceil$. This deletes at
most $13\sqrt{nh}$ vertices since $d\le2\sqrt{n/h}$. For $h>n$ delete
all vertices, and for $h=0$ skip this step. Planar separator recursion
as in Lemma~\ref{lem:132sep} deletes at most $20n/\sqrt r$ more
vertices, leaving pieces of order at most $r$. Each deleted cluster
costs at most $2D$ tiles. Thus
\begin{equation}\label{eq:hsep}
\begin{aligned}
 C_{\rm sep}
 &\le 2D\left(13\sqrt{nh}+\frac{20n}{\sqrt r}\right)\\
 &\le \frac{6400k}{\sqrt r}+330\sqrt{Dhk}+4720Dh
 \qquad (n>r).
\end{aligned}
\end{equation}
The second inequality uses $\sqrt{x+y}\le\sqrt x+\sqrt y$,
$26\sqrt{160}<330$ and $26\sqrt{216}+4320<4720$.
For $n\le r$ the final bound holds directly since $C_{\rm sep}=0$.

\steps{Comparison with the optimum}
Discard the demands served by the separator. Every surviving
demand still lies in one piece, including all three
options at a reflex vertex. Each piece has at most $2Dr$ tiles and
at most $4bDr$ residual pixels. For the comparison, fix one owner
per selected pixel after the initial purchase and before the trials.
The at most four component contact records per owner are monotone
under coarsening. The proof of Lemma~\ref{lem:132gap} therefore
gives a trial with at most $4k/m$ exceptional owners. A nonexceptional
owner spanning two pieces uses Lemma~\ref{lem:howner}. Split
exceptional owners when needed and use an ordinary block for an
owner confined to one piece. This gives comparison cost at most
$k+4k/m$ in that trial.

\steps{The linear program}
Enumerate the same local configurations, now allowing any eligible
signed type for each terminal. Its tag $0$ or $1$ is a separate
choice. Use~\eqref{eq:132lp} with the new compatibility test.
Lemma~\ref{lem:hsub} permits arbitrary pairings on a compatible edge.
The basic optimum and flow argument in Lemma~\ref{lem:132round}
therefore incurs additional cost at most
\begin{equation}\label{eq:hround}
       4Drg_E \le 1152rk/Q+1632rDh .
\end{equation}

\clearpage
\steps{The additive guarantee}
For $0<\varepsilon\le1$ choose
\[
 b=\left\lceil\frac{240}{\varepsilon}\right\rceil,\qquad
 m=\left\lceil\frac{20}{\varepsilon}\right\rceil,\qquad
 r=\left\lceil\left(\frac{32000}{\varepsilon}\right)^2\right\rceil,
 \qquad Q=\left\lceil\frac{5760r}{\varepsilon}\right\rceil .
\]
In~\eqref{eq:hsep} use
\[
 330\sqrt{Dhk}\le \frac{\varepsilon k}{5}
                      +\frac{136125}{\varepsilon}Dh .
\]
Adding~\eqref{eq:hpre}, \eqref{eq:hsep}, the comparison cost and
\eqref{eq:hround}, the excess over $k$ in the favorable trial is
at most
\[
 \left(\frac{48}{b}+\frac{6400}{\sqrt r}
       +\frac{\varepsilon}{5}+\frac4m+\frac{1152r}{Q}\right)k
 +\left(64+\left(4720+\frac{136125}{\varepsilon}+1632r\right)D\right)h .
\]
Each of the five coefficients of $k$ is at most $\varepsilon/5$.
Since $D\le bQ^m$, we may take
\begin{equation}\label{eq:hA}
 A(\varepsilon)=64+
       \left(4720+\frac{136125}{\varepsilon}+1632r\right)bQ^m .
\end{equation}
All box tests, including those at gates, take polynomial time on the
compressed grid. Each block has at most four choices of signs and
two tags besides the ordinary option. The bound $4bDr$ on the number
of pixels therefore suffices for the same form of running time as
in Section~\ref{sec:132guarantee}. In particular the additive
algorithm has polynomial exponent independent of $h$ and
$\varepsilon$. We make no use of the faster table bound of
Corollary~\ref{cor:132fast} here.

\steps{From the additive estimate to a scheme}
Count the $n_P=c+u$ turns of $P$. By the proof of
Lemma~\ref{lem:hmarks}, $n_P=2c-4+4h\le8k+4h$. If
\[
       n_P>4h+16A(\varepsilon/2)h/\varepsilon ,
\]
then $A(\varepsilon/2)h\le\varepsilon k/2$. Running the additive
algorithm at accuracy $\varepsilon/2$ gives at most
$(1+\varepsilon)k$ rectangles.

Otherwise $n_P$ is bounded by a function only of $h$ and
$1/\varepsilon$. The grid has at most $n_P$ distinct coordinate
lines in either direction, so it suffices to enumerate subsets of
at most $n_P^4$ candidate grid rectangles and select a minimum
feasible cover. Maximal enlargement and the demand encoding justify
this exact search for all three problems. The resulting time bound
is $F(h,1/\varepsilon)N^{O(1)}$, as asserted.
\end{proof}

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\bibliographystyle{abbrvnat}
\bibliography{rectangle-cover-bounds-v22}
\end{document}